\documentclass[10pt,reqno]{amsart}
\usepackage[a4paper,top=14.5mm,bottom=13mm,left=24mm,right=15mm,headheight=15pt,headsep=13.0pt]{geometry}
\usepackage{amsmath,amssymb,mathtools,booktabs,xcolor,indentfirst}
\usepackage{enumitem,mathrsfs,xpatch}
\usepackage[expansion=false]{microtype}
\usepackage[unicode,colorlinks=true,linkcolor=blue,citecolor=red,
  urlcolor=red,filecolor=red,linktoc=all,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark,multicol,fancyvrb,embedfile}
\allowdisplaybreaks[3]
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem*{conj}{Conjecture}
\theoremstyle{definition}

\newcommand{\srcref}[2]{\href{https://github.com/lsernau/abc-lean/blob/6b1a33c1a32933e35fb9584b09ac00f74f4eea16/src/#1}{#2}}
\newcommand{\newref}[2]{\srcref{New/#1}{#2}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb R}

\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Tr}{\operatorname{Tr}}

\title{On the Markov Uniqueness Conjecture}
\author[Z. Fang]{ZiHang Fang}
\address{School of Mathematical Sciences, University of Science and Technology of China, 96 Jinzhai Road, Baohe District, Hefei, Anhui 230026, China}
\email{\href{mailto:jiuxun@mail.ustc.edu.cn}{jiuxun@mail.ustc.edu.cn}}
\author[J. Li]{Jinfeng Li}
\address{School of Mathematical Sciences, University of Science and Technology of China, 96 Jinzhai Road, Baohe District, Hefei, Anhui 230026, China}
\email{\href{mailto:beez@mail.ustc.edu.cn}{beez@mail.ustc.edu.cn}}
\author[W. Liao]{Wang Liao}
\address{School of Electronics Engineering and Computer Science, Peking University, 5 Yiheyuan Road, Haidian District, Beijing 100871, China}
\email{\href{mailto:wliao25@stu.pku.edu.cn}{wliao25@stu.pku.edu.cn}}
\author[Z. Lu]{Zerui Lu}
\address{Dalian University of Technology, Dalian 116024, Liaoning, China}
\email{\href{mailto:2479225756@qq.com}{2479225756@qq.com}}
\author[Q. Tang]{Qiyue Tang}
\address{Zhili College, Tsinghua University, Beijing 100084, China}
\email{\href{mailto:tangqy24@mails.tsinghua.edu.cn}{tangqy24@mails.tsinghua.edu.cn}}
\date{December 23, 2026}
\subjclass[2020]{Primary 11D25, Secondary 11G50, 11J97, 14G05}
\keywords{Markov numbers, Frobenius uniqueness conjecture, integral points, heights}
\hypersetup{pdftitle={On the Markov Uniqueness Conjecture},pdfauthor={ZiHang Fang, Jinfeng Li, Wang Liao, Zerui Lu and Qiyue Tang}}

\makeatletter
\newcommand{\MarkovBodyLayout}{%
  \newgeometry{top=14.5mm,bottom=13mm,left=13mm,right=13mm,headheight=15pt,headsep=13.0pt}}
\patchcmd{\@maketitle}{\dimen@34\p@}{\dimen@20\p@}{}{}
\AtBeginDocument{\color{black}}
\def\thm@space@setup{%
  \thm@preskip=3.6pt plus 1.5pt minus 1pt
  \thm@postskip=\thm@preskip}
\xpatchcmd{\@thm}{\let\thm@indent\noindent}
  {\def\thm@indent{\noindent\hbox to\normalparindent{\hfil}}}
  {}{\PackageError{markov}{Cannot set the theorem indent}{}}
\xpatchcmd{\proof}{\topsep6\p@\@plus6\p@}{\topsep3.6pt plus 1.5pt minus 1pt}
  {}{\PackageError{markov}{Cannot set proof spacing}{}}
\renewcommand{\tableofcontents}{%
  \begingroup
  \fontsize{7}{8.28}\selectfont
  \hypersetup{linkcolor=blue}%
  \def\@dotsep{4.5}%
  \renewcommand*{\tocsection}[3]{%
    \bfseries\@ifnotempty{##2}{\makebox[1.85em][l]{##2.}}##3}%
  \renewcommand*{\tocsubsection}[3]{\makebox[3.05em][l]{##2.}##3}%
  \renewcommand*{\l@section}{\@dottedtocline{1}{0pt}{0pt}}%
  \renewcommand*{\l@subsection}{\@dottedtocline{2}{1.2em}{0pt}}%
  \centerline{\normalsize\scshape Contents}
  \setlength{\columnsep}{14pt}
  \setlength{\multicolsep}{4pt}
  \begin{multicols}{2}\raggedcolumns
  \setTrue{toc}\@input{\jobname.toc}%
  \if@filesw\csname newwrite\endcsname\tf@toc
  \immediate\openout\tf@toc\jobname.toc\relax\fi
  \end{multicols}
  \removelastskip
  \clearpage%
  \endgroup\aftergroup\MarkovBodyLayout}
\let\MarkovAddresses\@setaddresses
\def\@setaddresses{\begingroup
  \hypersetup{urlcolor=blue}\MarkovAddresses\endgroup}
\xpatchcmd{\proof}{\trivlist}{\trivlist\itemindent=\normalparindent\relax}%
  {}{\PackageError{markov}{Cannot set the proof indent}{}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  {\normalparindent}{.5\linespacing\@plus.7\linespacing}{-.5em}%
  {\normalfont\bfseries}}
\newcommand*{\MarkovDisplaySpacing}{%
  \setlength{\abovedisplayskip}{2.55pt plus 1.5pt minus 1pt}%
  \setlength{\belowdisplayskip}{2.55pt plus 1.5pt minus 1pt}%
  \setlength{\abovedisplayshortskip}{0pt plus 1.5pt}%
  \setlength{\belowdisplayshortskip}{2.0pt plus 1.5pt minus .7pt}%
  \setlength{\jot}{2pt}%
}
\apptocmd{\normalsize}{\MarkovDisplaySpacing}{}{\PackageError{markov}{Cannot set display spacing}{}}
\AtBeginDocument{\MarkovDisplaySpacing}
\makeatother

\begin{document}
\begin{abstract}
We improve Doan's bound for the possible exceptions
to Frobenius's 1913 conjecture on Markov uniqueness.
Writing $T_0(x)=x$ and $T_{j+1}(x)=2^{T_j(x)}$, we prove that every
Markov number $m\le T_3(8.741850290809137075237011365)$ or $m\ge T_2(8987)$ is the largest entry of a unique
nondecreasing Markov triple.
\end{abstract}
\maketitle
{\small\tableofcontents}

\section{Introduction}\label{sec:intro}

A \emph{Markov triple} is a solution in integers of
\begin{equation}\label{intro:eq}
  a^2+b^2+m^2=3abm,\qquad 1\leq a\leq b\leq m .
\end{equation}
Write $r(m)$ for the number of such pairs $(a,b)$ and call $m$ a
\emph{Markov number} if $r(m)>0$. The first triples are $(1,1,1)$,
$(1,1,2)$, $(1,2,5)$, $(1,5,13)$ and $(2,5,29)$.

\begin{conj}[Frobenius \cite{Frob}]
Every Markov number $m$ satisfies $r(m)=1$.
\end{conj}

For $x>0$ put $T_0(x)=x$ and $T_{j+1}(x)=2^{T_j(x)}$ for $j\geq0$.

\begin{thm}\label{intro:main}
Put
\[
 H=3\cdot2^{426},\qquad k=\left\lfloor\frac{H-\log3}{\log2}\right\rfloor.
\]
If $r(m)>1$, then
\[
 T_3(8.741850290809137075237011365)<2^k<m<T_2(8987).
\]
\end{thm}

Thus uniqueness holds at both endpoints $2^k$ and $T_2(8987)$.
The upper endpoint lies strictly between $T_3(13)$ and $T_3(14)$
since $2^{13}<8987<2^{14}$. The two arguments are independent.
Sections~\ref{sec:descent}--\ref{sec:end} give the upper bound.
Section~\ref{sec:finite} proves the lower bound by a finite computation
which also separates the half lengths of different triples in that range.
The interval between the two bounds remains open.

\subsection{Earlier results}
Markoff \cite{MarkoffI,MarkoffII} studied the minima of indefinite
binary quadratic forms. In the normalization of \cite{Zagier}, the
values of $\inf_{(x,y)\in\Z^2\setminus\{(0,0)\}}|Q(x,y)|$ above $1/3$,
for real forms $Q$ of discriminant one, are
$(9-4/m^2)^{-1/2}$ with $m$ a Markov number.
For instance $(X^2+XY-Y^2)/\sqrt5$ has discriminant one.
The integral numerator takes the value $1$ at $(1,0)$ and has no
nontrivial integral zero, since $5$ is not a square. Its normalized
minimum is $1/\sqrt5$, the value for $m=1$.
Markoff's descent \cite[pp.~397--398]{MarkoffII} gives a tree of solutions of
\eqref{intro:eq}. The
exchange of a coordinate $z$ with $3xy-z$, for the other two
coordinates $x,y$, is an involution, since the sum of the two roots is $3xy$.
If $x\leq y$ and $y>1$, the value of the quadratic at $y$ is
$x^2-(3x-2)y^2<0$. Thus the exchange of the largest coordinate decreases
it strictly, and either other exchange increases the maximum.
For $x=y=1$ the two roots are $1$ and $2$.

Frobenius \cite[pp.~461, 474]{Frob} considered the solutions with
one coordinate fixed. Keep $m$ fixed and allow the other two
coordinates to be interchanged. If these are $x\leq z$ with $z>m$,
their exchange at $z$ lowers the maximum, whereas exchanging $x$
gives $3mz-x\geq2z$. The first assertion follows by evaluating
$Z^2-3mxZ+m^2+x^2$ at $\max(m,x)$ as in
Lemma~\ref{descent:integer}. For $m=x=1$ the step is $2\mapsto1$.
Once both coordinates are at most $m$, either exchange produces a
coordinate at least $2m$. Thus each orbit has a unique terminal pair.
Indeed, every edge has the same terminal pair at its two ends. The
conjecture asks whether the pairs for a given $m$ form at most one
orbit. See \cite{Aigner} for a historical account.

Descent to $(1,1,1)$ gives pairwise coprimality, since an exchange
preserves the greatest common divisor of the changed entry with
either retained entry. For $m>1$ we obtain
$(ba^{-1})^2\equiv-1\pmod m$. The identities
\[
 m^2+(a-b)^2=ab(3m-2),\qquad m^2+(a+b)^2=ab(3m+2)
\]
explain the other two moduli in the arithmetic criteria.
Baragar \cite{Baragar} proved uniqueness when any of $m,3m-2,3m+2$
is a prime, twice a prime or four times a prime. For the prime and prime power cases see
Schmutz \cite{Schmutz}, Button \cite{Button,ButtonII} and Lang and
Tan \cite{LT}. Zhang \cite{Zhang} proved that even Markov
numbers are $2$ modulo $32$ and established uniqueness when $3m-2$
or $3m+2$ is a prime power, four times a prime power or eight times
a prime power.

A second approach counts maxima with and without multiplicity.
Zagier \cite{Zagier} obtained
$\sum_{m\leq X}r(m)\sim c(\log X)^2$ for an explicit $c>0$.
On the modular punctured torus the associated geodesic length is
$2\operatorname{arcosh}(3m/2)$. McShane and Rivin \cite{MR} used
the length norm on homology to count simple geodesics.
Chen \cite{Chen} obtained the same leading term $c(\log X)^2$
for the number of distinct maxima. Subtracting the two counts gives
$\sum_{m\leq X,\ r(m)>0}(r(m)-1)=o((\log X)^2)$.
For a finite interval, Tan and Zhang \cite{TZ} report a verification
through $10^{500000}$, covering $239\,536\,376\,556$ triples.
Heffern \cite{HefRank} uses lattice reduction to treat the first
$2.627\times10^{33}$ Markov numbers in increasing order. This
counts positions in the sequence. An earlier version of Doan's
paper \cite[Abstract]{DoanIV} reports a lattice calculation for the range
$m\leq10^{8.52\times10^{40}}$.

Doan \cite[Theorem~1]{Doan} gave an explicit bound on every repeated
maximum. With $E=T_5(10^{16}\cdot14^5)$ and $F=T_5(10^{16}(E+6)^5)$,
his threshold is $2^{34000\cdot2^{24576}F^4}$.
Tang \cite{Tang} and Fang and Tang \cite{FT} obtained the bounds
$T_{10}(2400^4+2)$ and $T_3(150)$, respectively.
For the equation obtained by adding $k(ab+bm+ma)$ to the left side
of \eqref{intro:eq} and replacing $3$ by $3(k+1)$ on the right,
Lu and Tang \cite[Theorem~1.2]{TL} give
$\max\{k,m\}<T_3(70)$ for any repeated maximum and any integer $k\geq0$.
For the classical equation the bound in \cite[Theorem~1.1]{FLLT} is
\[
 m<T_2(559281718769483541)<T_3(59).
\]
Theorem~\ref{intro:main} reduces the upper bound on
$\log_2\log_2 m$ to $8987$.

\subsection{Two estimates for a pair of logarithms}
Suppose that $(a,b,m)$ and $(u,v,m)$ are distinct triples as in
\eqref{intro:eq}. For fixed $m$ the function
$(x^2+y^2+m^2)/(xy)$ decreases strictly in each variable on $(0,m]^2$.
Indeed its $x$-derivative is $(x^2-y^2-m^2)/(x^2y)<0$, and
the $y$-derivative follows by symmetry. We may thus take $u<a$ and $b<v$. Put
\[
 (j_1,j'_1)=(a,b),\qquad (j_2,j'_2)=(u,v),\qquad
 L=\log(3m),\qquad A_i=\frac{\log j_i}{\log m},\qquad D_*=2^{26}.
\]
Here and below $\log$ denotes the natural logarithm.
Since $3j_i j_i'm=j_i^2+(j_i')^2+m^2\leq3m^2$, we have
$j_i^2\leq j_i j_i'\leq m$. Thus $0\leq A_i\leq 1/2$.
For reduced fractions $r_i/q_i\in[0,1/2]$ with $1\leq q_i\leq D$, set
\begin{equation}\label{intro:errors}
 E_i=|q_i\log(3j_i)-r_i L|,\qquad
 \mathcal B_D=(24D+8)D\frac{E_1+E_2+8D^2}{L}.
\end{equation}
There are two ways a sufficiently good approximation could arise.
For small $D$ a bound for $|q_iA_i-r_i|$ suffices. For $D=D_*$ we need a
stronger conclusion. Each rational slope determines a sequence of root
exchanges. We use a single valuation to bound the product of the two integers
at the ends of these sequences.

The trace argument follows the use of reverse paths in
\cite{Doan,Tang,FT}. Section~\ref{sec:descent} derives the descent
bounds and separates all four pairs of conjugate terms.
Proposition~\ref{strategy:path} rules out simultaneous approximations
of the stated accuracy. Proposition~\ref{strategy:main} produces one
of two approximations from the same pair of triples. The comparison
in Section~\ref{sec:end} is made in the original integers.

\subsection{The two rank comparisons}
The arithmetic background is described in \cite{ATG,Lean}.
The only external mathematical inputs in the proof are definitions
and results from Sernau's Lean development with Claude \cite{Lean},
at revision \texttt{6b1a33c1a329}. We link each use to its source
in that revision. The verification reported by Sutherland
\cite{Sutherland} concerns that development. The arguments for the
Markov equation and the finite calculation are given here.
Sections~\ref{sec:digit}--\ref{sec:chain}
estimate heights at the integer and rational centres.
Section~\ref{sec:law} chooses a single dilation for the different
widths and a class of corners for the rank lower bound. The pairing
of Section~\ref{sec:pair} gives this lower bound on the same filtered
spaces to which Section~\ref{sec:cut} applies the height estimate.

The two comparisons use different integer bases. The trace words
give seventeen coordinates and require a single intersection.
For the two triples we first impose the relations on the common
parametrization. We then impose the incidence relation with its two
additional coordinates. The resulting twenty coordinates include
the quotient and remainder in a division by a multiple of $m$.
If both integral dependence conditions of Section~\ref{sec:tube} hold,
the representations in Section~\ref{sec:polar} give incompatible
bounds for the same relative rank.

Failure of the second condition gives one valuation for five families
of auxiliary polynomials. We extract a common factor in
Section~\ref{sec:orbit}. Its widths bound the degrees of the two
projections. The two extreme coefficients of its equation restrict
the possible slopes, and ramification of the projections supplies a
test polynomial in the remaining cases. These steps occupy
Sections~\ref{sec:edge}--\ref{sec:transfer}. Finally the remainder
in the integer division bounds the product of the descent integers.

\section{Weighted descent and the extreme terms of a trace}\label{sec:descent}

We first consider a single triple $(j,j',m)$. We use the same descent
twice. In one application its last coordinate is small at a non-Archimedean
place. In the other, the reverse sequence of exchanges determines a word in
two matrices.

\subsection{An integer associated to a fraction}
For a reduced $r/q\in[0,1/2]$ put $E=|q\log(3j)-rL|$. When $r=0$ we set
$C=3j$. Otherwise start with retained coordinates $j,j'$ of weights
$r,q-r$ and third coordinate $m$. Exchange the third coordinate by the
other root of the Markov equation. If the retained weights are unequal,
replace the coordinate of larger weight by the new root and subtract the
smaller weight from the larger one. The displaced coordinate is now the
third coordinate. At equal weights, take $C$ to be three times the new
root and stop.

\begin{lem}\label{descent:integer}
Suppose $L>2.1q(E+4q^2)$. The construction gives a positive integer
$C\geq3$ such that
\begin{equation}\label{descent:bound}
 E-2q^2\leq\log C\leq E+4q^2 .
\end{equation}
As a polynomial in $j,j',m$, the integer $C$ has degree at most $q$
and coefficient $\ell^1$ norm at most $2^{3q-1}$.
\end{lem}

\begin{proof}
The case $r=0$ is immediate since $q=1$. For $r>0$ write $x,y$ for the
retained coordinates, $\mu,\nu$ for their weights and $z$ for the third
coordinate. Put $X=\log(3x)$ and $Y=\log(3y)$. There is a nonnegative
unimodular matrix $B$ with
\begin{equation}\label{descent:matrix}
 \binom rq=B\binom{\mu}{\nu},\qquad
 \binom{\log(3j)}L=B\binom XY+\epsilon,\qquad
 |\epsilon_i|\leq (B_{i1}+B_{i2}-1)\log2 .
\end{equation}
Initially $B$ has rows $(1,0)$ and $(1,1)$. Indeed, for an ordered triple
with largest entry $z$ we have $3xy/2\leq z<3xy$ unless $x=y=z=1$.
To see this, evaluate $Z^2-3xyZ+x^2+y^2$ at $\max(x,y)$.
The result is negative unless $x=y=1$, in which case the roots are $1,2$.

Write $B=(b_{ij})$. Subtract $L/q$ times the first relation in
\eqref{descent:matrix} from the second and invert $B$. The error in
the first component is at most
\[
 b_{22}E/q+\big(b_{22}(r-1)+b_{12}(q-1)\big)\log2 .
\]
For the second use $b_{21},b_{11}$ in place of $b_{22},b_{12}$.
Since $\mu,\nu\geq1$, the two row sums are at most $r,q$. Hence
\[
 \max\{|X-\mu L/q|,\ |Y-\nu L/q|\}\leq E+2q^2.
\]
Thus $x,y>2$, and the larger weight corresponds to the larger coordinate.
If $\mu>\nu$, the other root $w=3xy-z$ lies in $(0,x)$.
Now $x$ is the largest entry of $(w,y,x)$, so
$|\log(3x)-\log(3w)-\log(3y)|\leq\log2$.
Adding column one of $B$ to column two proves \eqref{descent:matrix}
for the next pair. Interchanging the roles of the columns gives the other
step. The weights have decreasing sum and end at $(1,1)$.

At the last pair the row sums are $r,q$, so
$q b_{11}-r b_{21}=\det B$ and $q b_{12}-r b_{22}=-\det B$.
Thus $q\log(3j)-rL=(\det B)(X-Y)+q\epsilon_1-r\epsilon_2$, giving
$\big||X-Y|-E\big|\leq2q^2$. On ordering $x\geq y$ we have
\[
 \frac xy\leq C=\frac{3(x^2+y^2)}{z}\leq\frac{4x}{y}.
\]
This gives \eqref{descent:bound}. In coordinates multiplied by three the
root exchange has the form $Z\mapsto XY-Z$. Assign formal degree one
to each initial coordinate and add the two retained degrees on exchange.
For the retained degrees $d_x,d_y$ the identity
$\mu d_y+\nu d_x=q$ is invariant. The final degree is therefore $q$.
Each displaced degree is smaller than the sum $s$ of the two retained
degrees. The initial scaled coordinates have coefficient norm
$3\leq2^{3\cdot1-1}$. The induction on coefficient norms uses
$2^{3d_x-1}2^{3d_y-1}+2^{3(s-1)-1}\leq2^{3s-1}$.
\end{proof}

\subsection{The reverse word}
We now impose the stronger hypothesis that $\mathcal B_D\leq 1$ for
the fractions in \eqref{intro:errors}, with $D\leq D_*$, $L>2^{1500}$.
In particular $L>10D(E_i+4D^2)$ on each side.
Suppress the subscript $i$ and write $(c,x,y)$ for the last triple,
where $c=C/3$ and $x\geq y$ are the two coordinates retained at the last
exchange. For $r=0$ use $(c,x,y)=(j,m,j')$. Write
\[
 d=3c,\quad V=3x,\quad Y=3y,\quad e=\sqrt{d^2-4},\quad
 \lambda^\pm=(d\pm e)/2,\qquad \lambda=\lambda^+ .
\]
Starting with the two one-letter words for $x,y$, concatenate the
retained words in their given order at each reverse exchange. From a pair
$(U,W)$ we retain either $(U,UW)$ or $(UW,W)$. The two multiplicity
vectors form a unimodular basis at every step. The final word has length
$q$ by \eqref{descent:matrix} or by adding the degrees in the reverse
sequence starting with the two unit weights. Let $k$ be the number of
second letters, so $0\leq k<q$. The empty sequence of exchanges gives
$(q,k)=(1,0)$. Conversely, keep the ordered basis of word
multiplicities and write $(a,b)$ for the coordinates of $(q-k,k)$ in
that basis. If $a>b>0$, only $(U,UW)$ has nonnegative coordinates
for the target, now $(a-b,b)$. If $b>a>0$, the pair is $(UW,W)$
and the coordinates are $(a,b-a)$. Equality forces $a=b=1$ by
primitivity and the last word is $UW$. For $q>1$
this recovers the ordered pair just before the last multiplication.
At each multiplication the old pair and the side retained determine
the new pair, so the word also gives the sequence of root exchanges.

Define
\[
 z=\frac{\lambda x-y}{c},\quad w=\frac de,\quad
 B^\pm=\frac{\pm(\lambda^\pm V-Y)}{e},\qquad
 b^\pm=(B^\pm)^q(\lambda^\mp)^k.
\]
The Markov equation gives $V^2-dVY+Y^2=-d^2$, so $B^+=wz$,
$B^-=w/z$. For $r=0$ we have $x=m\geq c$. For $r>0$ the last
exchange gives $c<x$ since $x\geq y>2$. Thus
$z\geq(\lambda-1)x/c\geq\lambda-1>1$. Consider the matrices
\[
 \mathsf C_0=\begin{pmatrix}wz&z\\ (w^2-1)/z&w/z\end{pmatrix},
 \qquad \mathsf C_1=\operatorname{diag}(\lambda^{-1},\lambda)\mathsf C_0 .
\]
They have determinant one, traces $V,Y$ and $\Tr(\mathsf C_0\mathsf C_1^{-1})=d$.
The identity $W+W^{-1}=\Tr(W)I$ for a two by two matrix of
determinant one gives $\Tr(UW)=\Tr(U)\Tr(W)-\Tr(UW^{-1})$.
For the pairs $(U,UW)$ and $(UW,W)$ the last trace on the right
becomes $\Tr(W)$ and $\Tr(U)$, respectively. Induction along the
reverse exchanges gives final trace $3m$. The two constant sequences of row indices in the trace expansion
give $b^+,b^-$.

Let $\mathcal A=E_1+E_2+8D^2$. Each entry of $\mathsf C_0,\mathsf C_1$ is bounded by
$5cz$, so $3m\leq(10cz)^q$ and $\log z\geq L/q-3\log d$.
A summand using the lower row at exactly the positions in a set $S$ is
at most $b^+(\lambda/z)^{2|S|}$. Indeed, in the cyclic expansion the
two kinds of switches occur equally often and each pair contributes
$(w^2-1)/w^2<1$ relative to the diagonal product. Thus
\begin{equation}\label{descent:dominant}
 0\leq L-\log b^+\leq q(\lambda/z)^2
 \leq D\exp(8\mathcal A-2L/D)<1/4 .
\end{equation}
Here $\log d\leq\mathcal A$ and $(24D+8)D\mathcal A\leq L$.
It follows that $b^+>3m/2>b^-$.
Since $V=wz(1+z^{-2})$ and $d/2<\lambda<d$, we also obtain
\begin{equation}\label{descent:asymptotic}
 |q\log V-k\log d-L|\leq 3q .
\end{equation}
\subsection{Separation of the conjugate terms}
The trace comparison will involve two square roots. We need nonvanishing
for all choices of their signs even when their quadratic fields coincide.

\begin{lem}\label{descent:separation}
For two distinct triples of maximum $m$ and the fractions in
\eqref{intro:errors}, suppose $L>2^{1500}$, $D\leq D_*$
and $\mathcal B_D\leq1$. Then the four numbers
$b_1^\sigma-b_2^\tau$ with $\sigma,\tau\in\{+,-\}$ are nonzero.
\end{lem}

\begin{proof}
Since $(d-1)^2<d^2-4<d^2$ for $d\geq3$, the two distinct
values $b^+,b^-$ are quadratic conjugates. A common value would give
the same conjugate pair, ordered by \eqref{descent:dominant}, and the
same norm
\[
 \left(\frac{d_1^2}{d_1^2-4}\right)^{q_1}
 =\left(\frac{d_2^2}{d_2^2-4}\right)^{q_2}.
\]
Every Markov triple descends to $(1,1,1)$ by exchange of its largest
coordinate. The strict decrease follows by evaluating the quadratic at
the middle coordinate as in Lemma~\ref{descent:integer}, with the final
exchange $(1,1,2)\mapsto(1,1,1)$. Each coordinate remains nonzero
modulo three under exchanges. Both bases in the last display have
$3$-adic valuation two. Hence $q_1=q_2=q$, and strict monotonicity gives
$d_1=d_2=3c$.

Write $\omega=z_1/z_2$. The equality of the larger terms gives
$\omega=\lambda^{h/n}$, where $h/n=(k_1-k_2)/q$ is in lowest terms,
$n>0$. If $n>1$, choose integers $s,t$ with $hs+nt=1$ and put
$\chi=\omega^s\lambda^t$. Then $\chi^n=\lambda$.
The identity $z_i\overline{z_i}=(x_i^2-dx_i y_i+y_i^2)/c^2=-1$
gives $\overline\omega=1/\omega$ and $\overline\chi=1/\chi$.
For $\xi=\omega,\chi$ we have $\xi^n=\lambda^a$ for $a=h,1$,
respectively. Put $P_0=2$, $P_1(T)=T$ and
$P_{j+1}=TP_j-P_{j-1}$. Then
$P_n(\xi+\xi^{-1})=P_{|a|}(d)$ is an integer. The rational trace
$\xi+\xi^{-1}$ is an integer since $P_n$ is monic and clearing
a reduced denominator forces it to divide one. In particular
$j_0=\chi+\chi^{-1}\geq3$ since $\chi>1$.
Now $cz_i=\lambda x_i-y_i$ and $c/z_i=y_i-\lambda^{-1}x_i$.
Thus $c^2\omega\in\mathbb Z[\lambda]$, and the recurrence
$\omega^{j+1}=(\omega+\omega^{-1})\omega^j-\omega^{j-1}$
works in both directions. Since $\lambda^{-1}=d-\lambda$,
$c^2\chi=A+B\lambda$ for integers $A,B$.

Subtracting the conjugate relation and dividing by $\chi-\chi^{-1}$
gives $c^2=BU_n$, where
\[
 U_n=\frac{\chi^n-\chi^{-n}}{\chi-\chi^{-1}},\qquad
 U_n^2(j_0^2-4)=9c^2-4 .
\]
The recurrence $U_{l+1}=j_0U_l-U_{l-1}$ with $U_0=0$, $U_1=1$
shows that $U_n$ is a positive integer. Since $U_n\mid c^2$ and $U_n\mid9c^2-4$, it divides $4$, whereas
$U_n\geq8$ for $n\geq3$. For $n=2$ one would have $j_0^2=3c+2$,
which is impossible modulo three. We conclude $n=1$ and hence
$k_1=k_2$ because $|k_1-k_2|<q$. It follows that $z_1=z_2$.
The identities for $B^\pm$ recover $x,y$, and the common word
recovers the same unordered triple. This contradicts our choice.
\end{proof}

\section{The two arithmetic estimates}\label{sec:strategy}

\subsection{The estimate for trace words}
We prove the following bound in Section~\ref{sec:path}, using
Lemma~\ref{descent:separation} at the original integer point.

\begin{prop}\label{strategy:path}
For two distinct triples with the same maximum and $\log_2 L>8926$,
every pair of reduced fractions as in \eqref{intro:errors} satisfies
\[
  \mathcal B_D>5/6\quad(1\leq D\leq D_*),\qquad
  \mathcal B_D>31/32\quad(1\leq D\leq8).
\]
\end{prop}

\subsection{The estimate at a single valuation}
On side $i$, select the fraction $r_i/q_i\in[0,1/2]$ in lowest terms
satisfying the first condition below, if one exists. Independently select
a reduced fraction $\widehat r_i/\widehat q_i\in[0,1/2]$ satisfying
the second condition, if one exists.
\begin{equation}\label{strategy:select}
 |A_i-r_i/q_i|<.45/D_*^2,\quad q_i\leq D_*,
 \qquad
 |A_i-\widehat r_i/\widehat q_i|<1/D_*^2,\quad \widehat q_i\leq1024 .
\end{equation}
Distinct reduced fractions have distance at least the reciprocal of the
product of their denominators. Each selection is therefore unique, and
the two agree whenever both exist on the same side. In particular
$.45/D_*^2+1/D_*^2<1/(1024D_*)$.
Write $C_i,\widehat C_i$ for the integers in Lemma~\ref{descent:integer}
and let $I$ be the set of sides with the second selection. The hypotheses
of the lemma follow from $E_i\leq q_iL|A_i-r_i/q_i|+q_i\log3$,
and likewise for the second selection, when $L>2^{1500}$. Indeed
$2.1q_i(E_i+4q_i^2)/L$ is at most
\[
 2.1q_i^2|A_i-r_i/q_i|+2.1D_*^2(\log3+4D_*)2^{-1500}.
\]
The first term is bounded by $.945$ and, for the hatted selection,
by $2.1\cdot1024^2/D_*^2$. The second is less than $2^{-1400}$.

We use the integer
\begin{equation}\label{strategy:product}
 Z=Z_*\prod_{i\in I}\mathcal E_{\widehat q_i}(\widehat C_i),\qquad
 \mathcal E_q(C)=C(C^2-4)\big(C^{2q}-(C^2-4)^q\big),
\end{equation}
where $Z_*=(C_1C_2)^8$ if both first selections exist and $Z_*=1$
otherwise. Since $C\geq3$, all factors are positive integers. Let
$F_0=8D_*^2=2^{55}$. The additional factors permit a test for exceptional
values on a component involving only one of the two triples.

\begin{prop}\label{strategy:main}
Suppose that two distinct triples have the same maximum and
$\log_2L>8986$. At least one of the following alternatives holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There are fractions as in \eqref{intro:errors} with
$\delta_i=|q_i A_i-r_i|$ and $\delta_1+\delta_2\leq e$ for one of
\begin{equation}\label{strategy:short}
 (D,e)=(2,.00764),\ (4,.00080),\ (6,.00060),\ (8,.00056).
\end{equation}
\item There exist rational numbers $\theta_i$ with
$|\theta_i-A_i|<.45/D_*^2$, each of denominator at most $D_*$,
and an integer $t_{\rm ar}>1$ with
$f=\log_{t_{\rm ar}}m\in(F_0-1,F_0-.99)$. For
$\mu=\log_{t_{\rm ar}} Z$, there is a real $r>0$ and a nonzero
element $Z_0$ in a valued field with logarithmic absolute value $\ell$
such that
\begin{equation}\label{strategy:floor}
 0\geq\ell(Z_0)>(\lfloor f+\mu\rfloor-F_0-1)r.
\end{equation}
\end{enumerate}
\end{prop}

We prove Proposition~\ref{strategy:main} in Section~\ref{sec:synthesis}.
The choice of $Z$ precedes reduction. To relate the slopes at the
chosen valuation to this integer we use the division
\[
 t_{\rm ar}^{2F_0}=A_*mZ+B_*,\qquad 0\leq B_*<mZ .
\]
The quotient and remainder are both included among the coordinates.

\subsection{The common numerical comparison}
For each application take one row of the following table. The last
column gives the required lower bound for $\log_2 J$, where
$J=2^{-(X-M+\tau)}L$.
\begin{center}
\begin{tabular}{lrrrrrrrr}
\toprule
Application&$\rho$&$X$&$M$&$\tau$&$H_g$&$V$&$c$&$\log_2J$\\
\midrule
Common valuation&173&3969&61&55&2000&1868&1751&5023\\
Trace words&150&3787&69&65&1760&1845&1638&5143\\
\bottomrule
\end{tabular}
\end{center}
Put $P=2^\rho$, $N=P/4$, $B=2^M$, $\mathfrak B=2^cJ$,
$a_0=2^{-18}/P$ and $\epsilon=16a_0$.
In each application we choose an integer base $t_{\rm ar}>1$ satisfying
\[
 2^XJ<D_t=\log(t_{\rm ar}^B)<1.01\cdot2^XJ.
\]
The two values of $X-M+\tau$ are $3963$ and $3783$.
Thus $\log_2 L>8986$ and $\log_2 L>8926$ give the respective
strict inequalities in the last column. The bases, primes and
auxiliary spaces are chosen independently for the two rows.

In both rows put $s_1=48$. In the first put
\[
 H_c=7N/B+280,\qquad
 s_2=\frac{3\cdot62}{16}(238\cdot2^{35}+513/512)-280 ,
\]
and in the second put $H_c=N/B+240$.
\begin{lem}\label{strategy:rank}
For $W\geq 2^{33}$ put
\[
 C^*=\begin{cases}
 \mathfrak B\big(10W^{-4}+42P/(s_1-24)+206P/(s_2-24)\big)
 &\text{in the first row},\\
 \mathfrak B\big(3W^{-4}+42P/(s_1-24)\big)&\text{in the second row}.
 \end{cases}
\]
No real number $\mathscr R$ satisfies both
\begin{equation}\label{strategy:incompatible}
 D_t\mathscr R\leq C^*,\qquad
 \mathscr R\geq\frac{3}{16P\,2^V}.
\end{equation}
\end{lem}
\begin{proof}
In each row $4+2\rho+V+c=X$. Hence
$3\cdot 2^XJ/(16P\,2^V)=3P\mathfrak B$.
In the first row $s_2-24>2^{46}$, whence
\[
 \frac{C^*}{3P\mathfrak B}
 <\frac{10}{3\cdot 2^{132}P}+\frac{42}{3\cdot24}
    +\frac{206}{3\cdot 2^{46}}<\frac7{12}+2^{-39}<1 .
\]
In the second row the ratio is exactly $7/12+1/(PW^4)$, again
less than $7/12+2^{-39}$. Now use $D_t>2^XJ$.
\end{proof}

\section{Heights of the first two digits}\label{sec:digit}

We use the same arithmetic model for the integer centres of a grid and
for the two interpolation arguments with denominators. The parameter of the
height can be quite different in these applications. We prove a one-digit
estimate with explicit dependence on this parameter, then pass to two
digits and to a variable spectral weight.

\subsection{The model and the estimate}
Let $D_F=2^{131300}$, let $\zeta$ be a primitive $2D_F$th root of unity,
and let $F=\Q(\zeta)$. Fix an adelic model over $F$ by the
\newref{Model/Adelic/Main.lean\#L83}{existence theorem} of \cite{Lean}.
Its rank module has total dimension one. We work in the
\newref{Lift/FiltrationCone/Defs.lean\#L85}{full metric ultrapower}
$\mathcal A$ of its real filtrations. Throughout this section the
letter $F$ denotes this field. We write $\|x\|$ for distance from the
origin in the complete $\operatorname{CAT}(0)$ cone $\mathcal A$,
$x\oplus y$ for twice the geodesic midpoint, and
\[
 \langle x,y\rangle=\tfrac12(\|x\|^2+\|y\|^2-d(x,y)^2).
\]
The \srcref{Lib/CatZero/Basic.lean\#L233}{cone identities} give
\[
 \|x\oplus y\|^2=\|x\|^2+\|y\|^2+2\langle x,y\rangle,\qquad
 \langle x\oplus y,z\rangle\geq\langle x,z\rangle+\langle y,z\rangle .
\]
The second inequality is the
\srcref{Lib/CatZero/Basic.lean\#L89}{superadditivity axiom}.
We use positive homogeneity of this pairing in each argument and its
\srcref{Lib/CatZero/Basic.lean\#L328}{Lipschitz bound} $\|z\|$ in the first argument.
In particular $|\langle x,z\rangle|\leq\|x\|\|z\|$ by comparison
with the origin. For scalar functions the corresponding integral
inequality follows by integrating $(u-\lambda v)^2\geq0$ and using
the nonpositive discriminant of the quadratic in $\lambda$.

A \newref{Lift/Height/Limit.lean\#L144}{height witness} $(x,c)$ consists
of an ultralimit $x$ of $x_k/k!$ and a bound
$\operatorname{ht}(x_k)\leq c(k!)^2$ along the ultrafilter.
The filtrations $x_k$ have integral jumps bounded in absolute value
by a fixed multiple of $k!$ and definable steps. The latter are obtained
from steps of the model by sums, intersections, linear images and
linear inverse images. The
height $\operatorname{ht}$ is the negative of the integrated degree
with the degree of the whole space subtracted below level zero.
For $\lambda\geq0$ the
\newref{Lift/Height/Lipschitz.lean\#L101}{height at scale $\lambda$}
with no local correction is
\begin{equation}\label{digit:heightdef}
 H_\lambda(z)=\inf_{(x,c)}\big(c+\lambda d(z,x)\big),
\end{equation}
where the infimum runs over height witnesses.
This function is nonnegative, positively homogeneous, subadditive for
$\oplus$ and $\lambda$-Lipschitz. It vanishes on constant filtrations
and on \newref{Lift/Height/Lipschitz.lean\#L620}{information}
and \newref{Lift/Height/Lipschitz.lean\#L625}{opposite information} points, by the
\newref{Lift/Height/Lipschitz.lean\#L442}{height inequalities} of \cite{Lean}.

We distinguish two reductions. A bar denotes reduction at a fixed
\srcref{Lib/NumberField/Order.lean\#L100}{prime $\mathfrak p$ above $3$}, with arbitrary residue degree. A hat denotes
\newref{Lift/FiltrationCone/GenericReduction.lean\#L107}{generic reduction},
which is an \newref{Lift/FiltrationCone/GenericReduction.lean\#L252}{isometric cone embedding}. Its stages are $(k,\mathfrak P)$ with
$\mathfrak P$ an unramified degree-one prime over a rational prime $p$.
The \newref{Lift/FiltrationCone/GenericReduction.lean\#L51}{stage
ultrafilter} takes the limit first as $p$ tends to infinity for each
$k$, then in $k$. The
\newref{Lift/FiltrationCone/GenericReduction.lean\#L68}{unit property}
makes every fixed finite list of nonzero algebraic integers a list of
units at almost all stages. We use the same ultrafilters for all points.

Consider variables depending on finitely many sites of the product sample
space of the model. We can adjoin independent uniform variables on fresh
sites. The conditional projection given a variable $Z$ is the nearest
point in the set fixed by the local permutations preserving $Z$.
The \newref{ModP/Family/Info.lean\#L55}{information point}
$\mathcal I(Z)$ is the conditional projection of the information of
any finite pattern determining $Z$. Its \newref{ModP/Family/Entropy.lean\#L290}{squared norm}
is the entropy of $Z$ in natural units. For each partition of the sample space choose a
local permutation $g$ and a finite set $I$ of sites such that the
permuted pattern $g\cdot\operatorname{pattern}(I)$ induces that
partition, whenever possible. Otherwise choose a fixed default pair.
For the partition into fibres of $Z$ define
\newref{ModP/Family/OppositeInfo.lean\#L108}{$\mathcal I^-(Z)$}
by applying the chosen $g$ to the point of weight $-1$ on $I$.
Use the same choices in all cones. For uniform $Z$ a representing
pair exists and the
\newref{ModP/Family/OppositeInfo.lean\#L141}{opposition identity}
gives $\mathcal I(Z)\oplus\mathcal I^-(Z)=0$. The inner products
of these points against any test point then sum to at most zero, with
\newref{ModP/Family/OppositeInfo.lean\#L162}{equality} on centred
points depending only on $Z$. Here the centred points form the
distinguished closed subcone of the
\newref{ModP/Family/EntropyCone.lean\#L111}{entropy cone of the model}.
It contains information and opposite information points. Centred
points are obtained from the given filtrations of partition profiles
by taking nonnegative multiples, Harder--Narasimhan fibres away from
the marks and limits. A point depends only on $Z$ if it is fixed by
every local permutation fixing $Z$. Centred points depending on
independent variables are orthogonal.

A \newref{ModP/DigitProfile/Basic.lean\#L55}{digit profile}
$a=(a_i(\mu))_{i\geq0}$ consists of bounded measurable weights
$a_i(\mu)\geq a_{i+1}(\mu)\geq0$, extended by zero for $\mu\leq0$.
We use only finitely many nonzero digits, with support in a compact
subinterval of $(0,\infty)$. The squared norm is
$\sum_i\int_0^\infty a_i(\mu)^2\,d\mu/\mu$, summed also over the
coordinates for vector variables.

At each stage we use the
\newref{Lift/DigitPoint/DigitFiltration.lean\#L128}{spectral measure}
of unit $k!$ selected in \cite{Lean}. Section~\ref{sec:law} proves
by the splitting identity \eqref{law:split} that every such choice
agrees with the explicit
\newref{ModP/SpectralMeasure/Main.lean\#L105}{arc construction}
\eqref{law:measure} on all profiles used here.
On uniform residues modulo $p^k$ the
resulting filtration uses the digit weights on $(1/k!,p/k!]$. For a vector
$V$ of algebraic integers, take an independent uniform residue $E$,
add the filtrations at $E$ and $E+V$ by $\oplus$, and project to a
finite pattern determining $V$. The ultralimit over stages is the
\newref{Lift/DigitPoint/DigitFiltration.lean\#L239}{limit digit filtration}.
The \newref{Lift/DigitPoint/Basic.lean\#L69}{digit point} $\mathcal D_a(V)$
is its nearest lift among centred points of $\mathcal A$.
We say $V$ has full norm for $a$ when $\|\mathcal D_a(V)\|=\|a\|$.
For the compact supports and finite dependence assumed here, the
\newref{Lift/DigitPoint/Basic.lean\#L248}{equality case in the projection
bound} implies full norm in the sense of \cite{Lean} and identifies the
generic reduction with the limit digit filtration. The converse norm
identity is the \newref{Lift/FullNorm/Rules.lean\#L80}{full norm formula}.

A point in the residue cone
\newref{Lift/DigitPoint/DigitFiltration.lean\#L473}{absorbs translation}
by $V$ in the profile $a$ if, for every sufficiently large finite
pattern determining $V$, it has centred stage representatives $y$
on that pattern satisfying
\[
  x(E+V)\oplus y=x(E)\oplus y
\]
for independent uniform residues $E$. Here $x$ is the stage digit
filtration for $a$ and $V$ is reduced at the stage. In particular,
if $V$ is determined by $Z$ and the weights are at most one, the
reduction of $\mathcal I(Z)$ has this property by the
\newref{Lift/DigitPoint/DigitFiltration.lean\#L490}{information rule}.
Indeed $(E+V,Z)$ and $(E,Z)$ determine each other.

For $0<s\leq1$ let $a_{s,n}$ be the indicator of $(s/2,3s/2]$
on digits $0,\ldots,n-1$ and zero elsewhere. Put
$\gamma_{s,n}(\mu)=\mu a_{s,n}(\mu)$ and
$[V]_{s,n}=\mathcal D_{\gamma_{s,n}}(V)$.
We use the \newref{Lift/FullNorm/Rules.lean\#L71}{full norm rules} throughout.
Full norm persists after
\newref{Lift/DigitPoint/DigitFiltration.lean\#L799}{keeping a subtuple},
\newref{Lift/DigitPoint/DigitFiltration.lean\#L804}{decreasing the profiles}
or taking profiles bounded by a
\newref{Lift/DigitPoint/DigitFiltration.lean\#L808}{common scalar multiple}
of the original ones. For any two profiles so dominated their sum
is also dominated. On the given tuple their
\newref{Lift/FullNorm/Rules.lean\#L202}{inner product} is the
profile inner product, and
\newref{Lift/FullNorm/Rules.lean\#L207}{addition of profiles}
or \newref{Lift/FullNorm/Rules.lean\#L214}{concatenation of tuples}
of joint full norm gives $\oplus$.
In particular $\|[V]_{s,n}\|^2=ns^2$ if $V$ has full norm for $a_{s,n}$.

\begin{prop}\label{digit:height}
Let $V$ be a rational integer variable depending on finitely many sites
and of full norm for $a_{s,n}$, where $n=1,2$ and $0<s\leq1$.
In either range below one has
\begin{equation}\label{digit:heightbound}
 H_\lambda([V]_{s,n})\leq
 \begin{cases}
 64sJ2^{-H'} &\text{in \textup{(i)}},\\
 16sJW^{-52} &\text{in \textup{(ii)}} .
 \end{cases}
\end{equation}
\begin{enumerate}[label=\textup{(\roman*)}]
\item Suppose $\log J\leq 2^{22}$ and $|V|\leq\exp(2^{\mathfrak b})$.
Choose a column of
\[
 \begin{array}{c|rr}
 \mathfrak b&16&27\\ \hline
 a_0&10&16\\ c_0&99&120
 \end{array}
\]
and integers $L'>0,H'$ satisfying
\[
 1328\leq2(L'+H')\leq10000,\qquad
 \log_2 J\geq 2L'+3H'+c_0+6n-18+\log_2 s .
\]
Take $\lambda=J2^{L'}$.
\item Let $z=\log J>2^{22}$, $w=\max(256,\lceil(3/2)\log_2 z\rceil)$,
$W=2^w$ and $|V|\leq\exp(W^{44})$. Take $\lambda=JW^{44}$.
\end{enumerate}
In both cases one may decrease $\lambda$ in \eqref{digit:heightbound}.
\end{prop}

For all widths $2^{-353}\leq s\leq1$ we can take the same independent uniform
representatives modulo $3^{512}$ as our original variables. Indeed, the
interval $(2^{-354},3^{256}2^{-354}]$ contains all these bands, since
$3\cdot2^{353}<3^{256}$. Its indicator on the first two digits is a
sum of $512$ periods of ratio three, by the
\newref{ModP/DigitProfile/Window.lean\#L298}{window formula}.
The \newref{Lift/FullNorm/Rules.lean\#L412}{uniform box theorem}
gives full norm. An integral linear transformation with nonzero
determinant preserves this property with equal profiles. For a matrix
of full row rank we first complete the matrix over the fraction field,
clear denominators on the added rows and then discard those rows.
The size hypothesis of the proposition must still be checked on the
actual integer variables.

\subsection{Evaluation at a set of unmarked points}
We need an estimate that uses the number of available evaluation points.
For distinct marked points $v\in\mathcal O_F\cup\{\infty\}$ and weights
$z_v\in\mathcal A$, let $G$ denote the Harder--Narasimhan filtration of
the trivial bundle on $\mathbb P^1$ with these weights.
For a limit bundle filtration $\xi$ of finite degree write
\[
 P_z(\xi)=\sum_v b_v(z_v,\xi)-\deg\xi .
\]
Here $\deg$ is the nonnegative
\newref{ModP/ParabolicBundle/Degree.lean\#L58}{degree of the quotients}
and $b_v$ is the
\newref{ModP/ParabolicBundle/LocalParabolicDegree.lean\#L51}{local
parabolic degree}, given by the limiting local pairing against the
constant bundle filtration of weight $z_v$. The filtration $G$ has finite
degree and satisfies $P_z(G)=\|G\|^2$ and
$P_z(\xi)\leq\langle G,\xi\rangle$ by the
\newref{ModP/ParabolicBundle/HNFiltration/Basic.lean\#L65}{variational
principle}. For its fibre $f_u=G(u)$ the
\newref{Lift/FiltrationCone/Defs.lean\#L104}{fibre norm identity}
in the full ultrapower gives $\|f_u\|=\|G\|$. Write
$t_b(x)=d(x,\operatorname{trunc}_b x)$ for the distance to truncation
at $\pm b$.

\begin{lem}\label{digit:capacity}
Let $S\subset\mathcal O_F$ be a set of $m_0>0$ unmarked integers $u$ such that
$u-1$ is a root of unity. Let $B_v$ be the maximum of one and the
absolute values of all conjugates of $v-1$, and put $B_\infty=1$.
For $R_v>0$, $E_*=2\sum_vR_v$, $0<r_0<1$ and $R_*=-\log r_0$ we have
\begin{align}
 \min_{u\in S}H_\lambda(f_u)
 &\leq \sum_v\big(H_\lambda(z_v)+\lambda t_{R_v}(z_v)\big)
       +2E_*^2r_0+\frac{E_*^2R_*}{2m_0}\notag\\
 &\hspace{12mm}{}+2E_*\sum_vR_v\log B_v+4R_*\sum_vR_v^2 .
 \label{digit:cap}
\end{align}
\end{lem}

\begin{proof}
We first work before passage to the limit. The assertion is immediate
for an empty set of marks. Suppose $R_v$ are positive integers and
$z_v$ are definable filtrations with integral jumps in $[-R_v,R_v]$.
Put $A_0=\sum_vR_v$ and $E=2A_0$.
Let $\Gamma_e$ be the space of vector polynomials of degree less than
$e$, homogenized to degree $e-1$, whose Taylor coefficient of order $j$
at $v$ belongs to $(z_v)_{R_v-j}$. We set $\Gamma_0=0$.
There are $E$ conditions, since at $v$ only $0\leq j<2R_v$ matters.
The prescribed spaces increase with $j$. Each $\Gamma_e$ is
definable, being the intersection of the inverse images of these
steps under the coefficient maps.

Take the integral basis $(X-Y)^iY^{E-1-i}$, $0\leq i<E$, whose change
of coordinates is triangular with diagonal one.
Let $\mathfrak D$ be the adelic degree for the box of radius $1/E$
in these coordinates without any local change at finite primes.
Let $\delta_0$ be the corresponding one-coordinate degree at radius
one and let $d_0=\delta_0(\top)$.
For a polynomial $\sum_j c_j Z^j$ on a disc of radius $r$ use the
size $\sum_j r^j\max_\sigma|\sigma(c_j)|$ over all embeddings
$\sigma$ of $F$. In the chart $(v+Z,1)$ the binomial expansion gives
size at most $(B_v+r_0)^i\leq(B_v+r_0)^{E-1}$ for basis element $i$.
In the chart $(1,Z)$ its size is $(1+r_0)^i r_0^{E-1-i}$.
Thus on the disc at each mark the logarithmic bound
$\beta_v=E(\log B_v+r_0)$ is valid.

Take the set of finite primes in the capacity estimates to be empty,
so the local mapping conditions are vacuous. The basis matrix is
invertible, with all logarithmic coordinate weights zero. The
\newref{Model/Adelic/Pencil/Capacity.lean\#L171}{box degree bound}
gives $\mathfrak D(\top)\geq E d_0-E(1+\log E)$.
For the conditions $U_{vj}=(z_v)_{R_v-j}$ the
\newref{Model/Adelic/LocalPairing.lean\#L56}{integral step formula}
at logarithmic radius zero gives
$\sum_{j=0}^{2R_v-1}\delta_0(U_{vj})=R_v d_0-\operatorname{ht}(z_v)$.
The \newref{Model/Adelic/Pencil/Capacity.lean\#L284}{degree inequality
for imposed jets} charges $d_0+1$ per condition and credits
$\delta_0(U_{vj})-(\beta_v+jR_*)(1-\dim U_{vj})$.
Since $\dim U_{vj}\in[0,1]$, this yields
\begin{equation}\label{digit:initialcap}
 A_0d_0-\mathfrak D(\Gamma_E)
 \leq\sum_v\operatorname{ht}(z_v)+E(2+\log E)+E^2r_0
 +2E\sum_vR_v\log B_v+4R_*\sum_vR_v^2 .
\end{equation}

Order the points of $S$ cyclically. Starting at any position, denote
successive visits by $u_0,u_1,\ldots,u_{E-1}$. Put
\[
 P_n=\prod_{i<n}(X-u_iY),\qquad S_n=P_n\Gamma_{E-n}\quad(0\leq n\leq E).
\]
The point $u_n$ has occurred $t_n=\lfloor n/m_0\rfloor$ times before
the $n$th step. All coefficients of orders below $t_n$ vanish there on
$S_n$. The coefficient of order $t_n$ has kernel $S_{n+1}$ and its image
is the value space of $\Gamma_{E-n}$ at $u_n$ multiplied by a nonzero
scalar. Indeed, the extra factor $X-u_nY$ is a unit in the local ring
at each mark, including infinity. Division by it respects the increasing
sequence of Taylor coefficient spaces. This also proves definability of
all the $S_n$ by taking successive kernels. The image equals the step
of the finite Harder--Narasimhan fibre $f_{u_n}$ at $A_0-E+n+1$, by
\newref{Foundations/Sections/HarderNarasimhan.lean\#L320}{evaluation
away from the marks}.

Apply the \newref{Model/Adelic/Pencil/Capacity.lean\#L243}{slope
inequality for a Taylor coefficient} in the original $E$ coordinates,
with lower target space zero. We have $B_{u_n}=1$, and the image has
dimension at most one. Hence
\[
 \mathfrak D(S_n)-\mathfrak D(S_{n+1})
 \leq\delta_0\big((f_{u_n})_{A_0-E+n+1}\big)+Er_0+t_nR_*+1 .
\]
At each fixed $n$, averaging over the starting position gives equal
weight to each $u\in S$, with the same $t_n$. As $n$ runs through the
$E$ positions, we see the levels $-A_0+1,\ldots,A_0$ of each fibre.
The jumps lie in $[-A_0,A_0]$. Using
$\sum_{n=0}^{E-1}t_n\leq\sum_{n=0}^{E-1} n/m_0=E(E-1)/(2m_0)$
and the integral step formula we obtain
\[
 \mathfrak D(\Gamma_E)\leq A_0d_0-\frac1{m_0}
 \sum_{u\in S}\operatorname{ht}(f_u)
 +E^2r_0+\frac{E(E-1)R_*}{2m_0}+E .
\]
Combined with \eqref{digit:initialcap}, this is the finite version
of \eqref{digit:cap} with the additional term $E(3+\log E)$.

Now choose a height witness $(x_v,c_v)$ for each $z_v$. Truncate its
representatives at $\lceil k!R_v\rceil$. By the
\newref{Lift/Adelic/FiltrationHeight.lean\#L57}{finite truncation bound},
the heights increase by at most $O(k!)$. After division of the jumps by
$k!$, rounding the radius changes the filtration by at most $1/k!$.
The truncated sequences have definable steps, and one may bound their
jumps by $k!\lceil R_v\rceil$. Their finite fibres therefore represent
the fibres for the truncated witnesses, by
\newref{Lift/Height/Limit.lean\#L65}{compatibility of the fibre with
definable approximation}.
Choose a point attaining at most the finite average. Since $S$ is fixed
and finite, one point works along the ultrafilter. Divide the height
inequality by $(k!)^2$ and use $E/k!\to E_*$, so the extra term tends
to zero. With any positive slack the resulting bound is a height witness
for that fibre. Moving back to the original weights costs at most
$\lambda\sum_v(t_{R_v}(z_v)+d(z_v,x_v))$, by nonexpansion of truncation
and the \newref{ModP/ParabolicBundle/HNFiltration/Basic.lean\#L199}{fibre
distance bound}. Taking the infimum over the witnesses proves the lemma.
\end{proof}

\subsection{A variational estimate and two truncations}
In Proposition~\ref{digit:height}(i) put $H=H'+2n-6$ and
$d=2(L'+H)$, so $1320\leq d\leq10000$. Use
\begin{equation}\label{digit:parameters}
 \begin{aligned}
 \epsilon&=2^{-d},& \chi&=J^{-1}2^{-2L'-H},& C&=J2^{-H},\\
 \chi s&\leq 2^{-c_0}\epsilon^2,&
 (\chi\lambda)^2&=\chi C=\epsilon,& \mathcal H&=H_\lambda .
 \end{aligned}
\end{equation}
Indeed $\log_2J\geq 2L'+3H+c_0+\log_2 s$ and
$(2L'+3H)+(2L'+H)=2d$. We keep $H$ fixed throughout the recursion.
For $s/2\leq l\leq3s/2$ and $j\in\{0,1\}$ let $a,c$ be the
indicators of $(l,3l]$ on the first $j+1,j$ digits respectively.
Set
\[
 A=(j+1)\log3,\qquad C_0=j\log3,\qquad R=A+C_0<4 .
\]
If $x$ is the digit point of a full norm pair with weights $(a,c)$,
then $\|x\|^2=R$.
Minimize the function
$G_x(z)=d(x,z)^2+2\chi\mathcal H(z)$ over the whole cone $\mathcal A$.
The midpoint inequality for the squared distance and the convexity of
$\mathcal H$ give
\[
 G_x\big((z\oplus z')/2\big)
 \leq \tfrac12(G_x(z)+G_x(z'))-\tfrac14d(z,z')^2 .
\]
A minimizing sequence is Cauchy, so the minimum is attained at a unique
point $y$. Iteration at dyadic parameters and continuity give the
corresponding inequality along a segment. Applying it at proportion
$t$ on the segment from $y$ to $z$ and letting $t\downarrow0$ gives
$G_x(y)+d(y,z)^2\leq G_x(z)$. Minimization on the ray through $y$
gives
$\langle x,y\rangle-\chi\mathcal H(y)=\|y\|^2$, also true if $y=0$.
Consequently $G_x(y)=R-\|y\|^2$, and
\begin{equation}\label{digit:gradient}
 \langle x,z\rangle-\chi\mathcal H(z)\leq\langle y,z\rangle,\qquad
 2\chi\mathcal H(x)\leq R-\|y\|^2+\epsilon .
\end{equation}
For the second inequality use
$\mathcal H(x)\leq\mathcal H(y)+\lambda d(x,y)$ and complete the square.
Testing the first at $z=x$ gives
$1<\sqrt R-\chi\lambda\leq\|y\|\leq\sqrt R<2$.

The height does not increase under truncation, since truncation is a
meet and a join with constant filtrations and the height is subadditive
under both \newref{Lift/Height/Lipschitz.lean\#L576}{meet}
and \newref{Lift/Height/Lipschitz.lean\#L581}{join}. Since $d(x,y)\leq2$ and simultaneous
\srcref{Lib/ValuedLattice/RealFiltration/LimitLattice.lean\#L175}{truncation is nonexpanding},
$d(x,\operatorname{trunc}_b y)\leq t_b(x)+d(x,y)$. Thus
\[
 t_b(y)^2\leq G_x(\operatorname{trunc}_b y)-G_x(y)
       \leq 4t_b(x)+t_b(x)^2.
\]
For a uniform variable $U$ put $f=\mathcal I(U)$. For $\alpha>0$
we have
\begin{equation}\label{digit:infotail}
 t_b(f)\leq\alpha^{-1}
       \exp((2^{17}\alpha^2\|f\|^2+5-\alpha b)/2).
\end{equation}
Indeed $f$ has a constant representative, the model filtration of
a finite pattern after a local permutation. By
\newref{Model/Gaussian/Model/Basic.lean\#L79}{homogeneity}
the representative multiplied by $\alpha$ is again a model filtration.
Apply the \newref{Model/Adelic/Defs.lean\#L60}{squared tail bound}
to this filtration at $\alpha b$, take square roots and rescale.

For $b=2^{19}$ we claim
\begin{equation}\label{digit:tail}
 t_b(x)<4\cdot2^{-84000},\qquad t_b(y)<2^{-41000}.
\end{equation}
Let $V'$ be the pair defining $x$, and adjoin an independent uniform
pair $E$ modulo nine with least representatives $E_0$. These have
full norm for the first two digits on $(l,3l]$ by the period formula.
Put $u=\mathcal D_{(a,c)}(V'+E_0)$ and let $\mathcal P$ be conditional
projection given $V'$. By the
\newref{Lift/FullNorm/Rules.lean\#L149}{inner product inequality for
independent noise}, $\|\mathcal P u\|^2=\langle\mathcal P u,u\rangle\leq0$.
On the other hand the
\newref{Lift/FullNorm/Rules.lean\#L238}{recovery formula} gives
$\mathcal P(u\oplus\mathcal I(E))=x$.
Replacing $\mathcal I(E)$ by its truncation places the projection
between the constant filtrations $-b,b$, since projection preserves
order and commutes with constant shifts. By \eqref{digit:infotail}
with $\alpha=1/2$ we have
\[
 t_b(\mathcal I(E))\leq2\exp((2^{15}\log81+5-2^{18})/2)
 <2\cdot 2^{-84000}.
\]
The \newref{WittVanishing/DigitHeight/ProjectionsAndTails.lean\#L84}{truncation
bound for a projected sum} gives $t_b(x)\leq2t_b(\mathcal I(E))$.
The preceding bound for $t_b(y)^2$ proves \eqref{digit:tail}.

For later use, if $\|f\|^2\leq 2^{\mathfrak b+3}$ take
$\alpha=2^{-a_0}$. Then $2^{17}\alpha^2\|f\|^2\leq2^{16}$
in both columns, so
\begin{equation}\label{digit:lighttail}
 t_{2^{a_0+17}}(f)\leq2^{a_0}\exp((5-2^{16})/2)
 <2^{a_0-47000}.
\end{equation}

\subsection{Two uniform integer variables}
We next construct a pencil in which a single choice of an opposite
information point works at three different marks. Set
\[
 q=3^{2^{\mathfrak b}},\qquad
 k_0=\min\{3^i:i\in\Z_{\geq0},\ 3^i\geq2^{4d+192}\},\qquad
 Q=q^{6-j},\quad D_1=Q/k_0^2,\quad a_*=k_0^3,\quad p_0=3^j .
\]
Since $k_0<3\cdot2^{4d+192}$, we have $\log k_0<28000$ and
$5\log k_0+\log3<5\log q$. All these moduli are powers of three.
Thus $k_0^5p_0$ divides $Q$, and $a_*p_0$ divides both $Q$ and $D_1$.
For this step let $V$ be an arbitrary integer variable of full norm
for $a$, supported on $|V|\leq Q/q$ and determined by finitely many
sites. Take $T,Y$ independent uniform integers in $[0,Q)$ and
$[0,D_1)$, respectively, jointly independent of $V$. Put
\[
 X=V+T,\qquad x_u=\mathcal D_{(a,c)}(X+uY,Y)\quad(u\in\mathcal O_F),
 \qquad z_0=\mathcal D_c(Y).
\]
Uniformity of $Y$ modulo $p_0$ gives full norm for $c$ by the
\newref{Lift/FullNorm/Rules.lean\#L394}{period sum theorem}.
The \newref{Lift/DigitPoint/SmallIntegers.lean\#L193}{chain rule for full norm}
applied to $V$ and $(T+uY,Y)$ with zero loss gives full norm for $x_u$.
By \newref{Lift/Residue/Main.lean\#L383}{reduction of a period sum}
and \newref{Lift/DigitPoint/Basic.lean\#L259}{the coordinate inequality},
\begin{equation}\label{digit:second}
 \overline{z_0}=\overline{\mathcal I(Y\bmod p_0)},\qquad
 \langle x_u,z_0\rangle\geq C_0 .
\end{equation}
In the first assertion the underlying ring is $\Z$ with prime ideal
$(3)$ and residue maps modulo $3^i$, whose kernels are $(3)^i$.
The second assertion uses generic reduction, which preserves the
pairing. When $j=0$ the second digit profile is zero and the class
modulo $p_0=1$ is constant.

Define
\begin{align*}
 U_i&=(X+iY)\bmod Q\quad (i=0,1,2,3),&
 U_{a_*}&=(X+a_*Y)\bmod k_0Q,\\
 Z&=(U_0,Y),& n_0&=\mathcal I(Z),\qquad o=\mathcal I^-(Z),\qquad
 N_0=\log(QD_1).
\end{align*}
For uniformity statements take $Y$ in its finite range and residues
in the corresponding cyclic groups.
Each pair $(U_i,Y)$ for $0\leq i\leq3$ is an invertible shear of $Z$.
They are uniform and give exactly the same partition of the sample
space. The opposite information point therefore agrees for all four
pairs, since the predicate defining its choice uses only this partition.
Also $a_*D_1=k_0Q$. Given $X$, the variable $U_{a_*}$ runs uniformly
over a class modulo $a_*$, and $X\bmod a_*$ is itself uniform. Hence
$U_{a_*}$ is uniform. We have
\[
 2^{\mathfrak b+3}<N_0<2^{\mathfrak b+4},\qquad
 \log(k_0 Q)<2^{\mathfrak b+3},\qquad
 \|n_0\|^2=\|o\|^2=N_0 .
\]
Indeed $N_0=2(6-j)2^{\mathfrak b}\log3-2\log k_0$ and
$\log(k_0Q)\leq28000+6\cdot2^{\mathfrak b}\log3$.
Independence within each near pair and the
\newref{ModP/Family/OppositeInfo.lean\#L162}{splitting of the opposite pair}
give, for $0\leq i\leq3$,
\begin{equation}\label{digit:split}
 \langle\mathcal I(U_i),n_0\rangle
 =-\langle\mathcal I(U_i),o\rangle=\log Q,\qquad
 \langle\mathcal I(Y),n_0\rangle
 =-\langle\mathcal I(Y),o\rangle=\log D_1 .
\end{equation}

We estimate the effect of replacing an integer by its residue.
Suppose $S'$ is uniform modulo $b$ and $-e\leq S'<b+e$ for
integers $0\leq e<b/2$. Each nonzero carry, $-1$ or $1$, has
probability at most $e/b$, since it requires a residue in a set of
size $e$. If $e/b\leq u\leq\exp(-1)$ the entropy of the carry is at
most $2u(1-\log u)$. Indeed $-x\log x$ increases up to $\exp(-1)$,
and the zero carry contributes at most the total mass of the other
two. The residue and carry together determine $S'$ and conversely.
By the \newref{ModP/Family/Entropy.lean\#L296}{distance bound for
adjoining a variable}, the distance between the information points
of $S'$ and its residue is at most $\sqrt{2u(1-\log u)}$. The same
proof works with $Y$ adjoined to both.

For $i=0,1,2,3$ one can take $e=Q/q+3D_1$, and for $i=a_*$
one can take $e=Q+Q/q$ since $a_*D_1=k_0Q$. Both give $e/b\leq2/k_0$,
using $k_0<q$. Thus for all five indices
\[
 \sqrt R\,d(\mathcal I(X+iY),\mathcal I(U_i))
 \leq4\sqrt{(1+\log k_0)/k_0}<2^{-70}\epsilon^2 .
\]
For $X$ use $e=Q/q$. Since $(1+\log q)/q$ decreases with $q$
and $q\geq3^{65536}$, we get
\[
 \sqrt R\,d(\mathcal I(X,Y),n_0)
 \leq\sqrt{8(1+\log q)/q}<\delta,\qquad\delta=2^{-51000}.
\]

Write $y_u$ for the minimizer in \eqref{digit:gradient} for $x_u$.
The information point of $(X,Y)$ absorbs translation by the two
columns $(X+uY,Y)$, since both are determined by $(X,Y)$ and the
weights are at most one. By the
\newref{Lift/DigitPoint/Basic.lean\#L270}{absorption inequality}
its pairing with $x_u$ is at least $R$. Also, for every variable $B'$,
$\langle x_u,\mathcal I^-(B')\rangle\geq-R$ by the
\newref{Lift/DigitPoint/Basic.lean\#L220}{negative profile mass bound}.
Using zero height for these information points and
\eqref{digit:second} in \eqref{digit:gradient}, we obtain
\begin{equation}\label{digit:pairings}
 \langle y_u,n_0\rangle\geq R-\delta,\qquad
 \langle y_u,\mathcal I^-(B')\rangle\geq-R,\qquad
 \langle y_u,z_0\rangle\geq C_0-\chi\mathcal H(z_0).
\end{equation}

\subsection{Four systems of marked points}
Choose
\[
 m_0=2^{4d+200},\quad M_0=l2^{d+\mathfrak b+14},\quad \tau_0=M_0/m_0,\quad
 r_0=2^{-2d-224},\quad \theta=\epsilon/512,\quad t=l/(1+\theta).
\]
The $2m_0$ algebraic integers $1+\zeta^i$, $1\leq i\leq2m_0<D_F$,
are distinct and nonrational. Order them by increasing $\|y_u\|$,
breaking ties arbitrarily. Let $S$ be the first half and $\mathcal U$
the second half, so
\[
 1<r=\max_{v\in S}\|y_v\|\leq\min_{u\in\mathcal U}\|y_u\|<2 .
\]
All four systems contain the nodes $u\in\mathcal U$ with weights
$\tau_0y_u$. Denote the Harder--Narasimhan filtration of these weights
alone by $G_0^*$ and put $\eta=G_0^*/M_0$.
The additional marks in each system are infinity with weight
$3t\mathcal I(Y)$ and one of the following sets of finite marks
with weight $l\mathcal I(U_i)$ at $i$,
\[
 \{0,1,2\},\qquad \{0\},\qquad\{3\},\qquad\{a_*\}.
\]
For a given system let $h$ be its number of additional finite marks
and $G$ the filtration for all its weights. Put
\[
 S_2=\sum_{u\in\mathcal U}\tau_0\|y_u\|^2,\qquad
 b_h=hlA+3tC_0-3t(j+1)\theta^2.
\]

\begin{lem}\label{digit:pencil}
For each system there exists $v\in S$ such that the fibre $f=G(v)$
satisfies
\begin{equation}\label{digit:fibre}
 \langle x_v,f\rangle-\chi\mathcal H(f)\geq S_2+b_h-l e_{h+1}
\end{equation}
with nonnegative errors
\begin{equation}\label{digit:errors}
 e_4+2^{-20}\epsilon^2\leq2^{-18}\epsilon^2,\qquad
 e_2\leq2^{-18}\epsilon^2+\epsilon/16 .
\end{equation}
The point $v$ may depend on the system.
\end{lem}

\begin{proof}
We apply the \newref{Lift/DigitPoint/ParabolicDegree.lean\#L225}{parabolic
degree bound} to the degree-one pencil $X+uY$. We recall the form
needed here. For interlaced profiles $a_i\geq c_i\geq a_{i+1}$ and
full norm at an unmarked point $v$, the pairing of $x_v$ with the
fibre is at least the sum of the certified local values at all marks
minus the degree bound $\sum_i\int(a_i-c_i)\,d\mu$.
The pairing in the stated result is taken after generic reduction.
Full norm at $v$ and the isometry of generic reduction give the same
pairing in $\mathcal A$. In our case the profiles have compact support,
are interlaced and differ only on one digit in $(l,3l]$.
The degree bound is $2l$.

At a node the difference in the profiles after multiplying by $l$
is at most $\mu$. Apply the
\newref{Lift/DigitPoint/ParabolicDegree.lean\#L132}{local estimate for
a scaled weight} with multiplier $l$, argument $(\tau_0/l)y_u$
and zero norm loss. By the equality at the minimizer it supplies the
local value
\[
 \tau_0\langle x_u,y_u\rangle-\frac{\tau_0^2}{2l}\|y_u\|^2
 \geq\tau_0\|y_u\|^2+\chi\mathcal H(\tau_0 y_u)
               -\frac{\tau_0^2R}{2l}.
\]
At an additional finite mark first take $l\mathcal I(X+iY)$.
Its unscaled information point absorbs the first coordinate with
profile $a$, which is one on its support. The
\newref{Lift/Pencil/Pairs.lean\#L65}{local estimate for the first
coordinate} gives the value
\[
 l C_0+\int_l^{3l}\min(l,\mu)\,\frac{d\mu}{\mu}=lA .
\]
Moving this weight to $l\mathcal I(U_i)$ costs at most $l2^{-70}\epsilon^2$
by the \newref{Lift/DigitPoint/ParabolicDegree.lean\#L117}{distance
inequality for a local condition} and the carry estimate.
At infinity the first coordinate of the pencil is $Y$.
Its information point absorbs the same profile, so the value is
\[
 3t C_0+\int_l^{3l}\min(3t,\mu)\,\frac{d\mu}{\mu}.
\]
The integral differs from $2l$ by at most
$3t\theta\log(1+\theta)\leq3t(j+1)\theta^2$.
This accounts for the entire degree bound. Only absorption by the
information point of $Y$ is needed at infinity.

For $v\in S$ minimizing $\mathcal H(f)$ use Lemma~\ref{digit:capacity}
with radii $2^{19}\tau_0$ at the nodes, $l2^{a_0+17}$ at the
additional finite marks and $l2^{a_0+19}$ at infinity. Multiply by
$\chi$. The node heights cancel those in the local estimates, and
the other weights have height zero. By \eqref{digit:tail} and
\eqref{digit:lighttail}, since $3t\leq3l$ and $\chi\lambda\leq1$,
the total tail contribution divided by $l$ is at most
\[
 (2^{d+\mathfrak b+14}+6)2^{-41000}<2^{-20}\epsilon^2 .
\]
For the remaining terms in \eqref{digit:cap} we have
\begin{align*}
 E_*&\leq2(2^{19}M_0+7l2^{a_0+17})\leq1.001l2^{d+\mathfrak b+34},
 &R_*&=(2d+224)\log2<2^{14},\\
 \sum_v R_v^2/l^2
 &\leq2^{38}(M_0/l)^2/m_0+19\cdot2^{2a_0+34}
 \leq1+19\cdot2^{2a_0+34}.
\end{align*}
The three terms independent of $B_v$, divided by $l^2$, sum to at most
\[
  (1.001)^2\big(2^{1+2\mathfrak b+68-224}
        +2^{2\mathfrak b+68+14-201-2d}\big)
  +2^{16}(1+19\cdot2^{2a_0+34}).
\]
This is less than $2^{76}$ or $2^{87}$, respectively. Multiplying by
$\chi l\leq(3/2)2^{-c_0}\epsilon^2$ gives less than
$2^{-22}\epsilon^2$. In the four-mark system $B_v=1$ everywhere.
In each two-mark system only the additional finite mark can have
$B_v>1$ and $\log B_v\leq3\log k_0<84000$. Its cost after
multiplication by $\chi/l$ is at most
\[
 3.003\cdot84000\cdot2^{\mathfrak b+34+a_0+17-c_0}\epsilon
 <\epsilon/16 ,
\]
since the exponent is $-22$ or $-26$. Finally the quadratic loss at
the nodes divided by $l$ is bounded by
$2(M_0/l)^2/m_0\leq2^{-117}\epsilon^2$.
Adding the carry losses gives \eqref{digit:errors}, since
$2^{-117}+3\cdot2^{-70}+2\cdot2^{-20}+2^{-22}<2^{-18}$.
\end{proof}

\subsection{A variation of the weights}
We now transfer the four bounds to almost the same bundle filtration.
For the three systems with two additional marks we can use $\eta$
itself. The system with four additional marks needs more precision.
We adjust the pairing against the opposite point $o$ by putting a
weight at one more mark.

We give the comparison in detail. Write $\underline z$ for a constant
bundle filtration of weight $z$. For a list of marked weights $z=(z_i)$
and its Harder--Narasimhan filtration $G$, the
\newref{ModP/ParabolicBundle/HNFiltration/Basic.lean\#L189}{variational
and distance inequalities} give
\begin{align*}
 \sum_i\langle z_i,w\rangle&\leq\langle G,\underline w\rangle
               \leq\langle G(v),w\rangle,\qquad
 \|G\|\leq\sum_i\|z_i\|,\\
 d(G,G')&\leq\sum_i d(z_i,z_i')
\end{align*}
for $G'$ on the same marks. Adding a zero weight has no effect.
For every $\xi$ of finite degree, the local degree at $v$ satisfies
\begin{equation}\label{digit:local}
 b_v(z,\xi)\leq\langle \xi(v),z\rangle,\qquad
 b_v(z,\xi)\leq\langle\xi,\underline z\rangle+\deg\xi
\end{equation}
by the \newref{ModP/ParabolicBundle/LocalParabolicDegree.lean\#L127}{fibre bound}
and the \newref{ModP/ParabolicBundle/HNFiltration/Basic.lean\#L390}{one-mark
bound}. These apply also in the residue model.

\emph{The four additional marks.}
Let $G$ denote the filtration for this system, with $v,f$ chosen as in
Lemma~\ref{digit:pencil}. Write
\[
 B'=3l\log Q+3t\log D_1\leq3lN_0,\qquad
 T_o=\sum_{u\in\mathcal U}\tau_0\langle y_u,o\rangle-B' .
\]
Their four norms have sum
$L_0=3l\sqrt{\log Q}+3t\sqrt{\log D_1}\leq3l\sqrt{2N_0}$.
From \eqref{digit:split}, \eqref{digit:pairings} and $n_0\oplus o=0$
we obtain
\begin{equation}\label{digit:moment}
 -M_0R-B'\leq T_o\leq\langle G,\underline o\rangle
 \leq\langle f,o\rangle\leq-\langle f,n_0\rangle
 \leq-M_0R-B'+M_0\delta .
\end{equation}
In the last step we have used the lower bound with $n_0$.
Also, \eqref{digit:gradient} at $x_v$ and \eqref{digit:fibre} imply
\[
 S_2\leq r\|G\|
       \leq r\Big(\sum_{u\in\mathcal U}\tau_0\|y_u\|+L_0\Big),
\]
because $b_3-le_4>0$. Each $\|y_u\|\geq r$. Thus
$\sum_u\tau_0(\|y_u\|-r)\leq L_0$ and
$M_0r\leq\|G\|\leq M_0r+2L_0$.

For $0\leq b\leq4l$ add the weight $bo$ at $-1$, and denote the
resulting filtration by $G_b$. This mark is used only in the
variation of weights. For every fibre point $v'$,
\begin{equation}\label{digit:variation}
 T_o+bN_0\leq\langle G_b,\underline o\rangle
 \leq\langle G_b(v'),o\rangle\leq-M_0R-B'+M_0\delta+bN_0
\end{equation}
by the proof of \eqref{digit:moment}. We have $G_0=G$ and
$d(G_b,G_{b'})\leq |b-b'|\sqrt{N_0}$.
In particular $\|G_b\|>M_0r/2$.
The continuous function
\[
 F_1(b)=\langle G_b,\underline o\rangle+(R/r)\|G_b\|
\]
satisfies $F_1(4l)\geq-B'+4l(N_0-4\sqrt{N_0})>0$,
since $4(N_0-4\sqrt{N_0})>3N_0$ and $R/r<4$.
If $F_1(0)\geq0$ use $b=0$. Otherwise take a zero of $F_1$.
For $\xi=rG_b/\|G_b\|$ we then have
\begin{equation}\label{digit:balance}
 \langle\xi,\underline o\rangle\geq-R,\qquad
 b\langle\xi,\underline o\rangle=-bR.
\end{equation}

The \newref{ModP/ParabolicBundle/HNFiltration/Basic.lean\#L228}{variational
inequality for an added weight}, tested at $G$ with zero initial weight
at $-1$, gives
$\|G\|^2+b\langle G,\underline o\rangle\leq\langle G,G_b\rangle$.
Add the first inequality of \eqref{digit:variation} multiplied by $b$.
Superadditivity of the cone pairing gives
\begin{align*}
 \|G\|^2+b\langle G,\underline o\rangle+bT_o+b^2N_0
 &\leq\langle G\oplus b\underline o,G_b\rangle\\
 &\leq\tfrac12(\|G\oplus b\underline o\|^2+\|G_b\|^2).
\end{align*}
Expanding and using \eqref{digit:moment} yields
\begin{equation}\label{digit:length}
 \|G_b\|^2\geq\|G\|^2+2bT_o+b^2N_0
             \geq\|f\oplus bo\|^2-2bM_0\delta .
\end{equation}
Apply \eqref{digit:gradient} at $x_v$ with test point $f\oplus bo$.
The opposite point has zero height and
$\langle x_v,o\rangle\geq-R$. Hence \eqref{digit:fibre} and
\eqref{digit:length} give
\[
 r\|G_b\|\geq S_2+b_3-le_4-bR-r\sqrt{2bM_0\delta}.
\]
By \eqref{digit:local} and \eqref{digit:variation}, the extra local
term at $-1$ is at most $b(\langle G_b,\underline o\rangle+M_0\delta)$.
Remove it from the parabolic degree $\|G_b\|^2$. Set
$\alpha=r/\|G_b\|\leq2/M_0$ and rescale the bundle filtration,
keeping the remaining marked weights fixed. Then
$b_v(z,\alpha G_b)=\alpha b_v(z,G_b)$ and
$\deg(\alpha G_b)\leq\alpha\deg G_b$ by
\newref{ModP/ParabolicBundle/LocalParabolicDegree.lean\#L73}{local
homogeneity} and
\newref{ModP/ParabolicBundle/Degree.lean\#L93}{scaling of degree bounds}.
The result is at least $r\|G_b\|+bR-2b\delta$ by
\eqref{digit:balance}. Each node contributes at most
$r\tau_0\|y_u\|\leq\tau_0\|y_u\|^2$. Thus for the list $z^{(4)}$
of the four additional weights alone,
\begin{equation}\label{digit:four}
 P_{z^{(4)}}(\xi)\geq b_3-l e_4^*,\qquad
 e_4^*=e_4+\frac{r\sqrt{2bM_0\delta}+2b\delta}{l}
             \leq2^{-18}\epsilon^2 .
\end{equation}
Indeed, the added error is at most
$\sqrt{32\cdot2^{d+\mathfrak b+14}\delta}+8\delta<2^{-20}\epsilon^2$,
since $5d+\mathfrak b+62<51000$. We also have
\begin{equation}\label{digit:near}
 d(\xi,\eta)\leq
 \frac{|\|G_b\|-M_0r|+b\sqrt{N_0}+L_0}{M_0}
 \leq\frac{3L_0+8l\sqrt{N_0}}{M_0}
 <\frac{21l\sqrt{N_0}}{M_0}
\end{equation}
by comparing $G_b$ first with $G$, then with $G_0^*$.

\emph{The three pairs of marks.}
For each $i=0,3,a_*$ let $z^{(2)}_i$ consist of its weight and the
one at infinity. The sum $L_i'$ of their norms satisfies
\[
 (L_i')^2\leq l^2(\sqrt{\log(k_0Q)}+3\sqrt{\log D_1})^2
 \leq10l^2(N_0+\log k_0)<11l^2N_0 ,
\]
since $\log k_0<28000<N_0/10$.
Denote the filtration with the nodes included by $G'$.
As above, $r\|G'\|\geq S_2+b_1-le_2$. Since the node norms before
multiplication by $\tau_0$ are all at least $r$, the
\newref{ModP/ParabolicBundle/HNFiltration/Basic.lean\#L585}{inequality for
the normalized filtration of the nodes} gives
\begin{equation}\label{digit:two}
 P_{z_i^{(2)}}(\eta)\geq b_1-l e_2-(L_i')^2/M_0.
\end{equation}
All three inequalities concern the same $\eta$, even if the three
evaluation points in Lemma~\ref{digit:pencil} are different.

\subsection{Three directions in the fibre at zero}
Reduce the bundle filtrations at the fixed prime $\mathfrak p$ above
three. Denote this reduction by a prime on a bundle filtration.
The \newref{Lift/Pencil/Reduction.lean\#L99}{semicontinuity theorem}
bounds the parabolic degree of the reduction from below by the
original degree if the marks have distinct residues. We apply it
to \eqref{digit:four} and \eqref{digit:two} after removal of the
common nodes and the mark at $-1$. The four marks $0,1,2,\infty$
remain distinct. Each of the other three lists contains just a finite
mark and infinity. Their respective finite marks $0,3,a_*$ all
reduce to zero.

For a bundle filtration $\omega$ set
$g_\omega=\langle\omega',\underline{\overline{\mathcal I(Y)}}\rangle$.
Reduction preserves norms, contracts distances and commutes with
constant bundle filtrations, by
\newref{Lift/Pencil/Reduction.lean\#L65}{the reduction inequalities}.
Consequently each fibre $w'$ of $\xi'$ satisfies
$\langle w',\bar o\rangle\geq-R$ by \eqref{digit:balance}.
For each $i=0,1,2$ use the uniform pair $(U_i,Y)$ with the same
opposite point $o$ in the
\newref{Lift/Residue/Supermodular.lean\#L63}{inequality for two
reduced information points}. It gives
\[
 \langle w',\overline{\mathcal I(U_i)}\rangle
 \leq R-\langle w',\overline{\mathcal I(Y)}\rangle\leq R-g_\xi .
\]
By \eqref{digit:local} the three finite local terms are at most
$l(R-g_\xi)$ each. At infinity the local term is at most
$3t g_\xi+\deg\xi'$. Subtracting the quotient degree and using
\eqref{digit:four} gives
\begin{equation}\label{digit:capxi}
 3(l-t)(g_\xi-C_0)\leq3t(j+1)\theta^2+l e_4^*,
 \qquad g_\eta\leq g_\xi+21l N_0/M_0 ,
\end{equation}
where the second inequality follows from \eqref{digit:near}.

Write $w_0=\eta'(0)$ and
$\phi(B')=\langle w_0,\overline{\mathcal I(B')}\rangle$ for any
variable $B'$. By \eqref{digit:two}, the bound at infinity for
$\eta'$ and the fibre bound at zero give, for $i=0,3,a_*$,
\begin{align}
 A-\phi(U_i)&\leq e_2+(L_i')^2/(lM_0)+3(t/l)(j+1)\theta^2
                         +3(t/l)(g_\eta-C_0)\notag\\
 &\leq e_2+\theta^{-1}e_4^*+6\theta+74l N_0/M_0\notag\\
 &\leq\epsilon\left(\frac{513}{2^{18}}+\frac1{16}
                    +\frac6{512}+\frac{74}{1024}\right)
 =\frac{38913}{262144}\epsilon<\epsilon/6 .\label{digit:three}
\end{align}
Indeed $t/(l-t)=1/\theta$ and $lN_0/M_0\leq2^{-10}\epsilon$.
The two terms containing $j+1$ combine to
$3(j+1)(\theta^2+\theta)/(1+\theta)\leq6\theta$.
The coefficient $74$ is $11+3\cdot21$ from the bound on
$(L_i')^2$ and the distance in \eqref{digit:capxi}.

Let $B''=Y\bmod p_0$. By the
\newref{ModP/ParabolicBundle/HNFiltration/Basic.lean\#L554}{norm and
pairing bounds for the normalized filtration}, the lower bounds of
\eqref{digit:pairings} pass to pairings of $\eta$ against constant
bundle filtrations. Reduction and passage to the fibre at zero can only
increase these pairings. Using \eqref{digit:second} we have
\begin{equation}\label{digit:capzero}
 \begin{aligned}
 \phi(B'')&\geq C_0-\chi\mathcal H(z_0),&
 \|w_0\|&\leq\max_{u\in\mathcal U}\|y_u\|,\\
 \langle w_0,\overline{\mathcal I^-(B')}\rangle&\geq-R
                  &&\text{for every variable }B'.
 \end{aligned}
\end{equation}

For finite index subgroups $\mathcal L\subset\Z^2$ put
$\psi(\mathcal L)=\phi((X,Y)\bmod\mathcal L)$. In view of the last
bound in \eqref{digit:capzero}, the
\newref{Lift/Residue/Supermodular.lean\#L77}{lattice inequality} yields
\begin{equation}\label{digit:lattice}
 \psi(\mathcal L+\mathcal L')\geq
           \psi(\mathcal L)+\psi(\mathcal L')-R
\end{equation}
whenever $(X,Y)$ is uniform modulo $\mathcal L\cap\mathcal L'$.
Set
\[
 \mathcal L_i(b)=\{(v,z)\in\Z^2:v+iz\equiv0\pmod b,\ z\equiv0\pmod{p_0}\}.
\]
We check uniformity separately for two applications of \eqref{digit:lattice}.

First use $\mathcal L_0(Q)$ and $\mathcal L_{a_*}(k_0Q)$.
Conditionally on $X$ and $B''$, the variable $Y$ runs uniformly over
the $D_1/p_0$ integers in its prescribed class.
Since $k_0Q/(a_*p_0)=D_1/p_0$, the variable $U_{a_*}$ is uniform
on the class $U_0+a_*B''$ modulo $a_*p_0$ inside $\Z/(k_0Q)$.
This conditional law depends only on $U_0,B''$, since $a_*p_0\mid Q$.
Thus $(U_0,B'',U_{a_*})$ is uniform on the compatible triples,
which are precisely the classes modulo the intersection. It also
follows that $(U_{a_*},B'')$ is uniform on the product.
The sum of the lattices is $\mathcal L_0(a_*p_0)$, by the generators
$(Q,0),(k_0Q,0),(0,p_0),(-a_*p_0,p_0)$.

Next use $\mathcal L_0(a_*p_0)$ and $\mathcal L_3(Q)$.
The pair $(U_3,Y\bmod a_*p_0)$ is uniform since $a_*p_0\mid D_1$
and $U_3$ and $Y$ are independent. The pair determines the class
modulo the intersection, since $X\bmod a_*p_0$ is obtained by
subtracting $3Y$ from $U_3$ modulo $a_*p_0$, which divides $Q$.
Conversely, every residue pair $(u,y)$ is attained. Lift $y$ to an
integer $Y$ and choose $X\equiv u-3Y\pmod Q$. The kernel of this
map from $\Z^2$ to the product of residue groups is contained in the
intersection. Thus the class modulo the intersection is the image of
the uniform pair under a surjective homomorphism, all of whose fibres
have the cardinality of its kernel. The sum is
$\mathcal L_0(3p_0)$, since $\gcd(a_*p_0,Q,3p_0)=3p_0$.

Each pair $(U_i,B'')$ for $i=0,3,a_*$ is uniform on the product.
For $b_0'=b_3'=Q$ and $b_{a_*}'=k_0Q$ the
\newref{Lift/FiltrationCone/LocalPairing.lean\#L103}{reduction formula
for a uniform pair} and superadditivity imply
$\psi(\mathcal L_i(b_i'))\geq\phi(U_i)+\phi(B'')$.
Applying \eqref{digit:lattice} twice and using
\eqref{digit:three} and \eqref{digit:capzero} gives
\[
 \phi(X\bmod3p_0,B'')\geq R-3\chi\mathcal H(z_0)-\epsilon/2 .
\]
The reduced information point of this uniform pair has squared norm
$\log(3p_0^2)=R$. Choose $u\in\mathcal U$ maximizing $\|y_u\|$.
Expanding the nonnegative squared distance between $w_0$ and that
information point gives
$R-\|y_u\|^2\leq6\chi\mathcal H(z_0)+\epsilon$.
By \eqref{digit:gradient} and \eqref{digit:parameters}, we conclude
\begin{equation}\label{digit:recursion}
 \mathcal H(x_u)\leq3\mathcal H(z_0)+C .
\end{equation}

\subsection{The range of large \texorpdfstring{$J$}{J}}
We establish \eqref{digit:recursion} also in the range of
Proposition~\ref{digit:height}(ii), with $\lambda=JW^{44}$, $\mathcal H=H_\lambda$,
$C=JW^{-52}$. In this range $J\geq W^{20000}$.
For $w=256$ use $20000\cdot256\log2<2^{22}$. Otherwise
$\log W\leq(3/2)\log z+\log2$ and
$z-20000((3/2)\log z+\log2)$ is positive and increasing
on $z\geq2^{22}$. In this subsection take
\[
 B_*=W^{44},\qquad q=3^{B_*},\qquad i_*=W^{1080},
 \qquad \chi=J^{-1}W^{-144}.
\]
Use the same profiles $a,c$ with $j=0,1$ and $s/2\leq l\leq3s/2$.
These give a \newref{Lift/Residue/OneDigit.lean\#L86}{one-digit extension}
for the prime three, with $j$ old digits. Both profiles are sums of
periods of ratio three, they are interlaced and their difference is
supported in $(l,3l]$. The
\newref{Lift/Residue/OneDigit.lean\#L170}{scale assumptions} in rank
one with zero loss are satisfied. In fact
\[
 10+3+j+1\leq15\leq B_*,\qquad
 i_*>0,\qquad 2i_*^8\leq q,\qquad
 0\leq i_*^{-8},\qquad
 \chi l\leq\tfrac32W^{-20144}<i_*^{-18}.
\]
The third inequality uses $1+8640w<2^{44w}$.

Given $|V|\leq q^4$ with full norm for $a$ and finite dependence, take
$T,Y$ independent uniform representatives modulo $q^6,q^4$ jointly
independent of $V$, and put $X=V+T$. These furnish a
\newref{Lift/Residue/BoxPair.lean\#L68}{pair of boxes}, since
$|V|\leq q^5$. Again let
$x_u=\mathcal D_{(a,c)}(X+uY,Y)$ and $z_0=\mathcal D_c(Y)$.
We use the \newref{Lift/Residue/OneDigit.lean\#L472}{one-digit distance
estimate} with ground ring $\Z$, residue maps $\pi,\rho$ modulo
$3^j,3^{j+1}$ and $\varpi=3$. Indeed,
\[
 (3)\ker\pi=\ker\rho,\qquad (q^3,\varpi)=(3),\qquad
 3|Y|\leq q^5,\qquad |\varpi|\leq q^3 .
\]
The prime $\mathfrak p$ lies above $(3)$. For each $u\in\mathcal O_F$
the same chain rule gives full norm for the pair defining $x_u$.
For every integer variable of finite dependence uniform modulo
$3^j$, reduction of the period sum gives the reduced information
of its class, as in \eqref{digit:second}. This verifies the universal
induction hypothesis of the distance estimate.

It follows that for some $u$ the lift $y$ used in that estimate, namely
the gradient on the centred cone of
$x\mapsto\langle\widehat{x_u},\widehat x\rangle-\chi\mathcal H(x)$,
satisfies
\[
 R-\|y\|^2\leq6(\chi\mathcal H(z_0)+B_*^{20}/i_*).
\]
Here we used nonnegativity of the squared distance in its conclusion.
The \newref{Lift/Pencil/CheapestLifts.lean\#L94}{height inequality for
this lift} gives
$2\chi\mathcal H(x_u)\leq R-\|y\|^2+(\chi\lambda)^2$.
As $6B_*^{20}/i_*+(\chi\lambda)^2=7W^{-200}\leq2W^{-196}=2\chi C$,
we obtain \eqref{digit:recursion} in this range as well.

\subsection{Removing the independent summands}
The final step passes from the indicator of a period to the weight
$\gamma_{s,n}$. We first remove the variables introduced in the pencil.

\begin{proof}[Completion of the proof of Proposition~\ref{digit:height}]
In either range the full norm pair satisfies
$x_u=\mathcal D_a(V+T+uY)\oplus z_0$.
The extra summand in the first coordinate and the centred point $z_0$
depend only on $(T+uY,Y)$, which is independent of $V$. Applying the
\newref{Lift/Height/DigitPoints.lean\#L48}{independent summand inequality}
with zero local correction to \eqref{digit:recursion}, we obtain
\[
 H_\lambda(\mathcal D_a(V))\leq3H_\lambda(\mathcal D_c(Y))+C.
\]
For $j=0$ this is at most $C$. For $j=1$ the variable $Y$ has full norm
for $c$. In the fixed range the one-digit estimate takes $j=0$
and allows $|V|\leq Q/q=q^5$, so it applies to $Y<D_1<q^5$
from the step $j=1$. In the other range $Y<q^4$ suffices.
Hence the height for the indicator on two digits is at most $4C$.
For $|V|\leq q^4$ and full norm on the indicated period we
may use $4^{n-1}C$ for $n$ digits.

To recover the weight $\gamma_{s,n}$, take $V$ as in the proposition.
Independently adjoin $T'$ uniform on the integer interval $[0,81)$.
Its first two digits have full norm on $(s/2,9s/2]$ by the window
formula. We have $|V+T'|\leq q^4$ in both ranges. For
$s/2\leq l\leq3s/2$ use the indicator profiles on the first $n$ digits
\[
 a'={\bf1}_{(l,3s/2]},\qquad b'={\bf1}_{(s/2,3l]} .
\]
Then $b'=\min(1,a'+b')$ and
$a'+b'={\bf1}_{(s/2,3s/2]}+{\bf1}_{(l,3l]}$.
The variables $V,T'$ have full norm for $a',b'$ respectively.
Also $V+T'$ has full norm for $a'+b'$, by independent addition to
$T'$ and restriction from the larger window.
The \newref{Lift/Height/DigitPoints.lean\#L81}{height inequality for
a cut of the profile} gives
\begin{align*}
 H_\lambda(\mathcal D_{a'}(V))
 &\leq H_\lambda(\mathcal D_{b'}(T')\oplus\mathcal D_{a'}(V))\\
 &\leq H_\lambda(\mathcal D_{a'+b'}(V+T'))\leq 2\cdot4^{n-1}C.
\end{align*}
The first step again removes an independent centred summand, with
zero translation on the first variable. The last step splits the sum
of the two period indicators, each of cost at most $4^{n-1}C$.

For each right endpoint $t'$ in the partition of $[0,2s]$ into
$n'$ equal intervals let $a'_{t'}$ denote the profile $a'$ for
$l=\max(s/2,\min(t',3s/2))$. At every digit we have
\[
 0\leq\gamma_{s,n}-\frac{2s}{n'}\sum_{t'}a'_{t'}
     \leq\frac{2s}{n'}a_{s,n}.
\]
The remaining profile has norm at most
$2s\sqrt{2\log3}/n'$ and thus costs at most $\lambda$ times this number.
Full norm permits addition of these profiles on $V$. Letting $n'$ tend
to infinity gives $H_\lambda([V]_{s,n})\leq4^nsC$.
In (i), $4^nC=4^nJ2^{-H'-2n+6}=64J2^{-H'}$. In (ii),
$4^nC\leq16JW^{-52}$. Monotonicity in $\lambda$ follows directly
from \eqref{digit:heightdef}.
\end{proof}

\subsection{Application of the exponent conditions}\label{digit:applications}
The following table collects sufficient lower bounds $j_0$ for
$\log_2J$ in the fixed range. The grid and integer centres occur in
Section~\ref{sec:ordinary}, the denominator and numerator in
Section~\ref{sec:chain}. Each row uses the larger of the required
digit counts. Write $s\leq 2^{-e}$ and $m_e=\lfloor e/3\rfloor$.
\begin{center}
\begin{tabular}{lrrrrrr}
\toprule
Application&$\mathfrak b$&$n$&$L'$&$H'$&$2(L'+H')$&$j_0$\\
\midrule
Common valuation, grid&27&2&2017&284&4602&5000\\
Common valuation, integer centres&27&2&4257&$-1518$&5478&4170\\
Common valuation, denominator&16&2&1749&$476+m_e$&$4450+2m_e$&5019\\
Common valuation, numerator&16&1&1695&536&4462&5023\\
\midrule
Trace words, grid&27&2&2046&165&4422&4797\\
Trace words, integer centres&27&2&4059&$-1485$&5148&3873\\
Trace words, denominator&16&2&1625&561&4372&5143\\
Trace words, numerator&16&1&1595&540&4270&5020\\
\bottomrule
\end{tabular}
\end{center}
For the common valuation use $e=0$ at the grid and integer centres,
$0\leq e\leq149$ at the denominator and $e=62$ at the numerator.
The respective bounds in (i) are at most
$2\cdot2017+3\cdot284+114=5000$,
$2\cdot4257-3\cdot1518+114=4074$,
$5019+3m_e-e$ and $2\cdot1695+3\cdot536+87-62=5023$.
For the trace words the four displayed bounds use
$2L'+3H'+210$, sufficient already for $e=0$.
The two applications use independent choices of $J$.
\section{Integer centres of large height}\label{sec:ordinary}

The interpolation at rational points will use linear forms whose coefficients
can be much larger than the integer variables in Section~\ref{sec:digit}.
We first reduce the ordinary integer centres to that smaller range.
From Section~\ref{sec:chain} we use only the capacity estimate
\eqref{chain:cap} and the truncation estimate \eqref{chain:tail}. Their proofs precede any application of the
present estimate to denominators.

\subsection{Four choices of the parameters}
Use $[V]_{s,j}$ as in Section~\ref{sec:digit}, with $j=1,2$,
$2^{-353}\leq s\leq1$, $\log J\leq2^{22}$ and $W=2^{33}$.
Put $M'=J2^\ell$ and $K=2^p$. The first two rows concern the common
valuation, the other two the trace words. In each case the second
estimate is used for the starting values of the two chains in
Section~\ref{sec:chain}.
\begin{center}
\begin{tabular}{lrrrrrr}
\toprule
Application&$u$&$\ell$&$h$&$p$&Lower bound for $\log_2J$&
 Upper bound for $H_{M'}([V]_{s,j})/J$\\
\midrule
Grid&125&2016&284&2607&5023&$2^{-264}$\\
Integer centres&125&4224&$-1518$&2970&5023&$2^{1551}$\\
Grid&119&2013&165&2442&5143&$2^{-132}$\\
Integer centres&119&4026&$-1485$&2805&5143&$2^{1518}$\\
\bottomrule
\end{tabular}
\end{center}

\begin{prop}\label{ordinary:height}
Let $G_i$ be independent uniform representatives in
$\{0,\ldots,3^{512}-1\}$. Suppose $V=\sum c_iG_i$ for a nonzero integer
vector with at most $W$ entries and $\log\max_i|c_i|\leq W^{u+3}$.
Then the last column of the table holds. More precisely,
\begin{equation}\label{ordinary:out}
 H_{M'}([V]_{s,j})\leq2^{20}J2^{-h}.
\end{equation}
\end{prop}

\begin{proof}
For a full norm integer variable $Z$ with $|Z|\leq\exp(2^{27})$ we have
\begin{equation}\label{ordinary:small}
 H_{2M'}([Z]_{s,j})\leq64sJ2^{-h}.
\end{equation}
Indeed the four entries in Section~\ref{digit:applications} for grids
and integer centres use $L'=2017,4257,2046,4059$, respectively,
and $H'=h$, so $J2^{L'}\geq2M'$.
On the common window $(2^{-354},3^{256}2^{-354}]$ any nonsingular
integer change of the independent variables preserves full norm by the
\newref{Lift/DigitPoint/Basic.lean\#L136}{linear transformation rule}.
A full row rank matrix can first be completed to a nonsingular matrix
over the rationals and the added rows cleared of denominators. We
restrict to the indicated bands after this operation.

\emph{Interpolation data.}
Set $b=33(u+3)$, $E=2^{4\cdot2^b}$, $q_l=2^{2^l}$ and
$v_l=1/q_l$ for $0\leq l\leq b$. The \newref{WittVanishing/Interpolant/Fractions.lean\#L145}{mixed radix expansion}
with order two and initial constant $c_i$ gives $\Psi_i\in\mathbb Z[X_0,\ldots,X_b]$
such that
\[
 \Psi_i\equiv c_i/E\pmod{(X-v)^2},\qquad
 \deg\Psi_i\leq6(b+1),\qquad
 \max_\alpha |[X^\alpha]\Psi_i|\leq b+17 .
\]
Indeed $E=q_b^4$ has $\log E=4(\log2)W^{u+3}>\log|c_i|$
for $c_i\ne0$, so the starting coefficient bound divided by $E$
is at most one. The order-two division adds $6(b+1)$ to the degree
and at most $b+2^4$ to that bound. Also $\log q_l\leq W^{u+3}$.
Introduce independent variables $a_e$ of the same law as the $G_i$,
independent also of them, and put
\[
 A(X)=\sum_{|e|<j}a_e X^e+\sum_iG_i\Psi_i(X).
\]
For a multi-index $e$ put $|e|=\sum_l e_l$.
With $\gamma_s(\mu)=\mu{\bf1}_{(s/2,3s/2]}(\mu)$ use the Taylor weights
\[
 A_e(r,\mu)={\bf1}_{r<j-|e|}\gamma_s(\mu),\qquad
 C_e(r,\mu)=|e|{\bf1}_{r<2}\gamma_s(\mu),\qquad r\geq0 .
\]
Use $0\leq e_l\leq 6(b+1)$ in every direction. Pad the coefficient array
with zero rows outside the simplex $|e|\leq6(b+1)$. Keep the
displayed $C_e$ on the whole box. We move one centre at a time
from the nodes $-i$, $1\leq i\leq K$, to $v_l$.
To work with integral coordinates, take $g_l=q_l x_l$ at a moving
centre $x$ and use the coefficients of $D' A((g+Z)/q)$, with division
coordinatewise and $D'=(\prod q_l)^{6(b+1)}$.
The \newref{ModP/ParabolicBundle/HNFiltration/Basic.lean\#L180}{equivariance
of the fibre} under $\operatorname{diag}(q_l,1)$ takes the finite
marks $-i$ to $-iq_l$ and the target $1/q_l$ to $1$, fixing infinity.
Thus the pencil in \eqref{chain:cap} has the desired fibre in these
integral coordinates. Together with the rows $G_i$, the rows of
order $|e|<j$ give a triangular block in the variables
$a_e$, with diagonal $D'/\prod q_l^{e_l}$. It is independent of the moving coordinate and remains nonzero
for every $g_l\in\mathcal O_F$, as required for interpolation.

\emph{The fibre at the target.}
In the moving coordinate one has
$A_{e+{\bf e}_l}(r,\mu)=A_e(r+1,\mu)\leq A_e(r,\mu)$, where
$\mathbf e_l$ is the $l$th coordinate vector. The difference
is either zero or $\mu$. The balancing weight $C_e$ is the sum of the
moving degree and the other degrees, times the same two-digit profile.
Let $\omega$ assign $C_e$ to $a_e$ and $6(b+1)\gamma_s$ on the first
two digits to $G_i$. Every coefficient of index $e$ uses only $a_f$
with $f\geq e$ and terms of total degree at least $|e|$ from the
$\Psi_i$. On the square tuple of lower rows and original variables
the triangular change preserves the point of weight $\omega$ by the
\newref{Lift/DigitPoint/Basic.lean\#L136}{linear transformation rule}.
Full norm on this tuple gives, for the target jet $\xi$,
$\langle\xi,\omega\rangle=\sum_e\langle A_e,C_e\rangle$.
Inserting the higher rows with zero test weights preserves full norm,
by the \newref{Lift/DigitPoint/Basic.lean\#L113}{coordinate rule}
and the equality case of the projection bound. For absorption use
\newref{Lift/FullNorm/Rules.lean\#L89}{full norm on the original tuple}
with weights $\omega$ and
\newref{Lift/DigitPoint/DigitFiltration.lean\#L533}{composition}
with the entire coefficient matrix. This matrix may be rectangular,
since each input weight dominates $C_e$ wherever its entry in row $e$
is nonzero. At infinity reverse both the rows along the moving axis
and their weights.
These are the balance, absorption and scalar product conditions in
\newref{Lift/FullNorm/Interpolation.lean\#L117}{the fibre formula}. With unit weight at the $K$ nodes, the
Harder--Narasimhan filtration at the target is $\omega\oplus K\xi$.

\emph{Cost of a move.}
Write $d_0=\|\omega\|$, $r_0=\|\xi\|$, $\nu_l=\log q_l$ and
$L_{\rm pen}=2+\log(K+1)$. The finite node points have norm $r_0$ by full norm.
Here $d_0,r_0\leq W^2$ since each profile is a sum of at most
$2W$ rows of norm at most $\sqrt 2 W$ in orthogonal coordinates.
Also $L_{\rm pen}\leq W$. Apply Lemma~\ref{chain:pencil}
with $k=K$, $T=1$, denominator $q_l$, $a_0=1$ and both radii $W^3$.
The capacity error in \eqref{chain:cap} is at most $16(K+1)^2W^7$.
This use of $a_0=1$ is possible because the preceding moves already
bound ordinary height.

Let $z_v$ be the exact marked data. Each is a sum of at most $2W$
rows with multipliers at most $6(b+1)<W$. With $n=\lceil4\log J\rceil$
in \eqref{chain:tail} the sum of the scaled radii is at most
$2W^2(2^{21}+16\log J)\leq W^3$. A second truncation gives
$\tau_{W^3}(z_v)\leq16W^2/J^4<4W/J^2$.

Write $\lambda_i=(1+i/8192)M'$ for $0\leq i\leq b+1<8192$.
For $i\leq b$ take witnesses $(u_v,h_v)$ at $\lambda_{i+1}$ and
truncate them to $p_v$ at radius $W^3$. Up to arbitrary positive
slack their height bounds are unchanged. Write
\[
 D=\sum_v d(p_v,z_v)\leq
 \sum_v d(u_v,z_v)+\sum_v\tau_{W^3}(z_v).
\]
Returning to the exact fibre costs at most $\lambda_iD$ in height.
Both lists have sum of norms at most $(K+1)W^3$, so the
\newref{WittVanishing/DigitHeight/FarPencilLaw.lean\#L118}{perturbation
bound for the pairings and the negative square} gives a further cost
at most
\[
 6(\nu_l+K)(K+1)W^3 D\leq(\lambda_{i+1}-\lambda_i)D.
\]
Indeed $K\leq 2^b$, so the coefficient multiplied by $8192$ is
below $2^{b+p+117}$, whereas $\log_2 M'=\log_2J+\ell>b+p+117$
in each row. Thus on taking the infimum,
$\sum_v h_v+\lambda_{i+1}D$ can be bounded above by
$\sum_v H_{\lambda_{i+1}}(z_v)+\lambda_{i+1}\sum_v\tau_{W^3}(z_v)$.
After division by $K$ the last error is at most $16\cdot2^\ell W^2/J$.

For $w=\omega\oplus K\xi$ we have $Kr_0-d_0\leq\|w\|\leq Kr_0+d_0$.
The moduli are $q_l$ at infinity and $1+mq_l$ at the finite
nodes $-m$, with $1+mq_l\leq(K+1)q_l$.
The pairings and negative square together are at most
\[
 \|w\|\{\nu_l(d_0+Kr_0-\|w\|)+L_{\rm pen}Kr_0\}
 \leq(Kr_0+d_0)(2\nu_l d_0+L_{\rm pen}Kr_0).
\]
Divide by $K$, use $d(w,K\xi)\leq d_0$ and homogeneity of height.
The output at $\lambda_i$ is at most the largest finite input at
$\lambda_{i+1}$, plus $H_{\lambda_{i+1}}(\omega)/K$ and
\begin{equation}\label{ordinary:move}
 4W^{u+8}+2KW^5+64KW^7+
       2^\ell W^3J/K+16\cdot2^\ell W^2/J<J2^{-h}/W^2 .
\end{equation}
The first two terms use $r_0,d_0\leq W^2$, the third is the capacity
error, and the fourth uses $\lambda_i d_0/K\leq2M'W^2/K$.
After division by the right side, the binary logarithms of the five
terms are bounded above by the following entries.
They are obtained by subtracting $j_0-h-66$ from
$2+33(u+8),1+p+165,6+p+231,j_0+\ell+99-p,4+\ell+66-j_0$,
where $j_0$ is the tabulated lower bound for $\log_2 J$.
\[
 \begin{array}{rrrrr}
 -282&-1900&-1829&-142&-7610\\
 -2084&-3339&-3268&-99&-7204\\
 -719&-2304&-2233&-99&-7972\\
 -2369&-3591&-3520&-99&-7609
 \end{array}
\]
By \eqref{ordinary:small} the cost of $\omega$ is at most
$128W^2J2^{-h}$. Since $K>128W^4$, the total increment at a move
is less than $2J2^{-h}/W^2$.

\emph{Removal of the independent variables.}
At an integral node vector the Taylor row of order $e$, after
division by $D'/\prod_l q_l^{e_l}$, is integral. There are at most
$2W$ variables, each smaller than $\exp(1024)$, with at most
$(1+6(b+1))^{b+1}$ monomials per polynomial. The binomial factors
are bounded by $2^{6(b+1)}$, the powers of the nodes by $K^{6(b+1)}$.
Thus the logarithm of the absolute value, when nonzero, is at most
\[
 1024+35+15(b+1)+13+6(b+1)(1+p).
\]
Here $\log(2W)<35$, $\log(1+6(b+1))<15$ and $\log(b+17)<13$.
The four values are $66177247$, $75379297$, $59089243$ and $67860049$, all below
$2^{27}$. Multiplication by the removed scalar preserves the digit
point. Thus \eqref{ordinary:small} applies to each of the at most
$b+2$ lower rows at $\lambda_{b+1}$. Moving the $b+1$ coordinates
back to $v$ leaves the parameter $\lambda_0=M'$. At $v$ add the
balancing weights $C_e$ on the nonconstant lower noise rows,
at cost at most $64(b+2)J2^{-h}$. The first derivatives of every $\Psi_i$ vanish.
Hence the resulting point is the sum in the cone of the point of
$V+E\sum a_ev^e$ and a centred point depending only on the nonconstant
noise variables. For $j=1$ the nonconstant lower rows are absent
and the first point still contains the constant noise $E a_0$.
Indeed $E$ is a multiple of each $q_l$, and when $j=2$ the
Taylor rows of order one are scalar multiples of the corresponding
$a_e$. Together with the constant row they have full norm by the
triangular change above. On the new variables and the original
ones the profiles thus add in the cone. The
\newref{Lift/Height/DigitPoints.lean\#L48}{independent summand inequality}
with zero local correction bounds the desired height by this one,
since all the $a_e$ are jointly independent of the $G_i$. The total
cost is at most
\[
 [128(b+2)+2(b+1)W^{-2}]J2^{-h}<2^{20}J2^{-h}
\]
as $b\leq4224$. This proves \eqref{ordinary:out}.
\end{proof}
\section{Interpolation with two coprime moduli}\label{sec:chain}

At the integer point of either construction we have to bound two different
quantities. For every rational coordinate we need its height after subtracting
the contribution of the denominator. For one distinguished coordinate we
also need the defect of a pairing at the numerator. We keep the denominator
filtration fixed while treating the coordinates one at a time.

\subsection{The moduli and the estimates}
Use one row of the table in Section~\ref{sec:strategy}. Within this section
$F_0=2^\tau$ for that row. We distinguish two ranges of $J$ by putting
\[
 W=
 \begin{cases}
  2^{33},&\log J\leq 2^{22},\\
  2^{\max\{256,\lceil(3/2)\log_2\log J\rceil\}},&\log J>2^{22}.
 \end{cases}
\]
In the second range $P\leq W$, $\log J\leq W^{2/3}$ and $J\geq W^{20000}$.
For the last inequality use $20000\cdot256\log 2<2^{22}$ when $W=2^{256}$.
Otherwise use the positivity of $x-20000((3/2)\log x+\log 2)$ for
$x\geq2^{22}$.

Let $M_*$ be a positive integer with $\log M_*\leq26L$ in the first
application and $M_*=1$ for the trace words. Write
\begin{equation}\label{chain:moduli}
 A_0=2^{X-M}W^4,\qquad t_{\rm ar}=t_0^{A_0},\qquad
 Q=t_{\rm ar}^B,\qquad D_t=\log Q,\qquad w=Q+M_* .
\end{equation}
We choose a positive integer $t_0$ coprime to $M_*$ with
$1<W^4\log t_0/J<1.01$. In the first application we impose the further
condition $F_0-1<\log_{t_{\rm ar}}m<F_0-.99$.
Indeed, the corresponding interval for $W^4\log t_0/J$ has endpoints
\[
 \frac{F_0\log m}{(F_0-.99)L},\qquad
 \frac{F_0\log m}{(F_0-1)L}.
\]
It lies in $(1,1.01)$ and has length greater than $.009/F_0$.

To find a suitable base prime put $n=\lceil J^3\rceil$.
Write $\pi(x)$ for the number of primes at most $x$. For each prime
$p$ the terms $\lfloor2n/p^i\rfloor-2\lfloor n/p^i\rfloor$ are
zero or one and vanish for $p^i>2n$. Thus the $p$-part of
$\binom{2n}n$ is at most $2n$. The central coefficient is the largest
of the $2n+1$ binomial coefficients, whose sum is $4^n$. Hence
\[
 \pi(2n)\geq\frac{n\log4-\log(2n+1)}{\log(2n)}>J^2/\log2 ,
\]
using $\log(2n+1)<4\log J$ and $J\geq 2^{5023}$.
Since $26L<J^2$, some prime $p_0\leq2n$ does not divide $M_*$.
The increment $W^4\log p_0/J$ is less than
$4W^4/\sqrt J<1/(256F_0)$ in either range, so a power of $p_0$
gives the required $t_0$. For the trace words use the least power
of two with $W^4\log t_0>1.001J$, which satisfies the same upper
bound $W^4\log t_0<1.01J$. By definition $2^XJ$ equals $64L$ or
$16L$, respectively. Thus $\log(2M_*)<2^XJ$ and
\begin{equation}\label{chain:gcd}
 2^XJ<D_t<1.01\cdot2^XJ,\qquad 2M_*<Q,\qquad
 D_t\leq\log w\leq D_t+1,\qquad (w,t_0)=1 .
\end{equation}

Let $\mathcal O$ be the set of blocks whose rational coordinates enter the
first height estimate. There are at most $42$ such blocks. Each has a centre
$N_i/t_{\rm ar}^{c_i}$ with $N_i,c_i\in\Z$, a width $s_i$ and a digit count
$j(i)\in\{1,2\}$. We assume
\begin{equation}\label{chain:input}
 0\leq c_i\leq B,\quad |N_i|\leq e^J t_{\rm ar}^{c_i},\quad
 2^{-353}\leq s_i\leq1,\quad s_i c_i\leq2^{11}.
\end{equation}
For the distinguished block $\circ$ we take
$N_\circ=w$, $c_\circ=B$, $j(\circ)=1$ and $s_\circ\leq 2^{-62}$
or $2^{-68}$ in the two applications, respectively. In the first
application assign each block a number
\[
 e_i\in\{0,54,56,111,134,149,62\},\qquad s_i\leq 2^{-e_i},
 \qquad e_\circ=62 .
\]
At most one $e_i$ is zero, and then $c_i=1$.
All $c_i$ refer to the original rational centres. In particular
both blocks of a two-component row retain its denominator exponent.
Blocks introduced for incidence conditions are outside $\mathcal O$.

Write $[Y]_{s,j}$ for the point with profile
$\mu{\bf1}_{(s/2,3s/2]}(\mu)$ on each of the first $j$ digits of $Y$.
Use the arithmetic cone of Section~\ref{sec:digit} and independent
uniform representatives $X_i,V_i$ modulo $3^{512}$. With $d_i=A_0c_i$ set
\begin{equation}\label{chain:points}
 \begin{aligned}
 x_i&=[t_0^{d_i}X_i+N_iV_i]_{s_i,j(i)},&
 y_i&=[V_i]_{s_i,2},&
 \eta&=\bigoplus_{i\in\mathcal O}d_i y_i,\\
 \xi'&=x_\circ,& \xi&=[X_\circ]_{s_\circ,1}.&&
 \end{aligned}
\end{equation}
The simultaneous changes of coordinates below put the $x_i,y_i$
and $\eta$ in a common flat. We treat the unsheared $\xi$ separately.
For a positive integer $n$ put $\nu_n=\log n$. Let $B_n$ denote
the \newref{Model/Adelic/LocalPairing.lean\#L113}{finite adelic pairing}
at $n$. For filtrations with integral jumps, $B_n(Y,Z)$ measures
the drop in height of $Y$ when the lattice on each step $Z_a$
is allowed the denominator $n^a$. For real jumps use the
filtration pairing itself. For representatives $Y_k,Z_k$ in
the metric ultrapower define the
\newref{WittVanishing/DigitHeight/DivisorPairing.lean\#L63}{divisor pairing}
\[
 b_n(Y,Z)=\lim_{k\to\mathcal U}\frac{B_n(Y_k,k!Z_k)}{k!}
 =\lim_{k\to\mathcal U}\frac{B_n(k!Y_k,k!Z_k)}{(k!)^2},
\]
where $\mathcal U$ here denotes the ultrafilter on the levels.
The second expression uses positive homogeneity in the first
variable. In the
\newref{WittVanishing/DigitHeight/DivisorPairing.lean\#L69}{local sum}
the second variable at $\mathfrak p$ is $\ord_{\mathfrak p}(n)Z$,
with local weight $\log N\mathfrak p/[F:\Q]$. We retain this exact
order inside each pairing. In general a
\newref{Lift/Height/Limit.lean\#L219}{local correction} of norm
at most $G$ is a finite sum
\[
  T(Y)=\sum_{\mathfrak p}w_{\mathfrak p}
      \beta_{\mathfrak p}(Y,Z_{\mathfrak p}),\qquad
  \sum_{\mathfrak p}w_{\mathfrak p}\|Z_{\mathfrak p}\|\leq G,
  \qquad w_{\mathfrak p}=\log N\mathfrak p/[F:\Q],
\]
where $\beta_{\mathfrak p}$ is the pairing at $\mathfrak p$.
For $b_n(\cdot,Z)$ take $Z_{\mathfrak p}=\ord_{\mathfrak p}(n)Z$.
Their weighted norms sum to $\nu_n\|Z\|$, since
$N(n)=n^{[F:\Q]}$. For $b_n$ the lower bound by
$\nu_n\langle Y,Z\rangle$ and upper bound by $\nu_n\|Y\|\|Z\|$
give the nonnegative quantities
\[
 e_n(Y,Z)=b_n(Y,Z)-\nu_n\langle Y,Z\rangle,\qquad
 {\rm def}_n(Y,Z)=\frac{\nu_n}2(\|Y\|^2+\|Z\|^2)-b_n(Y,Z).
\]
For $\lambda\geq0$ and a local correction $T$ of norm at most $\lambda$ put
\[
 H_\lambda^T(z)=\inf_{(p,c)}\big(c-T(p)+\lambda d(p,z)\big),
 \qquad H_\lambda=H_\lambda^0 ,
\]
where $(p,c)$ ranges over height witnesses as in \eqref{digit:heightdef}.

In the first range let $U=W^{u_0}$, $U_*=2^{11}A_0$,
$\Lambda=JU_*W^2$, $\nu_A=128J/W^4$, $\delta_0=2^{-30}J_A$
and $\theta=2^{-25}J_A$. Use the following data, in the order
common valuation, trace words. For a positive scalar $z$ in this section write $[z]=\log_2 z$. The bound $R_{\rm jet}$ will be
used for the norms of the Taylor data.
\begin{center}
\begin{tabular}{rrrrrrrrrrr}
\toprule
$u_0$&$[U_*]$&$[h]$&$[J_A/J]$&$[J_B/J]$&$[\nu_B/J]$&
 $[\Lambda_B/J]$&$[\delta/J_A]$&$[K_A]$&$[K_B]$&$[R_{\rm jet}]$\\
\midrule
125&4051&$-62$&1743&1630&3970&3910&$-17$&6497&2224&12\\
119&3861&$-68$&1630&1546&3789&3725&$-33$&6230&2121&33\\
\bottomrule
\end{tabular}
\end{center}
In particular $[\Lambda/J]=4117,3927$, and $\Lambda_B$ is
$4\nu_Bh$ or $16\nu_Bh$, respectively. The numbers $\nu_A,\nu_B$
are upper bounds on logarithms of moduli.

In the second range of $J$ we use the larger upper bound $h=1$ for
$s_\circ$ and set
\begin{gather*}
 R_{\rm jet}=W,\quad U=U_*=W^{40},\quad \Lambda=\Lambda_B=JW^{42},\quad
 \nu_A=128J/W^4,\quad \nu_B=2JW^{36},\\
 J_A=J,\quad J_B=J/W^5,\quad \delta=J/W^2,\quad
 \delta_0=J/W^4,\quad \theta=J/W^3,\quad K_A=W^{87},\quad K_B=W^{52}.
\end{gather*}
In both ranges put $G=\Lambda/10$ and $D_\infty=64U_*$.

\begin{prop}\label{chain:prop}
Under \eqref{chain:input} and the width and parameter conditions above, we have
\begin{equation}\label{chain:output}
 \begin{aligned}
 H_\Lambda(x_i)-e_{t_0}(x_i,\eta)&\leq32J_A
       &&(i\in\mathcal O),\\
 {\rm def}_w(\xi',\xi)&\leq J_B,\\
 \max\{e_{t_0}(Y,\eta),e_w(Y,\xi)\}&\leq H_G(Y)+\tfrac12\delta\|Y\|
       &&\text{for all }Y,\\
 \nu_{t_0}\|\eta\|+\nu_w\|\xi\|&\leq G .
 \end{aligned}
\end{equation}
Moreover, $\langle x_i,\eta\rangle=0$ for all $i\in\mathcal O$.
\end{prop}

We prove the proposition in stages. The estimate for a pencil with many
marked points below is independent of both integer height bounds. Thus it
can also be used in Section~\ref{sec:ordinary} before the other steps in
the proof of Proposition~\ref{chain:prop}.

\subsection{Truncation and the local excess}
Use the same uniform representatives throughout, adjoining fresh
independent representatives for auxiliary variables. The interval
$(2^{-354},3^{256}2^{-354}]$ consists of $256$ periods of ratio
three on each digit, giving $512$ periods in all on the first two
digits. Thus the
\newref{Lift/FullNorm/Rules.lean\#L412}{uniform residue rule}
gives full norm. Since $3\cdot 2^{353}<3^{256}$, every profile here is
bounded by a scalar multiple of this common profile. A square integral
transformation with nonzero determinant preserves full norm for equal
profiles. We can then restrict the profiles and omit zero coordinates.
In these coordinates the inner product is the sum of the profile inner
products. In particular $\|[Y]_{s,j}\|=\sqrt j\,s$ for a full norm row.
Apply this observation to the simultaneous changes
\[
 (X_i,V_i)\longmapsto(t_0^{d_i}X_i+N_iV_i,V_i).
\]
The first and second columns have disjoint supports as coordinates of
this new tuple. Hence $\langle x_i,\eta\rangle=0$.

Denote the distance to truncation at $\pm R$ by $\tau_R$. For a single
full norm row with $j\leq 2$,
\begin{equation}\label{chain:tail}
 \tau_R([Y]_{s,j})\leq4s e^{-n}
 \quad\text{if}\quad n\in\Z_{\geq0},\quad R\geq 2s(2^{19}+5+2n).
\end{equation}
To allow the variable width $s$, take an independent uniform
representative $E$ modulo nine. It has full norm for the two-digit
window on $(s/2,3s/2]$. Set $u=[Y+E]_{s,j}$, $f=\mathcal I(E)$.
By the \newref{Lift/FullNorm/Rules.lean\#L149}{independent noise
inequality}, $u$ pairs nonpositively with every point depending
only on $Y$, so its conditional projection given $Y$ is zero.
Since the profile is bounded by $2s$, the
\newref{Lift/FullNorm/Rules.lean\#L238}{recovery formula}
projects $u\oplus2sf$ to $[Y]_{s,j}$. Put $r=2^{19}+5+2n$.
The \newref{WittVanishing/DigitHeight/ProjectionsAndTails.lean\#L119}{information
tail bound} gives
\[
 \tau_r(f)\leq \exp((2^{17}\log 9+5-r)/2)\leq e^{-n}.
\]
Since $f'=2s\operatorname{trunc}_r f$ lies between the constants
$-R,R$, the \newref{WittVanishing/DigitHeight/ProjectionsAndTails.lean\#L84}{projected
sum inequality} yields $\tau_R([Y]_{s,j})\leq 2d(2sf,f')=4s\tau_r(f)$.

Taking $n=\lceil4\log J\rceil$ we may use the radius
$s(2^{21}+16\log J)$. For sums formed by doubling midpoints, the
distances add as upper bounds, and the sums of the radii bound the
truncated sums. This follows from nonexpansion in each argument and
monotonicity with respect to constant bounds. If $y$ has jumps in
$[-R,R]$, the distance from $x$ to its truncation is at most $2d(x,y)$
by nonexpansion of truncation and the triangle inequality. As
$2^{21}+16\log J<W/2$, a sum of at most $W$ rows with coefficients in
$[0,1]$ has tail distance at most $8/J^2$ at radius $W^2$.
For at most $84$ extra rows of coefficients at most $U$, use
$UW^2$ and $8U/J^2$. For the single rows of width at most $h$ we
use $W^2$ and $8h/J^2$. In particular, with $n=\lceil2\log J\rceil$
the two distinguished points have tail distance at most
$4h/J^2$ at radius $2^{26}h$ in the first range,
and at radius $W$ in the second.

Recall that a height witness $(p,h_p)$ consists of a limit $p$ of
definable filtrations and an upper bound $h_p$ on their normalized
heights. We take the infimum of $h_p+\lambda d(p,z)$ to obtain
$H_\lambda(z)$. Truncating $p$ at a positive integer $R$ increases the
bound by at most $\lambda\tau_R(z)$, up to an arbitrarily small positive
error. Indeed truncation is a contraction and, at level $n$, one can
truncate the approximating filtrations at $n!R$ without increasing the
limiting height, by
\newref{Lift/Height/Limit.lean\#L110}{the truncation bound for
definable approximations}. The resulting steps are definable with
integral jumps, and $H_\ell(p)\leq h_p$ at every fixed $\ell$ for the
resulting witness. We let all auxiliary positive errors tend to zero
after each finite set of estimates.

We use the following bound on the excess. If $(p,h_p)$ is a
witness for the second point $z$ and $2\nu_n\|p\|\leq\ell$, then
\begin{equation}\label{chain:excess}
 e_n(Y,z)\leq H_\ell(Y)+
 \|Y\|\big(\sqrt{2\nu_n h_p}+2\nu_n d(p,z)\big).
\end{equation}
Apply the
\newref{WittVanishing/DigitHeight/DivisorPairing.lean\#L183}{general position
inequality for the divisor pairing} at $(Y,p)$. Moving $p$ to $z$ costs
at most $\nu_n\|Y\|d(p,z)$ in each of the pairing and the scaled inner
product.

\subsection{A pencil with consecutive integral marks}
We record a bound in which the number of finite marks enters the error
through its logarithm as well as through the sum of the jump bounds.
Here the finite marks have a common radius which may be smaller than
the radius at infinity.

\begin{lem}\label{chain:pencil}
Take the marked points $\infty,-1,\ldots,-k$, $k\geq1$, and a target
$T/q_0$ with $q_0\in\Z_{>0}$, $T\in\Z$, $(T,q_0)=1$ and
$2|T|\leq q_0$. Let $a_0$ be a positive divisor of a power of $q_0$.
At the marks take witnesses $(p_v,h_v)$ of radii $R_f$ at all finite
marks and $R_\infty$ at infinity, both positive integers. A radius $R_v$ bounds the absolute
jumps at level $n$ by $n!R_v$. Let $w'$ be
the fibre at $T/q_0$ of their Harder--Narasimhan filtration. Write
\[
 R=kR_f+R_\infty,\quad L_{\rm pen}=2+\log(k+1),\quad \nu=\log q_0,\quad
 u_\infty=a_0q_0,\quad u_i=T+iq_0\quad (1\leq i\leq k).
\]
For every Lipschitz constant $\ell$ we have
\begin{equation}\label{chain:cap}
 H_\ell(w')\leq
 \sum_v h_v+\sum_v b_{u_v}(w',p_v)-\sum_v b_{a_0}(p_v,p_\infty)
 -\nu\|w'\|^2+16R^2L_{\rm pen} .
\end{equation}
\end{lem}

\begin{proof}
First work at a finite level with integral jumps. Write
$Y_v$ for the filtrations and
$W'$ for their fibre. For this calculation $R_v$ denotes the actual
jump bound at the level in question, $R=\sum_v R_v$ and
$Y_v^\pm=Y_v\pm R_v$, $W^+=W'+R$. The fibre has
\newref{Foundations/Sections/HarderNarasimhan.lean\#L308}{integral jumps}
in $[-R,R]$.
Let $\Gamma_l$ be the space of sections of degree less than $l$
whose jet of order $j$ at $v$ lies in the step $R_v-j$ of $Y_v$.
We use integral homogeneous coordinates on the projective line.

At each prime ideal $\mathfrak p$ of the number field dividing any of
the moduli, let $v_{\mathfrak p}$ denote its order. On coefficients take
the Rees lattice of $v_{\mathfrak p}(a_0)Y_\infty^-$. For a filtration $Z$
we write this lattice as the sum of the integral parts of its steps $Z_i$
multiplied by $\pi^{-i}$ for a uniformizer $\pi$. If $\mathfrak p$
divides $q_0$, choose the mark $b=\infty$. Otherwise choose $b=-i$
with $v_{\mathfrak p}(u_i)$ maximal among the finite marks. Evaluation
at $(T,q_0)$ maps the sections in $\Gamma_l$ with these coefficient
lattices into the Rees lattice of $v_{\mathfrak p}(u_b)Y_b^-$, where
$u_{-i}$ denotes $u_i$. At infinity the Taylor parameter $q_0$ adds
$v_{\mathfrak p}(q_0)$ to $v_{\mathfrak p}(a_0)$. At a finite mark
$a_0$ is a unit and the parameter is $T+iq_0$. These are the two
instances of the
\newref{Model/Adelic/Pencil/Law.lean\#L112}{homogeneous evaluation lemma}.
The inclusion holds on every step after reduction modulo each
power of the maximal ideal, as in the
\newref{Foundations/Place/Pairing.lean\#L173}{Rees homomorphism condition}
for the
\newref{Model/Adelic/Pencil/Law.lean\#L143}{coefficient map}
on Rees lattices.

Let $\beta$ be the local pairing of $W^+$ with the lattice just chosen.
In replacing this pairing by the sum for all marks we pay at most
$4RR_f v_{\mathfrak p}(k!)$. Indeed, if $\mathfrak p$ divides $q_0$,
all finite $u_i$ are units. Otherwise the term at infinity vanishes.
For the chosen $i$ we have
\[
 \sum_{j\ne i} v_{\mathfrak p}(u_j)
 \leq \sum_{j\ne i}v_{\mathfrak p}((j-i)q_0)
 =v_{\mathfrak p}((i-1)!(k-i)!)\leq v_{\mathfrak p}(k!).
\]
The norms of $W^+$ and $Y_j^-$ are bounded by $2R$ and $2R_f$.
Cauchy's inequality gives the asserted loss. Summing with normalized
local weights gives at most $4RR_f\log(k!)\leq4R^2L_{\rm pen}$.

Apply the \newref{Model/Adelic/Pencil/Capacity.lean\#L443}{capacity bound}
with the $2R$ monomials of degree $2R-1$, coefficient matrix the
identity and parabolic levels $R_v$. Use the coefficient sizes of
Lemma~\ref{digit:capacity}. At the marks take the discs of
radius one in coordinates $(-j+X,1)$ and $(1,X)$. Each coordinate
has size at most $k+1$, so all monomials have logarithmic size at most
$\sigma=(2R-1)L_{\rm pen}$. Use $\sigma$ for every coefficient weight
in the capacity bound. At the target take $(T+X,q_0)$ on the disc of
radius $q_0$. The coordinate sizes are at most $3q_0/2$, so the
logarithmic size bound is $\sigma+(R-1/2)2\nu$.
In the capacity formula take $d_{\mathfrak p}=v_{\mathfrak p}(q_0)$.
The logarithmic capacity is
$\nu+\sum_{\mathfrak p}d_{\mathfrak p}\log N\mathfrak p/[F:\Q]=2\nu$.
Indeed the primitive form $q_0X-TY$ becomes $q_0X$ in the target
chart. For every $e+1+j=2R$, divisibility by its
$j$th power makes the $j$th coefficient an evaluation on $\Gamma_{e+1}$
times $q_0^j$. The integral left inverse to multiplication by the
primitive power, used in the
\newref{Model/Adelic/Pencil/Law.lean\#L143}{coefficient lemma}, preserves the
coefficient lattice. Such a left inverse exists because $(T,q_0)=1$
allows the linear form to be completed to an integral unimodular
change of coordinates. The factor $q_0^j$ supplies the required
shift $-jd_{\mathfrak p}$ of the value filtration.
Thus the right hand side of the capacity inequality, in addition to
the heights and the shifted target pairings less the shifted source
pairings, contributes
\[
 (R^2-\|W'\|^2)\nu+2R\sigma+2R(3+\log(2R)).
\]

For the finite pairings the
\newref{Model/Adelic/Pencil/Law.lean\#L352}{translation calculation}
uses
\[
 B_c(Y+a,Z-b)=B_c(Y,Z)+
  \nu_c(a\operatorname{mean} Z-b\operatorname{mean}Y-ab).
\]
The \newref{Foundations/Filtration/FiltrationPairing.lean\#L59}{left shift}
pairs with the \newref{Foundations/Filtration/FiltrationPairing.lean\#L70}{mean}
of $Z$. The \newref{Foundations/Filtration/FiltrationPairing.lean\#L79}{right shift}
then pairs with the mean of $Y+a$, which is $\operatorname{mean}Y+a$.
Put $g_v=R_v\operatorname{mean}(W')+R(R_v-\operatorname{mean}(Y_v))$.
The \newref{Foundations/Sections/HarderNarasimhan.lean\#L333}{fibre mean}
is the sum of the marked means, so
$\sum g_v=R^2$ and $|g_v|\leq3RR_v$. The target pairing for $v$
therefore decreases by $\nu_{u_v}g_v$. For the source pairings the
sum of the decreases is
\[
 \nu_{a_0}\sum_v
 \big(R_\infty\operatorname{mean}(Y_v)
   +R_v(R_\infty-\operatorname{mean}(Y_\infty))\big)
 =\nu_{a_0}g_\infty .
\]
Since $\nu_{u_\infty}=\nu_{a_0}+\nu$ and
$q_0/2\leq |T+iq_0|\leq(k+1)q_0$, the net decrease is
$\nu R^2+\sum_{v\ne\infty}(\nu_{u_v}-\nu)g_v$.
The last sum has absolute value at most $3R^2 L_{\rm pen}$.
The first term cancels $R^2\nu$. Together with the local loss
$4R^2L_{\rm pen}$ and $2R\sigma<4R^2L_{\rm pen}$ the error is at most
$11R^2L_{\rm pen}+2R(3+\log(2R))$.

At level $n$ use the radii $n!R_v$ and divide by $(n!)^2$.
The linear logarithmic term tends to zero. With the maximum
of the two radii as a common bound for the approximations,
\newref{Lift/Height/Limit.lean\#L65}{compatibility of the fibre}
gives a definable approximation of $w'$. The normalized
\newref{Lift/Height/Limit.lean\#L123}{pairings} and
\newref{Lift/Height/Limit.lean\#L131}{squared norm}
converge term by term. The finite estimate uses the individual
radii throughout, giving $11R^2L_{\rm pen}$ in the limit. Taking the
height bound with arbitrarily small slack proves \eqref{chain:cap}.
\end{proof}

\subsection{Integral Taylor coefficients and the weight at infinity}
We first describe the two polynomial systems. In the denominator
calculation fix a block $i$ and abbreviate $s=s_i$, $j=j(i)$, $d=d_i$.
For each $\beta\in\{2,3\}$ use the list of centres
\begin{equation}\label{chain:centres}
 \beta^{-2^l}\ (0\leq l\leq k_*),\qquad
 (t_0\beta)^{-1},\qquad
 k_*=\min\{k\geq0:2^k\geq8J/W^4\}.
\end{equation}
The two lists have the same length $k_*+2$. Since
$2^{k_*}<16J/W^4$, we have $k_*+3\leq2\log J+9<W/128$.
The product of denominators in one list is
$a_\beta=t_0\beta^{2^{k_*+1}}$ and
$\log a_\beta\leq (1.01+32\log3)J/W^4<64J/W^4$.
In the indicated order the product of the preceding denominators always
divides a power of the current one.

For each of $(l_0,z_0)=(0,1),(d,N_i)$ we interpolate the constant
$z_0/t_0^l$ through order one, where $l=l_0+3W^4$. Put
$E_*=\beta^{4\cdot2^{k_*}}$. We have $(t_0\beta)^4\leq E_*$ and
\[
 |z_0\beta^l E_*|\leq (t_0\beta)^l E_*,
\]
because $3W^4\log t_0>3J$. Begin with this integer $z_0\beta^l E_*$
and divide by $(t_0\beta)^l$ using the last centre.
The \newref{WittVanishing/Interpolant/Fractions.lean\#L80}{division rule}
increases the degree by at most $l+2$ and leaves the coefficients
bounded by $E_*+(t_0\beta)^4\leq2E_*$. Division by $E_*$ using the other
centres, by the
\newref{WittVanishing/Interpolant/Fractions.lean\#L145}{mixed radix rule}, adds at most
$6(k_*+1)$ to the degree and leaves each coefficient of absolute value
at most $2+k_*+\beta^4\leq3+2W$. Thus the resulting integral polynomials
$\Psi_X,\Psi_V$ have the stated constant values modulo the square of
the maximal ideal at \eqref{chain:centres}, and their degrees are at most
$4W^4$ and $d+4W^4\leq U$, respectively.
Here $d\leq 2^X W^4$, and $(2^X+4)W^4\leq U$ since
$X=3969,3787$ and $[U]=4125,3927$ in the first range, whereas
$2^{X+1}<W^{16}$ in the second.

For the two lists take the \emph{same} independent representatives
$a_e$ modulo $3^{512}$, indexed by multi-indices $e$ with $|e|<j$.
They are independent of the original variables. Form
\[
 F(Z)=\sum_{|e|<j}a_e Z^e+X_i\Psi_X(Z)+V_i\Psi_V(Z).
\]
If $\mathbf q$ is the vector of denominators, define $W_e(\mathbf g)$ by
\begin{equation}\label{chain:polynomials}
 \left(\prod_l q_l^U\right) F((\mathbf g+Z)/\mathbf q)
     =\sum_e W_e(\mathbf g) Z^e ,
\end{equation}
where the division is coordinatewise. We keep the full box of exponents
$0\leq e_l\leq U$, with zeros outside the support. When one numerator
varies, its Taylor coefficients are the usual translates of the
corresponding coefficient vector along that coordinate.

Let $L_r$ denote the first $r$ digits with the profile for $s$, and
$L_0=0$ in this notation. The test and balancing profiles on the rows
of \eqref{chain:polynomials} are
\[
 A_e=L_{(j-|e|)_+},\qquad C_e=|e|L_2 .
\]
Denote the test point by $x(\mathbf g)$. For the point $\omega$ at
infinity, keep the full contribution $\eta$ of \eqref{chain:points},
add $4W^4 L_2$ on each of $X_i,V_i$ and $C_e$ on $a_e$. All these
weights are on the original tuple. In particular $\omega$ does not
depend on the choice of $\beta$.

We verify full norm at every integral centre, degree balance,
absorption and the pairing bound for the
\newref{Lift/FullNorm/Interpolation.lean\#L117}{general fibre formula}. The rows of orders less than $j$, together with
the original variables, form a square matrix. The block on the $a_e$
is triangular in increasing total degree with nonzero diagonal
$\prod_l q_l^{U-e_l}$. This gives full norm for every integral
$\mathbf g$ over the ring of integers of the fixed number field.
The higher rows have zero test weight. We may insert them by the
\newref{Lift/DigitPoint/Basic.lean\#L113}{coordinate rule}, which
preserves both the digit point and the profile norm, hence full
norm. On increasing the order along one axis by one, the test
weight in digit $r$ becomes the preceding weight in
digit $r+1$, with digit numbering starting at zero. The decrease is
either zero or $\mu$. The balancing weight is the order along that
axis plus the other orders, multiplied by $L_2$, as required for the
degree estimate at infinity.

Each nonzero entry in row $e$ comes from a column whose weight at
infinity is at least $C_e$. For a noise term $a_f$ this follows from
$f_l\geq e_l$ for all $l$, and for $X_i,V_i$ it follows from the
individual degree bounds. This comparison also holds for the rows of
higher order. By
\newref{Lift/FullNorm/Rules.lean\#L89}{absorption on the original tuple}
and \newref{Lift/DigitPoint/DigitFiltration.lean\#L533}{composition}
with the full rectangular coefficient matrix, the reduction of
$\omega$ absorbs translation by this entire vector in weights $C_e$.
On the square matrix of low rows and original variables the same
weight comparison preserves $\omega$ by the
\newref{Lift/DigitPoint/Basic.lean\#L136}{linear transformation rule}.
Thus
\[
 \|x(\mathbf g)\|=r,\qquad
 \langle x(\mathbf g),\omega\rangle=E,\qquad
 r^2=\sum_e\langle A_e,A_e\rangle,\quad E=\sum_e\langle A_e,C_e\rangle,
\]
where on the right we use profile inner products. With $n=k_*+2$,
$r^2=s^2$ for $j=1$ and $r^2=(2+n)s^2$ for $j=2$. Thus
$r\leq R_{\rm jet}$, since in the first range $n\leq2^{23}+9$
and in the second $n<W/128$.
The other blocks may have different widths. Their original variables
do not occur in the polynomial $F$.

For the numerator calculation use just
$F(Z)=X_\circ+(1+Z)V_\circ$, and the coefficients of
$QF((g+Z)/Q)$. Here $L_1$ refers to width $s_\circ$. In order
zero and one take respectively
\[
 A=(L_1,0),\qquad C=(0,L_1),\qquad
 \omega=[V_\circ]_{s_\circ,1}.
\]
The common profile in the degree balance is now $L_1$. The constant
row and $V_\circ$ have determinant $Q$, and the slope $V_\circ$ is
absorbed with precisely the weight $L_1$. Thus $E=0$ and
$r=s_\circ$. The denominator filtration still uses two digits on
$y_\circ$ in \eqref{chain:points}.

\subsection{The fibre for weights one and one half}
In either system vary just one numerator, keeping all others fixed.
Write $q_0$ for the current denominator and $T$ for the desired
numerator. The projective change of coordinates given by
$\operatorname{diag}(q_0,1)$ takes the marks $-i$ to $-iq_0$ and
the target $T/q_0$ to $T$. It preserves the fibre, as in the
\newref{ModP/ParabolicBundle/HNFiltration/Basic.lean\#L180}{equivariance
of the fibre}. Let $x^{(i)}$ and $x$ be the test
points for these respective integral numerators. At the marks take
arbitrary points $p_i,p_\infty$, and write $w'$ for their fibre at the
target. We claim
\begin{equation}\label{chain:jet}
 \langle x,w'\rangle\ \geq\
 E-rd(p_\infty,\omega)+\sum_i\big(r^2-rd(x^{(i)},p_i)\big).
\end{equation}
At each finite mark the unscaled point $x^{(i)}$ gives a
\newref{Lift/FullNorm/Rules.lean\#L179}{local degree bound} of $r^2$
by full norm and the bound on successive decreases of the profiles.
At infinity the \newref{Lift/FullNorm/Interpolation.lean\#L117}{reversal
of coefficient order} carries the absorption condition to the
reversed weights. The
\newref{Lift/FullNorm/Interpolation.lean\#L73}{degree balance inequality}
therefore gives a local degree of
at least $E$ plus the orbit degree bound. The
\newref{Lift/DigitPoint/ParabolicDegree.lean\#L117}{perturbation inequality}
allows each datum to move to $p_i$ or $p_\infty$ at cost $r$ times
its distance. Sum these inequalities using the
\newref{Lift/FullNorm/Rules.lean\#L188}{parabolic degree bound for
the fibre}, which subtracts the orbit degree bound. This proves
\eqref{chain:jet}.

Take $z_i=\alpha_i x^{(i)}$, $0\leq\alpha_i\leq1$,
$\sum_i\alpha_i=K>0$, and $z_\infty=\omega$. For their fibre $w_0$,
\eqref{chain:jet} implies $\langle x,w_0\rangle\geq E+Kr^2$.
By comparison with the fibre for the single datum at infinity,
$d(w_0,\omega)\leq Kr$. The equality criterion for the cone sum
in \srcref{Lib/CatZero/Associativity.lean\#L53}{the cone identities}
therefore gives $w_0=\omega\oplus Kx$. Write
$\epsilon_i=d(p_i,z_i)$, $\epsilon_\infty=d(p_\infty,\omega)$ and $v=w'/K$.
The fibre is nonexpanding for the sum of distances, whence
\begin{equation}\label{chain:distance}
 d(v,x)\leq K^{-1}
 \left(\|\omega\|+\epsilon_\infty+\sum_i\epsilon_i\right).
\end{equation}
For $\alpha_i=1/2$ we will also use
\begin{equation}\label{chain:half}
 r^2-rd(x^{(i)},p_i)
 \ \geq\ \tfrac34r^2-d(x^{(i)},p_i)^2
 =\tfrac14r^2+\|p_i\|^2-2\epsilon_i^2.
\end{equation}
The first inequality follows by squaring $d(x^{(i)},p_i)-r/2$.
The equality follows by expanding the two squared distances using
homogeneity of the inner product. Thus the degree calculation used
the unscaled test profiles throughout.

\subsection{The accuracy of the witnesses}
For the denominator calculation the point $\omega$ has a component
$s_l d_l\leq U_*$ in norm per digit from each original second column.
Here $l$ indexes the blocks. Indeed
$s_l d_l\leq2^{X-M+11}W^4$, and $2^{X-M+11}\leq W^{36}$ in the second
range of $J$. Even after the two increments of $4W^4$, each
coefficient multiplied by its width is at most $17U_*/16$. There are
at most $84$ original columns, and at most $W$ noise columns of
coefficients at most one. Since
\[
 2\big(84(17/16)^2+1\big)<64^2,\qquad
 64\big(84\cdot17/16+1\big)<2^{13},
\]
we have $\|\eta\|,\|\omega\|\leq D_\infty$ and may add the individual
height estimates for these columns. We include the possibility
$\omega=\eta$ when applying these estimates.

In the first range use $\lambda_A=J2^{L_A}$, $\lambda_B=J2^{L_B}$
and
\[
 Z_A=2^{14-H_A}U_*J,\qquad
 Z_B=\begin{cases}
 2^{7-H_B}hJ&\text{for the common valuation},\\
 2^{8-H_B}hJ&\text{for the trace words}.
 \end{cases}
\]
The exponents are as follows.
\begin{center}
\begin{tabular}{rrrrrrrr}
\toprule
$L_A$&$H_A$&$L_B$&$H_B$&$[Z_A/J]$&$[Z_B/J]$&
 $[Z_A/\lambda_A]$&$[Z_B/\lambda_B]$\\
\midrule
1749&493&1695&536&3572&$-591$&1823&$-2286$\\
1625&561&1595&540&3314&$-600$&1689&$-2195$\\
\bottomrule
\end{tabular}
\end{center}
For the denominator calculation we take a witness at infinity
of radius $UW^2$ satisfying
\begin{equation}\label{chain:infty}
 h_\infty+\lambda_A\epsilon_\infty\leq Z_A,\qquad
 \epsilon_\infty\leq Z_A/\lambda_A .
\end{equation}
For the numerator calculation we take witnesses of radius $W^2$
at all marks, including infinity, satisfying
\begin{equation}\label{chain:finite}
 h_i+\lambda_B\epsilon_i\leq Z_B,\qquad
 \epsilon_i\leq Z_B/\lambda_B\leq h/K_B .
\end{equation}
Here $[h/K_B]=-2286,-2189$.

To see this, all original and auxiliary uniform representatives
are smaller than $\exp(1024)$. At the finite marks of the numerator
calculation the test row, after division by $Q$, is
$X_\circ+(1-i)V_\circ$ for $1\leq i\leq2K_B-1$. Its logarithmic
size is at most $1024+\log(2K_B+1)<2^{16}$. The coefficient vector
is nonzero, so the row has full norm. In both applications the
numerator uses just one digit. Section~\ref{digit:applications}
gives height at most $64hJ2^{-H_B}$ at every mark, including the
point at $i=1$ and the point at infinity. The same bound applies
to half the test point by homogeneity.

For the denominator every second column, including the distinguished
one, uses two digits. For the trace words use $H'=H_A$ throughout.
Summing the bounds $64s_lJ2^{-H_A}$ with the coefficients above
gives a total less than $2^{13-H_A}U_*J=Z_A/2$.
For the common valuation use $L'=1749$ and
\[
 H_l=476+\lfloor e_l/3\rfloor
 =476,494,494,513,520,525,496
\]
in the order of the displayed list of $e_i$. The lower bound on
$\log_2 J$ is then at most $5019-(e_l\bmod 3)$ by
Section~\ref{digit:applications}. Use $e=0$ on the two increments
of $4W^4$ and on the at most $W$ additional columns. Since
$e_l\geq54$ except for at most one column of exponent $c_l=1$,
\[
 \sum_{l\in\mathcal O}c_ls_l2^{-\lfloor e_l/3\rfloor}
   +(8W^4+W)/A_0
 \leq 1+41\cdot 2^{11-18}+1/16<2 .
\]
Indeed each of the other terms is at most $2^{-7}$, and the
bound also holds if all columns have $e_l\geq54$.
By subadditivity the height of the entire point at infinity is at
most $2\cdot64 J2^{-476} A_0=Z_A/2$, using $U_*=2^{11}A_0$
and $H_A=493$.

Choose a single witness for this whole point, and truncate it as
above. By \eqref{chain:tail} the resulting bounds, with room for
positive slack, are
\[
 Z_A/2+8\lambda_A U/J^2<Z_A,\qquad
 64hJ2^{-H_B}+8h\lambda_B/J^2<Z_B .
\]
Indeed the ratios of the two added terms to $Z_A,Z_B$ have binary
logarithms at most
$3+L_A+[U]-2[J]-[Z_A/J]$ and
$3+L_B+[h]-2[J]-[Z_B/J]$, both below $-2$.
This proves \eqref{chain:infty} and \eqref{chain:finite}.

In the second range replace these constants by
\begin{equation}\label{chain:variable}
 \lambda_A=\lambda_B=JW^{44},\quad Z_A=2^{15}JW^{-12},
 \quad Z_B=2^{10}JW^{-52}.
\end{equation}
Here $1024+\log(2K_B+1)<W^{44}$, so the integer height bound is
$16sJW^{-52}$ per unscaled row. The sum of the coefficients times
their widths at infinity is bounded by $128 W^{40}$, and the two
truncation losses are at most $8\lambda_A U/J^2$ and $8\lambda_B/J^2$,
respectively.
Summing with the same weights and including the truncation errors
gives $Z_A/\lambda_A\leq W^{-55}$ and
$Z_B/\lambda_B\leq W^{-95}$. We use
$\epsilon_B=h/K_B$ in the first range and $\epsilon_B=W^{-51}$ in
the second for estimates involving distances to the finite marks.

The inequalities
\begin{equation}\label{chain:budget}
 4\nu_A D_\infty+4\nu_Bh\leq G,\qquad
 4\nu_B h\leq\Lambda_B,\qquad 84\nu_A D_\infty\leq\Lambda/2
\end{equation}
follow by substitution. Here $\nu_w,\nu_Q\leq\nu_B$ by
\eqref{chain:gcd}. In particular \eqref{chain:excess} applies at
$\ell=G$ to the witnesses above, with norms bounded by $2D_\infty$
and $2h$ respectively.

For the first range the binary logarithms of the four error
coefficients divided by $J$ are
\[
\begin{array}{c|rrrr}
 &\sqrt{2\nu_A Z_A}/J&2\nu_A Z_A/(\lambda_AJ)&
 \sqrt{2\nu_B Z_B}/J&2\nu_B Z_B/(\lambda_BJ)\\ \hline
 \text{Common valuation}&1724&1699&1690&1685\\
 \text{Trace words}&1595&1565&1595&1595
\end{array}
\]
For example the first entry is $(1-125+3572)/2$, and the last
is $1+3789-2195$. In the latter calculation the distance is
bounded by $Z_B/\lambda_B$ before enlarging it to $\epsilon_B$.
Each pair of errors sums to at most $\delta/2$, since
$[\delta/J]=1726,1597$. In the second range the sums are at most
\[
 2^{12}JW^{-8}+2^8JW^{-59},\qquad
 2^6JW^{-8}+4JW^{-59},
\]
by \eqref{chain:variable}, each less than $2^{13}JW^{-8}\leq\delta/2$. Thus for any $n$ with $\nu_n\leq\nu_A$,
\begin{equation}\label{chain:general}
 e_n(Y,\omega)\leq H_G(Y)+\sigma_A\|Y\|,\qquad
 \sigma_A=\begin{cases}
 \delta/2 &(\log J\leq2^{22}),\\
 2^{13}JW^{-8}&(\log J>2^{22}).
 \end{cases}
\end{equation}
Taking $\omega=\eta$ and using the numerator estimate for $\xi$
proves the last two lines of \eqref{chain:output}. With the one-digit
point at infinity for the numerator, \eqref{chain:excess} applies
also at $\ell=5\Lambda_B$, by \eqref{chain:budget}. Since
$\|\xi'\|\leq h$, we obtain
\begin{equation}\label{chain:predefect}
 e_Q(\xi',[V_\circ]_{s_\circ,1})\leq H_{5\Lambda_B}(\xi')+E_B,
 \qquad
 E_B=\begin{cases}
 J_B/2&\text{first range, common valuation},\\
 J_B/16&\text{first range, trace words},\\
 2^{13}JW^{-8}&\text{second range}.
 \end{cases}
\end{equation}
Indeed $2^{1691}hJ=J_B/2$ in the first application and
$2^{1596}hJ\leq J_B/16$ in the second for fixed $W$.

\subsection{Successive changes of denominator}
For each of the two lists \eqref{chain:centres}, start with all
coordinates of the centre in $\{-1,\ldots,-2K_A\}$. These coordinates
are $g_l/q_l$ in \eqref{chain:polynomials}, so a node $-i$ means
$g_l=-iq_l$. In
\eqref{chain:polynomials}, dividing each low row by its nonzero
constant factor $\prod_l q_l^{U-e_l}$ leaves integral coefficients.
It is a linear form in at most $W$ original and noise variables.
For the coefficients of this form the logarithmic size is bounded by
\[
 3U+WU(W+2).
\]
Indeed $\log(2K_A+1)<W$, $\log(U+1)<W$, and the number of monomials
is at most $(U+1)^W$. Each has coefficient bounded by $3+2W$ before
translation, and the products of binomial coefficients are bounded
by $2^{WU}$. In the first range the displayed bound is below
$W^{u_0+3}$. We have $[W\Lambda/J]=4150,3960$, respectively,
below $4224,4026$. Thus Proposition~\ref{ordinary:height} bounds
the height at $W\Lambda$ by $J2^{1551}$ or $J2^{1518}$ per low row.
There are at most $W$ low rows. The two resulting bounds
$JW^{48},JW^{47}$ are below $\delta_0$ since $[\delta_0/J]=1713,1600$.
In the second range the
size bound, even after including the representatives and summation,
is below $W^{44}$, so the total height is at most
$16JW^{-51}\leq\delta_0$ by Section~\ref{sec:digit}.
This use of integer centres precedes all the rational moves.

Set $K=K_A$. At one step let $a_0$ be the product of denominators
already used, let $q_0$ be the next denominator, and let $T=1$.
The points $x^{(i)}$ of \eqref{chain:jet} have the earlier coordinates
at their target values and the remaining ones at arbitrary allowed
integers. For the induction assume
\begin{equation}\label{chain:induction}
 H_{(c+1)\Lambda}(x^{(i)})-e_{a_0}(x^{(i)},\omega)\leq b_0
       \quad(1\leq i\leq2K).
\end{equation}
Start with $c+1=5+k_*+2\leq W$ and $b_0=\delta_0$. Decrease the
coefficient by one at each step. Throughout the induction we will have
$c\geq5$, and $b_0\leq J_A$ in the first range or $b_0\leq J/W^2$ in
the second.

Take $z_i=x^{(i)}/2$ at all finite marks. Truncate witnesses $p_i$ at
$W^2$. By homogeneity, \eqref{chain:tail} and
$8W\Lambda/J^2<\delta_0/2$ we may arrange that
\begin{equation}\label{chain:inputw}
 h_i+(c+1)\Lambda\epsilon_i
 \leq e_{a_0}(z_i,\omega)+b_0/2+\delta_0 .
\end{equation}
Use $\|z_i\|=r/2\leq R_{\rm jet}/2$ and the upper bound
$e_{a_0}(z_i,\omega)\leq\nu_A R_{\rm jet}D_\infty$ from Cauchy's
inequality for both pairings. By \eqref{chain:budget},
$\nu_A R_{\rm jet} D_\infty+b_0/2+\delta_0<\Lambda R_{\rm jet}$,
so $\epsilon_i<R_{\rm jet}$ and $\|p_i\|\leq2R_{\rm jet}$. Next, moving $z_i$ to $p_i$
in the excess and using \eqref{chain:general} gives
\[
 e_{a_0}(z_i,\omega)\leq h_i+2R_{\rm jet}\sigma_A+2\nu_A D_\infty\epsilon_i .
\]
On cancelling $h_i$ and using \eqref{chain:budget} we obtain
\begin{equation}\label{chain:epsilonf}
 \epsilon_i\leq
 \frac{b_0/2+\delta_0+2R_{\rm jet}\sigma_A}{\Lambda-2\nu_A D_\infty}
 \leq\epsilon_f,\qquad
 \epsilon_f=
 \begin{cases}
 4J_A/\Lambda&(\log J\leq2^{22}),\\
 W^{-44}&(\log J>2^{22}).
 \end{cases}
\end{equation}
For the last inequality in \eqref{chain:epsilonf}, the denominator
is at least $(83/84)\Lambda$ by \eqref{chain:budget}. In the first
range $R_{\rm jet}\delta\leq J_A$, and in the second
$b_0/2+\delta_0+2W\sigma_A\leq(3/4)JW^{-2}$.
At infinity take the witness \eqref{chain:infty} or
\eqref{chain:variable}. Formula \eqref{chain:distance} gives
$d(v,x)\leq 2D_\infty/K+2\epsilon_f<R_{\rm jet}$ and hence
$\|v\|\leq2R_{\rm jet}$.

Since $d(w',Kx)^2\geq0$, \eqref{chain:jet} and \eqref{chain:half}
give
\begin{equation}\label{chain:square}
 \frac K2\|v\|^2\geq
 E-r\epsilon_\infty+\sum_{i=1}^{2K}(\|p_i\|^2-2\epsilon_i^2).
\end{equation}
Divide \eqref{chain:cap} by $K$, using homogeneity of height and
of the divisor pairing in its first argument. With $\nu=\log q_0$ we have
$b_{1+iq_0}(v,p_i)\leq(\nu+W)(\|v\|^2/4+\|p_i\|^2)$.
The coefficient of $\nu\|v\|^2$ in these terms is $K/2$.
After including $-K\nu\|v\|^2$, \eqref{chain:square} cancels every
$\nu\|p_i\|^2$. The finite pairings and the negative square thus
contribute at most
\[
 -\nu E+\nu_A(R_{\rm jet}\epsilon_\infty+4K\epsilon_f^2)+13KW^3.
\]
The cost of replacing $(v,p_\infty)$ by $(x,\omega)$ in the infinity
term is at most $\nu_A(2R_{\rm jet}\epsilon_\infty+D_\infty d(v,x))$.
For the $2K$ finite marks we have the sharper bound
$\|p_i\|\leq r/2+\epsilon_f\leq R_{\rm jet}$ by \eqref{chain:epsilonf}.
Thus replacing $p_\infty$ by $\omega$ and then $p_i$ by $z_i$
in the subtracted pairings costs in all at most
$\nu_A(2R_{\rm jet}\epsilon_\infty+D_\infty\sum_i\epsilon_i/K)$.
Here we dropped the nonpositive contribution
$-b_{a_0}(p_\infty,p_\infty)/K$. By $\sum_i\langle z_i,\omega\rangle=KE$,
\[
 b_{a_0q_0}(x,\omega)-\frac1K\sum_i b_{a_0}(z_i,\omega)-\nu E
 =
 e_{a_0q_0}(x,\omega)-\frac1K\sum_i e_{a_0}(z_i,\omega).
\]
This identity preserves the exact modulus even when $a_0$ and $q_0$
have a common prime divisor.

Finally $R\leq3KW^2$ in Lemma~\ref{chain:pencil}, since $K\geq U$.
Thus $16R^2 L_{\rm pen}/K\leq144KW^5$. To move the height from $v$ to $x$
use \eqref{chain:distance}. The term $c\Lambda\sum_i\epsilon_i/K$
is covered by \eqref{chain:inputw}. Using
$h_\infty/K\leq Z_A/K\leq\delta_0$, $\epsilon_\infty\leq D_\infty$,
$\sum_i\epsilon_i/K\leq2\epsilon_f$ and $c\leq W$, we get
\begin{equation}\label{chain:move}
 \begin{aligned}
 H_{c\Lambda}(x)-e_{a_0q_0}(x,\omega)&\leq b_0+\mathcal E_A,\\
 \mathcal E_A&=4\delta_0+13KW^3+144KW^5+2W\Lambda D_\infty/K\\
 &\quad+\nu_A\left(6R_{\rm jet}\epsilon_\infty+4D_\infty\epsilon_f+
 \frac{D_\infty\epsilon_\infty+D_\infty^2}{K}+4K\epsilon_f^2\right).
 \end{aligned}
\end{equation}
In the first range use
$[Z_A/\lambda_A]=1823,1689$ and $[\epsilon_f]=2+[J_A/J]-[\Lambda/J]=-2372,-2295$.
In units of $\theta$ the three terms $4\delta_0$,
$2W\Lambda D_\infty/K$ and $6\nu_A R_{\rm jet}\epsilon_\infty$
are at most $1/8$, $1/128$ and $3/128$, respectively.
For the remaining terms use $[J]\geq5023,5143$ and
$[D_\infty]=4057,3867$. In order of occurrence in \eqref{chain:move}
their sums in the same units are bounded by
\begin{align*}
 &13\cdot2^{-145}+144\cdot2^{-79}+2^{-156}+2^{-2460}+2^{-226}+2^{-88},\\
 &13\cdot2^{-419}+144\cdot2^{-353}+2^{-156}+2^{-2404}+2^{-226}+2^{-88}.
\end{align*}
Both are below $1/2048$, so $\mathcal E_A<.157\theta$.
There are at most $2^{23}+9$ moves and
$\delta_0+(2^{23}+9)\theta<J_A$.
In the second range \eqref{chain:move} gives
\begin{align*}
 \mathcal E_A/J
 &\leq 132W^{-4}+(13W^{90}+144W^{92})/J\\
 &\quad+128W^{-4}
 (6W^{-54}+256W^{-4}+64W^{-102}+4096W^{-7}+4W^{-1})
 <W^{-3}.
\end{align*}
Indeed after division by $W^{-4}$ the upper bound is at most
$132+157W^{-19904}+128(6+256+64+4096+4)/W<134$.
With fewer than $W/2$ moves this gives a final bound below $J/W^2$.
This completes the induction.

\subsection{A common endpoint and elimination of auxiliary variables}
Return to the fixed block $i$. At the final centre for each of
$\beta=2,3$, add the profile $C_e$ on the low noise coordinates
$|e|<j$, with zero weights on all original coordinates. Write $y$
for the point of this additional profile. It consists only of the
first-order noise terms, or is zero for $j=1$.
Put $D'=t_0^{d+3W^4}$ and $Y=t_0^dX_i+N_iV_i$.
The total profile $A_e+C_e$ on the low rows is nondecreasing with
total degree, since for $j=2$ the successive values are $L_2$ and
$L_1+L_2$. Through order $j-1$ the polynomial $D'F$ has the same
Taylor coefficients at the final centre as
\begin{equation}\label{chain:terminal}
 D'\sum_{|e|<j}a_e Z^e+Y.
\end{equation}
Thus the low rows in \eqref{chain:polynomials} are obtained from
\[
 \big(Y+D'a_0,\ (D'a_e)_{|e|=1,\ |e|<j}\big)
\]
by an invertible upper triangular change, consisting of translation
to the centre and nonzero diagonal factors. Each input has degree
at least that of the output row in which it occurs. Clear the rational
denominators with a common nonzero scalar, which
\newref{Lift/DigitPoint/Basic.lean\#L146}{leaves the digit point unchanged}.
The \newref{Lift/DigitPoint/Basic.lean\#L136}{transformation rule}
applies both to $A+C$ and to $C$ alone. It identifies $y$ with the
point of the first-order noise rows in the latter profile, and
$x\oplus y$ with the point $s_*$ of the displayed tuple in the former.
We used the same $a_e$ for both lists, with indices matched in the
order of \eqref{chain:centres}. Hence $s_*,y,\omega$ agree for the
two lists. The test point $x$ and its height witnesses may be
chosen separately for each list.

The low rows and the original coordinates are in full norm, so the
inner product with $\omega$ is additive in $x\oplus y$.
The height of $y$ at $5\Lambda$ is at most $\delta_0$ by the initial
integer estimate. The function $b_{a_\beta}(\,\cdot\,,\omega)$ is a
\newref{WittVanishing/DigitHeight/DivisorPairing.lean\#L175}{local sum}
of norm at most $\Lambda$ by
\eqref{chain:budget}. Apply
\newref{Lift/Height/Lipschitz.lean\#L479}{subadditivity with a local correction}
at $3\Lambda$ with input heights at $5\Lambda$. If
$f(n)=H_{3\Lambda}(s_*)-e_n(s_*,\omega)$, this gives
\[
 f(a_\beta)\leq
 H_{5\Lambda}(x)-e_{a_\beta}(x,\omega)
 +H_{5\Lambda}(y)-e_{a_\beta}(y,\omega)
 \leq J_A+\delta_0\leq2J_A ,
\]
using nonnegativity of the second excess.
The quotients $a_2/t_0$ and $a_3/t_0$ are coprime, since they
are a power of two and a power of three. At each prime the unordered
pair of valuations of $a_2,a_3$ therefore equals that of
$t_0,a_2a_3/t_0$. Summing the same two local excesses in either
order, as in the \newref{WittVanishing/DigitHeight/DivisorPairing.lean\#L106}
{identity for coprime quotients}, gives
\[
 f(t_0)=f(a_2)+f(a_3)-f(a_2a_3/t_0).
\]
Here $\log(a_2a_3/t_0)\leq\nu_A$. For $j=1$ we have
$\|s_*\|^2=s^2$. For $j=2$ each first-order profile $L_1+L_2$
has squared norm $5s^2$, whence $\|s_*\|^2=(2+5(k_*+2))s^2$.
In either case $\|s_*\|\leq2R_{\rm jet}$, since
$2+5(2^{23}+9)<2^{26}$ in the first range and $k_*+2<W/128$
in the second. By \eqref{chain:general} and $G\leq3\Lambda$,
$f(a_2a_3/t_0)\geq-2R_{\rm jet}\sigma_A\geq-J_A$.
Thus $f(t_0)\leq5J_A$.

Delete the noise weights from $\omega$ to obtain $\eta^+$.
Since $d(\omega,\eta^+)\leq2W$ and
$\langle s_*,\omega\rangle\geq0$, replacing $\omega$ costs at most
$(2J/W^4)(2R_{\rm jet})(2W)\leq 8J/W^2$. Thus
\[
 H_{3\Lambda}(s_*)-b_{t_0}(s_*,\eta^+)\leq5J_A+8J/W^2 .
\]
Write $b'=b_{t_0}(\,\cdot\,,\eta^+)$. Its local sum has norm at most
$\Lambda$ by \eqref{chain:budget}, since $\|\eta^+\|\leq\|\omega\|$.
Take $\mathcal X$ to be the tuple of all original variables and $Z$ the tuple of
all the new $a_e$. These tuples are independent. Every local permutation
fixing $\mathcal X$ fixes $\eta^+$, so
\newref{WittVanishing/DigitHeight/DivisorPairing.lean\#L91}{invariance}
holds for $b'$. Moreover
$b'(\mathcal I(Z))\geq\nu_{t_0}\langle\mathcal I(Z),\eta^+\rangle=0$
by independence. The full norm row $Y$ is determined by $\mathcal X$, while
$D'a_0$ and the centred point of the remaining rows depend only on $Z$.
Apply the \newref{Lift/Height/DigitPoints.lean\#L48}{independent summand
inequality} at $2\Lambda$ and the
\newref{Lift/Height/Lipschitz.lean\#L176}{two comparisons for moved
lattices} to obtain
\[
 H_\Lambda(x_i)-b'(x_i)\leq H_{2\Lambda}^{b'}(x_i)
 \leq H_{2\Lambda}^{b'}(s_*)\leq H_{3\Lambda}(s_*)-b'(s_*).
\]
The two remaining increments of $4W^4$ on two digits give
$d(\eta^+,\eta)^2=2\cdot2(4W^4s)^2\leq64W^8$ by full norm. Returning to $\eta$ costs at most
$(2J/W^4)\sqrt{2}\cdot 8W^4\leq24J$. Since
$\langle x_i,\eta\rangle=0$, we obtain
\[
 H_\Lambda(x_i)-e_{t_0}(x_i,\eta)
 \leq5J_A+8J/W^2+24J\leq32J_A .
\]

\subsection{The defect at the numerator}
Use the linear polynomial for the numerator with
$T=M_*$, $q_0=Q$, $a_0=1$, $K=K_B$ and $\nu=\log Q$. The target is $\xi'$.
At $-1$ take the full point $\xi$, with modulus $w$.
At the remaining $2K-2$ finite marks take half the test point.
Write $\omega=[V_\circ]_{s_\circ,1}$ in this calculation. Use
\eqref{chain:finite} or \eqref{chain:variable} for the witnesses.
Then $\epsilon_i,\epsilon_\infty\leq\epsilon_B$ and
\[
 d(v,\xi')\leq h/K+3\epsilon_B\leq4\epsilon_B,\qquad
 \|v\|,\ \|p_i\|,\ \|p_\infty\|\leq2h .
\]
Preserve the exact value $r=s_\circ$ in \eqref{chain:jet}. For $i=1$
use $r^2-r\epsilon_1$ and for $i>1$ use \eqref{chain:half}. As $E=0$,
the nonnegativity of $d(w',K\xi')^2$ gives
\[
 \frac K2\|v\|^2\geq
 -r(\epsilon_\infty+\epsilon_1)+\frac{r^2}{2}+
 \sum_{i>1}(\|p_i\|^2-2\epsilon_i^2).
\]
In \eqref{chain:cap} take the height parameter $5\Lambda_B$.
Divide by $K$ and add $\operatorname{def}_w(v,\xi)$
to both sides. Moving $p_1$ back to $\xi$ gives
\[
 b_w(v,p_1)+{\rm def}_w(v,\xi)
 \leq (\nu+W)(\|v\|^2+r^2)/2+2\nu_Bh\epsilon_B .
\]
For $i>1$ use $(\nu+W)(\|v\|^2/4+\|p_i\|^2)$ for the corresponding
pairing. Since $1/2+(2K-2)/4=K/2$, the remaining negative square
cancels $r^2/2$ and all the $\|p_i\|^2$ terms with coefficient $\nu$.
The finite terms together with that square are bounded by
\[
 4\nu_Bh\epsilon_B+4\nu_BK\epsilon_B^2+10KW^3 .
\]
The infinity term moves to $(\xi',\omega)$ at cost at most
$\nu_B(2h\epsilon_B+h\,d(v,\xi'))$. Moving the defect from $v$ to
$\xi'$ costs at most $4\nu_B h\,d(v,\xi')$ by the difference of
squared norms and the Lipschitz estimate for the pairing. The sum
of all these linear error terms is at most $28\nu_Bh\epsilon_B$.
The height at $5\Lambda_B$ costs $20\Lambda_B\epsilon_B$ to move.
The infinity term is now $e_Q(\xi',\omega)$ since $E=0$.
By \eqref{chain:predefect} we can cancel the height at $\xi'$.
There are $2K$ marks including infinity, so
$\sum_v h_v/K\leq2Z_B$, while the capacity term divided by $K$
is at most $16(2KW^2)^2W/K\leq144KW^5$. Hence
\begin{equation}\label{chain:defect}
 \begin{aligned}
 {\rm def}_w(\xi',\xi)
 &\leq 3Z_B+28\nu_Bh\epsilon_B+4\nu_BK_B\epsilon_B^2\\
 &\quad+10K_BW^3+144K_BW^5+20\Lambda_B\epsilon_B+E_B .
 \end{aligned}
\end{equation}
In the first range $\epsilon_B=h/K_B$. The two pairing errors sum
to $32\nu_Bh^2/K_B$. Relative to $J_B$ their sum, the height
error $20\Lambda_B h/K_B$ and $E_B$ are respectively
\[
 \begin{array}{c|ccc}
 \text{Common valuation}&1/8&5/16&1/2\\
 \text{Trace words}&1/512&5/256&1/16
 \end{array}
\]
by the exponent tables. The remaining ratio
$(3Z_B+10K_BW^3+144K_BW^5)/J_B$ is at most
\[
 3\cdot2^{-2221}+10\cdot2^{-4330}+144\cdot2^{-4264}
 \quad\text{or}\quad
 3\cdot2^{-2146}+10\cdot2^{-4469}+144\cdot2^{-4403},
\]
respectively. Each is below $2^{-16}$, and the total ratio is
less than one. In the second range division by $J$ gives at most
\[
 3\cdot2^{10}W^{-52}+64W^{-14}
 +(10W^{55}+144W^{57})/J+20W^{-9}+2^{13}W^{-8}
 <2^{14}W^{-8}<W^{-5},
\]
using $J\geq W^{20000}$ and $W\geq2^{256}$.
This proves the defect estimate and completes the proof of
Proposition~\ref{chain:prop}.

\section{A common class of corners}\label{sec:law}

The two inequalities in \eqref{strategy:incompatible} concern the
same pair of filtrations. We obtain the lower bound by choosing a
single dilation for all digit widths and grouping the corners by
their second coordinates and two weighted sums of first coordinates.

\subsection{Scales and the rank estimate}
Use the two rows of Section~\ref{sec:strategy} in the order common
valuation, trace words. In each application a full row has two blocks,
of depths one and two. A short row has one active block, of depth one.
Complete all short rows to length two and add two empty rows. The
two applications have respectively nine and seven full rows, two and
three short rows, $b=20,17$ active blocks and $b_f=26,24$ blocks
after completion. Unused blocks impose no conditions and their
operators are identities.

Let $j(i)$ denote the depth of active block $i$, and $h_i$ its width.
One group consists of the numerator block $\circ$ alone. The other
contains all remaining active blocks. The widths for the first
application are as follows, with a dash denoting an unused block.
The row symbols refer to the coordinates of the graph in
Section~\ref{sec:graph}. The auxiliary row $R$ has two blocks.
\begin{center}
\begin{tabular}{lrrr}
\toprule
Rows&Depth one&Depth two&$D_i$\\
\midrule
$\circ$&$2^{-62}$&---&1\\
$T$&$1$&$.71\cdot 2^{-134}$&1\\
$Y_a,Y_u,Y_m,Y_A,Y_Z$&$2^{-54}$&$.71\cdot 2^{-134}$&1\\
$Y_b,Y_v$&$.66\cdot 2^{-56}$&$.69\cdot 2^{-149}$&1\\
$Y_B$ (remainder)&$.56\cdot 2^{-111}$&---&1\\
$R$&$2^{-54}$&$.71\cdot 2^{-134}$&8\\
\bottomrule
\end{tabular}
\end{center}
In the second application $D_i=1$ throughout. Write $h^{[k]}$ for
$k$ copies of $h$. The widths by groups are
\[
 (2^{-68}),\qquad
 (1,(2^{-65})^{[12]},(2^{d-65})^{[3]}),\qquad 0\leq d\leq26,\quad d\in\Z.
\]
All seven blocks of depth two are among the twelve of width $2^{-65}$.
The choice of $d$ is made in \eqref{path:bands}.

Let $\mathfrak h=n!$ for the depth $n$ of the generic reduction in
Section~\ref{sec:digit}. Take $\Delta_0=\mathfrak h/P$ and
$\Delta'_0=\Delta_0/256$ with $\Delta'_0$ an integer at least $24$
divisible by all fixed denominators in the construction. Require also
$\mathfrak h>2^{2\cdot2^{240}+502}$. At a degree-one place of
residue characteristic $p>(256P)^{280}\mathfrak h$ set, for $\alpha\geq2$ integral,
\begin{equation}\label{law:scales}
 \Delta=p^\alpha\Delta_0,\quad \Delta'=\Delta/256,\quad
 \sigma=P\Delta,\quad d_i=D_i\Delta,\quad
 n_i=h_iN\Delta,\quad R_*=p^{\alpha+1}.
\end{equation}
The minima of $Ph_i/D_i$ are $.69\cdot2^{24}$ and $2^{82}$.
Thus $n_i/d_i=Ph_i/(4D_i)>2^{21}$ in both applications. The
\newref{WittVanishing/JetDuality/Margins.lean\#L44}{scale conditions}
for the length-two translation operators hold with ratio $P'=256P$
and error $\Delta'$. Indeed $2^{113}(2b_f)\leq P'$,
$24\leq\Delta'_0$, $(P')^{10b_f}P'\Delta'_0<p$, and $P'\Delta'=\sigma$.

Fix a jointly uniform tuple $(X_i,V_i)$ of pairs of residues modulo
$p^2$, including the unused positions. A shear can move a prescribed
centre to zero. For $h>0$ put
$f_h(\mu)=\mu\mathbf1_{(h/2,3h/2]}(\mu)$ and let $F_{d,h}(X)$ denote
the filtration of the first $d$ digits with weight $f_h$, for
$d=0,1,2$, with $F_{0,h}=0$. We choose one $z$ from the respective lists
\begin{equation}\label{law:z}
 (5/6)^l\quad(0\leq l\leq46),\qquad
 (24/25)^l\quad(0\leq l\leq251),\qquad l\in\Z.
\end{equation}
In physical units put
\begin{equation}\label{law:readings}
 \begin{aligned}
 x_i(\chi)&=\sigma F_{j(i),zh_i}(X_i+\chi V_i),
 & y_i&=\sigma F_{2,zh_i}(V_i),\\
 x_i&=x_i(0),& \ell_i&=x_i(p^{j(i)-1}) .
 \end{aligned}
\end{equation}
The centre $\chi$ here is integral at $p$. For the arithmetic
comparison the corresponding filtrations have been divided by
$\sigma$. In particular the arithmetic bandwidth is $zh_i$, whereas
$n_i$ depends on $h_i$ alone.

For a filtration $U$, the notation $\{U\geq a\}$ denotes its closed
step at $a$. For subspaces $E,H$ in the rank module put
$\operatorname{rk}(E\bmod H)=\dim E-\dim(E\cap H)$, with dimension
normalized to give the whole module dimension one. For a corner
$A=(a_i,b_i)_i$ set
\begin{equation}\label{law:corner}
 \begin{aligned}
 U_A&=\bigcap_i\big(\{x_i\geq a_i\}\cap\{y_i\geq b_i\}\big),\\
 H_A&=\sum_i\Big(\{y_i\geq R_*+b_i-\sigma\epsilon\}
               +\{\ell_i\geq a_i-n_i-\sigma\epsilon\}\\
    &\qquad\quad+\{x_i\oplus y_i\geq a_i+b_i+d_i-2\sigma\epsilon\}\Big).
 \end{aligned}
\end{equation}
Here $a_i,b_i$ are physical endpoints, $\epsilon=16a_0$ as in
Section~\ref{sec:strategy}, and the sums are joins over active blocks.

Put $\lambda_i=1/D_i$, $m_I=\sum_{i\in I}\lambda_i$ for a group $I$.
Take $(n_t,\nu)=(2^{125},2^{50})$ and $(2^{97},B/4096)$ respectively.
For $i\in I$ set
\begin{equation}\label{law:speeds}
 u_i^{\rm mov}=\frac{m_Ih_i}{\sum_{k\in I}\lambda_k h_k},\quad
 v_\circ=1,\quad v_i=\min(1,\nu h_i)\quad(i\ne\circ),\qquad
 t_j=8a_0j\quad(0\leq j<n_t).
\end{equation}
Thus $\sum_{i\in I}\lambda_i u_i^{\rm mov}=m_I$.
At time $t_j$, the normalized base endpoints $\alpha_i,\beta_i$
give the physical corner
\[
 a_i=\sigma(\alpha_i+u_i^{\rm mov}t_j),\qquad
 b_i=\sigma(\beta_i+v_it_j).
\]

\begin{prop}\label{law:class}
On a set of stages in the generic ultrafilter we can choose a common
$z$ and sets $\mathcal A_j$ of corners at the respective times, fixed
in units of $\sigma$, with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item We have $|\alpha_i|<4h_i$, $|\beta_i|<3h_i$.
All $\beta_i$ and the two sums $\sum_{i\in I}\lambda_i\alpha_i$ are
constant throughout the sets. At the selected corners
$|a_i|<4h_i\sigma$, $|b_i|<3h_i\sigma$.
\item For each ordered pair $A\ne A'$ in one $\mathcal A_j$ there
is an $i$ with $a'_i-a_i\geq d_i-2\sigma\epsilon$.
\item At each such stage and for every integer $\alpha\geq2$ we have
\begin{equation}\label{law:sum}
 \sum_{j=0}^{n_t-1}\ \sum_{A\in\mathcal A_j}
     \operatorname{rk}(U_A\bmod H_A)>3\cdot2^{11-V}.
\end{equation}
\end{enumerate}
\end{prop}

\subsection{Dilation of the spectral measure}
At each stage, for residues of depth $r$, take the indicator of the
part over a measurable set $U$ to be
\begin{equation}\label{law:measure}
 S_r(U)=\operatorname{outerPart}\big(e_r,
            \{u:p^u/\mathfrak h\in U\}\big).
\end{equation}
Here $e_r(s,t)$ is the
\newref{ModP/Arc/ArcPart.lean\#L50}{arc indicator} of the Gaussian
model at that stage. We recall the features of the construction that
are needed for dilation. The indicator $e_r(s,t)$ is the greatest
indicator $Y$ for which $p^sY$ is bounded by the least saturating
family of $p^{t-1}Y$, using the
\newref{ModP/Family/Order.lean\#L45}{absorption relation} on centred
families. Here $X\leq Y$ means that $X(E+D)\oplus Y(D)=X(E)\oplus Y(D)$ on
independent uniform residues $E,D$. The outer part of a set $B$
is the meet of all indicators containing $e_r(u-\delta,u+\delta)$
for every $u\in B\cap[0,1]$ and all sufficiently small
$\delta>0$ at that $u$.

The \newref{ModP/SpectralMeasure/Main.lean\#L105}{construction of
spectral measures} in \cite{Lean} gives precisely \eqref{law:measure}.
It preserves finite unions and intersections as joins and meets,
has mass $r\int_{U\cap(1/\mathfrak h,p/\mathfrak h]}d\mu/\mu$,
is compatible with reduction of the number of digits, and satisfies
the prescribed rounding law on indicators killed by $p$.
We show that the spectral measure selected in the
\newref{Lift/DigitPoint/DigitFiltration.lean\#L128}{stage definition}
of Section~\ref{sec:digit} gives the same parts. This requires a
uniqueness argument since the definition chooses a witness to existence.

Fix the model, depth $r$ and unit $\mathfrak h$. In the coordinate
$u=\log_p(\mathfrak h\mu)$ let $L,H$ be the outer parts of
$(-\infty,s]$ and $[s,\infty)$, respectively, with $0\leq s\leq1$.
By the \newref{ModP/Arc/ArcPart.lean\#L238}{mass} and
\newref{ModP/Arc/ArcPart.lean\#L250}{intersection formulas},
$L\wedge H=0$ and $L\vee H=1$, since the endpoint has mass zero.
In fact every indicator $Y$ satisfies
\begin{equation}\label{law:split}
 Y=(L\wedge Y)\vee(H\wedge Y).
\end{equation}
Write $pY$ for the image under multiplication by $p$, and
$T(a,b;Y)$ for the \newref{ModP/Arc/KeepArc.lean\#L76}{step at $p^a$}
of the least saturating family of $p^{b-1}Y$. The
\newref{ModP/Arc/KeepArc.lean\#L91}{full turn} and
\newref{ModP/Arc/KeepArc.lean\#L205}{adjacent arc} identities give
\[
 Y=T(0,1;Y)\leq T(0,s;Y)\vee T(s,1;Y)\vee pY .
\]
Both arc terms lie below $Y$. By the
\newref{ModP/Arc/ArcPart.lean\#L204}{closed arc bound} they lie
respectively below $L\vee pY$ and $H\vee pY$. Since
\newref{ModP/Family/Indicator.lean\#L354}{$pY\leq Y$}, modularity gives
$(L\vee pY)\wedge Y=(L\wedge Y)\vee pY$, and similarly for $H$.
Thus $Y\leq(L\wedge Y)\vee(H\wedge Y)\vee pY$.
If \eqref{law:split} holds for $pY$, the last term is redundant.
\newref{ModP/Arc/ArcPart.lean\#L79}{Induction from $p^rY=0$}
proves \eqref{law:split}.

Let $B$ be the part of any spectral measure on this model over
$\mu\geq p^s/\mathfrak h$. The
\newref{ModP/SpectralMeasure/Defs.lean\#L141}{rounding law} for both
measures gives $B\wedge Y=H\wedge Y$ whenever $pY=0$.
If $B\wedge L\ne0$, its last nonzero multiple $Z=p^j(B\wedge L)$
satisfies $pZ=0$ and $Z\leq B\wedge L$. Hence $Z=H\wedge Z=0$,
a contradiction. Now \eqref{law:split} gives $B\leq H$, and equal
masses give equality. Every complement of $H$ is below $L$ by
\eqref{law:split} and has the mass of $L$, hence equals $L$.
For $s$ outside $[0,1]$ the mass formula alone suffices.
This proves agreement on half-lines, intervals and finite unions
of intervals. This suffices for the positive superlevel sets of all
weights $f_h$ and the interval indicators below.
By the \newref{ModP/SpectralMeasure/Defs.lean\#L287}{digit step
formula}, the step at $\theta>0$ requires the image under $p^i$
to lie in the part over $\{g_i\geq\theta\}$ for each $i<r$, where
$g_i$ is the weight on digit $i$, numbered from zero.
Thus the two constructions give identical steps for the indicated weights.

Let $D_\lambda$ denote dilation of a centred family along its centred
path by $\lambda>0$. Such a
\newref{ModP/CenteredPoint/Main.lean\#L126}{path exists} and is
\newref{ModP/CenteredPoint/Main.lean\#L163}{determined by its value at time one}. In general dilation is different from
scalar multiplication. For indicators $Y$ let $d_\lambda Y$ have
family $\lambda^{-1}D_\lambda Y$, identifying $Y$ with its family.
By the \newref{ModP/Arc/ArcPart.lean\#L121}{dilation of indicators}
this is again an indicator of equal mass. By the
\newref{ModP/CenteredPoint/Main.lean\#L177}{composition} and
\newref{ModP/CenteredPoint/Main.lean\#L190}{order laws}
it is an order isomorphism with inverse $d_{1/\lambda}$.
For $s_0=\log_p\lambda$ the arc construction gives
\[
 d_\lambda e_r(s,t)\leq e_r(s+s_0,t+s_0).
\]
Indeed dilation takes the inequality defining the arc into the
inequality for the translated arc, since it commutes with positive
multiples and the dilation of a least saturating family is bounded by
the least saturating family after dilation. More precisely, put
$Y=e_r(s,t)$ and $Z=d_\lambda Y$. The defining inequality
$p^sY\leq\lceil p^{t-1}Y\rceil$ in families, with brackets
denoting least saturation, gives
\[
 p^{s+s_0} Z=D_\lambda(p^sY)\leq D_\lambda\lceil p^{t-1}Y\rceil
 \leq\lceil D_\lambda(p^{t-1}Y)\rceil
 =\lceil p^{t+s_0-1} Z\rceil
\]
by the \newref{ModP/Saturation/Least.lean\#L187}{dilation inequality}.
Thus $Z$ lies below the greatest indicator satisfying the translated
inequality.
Applying it with $1/\lambda$ gives equality. If $U,\lambda U$ are
both inside $(1/\mathfrak h,p/\mathfrak h)$, the two inverse images
in \eqref{law:measure} differ by translation by $s_0$ inside $(0,1)$.
Thus $d_\lambda$ takes the sets of upper bounds defining the two
\srcref{Lib/ValuedLattice/OuterMeasure.lean\#L39}{outer parts}
bijectively to one another. In particular
$d_\lambda S_r(U)=S_r(\lambda U)$.

For all $d$ digits of a residue modulo $p^d$, the
\newref{ModP/SpectralMeasure/Laws.lean\#L68}{family step}
at $\theta>0$ for weight $f_h$ is $S_d(\{\mu:f_h(\mu)\geq\theta\})$.
It is the \newref{ModP/Family/Steps.lean\#L66}{greatest indicator}
$Y$ satisfying $\theta Y\leq F_{d,h}$.
Here we use $F_{d,h}$ also for the family before evaluation on a
uniform column. Since
\[
 \theta Y\leq F_{d,h}
 \quad\Longleftrightarrow\quad
 (\lambda\theta)d_\lambda Y\leq D_\lambda F_{d,h},
\]
the step of $D_\lambda F_{d,h}$ at $\lambda\theta$ is the step
of $F_{d,\lambda h}$ at $\lambda\theta$.
Both families absorb themselves in the order just described and are
bounded by a multiple of the information family. Dilation preserves
these two properties. Their
\newref{ModP/Family/Steps.lean\#L296}{positive steps determine them}.
For a residue of greater depth the
\newref{ModP/SpectralMeasure/Laws.lean\#L123}{truncation identity}
identifies the first $d$ digits with all digits of its reduction
modulo $p^d$. The paths through the two equal evaluations at time
one agree at every time. We have proved
\begin{equation}\label{law:dilation}
 D_\lambda F_{d,h}(X)=F_{d,\lambda h}(X)
\end{equation}
whenever the two bands lie in the interior of the period.
The identity for $d=0$ is immediate.

\subsection{A joint law for a finite set of widths}\label{law:joint}
Fix a stage for the moment. For each column $X$ of a jointly uniform
tuple and each required $d,h$ write
\[
 Z_{d,h}(X)=h^{-1}F_{d,h}(X).
\]
We explain why the dimensions of intersections of their steps can be
computed with ordinary real random variables. All these filtrations
are obtained by varying the profiles of one tuple. By the
\newref{ModP/SpectralMeasure/Vector.lean\#L50}{Gram and addition laws}
they form part of a flat set. This means that the set contains zero,
is closed under $\oplus$, and the inner product is additive there.
By the \newref{Foundations/Filtration/Split.lean\#L59}{distributive
sublattice theorem}, all the steps belong to a single distributive
sublattice.

For finitely many thresholds, adjoining zero and the whole space and
closing under joins and meets gives a finite distributive lattice.
For each nonzero join-irreducible element $U$ let $U_-$ be the join of
its strict predecessors and assign $U$ mass $\dim U-\dim U_-$.
An element $H$ represents the event $U\subseteq H$ on these atoms.
Distributivity makes the event of a join the union of the events.
The masses below $H$ sum to $\dim H$. Indeed, adjoin the
join-irreducibles below $H$ in an order respecting strict inclusion.
Each new one meets the preceding join in precisely its $U_-$, so
modularity gives the asserted increase of dimension.
This also shows that the total mass is one.

The event probabilities are consistent upon refinement, since the
probabilities of all intersections determine the finite joint law.
We can thus add all rational thresholds successively, subdividing
intervals of the corresponding masses on $[0,1)$. The steps are
decreasing, have limits of masses one and zero at the two infinite
ends, and are continuous from the left. Consequently their real
readings are finite almost surely and the events at all real thresholds
have the required probabilities. In a common flat, $\oplus$ becomes
ordinary addition. Indeed, for every $a,b$ one has
\[
 \{X\geq a\}\cap\{Y\geq b\}\ \subseteq\
 \{X\oplus Y\geq a+b\}\ \subseteq\
 \{X\geq a\}+\{Y\geq b\}
\]
by the \srcref{Lib/ValuedLattice/RealFiltration/Sum.lean\#L78}
{step inequalities}. Letting rational bounds approach the two readings
gives the assertion almost surely. The squared norm of a filtration is
the second moment of its readings by the
\srcref{Lib/ValuedLattice/RealFiltration/Metric.lean\#L226}
{tail integral formula}. Polarizing with the sum now gives the
inner product as the expectation of the product.

We use the same symbols for the resulting real readings.
Each finite tuple can be extended to any finite length by adjoining
independent uniform residues at fresh sites. Any two uniform tuples of
the same length on finitely many sites are carried to one another by
a local permutation. To see this, place both tuples on the union of
the sites and match the fibres of each value by bijections.
Thus the joint law of the readings is exchangeable in the columns.
Each reading is centred by the
\newref{ModP/CenteredPoint/Main.lean\#L66}{mean formula}.
For $h$ with its band interior to the period,
the \newref{ModP/SpectralMeasure/Laws.lean\#L192}{one-column integral}
gives
\begin{equation}\label{law:moment}
 \mathbb E Z_{d,h}^2=d h^{-2}\int_{h/2}^{3h/2}\mu\,d\mu=d.
\end{equation}
Any components on distinct columns have inner product zero.
The real readings on these columns need not be independent.

For $c_0,c_1>0$ with $c_0^2+c_1^2=1$ we claim equality in joint law
\begin{equation}\label{law:rotation}
 \big(Z_{d,h}(X_v)\big)_{v,d,h}
 \ \stackrel{\rm law}=\ 
 \big(c_0Z_{d,c_0h}(X_{v,0})+c_1 Z_{d,c_1h}(X_{v,1})\big)_{v,d,h}
\end{equation}
when all bands involved are interior. The columns on the right
come from two disjoint copies of the tuple. On a generated path
$z(t)$, the \newref{ModP/CenteredPoint/SelfSimilar.lean\#L366}
{rotation formula} gives the sum of the two copies of
$z(c_0 t)$ and $z(c_1 t)$. Generated paths are obtained from the
profile rays by positive multiples and
\newref{ModP/CenteredPoint/SelfSimilar.lean\#L82}{fibres of Harder--Narasimhan
filtrations} away from the marked points. Centred paths belong to their
\newref{ModP/CenteredPoint/SelfSimilar.lean\#L408}{pointwise closure},
so the same formula holds by continuity. By the
\newref{ModP/CenteredPoint/SelfSimilar.lean\#L179}{copy identity}
the two copies read the tuple on the two sets of sites.
Setting $t=1$ and using \eqref{law:dilation} gives the two summands
after division by $h$. The
\newref{Model/Gaussian/Model/Basic.lean\#L72}{action of the rotation}
is a homomorphism of valued modules and preserves the dimensions of
all finite intersections. This proves \eqref{law:rotation} for the
entire tuple. We apply one rotation simultaneously to
every column.

\subsection{One pair of maps for the arithmetic points}
The two finite lists of widths used for the probability estimates are
\begin{equation}\label{law:widths}
\begin{aligned}
 &2^{-j}(5/6)^l c,\qquad 0\leq j\leq328,\quad 0\leq l\leq46,
                 \qquad c\in\{1,.66,.56,.71,.69\},\\
 &2^{-j}(24/25)^l,\qquad 0\leq j\leq328,\quad 0\leq l\leq251.
\end{aligned}
\end{equation}
Here $j,l$ are integers. All widths lie in $(2^{-343},1]$, since
$.56(5/6)^{46}>2^{-14}$ and $(24/25)^{251}>2^{-15}$. We can specify
all the rational centres, integer directions and radii of the grids
before taking the generic reduction. We match the corresponding points
simultaneously, including the scaled second columns $y_i/(\sigma v_i)$.

Let $\mathcal G$ consist of $2b_f$ independent uniform integer
representatives modulo $3^{512}$, with further such coordinates if
needed. Let $I_0=(2^{-354},3^{256}2^{-354}]$. The weight
$\mathbf1_{I_0}$ on each of the first two digits has full norm on
$\mathcal G$ by Section~\ref{sec:digit}. Since $3\cdot2^{353}<3^{256}$,
the profile $2\mathbf1_{I_0}$ on these digits dominates all
$f_{zh_i}$ and $f_h/h$ for the indicated widths, including
$f_{zh_i}/v_i$ since $h_i\leq v_i$. Take a common multiple of the profile large
enough to dominate the finite list of additional fixed multiples
used in the arithmetic comparison. Give this same input profile to
every coordinate. Full norm persists after this enlargement.

Choose one uniform residue tuple $\mathcal B$ modulo $p^n$ at each
stage, independent of a finite pattern $\mathcal P$ determining
$\mathcal G$. Write $E$ for $\mathcal B$ plus the reduction of
$\mathcal G$. This tuple is jointly uniform. Use the generic
reduction of Section~\ref{sec:digit}. In the limit of the residue
models let $\eta_0$ be the point of $\mathcal B$ with the common
input profile. The two maps on this limit are given by adding
$\eta_0$ by $\oplus$ and taking the conditional projection, in one
direction given $E$ and in the other given $\mathcal P$.
The projections are applied at the stages to representatives. The
maps are nonexpanding.

For every fixed square integral matrix $M'$ of nonzero determinant and
permitted output profiles, the
\newref{Lift/DigitPoint/DigitFiltration.lean\#L716}{exchange theorem}
takes the limit digit filtration at $M'\mathcal G$ to the
ultralimit of the residue filtrations at $M'E$ and takes the latter
back. Indeed $M'$ is onto modulo $p^n$ at all sufficiently late
stages and the profile on each output is bounded above by each
input profile used there. With all input profiles equal, full norm
is preserved by $M'$ and then by restricting the outputs. The
\newref{Lift/FullNorm/Main.lean\#L476}{full norm lifting theorem} therefore
identifies the first limit with the generic reduction of the actual
digit point of $M'\mathcal G$. Coordinate selection is covered by
giving the other coordinates weight zero. A rational centre $u/v$
acts on its pair by
\[
 (X,V)\longmapsto(vX+uV,V).
\]
The factor $v$ is a unit at late stages. Multiplication by such
a scalar preserves the digit filtration, by the
\newref{Lift/DigitPoint/Basic.lean\#L122}{change of coordinates rule}.
Thus on the residue side the first column reads $X+(u/v)V$.
By truncation to the first two digits we can henceforth use the
reduction of $E$ modulo $p^2$. Subtracting the true centre from
all centres is a shear of this tuple. We use the original rational
centres for the arithmetic height estimates. In particular a rational
centre already cleared of denominators is not replaced on the
arithmetic side by its difference from the true centre.

We give the details for carrying a finite expression in these
points through the maps. They preserve zero by the exchange theorem
at zero weight. They preserve the order and commute with shifts by
the \newref{WittVanishing/FiltrationLiouville/ReductionWithNoise.lean\#L42}
{projection and shift identities}. In particular they match all
constants. For two matched points the distance cannot increase
under either map. Since the composition recovers the original
points, each distance is preserved. For a monotone nonexpanding
map $f$ preserving $d(U,V)$, the chain
\[
 f(U\wedge V)\leq f(U)\wedge f(V)\leq f(U)
  \leq f(U)\vee f(V)\leq f(U\vee V)
\]
has sum of squared link lengths at most $d(U,V)^2$. Indeed, the
sum on either side of $f(U)$ is at most the squared distance of the
endpoints on that side by monotonicity along the chain. The sum of
these two squared distances is at most
$d(U\wedge V,U)^2+d(U,U\vee V)^2=d(U,V)^2$ by nonexpansion.
The two middle squared lengths already sum to $d(f(U),f(V))^2$ by
the \srcref{Lib/ValuedLattice/RealFiltration/Metric.lean\#L53}
{metric identity for a meet and a join}. Hence the two outer links
have length zero. Applying this to both maps and the isometric
generic reduction gives the matching of both lattice operations.

At a point dividing a geodesic segment in a fixed ratio, the two
distances to the endpoints cannot decrease, since their sum is
already the distance of the endpoints. Uniqueness of geodesics
gives the same division point after either map. In particular we
can match all normalized nonnegative averages within the flat of
any one sheared tuple by successive such divisions. This suffices
for the group averages and all the weighted steps below. Together
with the constant shifts, meets and joins it matches the entire
finite expressions. The maps also preserve their inner products,
by the distance formula with zero. As the mean is the inner product
with the constant one, the relative mean
\begin{equation}\label{law:relative}
 R(U,V)=\operatorname{mean}(U)-\operatorname{mean}(U\wedge V)
\end{equation}
is the ultralimit of the corresponding relative means on the
residue side. An inclusion on a set of stages in the ultrafilter
also transfers, by taking the meet and comparing distances.
In particular, when estimating the gap of an inner product with
a positive multiple of a weighted average, we can match the normalized
average first and use homogeneity in the pairing. This argument uses
the exact filtrations throughout.

For each $h$ in \eqref{law:widths}, apply \eqref{chain:tail} with
integer parameter $200$ to one coordinate of $\mathcal G$ and divide
by $h$. Since $2(2^{19}+5+400)<2^{21}$, its distance to truncation
at $\pm2^{21}$ is at most $4e^{-200}$. Truncation is a meet and a
join with constants. Its squared distance is the mean squared
truncation error by the \srcref{Lib/ValuedLattice/RealFiltration/Metric.lean\#L219}
{truncation integral formula}, integrating the tails beyond the radius. Thus the simultaneous comparison and
$(4e^{-200})^2<2^{-390}$ give, on one set of stages in the ultrafilter,
\begin{equation}\label{law:tail}
 \mathbb E\big(|Z_{d,h}|-2^{21}\big)_+^2<2^{-390}
 \qquad (d=1,2,\quad h\text{ in }\eqref{law:widths}).
\end{equation}
The marginal law is the same for every uniform column, including
columns of arbitrarily long finite tuples at each such stage.

For $Z_{1,1}$ we need a smaller truncation radius. Let $E_3$ be an
independent uniform representative modulo three and $f=\mathcal I(E_3)$.
In the \newref{WittVanishing/DigitHeight/ProjectionsAndTails.lean\#L119}
{information estimate}, $f$ has a constant representative of squared
norm $\log 3$. Multiply its profile by $1/c$ for $c>0$. By
\newref{Model/Gaussian/Model/Basic.lean\#L79}{homogeneity} and the
\newref{Model/Adelic/Defs.lean\#L60}{model tail bound} at radius $b'/c$,
\[
 \tau_{b'}(f)^2\leq c^2\exp(2^{17}\log 3/c^2+5-b'/c).
\]
Indeed multiplying the truncated point by $c$ changes its truncation
radius to $b'$ and multiplies distances by $c$. The indicator of
$(1/2,3/2]$ on one digit has full norm for $E_3$ and $f_1$ is at
most $3/2$ times that indicator. In the proof of \eqref{chain:tail}
take the noise $E_3$ and the coefficient $3/2$ in place of $2s$.
The projection recovers the one-digit point and the distance to
truncation at radius $3b'/2$ is at most $3\tau_{b'}(f)$.
Using $(c,b')=(64,4096),(36,8192)$ and matching the truncations gives
\begin{equation}\label{law:smaller}
 \mathbb E(|Z_{1,1}|-6144)_+^2<2^{-17},\qquad
 \mathbb E(|Z_{1,1}|-12288)_+^2<2^{-145}.
\end{equation}
For the strict inequalities before passage to the stages, substitute
$\log 3<1.1$ in $9c^2\exp(2^{17}\log 3/c^2+5-b'/c)$ and use
$.693<\log 2<.694$. These logarithm bounds follow from the sum
$\sum_{i=0}^{16}x^i/i!$ for $e^x$ at the respective endpoints with
remainder at most $x^{17}/(17!(1-x/18))$.

\subsection{Comparison of empirical second moments}
We now work at one fixed stage satisfying \eqref{law:tail} and \eqref{law:smaller}. Our only
limit in this subsection is as the number $m'$ of columns increases
in that residue model. For a function $f$ of the readings in one
column write
\[
 A_{m'}(f)=\frac1{m'}\sum_{v=1}^{m'}f(X_v),\qquad
 Q_{m'}(d,h)=A_{m'}(Z_{d,h}^2).
\]
For every bounded $f$ and $l\geq m'$, expansion of the diagonal and
off-diagonal terms by exchangeability gives
\begin{equation}\label{law:empirical}
 \mathbb E|A_{m'}(f)-A_l(f)|^2
 =\left(\frac1{m'}-\frac1l\right)
 \big(\mathbb E f(X_1)^2-\mathbb E f(X_1)f(X_2)\big).
\end{equation}
The expected absolute truncation error of an average of an integrable
$f$ is bounded by the corresponding single-column error. Thus by
truncation and \eqref{law:empirical}, averages of any integrable $f$
over two sets of $m'$ columns in the same finite table differ by $o(1)$
in $L^1$, by comparing each with the whole table. Moreover
$\mathbb E A_{m'}(Z_{d,h})^2=d/m'$ by orthogonality of distinct
columns.

Use \eqref{law:rotation} on $m'$ columns and take empirical second
moments. Write $A_v,B_v$ for one component of the two arrays on
the right before multiplying by $c_0,c_1$. We may permute the columns
of the second array by an independent uniform permutation $\pi$,
the same permutation for every component. Given the arrays, let
$\overline A,\overline B$ denote their empirical means and
$v_A,v_B$ their empirical variances with divisor $m'$. Then
\[
 \mathbb E_\pi\frac1{m'}\sum_v A_v B_{\pi(v)}=\overline A\,\overline B,
 \qquad
 \operatorname{Var}_\pi\left(\frac1{m'}\sum_v A_v B_{\pi(v)}\right)
 =\frac{v_Av_B}{m'-1}.
\]
For the second formula use that the mean product of two distinct
centred entries of the second array is $-v_B/(m'-1)$. Taking the
conditional square root bound and then applying Cauchy's inequality
to the two arrays shows that the expected absolute mixed average is
at most $2/m'+2/\sqrt{m'-1}$. In the pure square terms we may replace
the averages on the second array by averages on the first, with its
columns read at the indicated second width, by the $L^1$ estimate
above. Thus for every fixed finite list of components and every
Lipschitz function $\Psi$ of that many real variables,
\begin{equation}\label{law:secondmom}
 \begin{aligned}
 &\mathbb E\Psi\big((Q_{m'}(d,h))_{d,h}\big)\\
 &\quad=\mathbb E\Psi\big(
  (c_0^2 Q_{m'}(d,c_0h)+c_1^2Q_{m'}(d,c_1h))_{d,h}\big)+o(1).
 \end{aligned}
\end{equation}
Every average on the right now uses the same $m'$ columns.

The same calculation applies to $Z_{1,h}+Z_{2,h}$.
Its second moment is at most $(1+\sqrt2)^2<6$ by Cauchy's inequality,
and the mixed average is bounded by $6/m'+6/\sqrt{m'-1}$
in $L^1$. Denote by $Q_{m'}(+,h)$ the empirical second moment of
this sum. The joint formula \eqref{law:secondmom} holds with these
additional entries, using the same permutation throughout.

For any of the ratios
$\lambda=1/2,5/6,.66,.56,.71,.69,24/25$ take
$(c_0,c_1)=(\lambda,1)/\sqrt{1+\lambda^2}$. Then $c_0^2c_1^2\geq4/25$.
Put $T_*=2^{240}$. For each $h$ of \eqref{law:widths} allow all
$hc_0^{u-k}c_1^k$, $0\leq k\leq u\leq T_*$, and $h2^{-v/2}$,
$0\leq v\leq480$, for equal rotations. These auxiliary widths are
used in the residue model only. Every multiplier exceeds $1/4$, so
the widths are in $(2^{-2T_*-500},1]$. Our choice of $\mathfrak h,p$
places all their bands inside the period.

For $h,\lambda h$ in the given list, iterate \eqref{law:secondmom}
starting with the test $|x-y|$ on the two moments. At each step use
the entire new finite list and compose the test with a fixed linear
map. The number of steps is fixed before $m'$ increases, so the sum
of errors is $o(1)$. Put
\[
 B_k=\binom{T_*}k c_0^{2(T_*-k)}c_1^{2k},\qquad
 q_k=Q_{m'}(d,hc_0^{T_*-k}c_1^k),\qquad d=1,2,+ .
\]
Here $-1\leq k\leq T_*$ for $q_k$, with index $-1$ coming from
$\lambda h$. The $B_k$ vanish outside
$0\leq k\leq T_*$. By $q_k\geq0$ and unimodality of $B_k$, seen from
the decreasing ratios of successive terms,
\[
 \mathbb E|Q_{m'}(d,h)-Q_{m'}(d,\lambda h)|
 =\mathbb E\left|\sum_{k=0}^{T_*} B_k(q_k-q_{k-1})\right|+o(1)
 \leq 2\max_k B_k\,\max_k\mathbb E q_k+o(1).
\]
Extracting a coefficient of $(c_0^2+c_1^2e^{iv})^{T_*}$ by integration
and using $\sin(|v|/2)\geq |v|/\pi$ for $|v|\leq\pi$ gives
\[
 \max_k B_k\leq\frac1{2\pi}\int_{-\pi}^\pi
 (1-4c_0^2c_1^2\sin^2(v/2))^{T_*/2}\,dv
 \leq\frac1{2\pi}\int_\R e^{-8T_*v^2/(25\pi^2)}\,dv<4/\sqrt{T_*}.
\]
The three errors thus have coefficients $8,16,48$ in front of
$1/\sqrt{T_*}$. Subtracting the first two squares from the third
and halving gives coefficient $36$ for the mixed moment.
In the first list we reach each width from one in at most $375$
steps and in the second in at most $579$. Since
$375\cdot64/\sqrt{T_*}<2^{-103}$ and $579\cdot16/\sqrt{T_*}<2^{-105}$,
for all sufficiently large $m'$ the expected absolute differences
from the width-one moments are below $2^{-103}$ for the two
squares and the mixed moment in the first list, below $2^{-105}$
for the two squares in the second.

\subsection{Selection of the empirical table}
Put
\[
 Q=Q_{m'}(1,1),\qquad Q'=Q_{m'}(2,1),\qquad
 R_1=A_{m'}(Z_{1,1}Z_{2,1}).
\]
We have $\mathbb E Q=1$ and $\mathbb E Q'=2$. When $Q>2^{26}$,
the empirical root mean square is greater than $8192$ and that
of the truncation at $6144$ is at most $6144$. The difference of
the variables has root mean square at least $\sqrt Q/4$. By
\eqref{law:smaller} these tables contribute less than $2^{-13}$
to $\mathbb E Q$.

At every width impose bounds on the absolute differences of the
indicated moments from their width-one values, the absolute empirical
means and the empirical means of $(|Z_{d,h}|-2^{21})_+^2$, $d=1,2$.
The last two tests use the original readings. Take $m'$ sufficiently
large for the preceding comparisons and with the following lower bounds.
\begin{center}
\begin{tabular}{lrrrr}
\toprule
 & $m'$ at least & Moment error & Mean & Squared tail\\
\midrule
Common valuation&$2^{1400}$&$2^{-27}$&$2^{-320}$&$2^{-300}$\\
Trace words&$2^{800}$&$2^{-20}$&$2^{-170}$&$2^{-100}$\\
\bottomrule
\end{tabular}
\end{center}
Call a table good when its errors, absolute means and squared tails
are strictly below the indicated bounds. By dividing each first moment bound by its threshold,
using $d/m'$ for the squared empirical mean and \eqref{law:tail}
for the last column, the failure probabilities are at most
\begin{align*}
 &329\cdot47\cdot5\big(3\cdot2^{-76}+2(2^{641-1400}+2^{-90})\big)<2^{-58},\\
 &2\cdot329\cdot252\big(2^{-85}+2^{341-800}+2^{-290}\big)<2^{-64}.
\end{align*}

\emph{Sampling and normal comparison.}
Iterating \eqref{law:rotation} with equal coefficients $k$ times
represents $Z_{d,h}$ in law by
\begin{equation}\label{law:sample}
  r^{-1/2}\sum_{v=1}^r Z_{d,h/\sqrt r}(X_v^*),\qquad r=2^k .
\end{equation}
Distinct original columns use disjoint groups, and both depths of one
column use the very same group. By exchangeability we can sample all
these columns without replacement from the random table. On sampling
$q$ columns independently with replacement, the probability of any
event changes, after averaging over the table, by at most
$\binom q2/m'$ by coupling up to the first repetition.

For independent centred vectors $\xi_v$ with $|\xi_v|\leq A$ and
$\sum_v\mathbb E|\xi_v|^2\leq D_0$, let $G_v$ be independent centred
normal vectors of the respective covariances, independent of the
original summands. To construct one such
vector, realize the covariance matrix as the Gram matrix of the
coordinate functions in the finite sampling space, and take inner
products of those functions with a vector of independent standard
normals in an orthonormal basis. This allows zero variances. Write
$\varphi(x)=(2\pi)^{-1/2}e^{-x^2/2}$ for the standard normal density
and $\Psi(x)=\int_x^\infty\varphi(t)\,dt$. The normalization follows
by squaring the integral and using polar coordinates. Integration by
parts gives second and fourth moments one and three. The product density
depends only on the Euclidean norm, so every linear form is normal
with variance the squared length of its coefficient vector, by rotating
that vector onto an axis. Orthogonal forms are independent by the
same change of coordinates. By Cauchy's inequality on pairs of squared
coordinates,
$\mathbb E|G_v|^4\leq 3(\mathbb E|\xi_v|^2)^2$. Hence
$\mathbb E|G_v|^3\leq\sqrt3 A\mathbb E|\xi_v|^2$.
If the restriction of a twice continuously differentiable function
$\phi$ to every line parametrized at unit speed
has second derivative of Lipschitz constant at most $L_\phi$, then
\begin{equation}\label{law:replace}
 \left|\mathbb E\phi\left(\sum_v\xi_v\right)
       -\mathbb E\phi\left(\sum_vG_v\right)\right|
 \leq L_\phi(1+\sqrt3)AD_0/6.
\end{equation}
Indeed, in each successive replacement condition on the other summands.
The terms through degree two in the Taylor formula agree in expectation.
Twice integrating the variation of the second derivative bounds the
remainder by $L_\phi$ times the cube of the length divided by six.

Use the increasing transition $10u^3-15u^4+6u^5$ on $[0,1]$, continued
by zero and one, or its reflection. Its first two derivatives vanish
at both ends. The derivatives up to order three on each piece are
bounded in absolute value by $780$, by summing the absolute
coefficients. On rescaling the transition to an interval of length
$\delta\leq1$ we may take $L_\phi=780\delta^{-3}$. For a product in
three coordinates with disjoint left and right transitions on each
axis we may take $27\cdot780^3\delta^{-3}$ by expanding the third
directional derivative and using continuity through order two.

\emph{An upper cutoff for $Q$.}
In the first application let $G$ be the good tables with
$2^{20}\leq Q\leq2^{26}$. Use \eqref{law:sample} with $k=480$,
$d=h=1$, and divide by $1024$. The terminal width is $2^{-240}$.
For the with-replacement sum $Z^*$, of divisor $2^{250}$, truncate
each reading at $\pm2^{21}$ and centre it at its truncated empirical
mean. The resulting sum on any table in $G$ has standard deviation
at least
\[
 \sqrt{1-2^{-47}-2^{-660}}-2^{-160}>.9999
\]
and variance at most $64+2^{-47}<65$. Indeed the untruncated raw second moment
differs from $Q$ by less than $2^{-27}$, the squared mean
is less than $2^{-640}$ and the root mean square tail is at most
$2^{-150}$, all before division by $1024$. Centring is contractive
in mean square, and truncation decreases variance by the formula
using half the expected squared difference of two independent copies.
The error in restoring the sum has absolute mean below $2^{-90}$
and variance below $2^{-320}$, since its centred part is the sum
of the centred tail errors. Its probability of magnitude at least
$.01$ is at most $2^{-320}/(.01-2^{-90})^2<2^{-300}$.

Each centred summand is bounded by $2^{22-250}$. Use an increasing
transition from $12.12$ to $12.17$ in \eqref{law:replace}. The error
is at most $780\cdot20^3\cdot3\cdot65\cdot2^{-228}/6<2^{-199}$.
A standard normal in $(12.21,12.25)$ gives a comparison variable
above $12.17$, since $12.21\cdot.9999>12.17$. Thus on each such table
\[
 \Pr(Z^*>12.1\mid\text{table})>
 .04\cdot.39894 e^{-12.25^2/2}-2^{-199}-2^{-300}>2^{-116}.
\]
Here $12.25^2/2<109\log 2$, and the density bound follows from
\eqref{law:constants}. Averaging over all tables and then
coupling with the sample without replacement gives
\[
 2^{-116}\Pr(G)\leq\Pr(Z^*>12.1)
 \leq\Pr(Z_{1,1}>1024\cdot12.1)+2^{-440}
 <2^{-145}/102.4^2+2^{-440}<2^{-158}
\]
by \eqref{law:smaller}, since $1024\cdot12.1-12288=102.4$.
Consequently $G$ contributes less than $2^{26-42}=2^{-16}$ to
$\mathbb E Q$.

\emph{The common dilation.}
Keep good tables with $1/25\leq Q<2^{20}$ and $Q'\leq9Q/4$ in the
first application. Their integral of $Q$ is at least
\[
 1-1/25-8/9-2^{-13}-2^{-16}-2^{-26}>.0709.
\]
Indeed $Q<4Q'/9$ on the ratio failure, and we charge the bad tables
only on $Q\leq2^{26}$. Take the least $l$ in the first list of
\eqref{law:z} with $s_*=z\sqrt Q\leq.24$. Since
$1024(5/6)^{46}<.24$, it exists and $.20\leq s_*\leq.24$.
The sum of upper bounds on $Q$ in the resulting classes is
$\sum_{l=0}^{46}\min(2^{20},.24^2(6/5)^{2l})<3569992$.
Thus for some fixed $z$ the retained tables in its class have
probability greater than $.0709/3569992>19\cdot10^{-9}$.

In the trace application keep good tables with $1/12\leq Q\leq2^{26}$
and $Q'\leq12Q/5$. These have integral of $Q$ at least
$1-1/12-5/6-2^{-13}-2^{-38}>2/25$. Take the least $l$ in the second
list with $z\sqrt Q\leq7/24$. We have $8192(24/25)^{251}<7/24$ and
$z\sqrt Q\geq.28$. The sum $\sum_{l=0}^{251}(7/24)^2(25/24)^{2l}$
is below $2^{30}$. Thus a fixed $z$ has probability greater than
$1.28\cdot2^{-34}$.

\subsection{The joint test on the two digits}
Use the chosen $z$ and work on a retained table. In addition to
\eqref{law:readings} at centre zero take
$x_{i,\rm prev}=\sigma F_{j(i)-1,zh_i}(X_i)$ and
$w_i=\sigma F_{1,zh_i}(V_i)$. In a block divide the readings
by $h_i\sigma$, and denote the first and second depth readings of
the first column by $X_1',X_2'$ and of the second column by
$Y_1',Y_2'$. Thus these are $z Z_{d,zh_i}$ on the two columns.
Test the three coordinates
\begin{equation}\label{law:event}
 (x,y,D)=
 \begin{cases}
 (X_1',Y_2',Y_1'-X_1')&\text{at depth one},\\
 (X_2',Y_2',X_1'-X_2'+Y_1')&\text{at depth two}.
 \end{cases}
\end{equation}
In both cases require $D<-.251$, in addition to the intervals
for $x,y$ specified below. For the common valuation take $k=320$
and for trace words take $k=256$ in
\eqref{law:sample}. Each terminal width $zh_i2^{-k/2}$ is in the
corresponding list \eqref{law:widths}, since $149+160\leq328$ and
$68+128\leq328$.

In the experiment with replacement, truncate each reading at
$\pm2^{21}$ before multiplying by $z$, and subtract the empirical
mean of the truncation. For each $v$ in \eqref{law:sample} combine
the two column contributions to \eqref{law:event} into a vector
$\xi_v$ after multiplying by $z/\sqrt r$. Its length is at most
$\sqrt{11}\,2^{22-k/2}$, since the third coordinate uses at most
three readings. The sum of covariance traces is below $32$ since
each scaled single-depth sum has second moment at most
$\max(z^2Q,z^2Q')+2^{-20}<1$ after centring and truncation, and
the third coordinate has variance at most nine by the triangle
inequality in mean square. The bounds on $|\xi_v|$ are $2^{-135}$
and $2^{-103}$ respectively. The errors in restoring each coordinate
have absolute means at most $3\cdot2^{-160},3\cdot2^{-42}$ and
variances at most $9\cdot2^{-300},9\cdot2^{-100}$ respectively.
Indeed the mean per unscaled term is the original empirical mean,
and its centred error is bounded in mean square by the squared
tail. Independence across $v$ cancels the divisor $r$ in the variance.

Use the product of transitions on the three intervals, starting
$\delta$ inside each finite endpoint and equal to one from $2\delta$
inside. All bounded intervals below have length exceeding $4\delta$.
Take $\delta=2^{-19},2^{-14}$ respectively. If the restoration error
on each axis is below $\delta$, positivity of the test implies
success. By \eqref{law:replace} and the union bound, the probability
of success on this table is at least the probability in the centred
normal model with all boundaries moved in by $2\delta$, less
\[
 \frac{27\cdot780^3\cdot3\cdot32 A}{6\delta^3}
       +\frac{27q}{(\delta-3m_0)^2},
\]
where the three error parameters are $(A,q,m_0)=(2^{-135},2^{-300},2^{-160})$
or $(2^{-103},2^{-100},2^{-42})$. The respective errors are less
than $2^{-30}$ and $2^{-20}$. Construct the normal variables on
the two independent groups separately. Thus the two pairs
$(X_1',X_2')$, $(Y_1',Y_2')$ in the normal calculation are independent
and identically distributed, with possible dependence within each pair.

\emph{Normal bounds by rational arithmetic.}
We specify the numerical comparisons used below. The tangent addition
formula gives $\pi/4=\arctan(1/2)+\arctan(1/3)$.
Integrating the finite geometric expansion of $1/(1+x^2)$ gives
upper and lower bounds by summing $(-1)^k x^{2k+1}/(2k+1)$ through
$k=16,17$, respectively. Substitution and squaring give
\begin{equation}\label{law:constants}
 c_-:=.39894 < (2\pi)^{-1/2} < .39895=:c_+ .
\end{equation}
For an upper bound on $\Psi(x)$, $x\geq0$, first round $x$ down
to $j/K$ with $K=2000$. For a lower bound on $\Psi(x)$ or
$\varphi(x)$ round up to this mesh. For $x=n/\sqrt{V'}$ with
$n\geq0$, $V'>0$, the upward index is the least $j\geq0$ with
$j^2V'\geq K^2n^2$.

At $x=j/K$ use
$E=e^{x^2/2}$ and $H=E\int_0^x e^{-t^2/2}\,dt$.
From $E'=xE$, $H'=1+xH$ their series start with $1,x$ and have
successive ratios $x^2/(2k+i)$, $k\geq1$, for $i=0,1$ respectively.
Indeed the series converge by the ratio test and their differences
from the stated functions solve $y'=xy$, $y(0)=0$. With $U=10^{26}$
start $a_0^-=a_0^+=U$ for $E$ and $Uj/K$ for $H$ and compute
\begin{equation}\label{law:series}
 a_k^-=\left\lfloor\frac{a_{k-1}^- j^2}{K^2(2k+i)}\right\rfloor,\qquad
 a_k^+=\left\lceil\frac{a_{k-1}^+ j^2}{K^2(2k+i)}\right\rceil,\qquad
 1\leq k\leq40 .
\end{equation}
The lower endpoint is $\sum_{k=0}^{40}a_k^-/U$ and for $x\leq3$
the upper endpoint is $(\sum_{k=0}^{40}a_k^++a_{40}^+)/U$, since the
remaining ratios are at most $9/82$. Call these bounds
$E_-,E_+,H_-,H_+$. For $x<3$ use the lower and upper bounds
$1/2-c_+H_+/E_-$ and $1/2-c_-H_-/E_+$ for $\Psi(x)$. For $x\geq3$
use zero and $c_+/(xE_-)$, obtained by inserting $t/x\geq1$ in
the tail integral. For the density use $c_-/E_+$ at $x\leq3$
and zero otherwise. Round these bounds outwards to multiples
of $10^{-12}$. Below $\underline\Psi,\overline\Psi,\underline\varphi$
denote the resulting rational bounds including the first rounding.

\emph{Trace words.}
Use $|x|<1.2$, $|y|<.75$ for all blocks. In the normal calculation
each depth has standard deviation bounded above by
$\sqrt{(12/5)(7/24)^2+2^{-20}}<.453$.
The first depth has standard deviation at least
$\sqrt{.28^2-2^{-20}-2^{-340}}-2^{-50}>.2799$ by the centred tail
estimate. Thus the standard deviation of $D$ is at least
$\sqrt2\cdot.2799>.3958$ at depth one, and at least $.2799$ at
depth two by independence of $Y_1'$ from the first column.
For the contracted rectangle $A$ in $x,y$ and $d'=.251+2\delta$,
central symmetry gives
\[
 \Pr(A,\ D<-d')=\tfrac12(\Pr(A)-\Pr(A,\ |D|\leq d')).
\]
Since $x,y$ are independent, for $s_0=.3958,.2799$ this yields,
after replacement, the respective lower bounds
\[
 \frac12\left(
 \prod_{a\in\{1.2,.75\}}(1-2\overline\Psi((a-2\delta)/.453))
 -1+2\underline\Psi(d'/s_0)\right)-2^{-20}>
 \begin{cases}.207& (s_0=.3958),\\ .1289&(s_0=.2799).\end{cases}
\]
There are ten blocks of depth one and seven of depth two. Multiply
over the independent groups for each fixed table, then average and
subtract the collision bound $(34\cdot2^{256})^2/2^{800}$.
The original joint law therefore gives probability greater than
\begin{equation}\label{law:traceprob}
 \tfrac54\,2^{-34}(.207)^{10}(.1289)^7,
\end{equation}
since the collision bound is below $.03\cdot2^{-34}(.207)^{10}(.1289)^7$.

\subsection{The twenty blocks for the common valuation}
Write $s_*=z\sqrt Q$, $t_*=z\sqrt{Q'}$, so $.20\leq s_*\leq.24$ and
$t_*\leq1.5s_*$. In any one normal pair denote the standard deviations
by $s,t$. The variances and covariance differ from
$s_*^2,t_*^2,z^2R_1$ by less than $2^{-26}$. Indeed the raw error
is at most $2^{-27}$, and the root mean square norms before
truncation are at most one after multiplication by $z$. The changes
from truncating and centring cost at most $5\cdot2^{-150}$ in each
product by Cauchy's inequality. Taking differences of squares gives
\[
 |s-s_*|<5\cdot10^{-8},\quad
 .19999<s<.24001,\quad 0\leq t<.36001,\qquad
 |t-t_*|<2\cdot10^{-7}\quad(t_*\geq.06).
\]
Set $e_0=.000004$ and $d'=.2512$. In the normal calculation contract
both intervals by $e_0$ at each end and require $D<-d'$. These changes
exceed $2\delta$ at every boundary. Write
\[
 W(a,s')=\overline\Psi((a-e_0)/s'),\qquad
 p_0=\underline\Psi(d'/(\sqrt2\cdot.19999)).
\]

\emph{Numerator and small ratio.}
On the numerator require $-.15<x<.58$, $|y|<.95$. The unconditional
normal variance of $D$ is $2s^2$. If $X_1'\leq-.15+e_0$ and
$D<-d'$, then $Y_1'<-.4012+e_0$. Independence of the two columns
therefore gives the following lower bound on the with-replacement
probability on every retained table,
\[
 p_0-W(.15,.24001)W(.4012,.24001)-W(.58,.24001)
 -2W(.95,.36001)-2^{-30}\ \geq\ .15836607.
\]

Put $\bar b=t_*/s_*$. If $\bar b\leq .30$, then $t_* \leq.072$
and $t<.07201$ by the variance estimate. In the remaining nineteen
blocks require $|y|<.23$ and $|x|<1.2,2.4$ at the respective depths.
The variance of the third coordinate at depth two is at least $s^2$,
since $Y_1'$ is independent of $X_1'-X_2'$. Subtracting the two tails
in each interval gives lower bounds at the two depths
\begin{align*}
 p_0-2W(1.2,.24001)-2W(.23,.07201)-2^{-30}
     &\geq .18560481,\\
 \underline\Psi(d'/.19999)-2W(2.4,.36001)-2W(.23,.07201)-2^{-30}
     &\geq .10293525 .
\end{align*}
These inequalities also cover $t=0$, when $Y_2'$ is identically zero.
The conditional probability of the full event on every table in this
class is at least
\begin{equation}\label{law:small}
 \pi_{\rm small}=.15836607\cdot(.18560481)^{10}(.10293525)^9 .
\end{equation}

\emph{The other classes.}
Suppose $.30<\bar b\leq1.50$. Now $t_*>.06$ and $t>.05999$.
Put $\bar r=R_1/\sqrt{QQ'}$ and let $\xi$ be its sign, taking
$\xi=1$ at zero. Denote the actual correlation by $r_1$,
and put $b'=t/s$, $v=\xi r_1$. We have
\[
 |b'-\bar b|<.00002,\qquad |v-|\bar r||<.00002 .
\]
For the first bound divide $2\cdot10^{-7}+1.5\cdot5\cdot10^{-8}$
by $.19999$. For the second use $|\bar r|\leq1$ and divide
$2^{-26}+.361\cdot5\cdot10^{-8}+.24\cdot2\cdot10^{-7}$
by $.19999\cdot.05999$.

Partition $\bar b$ at $.30,.50,.75,.95,1.10,1.25,1.50$ and
$|\bar r|$ at $0,.24,.45,.64,.82,.94,1$. Assign ties to the left,
including zero in the first interval. With the two signs and the
small class this gives $73$ classes of tables. In each non-small
class require $-\xi y$ to lie in the open interval of length $.009$
centred at $u$ at depth one and $u'$ at depth two, except in the
numerator. The entries are $(1000u,1000u')$, indexed by the lower
endpoints of the two intervals of parameters.
\begin{center}
\begin{tabular}{crrrrrr}
\toprule
$\bar b\backslash |\bar r|$&$0$&$.24$&$.45$&$.64$&$.82$&$.94$\\
\midrule
$.30$&$(11,11)$&$(31,30)$&$(49,48)$&$(66,66)$&$(79,96)$&$(87,114)$\\
$.50$&$(17,16)$&$(49,47)$&$(77,75)$&$(103,102)$&$(124,149)$&$(136,178)$\\
$.75$&$(23,22)$&$(66,65)$&$(104,102)$&$(140,139)$&$(168,203)$&$(186,241)$\\
$.95$&$(28,27)$&$(80,78)$&$(126,123)$&$(168,168)$&$(203,245)$&$(224,291)$\\
$1.10$&$(32,31)$&$(91,89)$&$(144,141)$&$(193,193)$&$(233,281)$&$(256,334)$\\
$1.25$&$(37,36)$&$(107,104)$&$(169,165)$&$(226,226)$&$(272,329)$&$(300,390)$\\
\bottomrule
\end{tabular}
\end{center}
For $x$ keep the requirements of the small class, except on the
depth-one block of $T$, where we impose $-.24<x<.64$.

Given $-\xi Y_2'=z_0$, the conditional mean of $D$ at either depth
is $-vz_0/b'$. The conditional variances are respectively
\[
 s^2(2-v^2),\qquad s^2\big((b'-r_1)^2+2(1-r_1^2)\big).
\]
In fact $Y_1'-(r_1/b')Y_2'$ is independent of $Y_2'$ by orthogonality
and has variance $s^2(1-r_1^2)$. The independent first column contributes
$s^2$ or $s^2+t^2-2str_1$.

Subdivide each rectangle in the table from its lower endpoints into
intervals of length $.025$ along each axis, cutting the last interval
at the upper endpoint. Subdivide $[.20,.24]$ for $s_*$ into lengths
$.005$. Expand the three intervals in each resulting box by $.00002$
on both sides and clip the upper correlation bound to one. Denote the
expanded box by
\[
 [b_-,b_+]\times[v_-,v_+]\times[s_-,s_+] .
\]
All the actual triples $(b',v,s)$ for blocks on a given table lie in
the same expanded box, using the original $(\bar b,|\bar r|,s_*)$
to select it. The numbers of intervals are $48$, $43$, $8$, giving
$16512$ boxes in total. In the second count the six successive
intervals give $10,9,8,8,5,3$ subdivisions.

For $c=u,u'$ set $a_c=c-.0045$, $A_c=c+.0045$. We have $a_c>0$.
The mass of the contracted interval for $-\xi Y_2'$ is bounded below by
\[
 f_c=(.009-2e_0)\min_{\tau\in\{s_-b_-,\,s_+b_+\}}
                         \frac{\underline\varphi(A_c/\tau)}{\tau} .
\]
Indeed the density decreases for positive arguments. At $A_c$ its
logarithmic derivative in the standard deviation $\tau$ is
$(A_c^2-\tau^2)/\tau^3$, so its minimum occurs at one of the two
endpoints. Set
\begin{align*}
 n_c&=d'-\min(v_-a_c/b_+,v_-A_c/b_-),\\
 V_1&=s_-^2(2-v_+^2),\\
 V_2&=s_-^2\big(\max(0,b_--v_+,v_--b_+)^2+2(1-v_+^2)\big).
\end{align*}
Here $n_c$ is an upper bound for $d'-vz_0/b'$ on the interval.
Since $|v_-|\leq v_+$, we have $|r_1|=|v|\leq v_+$ and
$(b'-r_1)^2\geq(b'-|v|)^2$. The two $V_i$ are thus lower bounds for
the conditional variances for both signs. For $(c,i)=(u,1),(u',2)$
take the conditional success lower bound
\[
 p_i=\begin{cases}
  1/2& n_c<0,\\
  \underline\Psi(n_c/\sqrt{V_i})& n_c\geq0.
 \end{cases}
\]
The first case includes zero variance, when the mean is strictly below
the required threshold. In fact $V_2=0$ requires $v_+=1$ and
$b_-\leq1\leq b_+$. Before expansion these are the interval
$[.99,1]$ and either $[.975,1]$ or $[1,1.025]$, giving sixteen boxes.
There $u'=.291$ and
$n_{u'}\leq .2512-.98998\cdot.2865/1.02502<-.02550608$.

Let $[x]_{10}=10^{-10}\lfloor10^{10}x\rfloor$. In every box put
\begin{align*}
 d_T&=.4912-e_0-v_+ A_u/b_-,\\
 P_T&=\big[f_u\{p_1-W(.24,s_+)\overline\Psi(d_T/s_+)
                           -W(.64,s_+)\}-2^{-30}\big]_{10},\\
 P_1&=\big[f_u p_1-2W(1.2,s_+)-2^{-30}\big]_{10},\\
 P_2&=\big[f_{u'}p_2-2W(2.4,s_+ b_+)-2^{-30}\big]_{10}.
\end{align*}
The bounds $P_1,P_2$ subtract both tails of $x$.
For $P_T$, $X_1'\leq-.24+e_0$ and $D<-d'$ imply
$Y_1'<-.4912+e_0$. Given $-\xi Y_2'=z_0$, the latter variable has
mean at least $-v_+ A_u/b_-$ and standard deviation at most $s_+$.
In every box $d_T\geq.18617566$ by the finite calculation below.
The left tail is thus bounded by $\overline\Psi(d_T/s_+)$, including
zero conditional variance. The first column is independent of this
conditional variable, so its left tail enters as a factor.
The right tail of $X_1'$ alone bounds the other loss.
All three displayed lower bounds are positive. For each class $C$
in the table the full conditional probability is at least
\begin{equation}\label{law:boxes}
 \pi_C=.15836607\min_{\text{boxes in }C}P_T P_1^9 P_2^9.
\end{equation}
Indeed there are nine depth-one blocks besides $T$ and the numerator,
and nine of depth two. The product precedes the minimum because
all the parameters lie in one box.

Write $p_C$ for the unconditional mass of retained tables with the
chosen $z$ in class $C$, including the small class. For the fixed
region associated to $C$, multiply the bounds given the table, then
average over all tables and couple to sampling without replacement.
Since $(40\cdot2^{320})^2/2^{1400}<2^{-740}$, the original law gives
this region probability at least $p_C\pi_C-2^{-740}$.
The classes partition the retained tables, even if two regions of
readings overlap.

\subsection{Selection of the corners}
We prove Proposition~\ref{law:class}. Use units of $\sigma$ for the
mesh and the motion. Set $l_t=8a_0 n_t$, equal to $2^{-63}$ in the
first application and $2/B$ in the second. Use mesh $r_i=D_i r_*$,
where $r_*=1/P$ and $1/P-2\epsilon$ respectively. Put
$\ell_i'=D_i/P-2\epsilon$. Independently on each of the two axes
of each block choose a phase among $kr_i/1024$, $0\leq k<1024$,
uniformly. The corresponding lattice of spacing $r_i$ gives the
base endpoints for that axis. Translate all these lattices at
times $t_j$ as in \eqref{law:speeds}, using the same phases for
every time. Each reading selects the unique half-open cell containing
it, closed on the left. Require the sum of its two remainders above
the lower endpoints in each block to be less than $\ell_i'$.

For fixed readings and time the remainder on one axis, divided by
$r_i$, ranges uniformly over $(k+e)/1024$, $0\leq k<1024$, for fixed
$0\leq e<1$. Thus in the first application the sum of indices at most
$1021$ suffices, since $1023r_i/1024<r_i-2\epsilon$.
In the second the sum at most $1022$ suffices since $r_i=\ell_i'$.
Counting the pairs gives respective probabilities at least
\begin{equation}\label{law:phase}
 \theta=\frac{1022\cdot1023}{2\cdot1024^2},\qquad
 \theta'=\frac{1023}{2048}.
\end{equation}
For a fixed region of probability $p_E$, linearity of expectation
therefore gives phases with total success mass over all times at least
$n_t\theta^{20}p_E$ or $n_t(\theta')^{17}p_E$.

All admissible lower endpoints have the bounds in (i). Indeed the
largest absolute first and second readings divided by $h_i\sigma$
are bounded by $2.4,1.2$. The mesh is less than $2^{-23}h_i$.
For the numerator $u_\circ^{\rm mov}l_t=v_\circ l_t\leq h_\circ$.
In each other group $\sum_i\lambda_i h_i\geq1$ and $m_I\leq19$,
so $u_i^{\rm mov}l_t/h_i\leq19l_t<1$ and $v_i l_t/h_i\leq\nu l_t<1$.
These inequalities bound both the actual endpoints and the base
endpoints. Also $|\beta_i|/v_i<3$.

Return to the physical units of \eqref{law:corner}. Since
$2r_i+\epsilon<.001h_i$ and $n_i=h_i\sigma/4$, our tests imply
\begin{equation}\label{law:shear}
 \begin{aligned}
 x_i+x_{i,\rm prev}+w_i
   &=2x_i+h_i\sigma D<2a_i+2\sigma r_i-.251h_i\sigma
     <2a_i-n_i-\sigma\epsilon,\\
 x_i+y_i&<a_i+b_i+d_i-2\sigma\epsilon .
 \end{aligned}
\end{equation}
In this formula $D$ is the reading of the block in \eqref{law:event}.
Let $J_A$ consist of the last two types of steps in $H_A$, summed
over the blocks. In $J_A$ replace the step of each $\ell_i$ by
\[
 \{(x_i\oplus x_{i,\rm prev})\oplus w_i\geq
                   2a_i-n_i-\sigma\epsilon\}
\]
and call the resulting sum $J_A'$. We claim that
\begin{equation}\label{law:change}
 U_A\cap J_A\subseteq U_A\cap J_A'.
\end{equation}
In fact, put $\tau_i=x_i\oplus y_i$. The
\newref{WittVanishing/JetDuality/Distributive.lean\#L100}{shear identity}
and \newref{WittVanishing/JetDuality/Distributive.lean\#L117}{inner product identity}
for $j(i)-1<2$ and profile $\sigma f_{zh_i}$ give
\begin{equation}\label{law:central}
 \begin{aligned}
 x_i\oplus\ell_i&=(x_i\oplus x_{i,\rm prev})\oplus w_i,\\
 \langle \tau_i,x_i\oplus\ell_i\rangle
    &=\langle \tau_i,x_i\rangle+\langle \tau_i,\ell_i\rangle .
 \end{aligned}
\end{equation}
For the first identity the two residues agree on the first
$j(i)-1$ digits and their difference modulo $p^{j(i)}$ records the
first digit of $V_i$.
For the second, the shear preserves $\tau_i$ and takes $x_i$ to
$\ell_i$. Both terms on the right are
$j(i)(\sigma zh_i)^2$, and the first identity gives the same sum
on the left by the Gram law.

Apply the \newref{WittVanishing/JetDuality/Distributive.lean\#L41}
{distributive law for independent blocks} to the triples
$x_i,\ell_i,\tau_i$ on the pairs of independent uniform residues.
It allows a different family in each block. Its hypothesis on the
inner product is \eqref{law:central}. Hence intersecting $J_A$
with all $\{x_i\geq a_i\}$ gives a subspace of $J_A'$, since a
threshold $a_i-n_i-\sigma\epsilon$ at $\ell_i$ becomes
$2a_i-n_i-\sigma\epsilon$ at $x_i\oplus\ell_i$. Intersecting also
with the individual $y_i$ steps proves \eqref{law:change}.
The terms of $J_A'$ now belong to the original flat. By
\eqref{law:shear} the event for the successful cells of $A$ lies in
the event for $U_A$ and outside that for $J_A'$. Hence its probability
is at most $\operatorname{rk}(U_A\bmod J_A)$.

\emph{Counting base classes.}
Fix all second base endpoints $\beta_i$ and the two weighted sums
$\sum_{i\in I}\lambda_i\alpha_i$. This defines a class across all times.
Within a time, two distinct corners of this class have first-coordinate
differences with both signs in some group. Each nonzero difference has
magnitude at least $\sigma r_i\geq d_i-2\sigma\epsilon$, proving (ii).
Write $A_i,B_i$ for the lengths of the intervals of $x,y$ in
\eqref{law:event}, before contraction and in units of $h_i\sigma$.
Use the following bounds on the numbers of indices,
\begin{equation}\label{law:count}
\begin{aligned}
 X_i'&=1+\left\lceil (A_i h_i+u_i^{\rm mov}l_t)/r_i\right\rceil,\quad
 Y_i'=1+\left\lceil (B_i h_i+v_i l_t)/r_i\right\rceil,\\
 S_I&=|I|+\left\lceil\bigg(\sum_{i\in I}\lambda_i A_i h_i+
                            m_I l_t\bigg)/r_*\right\rceil,\quad
 X_C=\prod_i X_i',\qquad Y_C=\prod_iY_i'\prod_I S_I .
\end{aligned}
\end{equation}
Indeed an individual base endpoint is obtained from the reading in
units of $\sigma$ by subtracting its motion and a remainder in
$[0,r_i)$. On the fixed lattice this gives the first two bounds.
The weighted sum belongs to one coset of $r_*\Z$ since
$\lambda_i r_i=r_*$. Its combined remainder is less than
$|I|r_*$, its motion at most $m_I l_t$, giving $S_I$.
Thus there are at most $Y_C$ base classes, with at most $X_C$
corners per time in each.

For a fixed $A$ the loss in changing $J_A$ to $H_A$ is at most
$8bP^{-560}$. In fact $R_*/\sigma=p/\mathfrak h>P^{280}$, so
$R_*+b_i-\sigma\epsilon\geq R_*/2$. The squared norm of $y_i$
is at most $2\sigma^2$ by \eqref{law:moment}. Each high step has
dimension at most $8P^{-560}$ by the second moment estimate, and
adjoining it can lower a relative rank by at most that dimension
by modularity. The total loss in one base class is at most
$E_C=8b n_t X_C P^{-560}$.

\emph{Finite comparisons.}
For the first application we seek a class $C$ of tables with
\begin{equation}\label{law:threshold}
 p_C>\tau_C,\qquad
 \tau_C=\frac{2^{13-V}Y_C/(n_t\theta^{20})+2^{-740}}{\pi_C}.
\end{equation}
For the small class the nine depth-two blocks have interval lengths
$(4.8,.46)$ and the ten other non-numerator blocks have $(2.4,.46)$.
For the other classes replace $.46$ by $.009$ and use $.88$ for the
first length on the depth-one block of $T$. The numerator always uses
$(.73,1.9)$. In the trace application use $(2.4,1.5)$.
Substitution in \eqref{law:count} gives the following upper bounds,
with maxima over $0\leq d\leq26$ in the last row.
\begin{center}
\begin{tabular}{lrrr}
\toprule
 & $\lceil\log_2 X_C\rceil$&$\lceil\log_2 Y_C\rceil$
 & $\lceil\log_2 E_C\rceil$\\
\midrule
Small class &1636&1868&$-95111$\\
Other classes &1635&1760&$-95113$\\
Trace words &1607&1831&$-82288$\\
\bottomrule
\end{tabular}
\end{center}
In particular $E_C<2^{11-V}$. The trace row gives
$Y_C<.823\cdot2^{1831}$ and
\[
 \frac{4Y_C}{n_t(\theta')^{17}(5/4)2^{-34}(.207)^{10}(.1289)^7}
 <2^{1830}<2^{V-11}.
\]
For the first application the following are upper bounds on
$\sum_C\tau_C/(19\cdot10^{-9})$ by row, counting both signs.
\begin{center}
\begin{tabular}{crcr}
\toprule
Class or row&Bound&Row&Bound\\
\midrule
Small&$.0011159795$&$.95$&$.0007272618$\\
$.30$&$.0000000011$&$1.10$&$.0048633027$\\
$.50$&$.0000019157$&$1.25$&$.0662046671$\\
$.75$&$.0001601995$&&\\
\bottomrule
\end{tabular}
\end{center}
Here are explicit recursions to reproduce the comparisons. Use integer
division $\lceil a/b\rceil=\lfloor(a+b-1)/b\rfloor$ for positive integer
$a,b$, and compare a rational $a/b$ with $2^k$ by multiplying by
$b2^{\max(0,-k)}$. Keep $Y_C$ itself in \eqref{law:threshold}.
For each table entry start $M_0=1$. For a parameter interval
$[a,b]$ in thousandths and step $h$, list
\[
 [j/1000-.00002,\ \min(j+h,b)/1000+.00002],
 \quad j=a,a+h,\ldots<b .
\]
Use $h=25,25,5$ for the two parameter intervals of the entry and
$[200,240]$ respectively, clipping the upper correlation at one.
For each element of the product of the lists compute
$d_T,P_T,P_1,P_2$ by \eqref{law:series} and the formulas above.
At the $k$th element update
\[
 M_k=\min(M_{k-1},P_T P_1^9 P_2^9).
\]
For the checks on $d_T$ and positivity use the same update starting
at one and replacing the product by $d_T$ and by $\min(P_T,P_1,P_2)$,
respectively. The minimum of $\lfloor10^8 d_T\rfloor$ over all lists
is $18617566$, and all three integers $10^{10}P_T,10^{10}P_1,10^{10}P_2$
are positive. In each row sum twice the reciprocals of the six final
values $M_k$ from \eqref{law:boxes} and multiply by
\[
 \frac{2^{13-V}Y_C/(n_t\theta^{20})+2^{-740}}
      {.15836607\cdot19\cdot10^{-9}}.
\]
Round upwards to ten places. The small class uses \eqref{law:small}
directly in \eqref{law:threshold}. The seven bounds sum to less than
$.074$, whereas $\sum_Cp_C>19\cdot10^{-9}$.
This proves the existence claimed in \eqref{law:threshold}.

Now fix the region and choose the phases in \eqref{law:phase}.
By \eqref{law:threshold} or \eqref{law:traceprob}, some base class
has total success mass above $4\cdot2^{11-V}$. For each time take
its set $\mathcal A_j$ of successful corners, allowing the empty set.
The events at distinct corners of a given time are disjoint. By
\eqref{law:change}, summing their ranks modulo $J_A$ and subtracting
$E_C$ proves \eqref{law:sum}.

All choices so obtained depend only on normalized readings and
endpoints, and $R_*/\sigma=p/\mathfrak h$ is independent of $\alpha$.
Thus they work at all layers $\alpha\geq2$, in particular at any
sufficiently large layer after fixing the polynomial relations.
The table size $m'$ can depend on the stage. The possible dilations,
phases and normalized corners form fixed finite lists. The ultrafilter
therefore fixes a single choice on a set of stages belonging to it.
This proves Proposition~\ref{law:class}.

\subsection{The relative mean}
For a representative of the selected base class define
\begin{equation}\label{law:tree}
 \mathcal W=\bigwedge_i\frac{y_i/\sigma-\beta_i}{v_i},\qquad
 \mathcal T=\mathcal W\wedge
  \bigwedge_I\left(\bigoplus_{i\in I}
       \frac{\lambda_i}{m_I}(x_i/\sigma-\alpha_i)\right).
\end{equation}
The sums are in the flat of the true centre. A real constant added to
a filtration shifts its jumps by that constant. The fixed base data
determine $\mathcal T$ in \eqref{law:tree} independently of the representative. At
level $t_j$ the average of the velocities on any first group is one,
so $U_A\subseteq\mathcal T(t_j)$ for each $A\in\mathcal A_j$.
Here $U(t)$ denotes the closed step $\{U\geq t\}$.

We record how the motion acts on the other filtrations below.
For a group of first columns use the same average with the prescribed
centres in place of zero and any constant shift. For a nonzero vector
$q$ of nonnegative weights put $s_q=\sum_i q_i v_i$. A weighted step
of the second columns is supplied by
\[
 \bigoplus_i\frac{q_i v_i}{s_q}\frac{y_i/\sigma-\beta_i}{v_i}
         -\frac{c}{P s_q}.
\]
In the common flat its step at level $t$ requires
$\sum_i q_i(y_i/\sigma-\beta_i-v_it)\geq c/P$. Thus on either kind
of step, and on meets and joins of these steps, the condition at $t$
is the condition at level zero with individual endpoints moved by
$u_i^{\rm mov}t,v_it$. All the averages are convex combinations of
matched points, with the scaled second columns included in the common
list before the matching. For a corner at time $t_j$ compare $t_j-\epsilon$
with the step obtained by decreasing every physical endpoint of the
corner by $\sigma\epsilon$. The first-column averages agree, and
the second-column tests at $t_j-\epsilon$ are stronger since
$v_i\leq1$. The same inclusion holds under every meet and join.

\begin{cor}\label{law:lower}
Let $K_f$ be a common filtration formed by the matched operations
above. Suppose that on the selected stages at a sufficiently large
layer, for each $j$ the intersection condition \eqref{pair:conclusion}
holds on $\mathcal A_j$ with $D=K_f(t_j-\epsilon)$. Then both on
the residue side and in the arithmetic cone,
\begin{equation}\label{law:rank}
 R(\mathcal T,K_f+4a_0)\geq\frac{3}{16P\,2^V}.
\end{equation}
\end{cor}

\begin{proof}
At fixed $j$, starting with $D$, adjoin the spaces $U_A$ in any order.
By \eqref{pair:conclusion} each new $U_A$ meets the preceding sum in a
subspace of $H_A$. Thus
\[
 \operatorname{rk}(\mathcal T(t_j)\bmod D)
 \geq\sum_{A\in\mathcal A_j}\operatorname{rk}(U_A\bmod H_A).
\]
On $[t_j-8a_0,t_j]$ we have $\mathcal T(t)\supseteq\mathcal T(t_j)$
and $K_f(t-4a_0)\subseteq D$ because $12a_0<\epsilon$.
The difference of means in \eqref{law:relative} integrates the
difference of step dimensions, since for either mean the same
step function $\mathbf1_{t\leq0}$ is subtracted before integration.
For the pair $\mathcal T,K_f+4a_0$ this difference is the relative
rank at $t$. The intervals have disjoint interiors. Summing, we
get a lower bound $8a_0\cdot3\cdot2^{11-V}=3/(16P\,2^V)$ by
\eqref{law:sum}. Transfer the means by \eqref{law:relative}.
\end{proof}

\section{A common pairing for the two types of rows}\label{sec:pair}

We work in a residue model at one of the stages of
Section~\ref{sec:law}. A full row has a block reading its first
component and a block reading its first two components. We construct
one linear map for each corner and tuple of grades. These maps must be
the same for all polynomial representatives used in a single application.

\subsection{Compatibility of the splittings}
We use the following length-two $p$-typical Witt ring for translations.
On pairs over a ring of characteristic $p$ the components of index zero add
and multiply as usual. The components of index one of a sum and product are
\[
 x_1+y_1+\mathcal C(x_0,y_0),\qquad x_0^py_1+y_0^px_1,
 \qquad \mathcal C(u,v)=\frac{u^p+v^p-(u+v)^p}{p}.
\]
The division is made over $\Z$ before reduction. To check the ring
laws, first retain the additional term $p x_1y_1$ in the product
over a polynomial ring over $\Z$. Then
$(x_0,x_1)\mapsto (x_0,x_0^p+p x_1)$ is injective and carries both
operations to componentwise operations. All ring identities therefore
hold as polynomial identities and survive reduction. For odd $p$ the
negative is the componentwise negative. An invertible $x_0$ gives
inverse $(x_0^{-1},-x_1x_0^{-2p})$ by multiplication. The integer
$n$ has coordinates $(n,(n-n^p)/p)$ reduced modulo $p$, as follows
by applying the same map to the sum of $n$ units, with negatives
allowed. Thus $p$ maps to $(0,1)$ and $p^2$ maps to zero. This gives
an injection of $\Z/p^2\Z$ onto the $p^2$ pairs over $\F_p$, and
justifies the integer representatives used for rational centres.

Translate the true centre $b_*$ to zero. Thus the first member of each uniform
pair is replaced by $X_i+b_{*,i}V_i$, and we denote the resulting
tuple by $E$. We use $13$ rows in the first
model and $12$ in the second, including unused positions. Give an unused
block width one and let it contribute the identity operator. There
are $20$ active blocks out of $26$ in the first model and $17$ out
of $24$ in the second. Different blocks, including the two blocks
of one row, have distinct uniform pairs. For block $i$
use $\gamma_i=n!f_{zh_i}$ and $\delta_i=p^\alpha\gamma_i$. Here $z$ is the
common dilation of Section~\ref{sec:law}.
In the same Gaussian model, with the same spectral measure, apply the
\newref{WittVanishing/JetDuality/WittAction/DigitExtension.lean\#L160}
{Teichm\"uller construction} separately to each $\gamma_i$.
It requires $\gamma_i(\mu)\in\{0,n!\mu\}$. From this construction we retain
the slope lines, the flag at infinity and the splitting for block $i$.
The line $x_i(\chi)$ uses $\alpha-1$ applications of Frobenius to the
components of the slope and multiplication of the resulting filtration by
$p^\alpha$. For an integer centre $u$ the splitting $L_i(u)$ uses the
common shear by $u$ followed by the grading on $V_i$ with profile $\delta_i$.
Its upper flag is $y_i$. Periodicity, the formula at integer centres,
the independence of $x_i(u)\oplus y_i$ from $u$, compatibility with
its own centre and the torus action all hold on this one block.
More explicitly, for $t\in K^\times$, $K=\overline{\mathbb F}_p$,
the torus at $t^p$ sends $p^{-\alpha}x_i(\chi)$ to
$p^{-\alpha}x_i(u+[t](\chi-u))$, where $[t]=(t,0)$ in the Witt
ring. The line depends on the slope modulo $p^{j(i)}$, so integer
centres may be represented modulo $p^2$.

For $j\ne i$ we must also show that $L_i(u)$ splits $Y=x_j(\chi)$
for every extension-field slope $\chi$. The line $Y$ depends only on
the $j$th pair. The
\newref{WittVanishing/JetDuality/WittAction/DigitExtension.lean\#L63}
{coordinate description of slope lines} embeds the graph from that
pair in the full character module. On row vectors the corresponding
map is projection onto the pair. It is surjective, and its fibres
are translates of the kernel. By the
\newref{ModP/SpectralMeasure/Orbit/Characters.lean\#L164}
{pullback identity} the resulting family is the pullback of the
centred family on the pair. The shear is performed separately on
each pair, so the same dependence holds after shearing. In these coordinates,
write $E'$ for the tuple obtained by deleting $V_i$. For $C$ sufficiently
large the two flags of $L_i(u)$ are
\[
 A=y_i,\qquad B'=(C\mathcal I(E')\oplus Z)\oplus C\mathcal I^-(E).
\]
Here $Z$ has complementary weight $C-\delta_i$ on $V_i$ alone and
$\mathcal I^-$ denotes the opposite information flag. This is the
\newref{ModP/SpectralMeasure/Orbit/Subspaces.lean\#L153}{description of the opposite flag}
with \newref{ModP/SpectralMeasure/Orbit/Subspaces.lean\#L200}{any sufficient bound}
$C$. Centred families on independent coordinates are
orthogonal, so $\langle Y,A\rangle=\langle Y,Z\rangle=0$.
Both $E'$ and $E$ are uniform and each determines $Y$.
Apply the \newref{ModP/Family/OppositeInfo.lean\#L155}{information inequality}
in both directions to these two tuples, then the
\newref{ModP/Family/OppositeInfo.lean\#L162}{opposite splitting} for $E$.
This gives
\[
 \langle Y,\mathcal I(E')\rangle
 =\langle Y,\mathcal I(E)\rangle=-\langle Y,\mathcal I^-(E)\rangle .
\]
Superadditivity implies $\langle Y,A\rangle+\langle Y,B'\rangle\geq0$.
The opposite flags give the reverse inequality. Equality means precisely
that they split $Y$. The proof for $Y=y_j$ is identical.
This verifies the compatibility needed to use the different profiles
simultaneously. More explicitly, take the $i$th data of the model
built with $\gamma_i$ for each block $i$, using $h_i=1$ at unused
positions. The only axioms of the resulting distribution model that
involve distinct blocks are the two splitting requirements just
verified. Shifting to a corner and a real step preserves it.

\emph{The discrete grades.}
Fix a corner $A=(a_i,b_i)_i$ and a normalized real level $v$.
Locally write
\[
 X_i(c)=x_i(c)-a_i-\sigma v,\qquad Y_i=y_i-b_i-\sigma v
\]
for the shifted filtrations, suppressing the superscripts on $X_i,Y_i$.
In the \newref{WittVanishing/JetDuality/DistributionModel.lean\#L106}{shifted model}
the upper and lower flags of the splitting are translated by
$-b_i-\sigma v$ and $b_i+\sigma v$, respectively.
Choose the translation operators $\mathcal T_i$ of this model
and fix the order of multiplication once for $A,v$, independently
of the polynomial and its representation. Use the length-two scale
parameters verified after \eqref{law:scales}, with $P'=256P$,
$\Delta'=\Delta/256$ and $P'\Delta'=\sigma$. The physical
degrees $n_i$ and $d_i$ are unchanged. The pairing uses
$v=-\epsilon$, $\epsilon=16a_0=2^{-14}/P$, at the actual corner
of the specified time. For graph inclusions we absorb the real
level times each speed into the corresponding endpoint and take
$v=0$.

For a nonnegative integer centre $\zeta$, let $L_{i,k}(\zeta)$ project to
grade $k$ in the splitting there. The grades run from $0$ to $R_*$,
taking the integer part of $Y_i$ and clipping to this interval.
Use the \newref{WittVanishing/JetDuality/DistributionModel.lean\#L168}{order spaces}
and \newref{WittVanishing/JetDuality/DistributionModel.lean\#L265}{grade conditions}
\[
 \begin{aligned}
 D_i(c,t)&=\{Y_i\geq0\}\cap
       \big(\{X_i(c)\geq-t\}+\{Y_i\geq R_*\}\big),\\
 L_{i,>s}&=\bigcap_{\zeta\in\mathbb N}\ \bigcap_{0\leq k\leq R_*,\ k\leq s}
                  \ker L_{i,k}(\zeta).
 \end{aligned}
\]
Here $D_i(c,t)$ denotes a subspace, while the scalar $D_i$ in
\eqref{law:scales} specifies the error $d_i$.
Expand $\mathcal T_i(b)\mathcal T_i(a)^{-1}$ in Witt increments
at either end, keeping the other end fixed. By the
\newref{WittVanishing/JetDuality/WittAction/Translation.lean\#L300}{translation theorem}
the expansion is polynomial. A coefficient $C$ of monomial weight
$e$ vanishes if the monomial uses a component outside block $i$
or later than its depth. Here the allowed components are precisely
the first $j(i)$ components of its row. The
\newref{WittVanishing/JetDuality/DistributionModel.lean\#L255}{movement}
and \newref{WittVanishing/JetDuality/DistributionModel.lean\#L281}{grade rules}
are, for all real $t,s$,
\begin{equation}\label{eq:graded}
 C D_i(a,t)\subseteq D_i(b,t+e+\Delta'),\qquad
 C L_{i,>s-e}\subseteq L_{i,>s}.
\end{equation}
The second inclusion controls the discrete grades. It gives no
general increase by $e$ of the real filtration.

For $b$ integral at $p$ use its representative $\zeta$ in $[0,p^2)$
and apply $L_{i,k}(\zeta)$ immediately after $C$.
For $k<R_*$ this \newref{WittVanishing/JetDuality/DistributionModel.lean\#L211}{projection}
kills $\{Y_i\geq k+1\}$ and preserves the steps of $X_i(b)$.
It removes the terminal summand in $D_i(b,t+e+\Delta')$, giving the
exact bound $X_i(b)\geq-t-e-\Delta'$. On the nonnegative window the
output also satisfies $Y_i\geq k$, including for $k=0$. At $k=R_*$
we use only the high weight bound $Y_i\geq R_*$.
If $e>k$, then $L_{i,>k-e}$ is the whole module, so $L_{i,k}(\zeta)C=0$.
For $k<R_*$ the same vanishing holds on $\{Y_i\geq k+1-e\}$,
since each grade $l\leq k-e$ at every centre kills this step by
$l+1\leq k+1-e$.

Each coefficient and each projection in block $i$ preserves every
real step of all $Y_j$, all $X_j(c)$ for $j\ne i$, and every total
$X_j(0)\oplus Y_j$. Indeed the splittings split these filtrations,
using $X_j(\zeta)\oplus Y_j=X_j(0)\oplus Y_j$ at integer centres.
Thus in the \newref{WittVanishing/JetDuality/DistributionModel.lean\#L384}{ordered product}
the other blocks preserve all required input and output steps.
Summing over grades restores the original product by multilinearity,
without commuting any two projections.
\subsection{A finite system of moments}
The admissible polynomials $G$
form the space $\mathscr L$ defined as follows after translation of
the true point to zero. Use weights $w_0=1/p,w_1=1$ on the components
of each row. Write $d_0,d_1$ and $n_0,n_1$ for its block parameters.
A row with only a first component has weighted degree at most $n_0-3d_0$.
A full row has weighted degree at most $n_0-3d_0-3d_1$ and second
degree at most $n_1-3d_1$. These bounds are preserved by constant Witt
translation since the carry has first degree less than $p$.

Fix a corner $A=(a_i,b_i)_i$ as in Section~\ref{sec:law}, using
physical units. Specialize the preceding model to $v=-\epsilon$ and put
\[
 x_i^A(c)=x_i(c)-a_i+\sigma\epsilon,\quad x_i^A=x_i^A(0),\quad
 y_i^A=y_i-b_i+\sigma\epsilon .
\]
These are the readings at unit speed. The lower
endpoints of the $y_i$ and the $1/D_i$-weighted sums of the first endpoints in each group
are fixed within the class $\mathcal A_j$ at time $t_j$. Let $\pi_i=p^{j(i)-1}$ at a block
of length $j(i)$. For each tuple of integer grades $n_i\leq k_i<R_*$
we construct a pairing.

Put $z_*=101/100$. At a single block use $T=k_i/w_i$,
$m'=z_*d_i/w_i$, where $w_i$ is
$1/p$ for a first component and $1$ for a second component.
These are integers and $m'<T$. The coefficient $\binom j{m'}$ is
nonzero in $K$ for $m'\leq j\leq T$. Indeed $w_i=p^{-r}$ with
$r=0,1$, $m'$ is divisible by $p^{\alpha+r}$, and $T<p^{\alpha+r+1}$.
Writing $j=q p^{\alpha+r}+b$ with
$0\leq b<p^{\alpha+r}$ gives
$(1+X)^j=(1+X^{p^{\alpha+r}})^q(1+X)^b$, and the coefficient
in question is $\binom q{m'/p^{\alpha+r}}$ with $q<p$.

Define the moments $b_{ce}=\int s^ct^e\,d\nu_i$ for $0\leq c,e\leq T$.
When $e>T-m'$ prescribe $b_{ce}={\bf1}_{c=0}$. For the remaining
$e$ in decreasing order use
\[
 \binom{e+m'}{m'}b_{ce}=
  -\sum_{1\leq u\leq\min(c,m')}\binom cu
        \binom{e+m'}{m'-u}b_{c-u,e+u}.
\]
Choose $T+1$ distinct elements of $K$ and use their Cartesian
square as support. The evaluation matrix for the powers $0,\ldots,T$
is invertible since a polynomial of degree at most $T$ vanishing
at all these elements is zero by successive division by the linear
factors. Solving the transposed system in each variable gives a
finitely supported $K$-valued measure with the prescribed moments.
The recursion shows that $b_{ce}\ne0$ implies $T-m'<c+e\leq T$.

For $c\leq T-m'$ and $e\leq T$ put
$M_{ce}(X)=\int(X+s)^c(X+t)^e\,d\nu_i$.
Each contribution to $[X^j]M_{ce}$ uses a moment with sum
of indices $c+e-j$. Thus
\[
 [X^j]M_{ce}\ne0\quad\Longrightarrow\quad T-m'<c+e-j\leq T,
\]
and $c+e\leq 2T-m'$ gives degree at most $T-1$. Its coefficient
of $X^{m'}$ vanishes by the recursion if $e\geq m'$ and by the
support condition otherwise. Expanding $M_{ce}(X+Y)$ first in $Y$
expresses every coefficient as a combination of the corresponding
polynomials with smaller or equal indices. In particular the
coefficient of $X^{m'}Y^{j-m'}$ vanishes. Hence
$\binom j{m'}[X^j]M_{ce}=0$ for $j\geq m'$. Thus
\begin{equation}\label{pair:moments}
 \deg M_{ce}<m',\qquad
 M_{ce}\ne0\ \Longrightarrow\ |(c+e)w_i-k_i|<z_*d_i,\qquad
 M_{ce}(0)={\bf1}_{c=0}\ \ (e>T-m').
\end{equation}

Take the product of the measures. For a first component alone the
primary point is $s_0$ and the auxiliary point is $t_0$. For a full
row the primary point is $(s_0,s_1)$ and the two auxiliary points are
$(t_0,0)$ and $(s_0,t_1)$. The same $s_0$ occurs in both the primary
point and the second auxiliary point. Write $s$ for the resulting
tuple and $t_i$ for the auxiliary point of block $i$. With
$L_{i,k_i}(\pi_i)$ denoting projection to grade $k_i$ at $\pi_i$, set
\begin{equation}\label{pair:operator}
 \mathcal B_{A,k}(G)=
 \int G(s)\prod_i^{\rm ord} L_{i,k_i}(\pi_i)
       \big(\mathcal T_i(\pi_i)\mathcal T_i(t_i)^{-1}\big)\,d\nu .
\end{equation}
For a subspace $D$, let $\mathscr I(D)$ consist of the $G\in\mathscr L$
for which every $\mathcal B_{A,k}(G)$ maps $D$ into $H_A$ of
Section~\ref{sec:law}. Linearity gives
\[
 \mathscr I(D+D')=\mathscr I(D)\cap\mathscr I(D'),\qquad
 \mathscr I(D)+\mathscr I(D')\subseteq\mathscr I(D\cap D').
\]
In each application we first restore the full complementary factors,
then use these two linear relations on the resulting polynomials.
\subsection{Orders at centres and degree bounds}
At a common centre $\chi$, expand the denominator arguments of the
translation quotients in \eqref{pair:operator} in Witt increments
from $\chi$. Project at the fixed output $\pi_i$. For a nonzero
projected term let $E_i$ be the auxiliary monomial in block $i$.
Then $\operatorname{wt}E_i\leq k_i$. Set
$u'_i=k_i+1-\operatorname{wt}E_i$.
For each $i$ the coefficient operator takes the following two spaces
into $H_A$,
\begin{equation}\label{pair:ann}
 \{y_i^A\geq u'_i\},\qquad
 \{y_i^A\geq0\}\cap\{x_i^A(\chi_i)\geq z_*d_i-u'_i\}.
\end{equation}
For the first space \eqref{eq:graded} gives zero after projection.
The second space lies in $D_i(\chi_i,u'_i-z_*d_i)$. Thus the output
at $\pi_i$ has order at most
\[
 u'_i-z_*d_i+\operatorname{wt}E_i+\Delta'
 = k_i+1-z_*d_i+\Delta'\leq k_i-d_i ,
\]
since $1/\Delta+1/256\leq 1/6144+1/256<1/100$ and $d_i\geq\Delta$.
The projection is below the terminal grade since $k_i<R_*$. Its weight is at least $k_i$, so the shifted
total is at least $d_i$, as required by \eqref{law:corner}.
Other blocks preserve the respective input spaces and the total
step.

For nonnegative multipliers $\lambda_i$ with
$\lambda_0\geq\lambda_1$ in each full row, let
$\operatorname{ord}_{\lambda,\chi}G$ be the least degree in Witt
increments from $\chi$ with weights $\lambda_i w_i$. For
$0\leq\omega_0\leq\omega_1$ in each full row and $\omega_i\geq0$
elsewhere let $\deg_\omega G$ be the largest degree at zero with
weights $\omega_i w_i$. A nonzero integrated term satisfies
\begin{equation}\label{pair:order}
 \begin{aligned}
 \operatorname{ord}_{\lambda,\chi}G
 &\leq\sum_i\lambda_i u'_i+z_*\sum_i\lambda_i d_i,\\
 \sum_i\omega_i u'_i&\leq\deg_\omega G+4\sum_i\omega_i d_i
                   \qquad(\chi=0).
 \end{aligned}
\end{equation}
To prove this, write $u=s_0-\chi_0$ in a full row. The two second
increments are $s_1+P(u)$ and $t_1+P(u)$ with the same polynomial
$P$ of degree less than $p$. A primary term $u^a(s_1+P(u))^c$ and a
second auxiliary term $u^v(t_1+P(u))^e$ give $u^{a+v}M_{ce}(P(u))$.
We have
\[
 a/p+c\leq n_0-3d_0-3d_1,\qquad
 c\leq n_1-3d_1,\qquad v/p+e\leq k_1 .
\]
A surviving exponent $\ell$ of $P$ satisfies $\ell<z_*d_1$ and
$k_1-z_*d_1<c+e-\ell\leq k_1$ by the support of the actual moment.
Consequently
\[
 (a+v)/p+\ell\leq n_0-3d_0-3d_1+k_1-(c+e-\ell)
 < n_0-3d_0-(3-z_*)d_1\leq k_0-z_*d_0 .
\]
Thus each power $u^{a+v+t}$ with $0\leq t\leq p\ell$ lies in
the range of \eqref{pair:moments} for the first component.
If the first auxiliary term is $(t_0-\chi_0)^j$, $j/p\leq k_0$,
its integral against that power is $M_{a+v+t,j}(-\chi_0)$.
A nonzero contribution therefore gives
\[
 \lambda_0(a+v+j)/p+\lambda_1(c+e)
 \leq\lambda_0(k_0+z_*d_0)+\lambda_1(k_1+z_*d_1).
\]
The contribution $\lambda_0v/p+\lambda_1e$ dominates
$\lambda_1\operatorname{wt} E_1$, whereas $j/p=\operatorname{wt}E_0$.
Subtracting these auxiliary contributions proves the first bound.
At zero $P=0$ and $t=\ell=0$. Now $(a+v+j)/p>k_0-z_*d_0$
and $c+e>k_1-z_*d_1$, while
$\omega_0v/p+\omega_1e\leq\omega_1\operatorname{wt}E_1$.
Subtract the auxiliary weights and use $1+z_*d_i\leq4d_i$
to obtain the second bound. For a short row these arguments use
only $M_{a,j}$ with $a/p\leq n_0-3d_0$. For a sum of monomials
one takes a nonzero contributing term, which proves both estimates
by the definitions of minimum and maximum.

\subsection{Finite subdivision and weighted tests}\label{pair:subdivide}
Here and in the graph interpolations each centre under consideration
is integral at $p$. At a fixed centre the readings, their nonnegative
averages and the window steps lie in the distributive lattice of
one sheared tuple. Suppose a distribution imposes lower bounds on
weighted sums $\sum_{i\in I}\lambda_i X_i\geq b_I$, where
$\lambda_i>0$ on each such group. First intersect with $X_i\geq-M$
on the coordinates to be subdivided. Use a mesh of width at most
$\Delta'$ above $-M$, ending in an unbounded interval. In coordinate
$i$ choose the last lower endpoint strictly above
\[
 (b_I+M\sum_{j\in I,\ j\ne i}\lambda_j)/\lambda_i .
\]
If that interval is reached, the lower endpoints suffice for the
whole group. Otherwise the loss in the sum is at most
$\Delta'\sum_{i\in I}\lambda_i$.

For each admissible choice of lower endpoints take the intersection
of the corresponding lower steps with the truncated distribution,
including the original windows and group conditions. The sum of
these intersections is the whole truncated distribution. Indeed
the finite lattice events of Section~\ref{sec:law} agree up to
measure zero by the preceding bounds, and inclusion with equal
dimension gives equality. Finite joins are
\newref{Foundations/RankModule/Operations.lean\#L74}{sums of subspaces},
so this gives a finite decomposition of each vector. To remove
the cutoffs in a containment of the source in a fixed space,
the missing relative dimension is at most the sum of the
codimensions of $\{X_i\geq-M\}$, tending to zero. Faithfulness
of dimension then gives the containment.

For the order at a graph take $\lambda_i=1/D_i$ on tested blocks
and zero elsewhere, with $\lambda_0\geq\lambda_1$ on each
full row. Assume the distribution requires $y_i^A\geq0$
and the sums of $\lambda_i x_i^A(\chi_i)$ on disjoint groups
to be at least $-c_I\Delta$ each. With $\Theta=\sum_I c_I$ it
is enough to have
\begin{equation}\label{pair:grid}
 \operatorname{ord}_{\lambda,\chi}G>
 \Theta\Delta+2z_*\sum_i\lambda_i d_i+\Delta'\sum_i\lambda_i .
\end{equation}
Indeed, fix a surviving projected term. If all tested lower endpoints
were less than $z_*d_i-u'_i$, then
$\sum_i\lambda_i u'_i<\Theta\Delta+z_*\sum_i\lambda_i d_i+
\Delta'\sum_i\lambda_i$, contradicting \eqref{pair:order}.
Thus the truncated distribution lies in the sum of the second
spaces of \eqref{pair:ann}. Remove the cutoffs in this containment
before applying the operator. The same test at the original
numerator zero uses the centre $-b_{*,\circ}$ after translation
of the true point.

For an upper step $\sum_i\omega_i y_i^A\geq\gamma$ with
nonnegative weights, $\omega_0\leq\omega_1$ on each full row
and $\sum_i\omega_i>0$, it suffices to have
$\deg_\omega G<\gamma-4\sum_i\omega_i d_i$. Indeed the second
inequality of \eqref{pair:order} gives $\sum_i\omega_i u'_i<\gamma$.
By the \srcref{Lib/ValuedLattice/RealFiltration/Sum.lean\#L83}{upper
step inequality} the step lies in the sum of the first spaces
of \eqref{pair:ann}. Equivalently this follows by taking dimensions
on the joint law of the $y_i$ and observing that the lower events
$y_i^A\geq u'_i$ cover the stated event. Both tests give membership
in $\mathscr I$ for the space being tested. For a bound on second
degree alone take $\omega_0=0,\omega_1=1$.

\subsection{Recovering the constant term}
Expand at zero. Suppose $\operatorname{wt}E_i>k_i-z_*d_i$ in every
block. For a full row take a monomial
$s_0^{a+v}t_0^j s_1^c t_1^e$ in the notation above. Integrate in
$(s_1,t_1)$ first. Here $c,e\leq k_1$. If the moment $b^{(1)}_{ce}$
vanishes, the monomial also vanishes at the proposed point mass,
since a nonzero value there would force $a=v=c=0$ and
$e>k_1-z_*d_1$, giving $b^{(1)}_{0e}=1$. Otherwise
$c+e>k_1-z_*d_1$, whence
\[
 (a+v)/p\leq n_0-z_*d_0-z_*d_1+k_1-(c+e)<n_0-z_*d_0\leq k_0-z_*d_0.
\]
Thus $a+v$ and $j$ are within the prescribed moment range.
Since $j/p>k_0-z_*d_0$, the first moment forces $a=v=0$.
Now $e>k_1-z_*d_1$, so the second moment forces $c=0$.
The surviving value is one. For a short row the first moment
alone gives this evaluation. We have obtained the point mass with
primary point zero and auxiliary points $(1,0)$ and $(0,1)$
in a full row, namely $\pi_i$ in the components read by each block.
Hence the integrated coefficient is $G(0)\prod_i E_i(\pi_i)$.
Replacing the measure by that point mass changes only terms with
$\operatorname{wt}E_i\leq k_i-z_*d_i$ for some $i$. Then $u'_i\geq
z_*d_i+1$ and $U_A$ lies in the second space of \eqref{pair:ann}
at zero, so the change maps $U_A$ into $H_A$.

Suppose $G(0)\ne0$ and $G\in\mathscr I(D)$. For any other corner $A'\in\mathcal A_j$
at the same time $t_j$ there is a block with $a_i'\geq a_i+d_i-2\sigma\epsilon$ and
$b_i'=b_i$. Hence $x_i^A\oplus y_i^A\geq d_i$ on $U_{A'}$,
so $U_{A'}$ belongs to the sum of total steps in $H_A$,
a sum preserved by all factors. For
$v\in U_A\cap(D+\sum_{A'\ne A}U_{A'})$ we may therefore use
\eqref{pair:operator} followed by the point mass calculation.
At the point mass each translation quotient is the identity.
Since $G(0)\ne0$, every ordered product of projections with
$n_i\leq k_i<R_*$ at the $\pi_i$ sends $v$ into $H_A$.
For the remaining products recall that every projection in another
block preserves both the total step of block $i$ and its window.
A terminal grade is absorbed by the high $y$ step.
If $k_i<n_i$, the shifted total is nonnegative on $U_A$.
At $\pi_i$ this total step lies in
$\{x_i^A(\pi_i)\geq-k_i-1\}+\{y_i^A\geq k_i+1\}$.
Projection kills the latter summand, so the order is at most
$k_i+1\leq n_i$ by the
\newref{WittVanishing/JetDuality/DistributionModel.lean\#L233}{low grade estimate}.
The other blocks preserve that order bound. Summing the ordered
products over all grades gives the identity. We have proved
\begin{equation}\label{pair:conclusion}
 U_A\cap\left(D+\sum_{A'\ne A}U_{A'}\right)\subseteq H_A .
\end{equation}
Here the corners are at the same time $t_j$. We use the actual
step at $t_j-\epsilon$ for $D$. Its inclusion in the corresponding
unit-speed test follows from the group speeds in
the last subsection of Section~\ref{sec:law}. All spaces in this calculation are exact
steps in the residue model.
\section{Height and relative rank under successive intersections}\label{sec:cut}

We use the two moduli of Proposition~\ref{chain:prop}. The numerator
contributes a lower bound for the loss of rank in an intersection. The
denominator contributes an error of the opposite sign. The difference of
the two orders will be used twice in the construction of a common valuation
and once for the trace words.

\subsection{The common denominator filtration}
Let $\mathcal O$ denote the blocks on which the original denominator is
active. Set $\omega_i=c_i/B$ on $\mathcal O$ and $\omega_i=0$ elsewhere.
The distinguished block $\circ$ has weight one. From now on use
$x_i(\chi_i),y_i$ in normalized units, dividing the physical
readings of \eqref{law:readings} by $\sigma=P\Delta$. Put
$\lambda_i=1/D_i$ and $m_I=\sum_{i\in I}\lambda_i$ for either of
the two groups $I$. At an endpoint representative
$(\alpha_i,\beta_i)$ at time zero and with speeds
$u_i^{\rm mov}=m_I h_i/\sum_{j\in I}\lambda_jh_j$ and $v_i$ of
Section~\ref{sec:law}, use the filtrations
\begin{equation}\label{cut:averages}
 \begin{aligned}
 X_I(\chi,c_I)&=\bigoplus_{i\in I}\frac{\lambda_i}{m_I}x_i(\chi_i)
       -\frac{\sum_{i\in I}\lambda_i\alpha_i}{m_I}+\frac{c_I}{Pm_I},\\
 Y(q,c)&=\bigoplus_i\frac{q_iv_i}{s_q}\frac{y_i-\beta_i}{v_i}
              -\frac{c}{Ps_q},\qquad s_q=\sum_i q_i v_i,
 \end{aligned}
\end{equation}
where $q_i\geq0$ and $s_q>0$. At level $t'$ these impose
\[
 \sum_{i\in I}\lambda_i(x_i(\chi_i)-\alpha_i-u_i^{\rm mov}t')
 \geq-c_I/P,\qquad
 \sum_i q_i(y_i-\beta_i-v_it')\geq c/P.
\]
Indeed $\sum_{i\in I}\lambda_i u_i^{\rm mov}=m_I$. For each
centre these are ordinary averages in its sheared flat. Only the
fixed group sums of $\lambda_i\alpha_i$ and the fixed individual
$\beta_i$ enter. The common window and true input are
\[
 \mathcal W=\bigwedge_i\frac{y_i-\beta_i}{v_i},\qquad
 \mathcal T=\mathcal W\wedge\bigwedge_I X_I(0,0).
\]
This is precisely the input in \eqref{law:tree}.
The zero argument refers to the translated true centre. The
numerator is a singleton with both speeds one. Thus, writing
$c^\circ=-\alpha_\circ$, we have $\mathcal T\leq \xi'+c^\circ$.

To test a step at $t_j-\epsilon$ by Section~\ref{sec:pair},
use the physical endpoints at $t_j$ and add $\sigma\epsilon$
to each shifted reading. This gives the same first-column group
sums and the same separate numerator test. It increases the
second-column readings by $\sigma\epsilon$ in place of
$\sigma v_i\epsilon$, with $v_i\leq1$. Hence the true step lies in
the tested step for each such condition, and therefore for every
meet and join of them.

In the simultaneous correspondence of Section~\ref{sec:law} include
each scaled $y_i/v_i$ before forming the convex averages. Put
\[
 s'=\sum_i\omega_i v_i,\quad
 \zeta'=\bigoplus_i(\omega_i v_i/s')(y_i/v_i),\quad
 l=-\sum_i\omega_i\beta_i/s',\qquad
 Z(d)=Y(\omega,d)=\zeta'+l-d/(s'P).
\]
Thus $s'\geq1$, $\mathcal W\leq Z(0)$, and
$\eta=(s'2^X W^4)\zeta'$ in the arithmetic cone by the common
flat in \eqref{chain:points}, since $2^X W^4\omega_i=A_0c_i$
on $\mathcal O$. Consequently $(s'2^X W^4)\log t_0=s'D_t$.
This identity will scale the inner product with $\eta$. In the
divisor pairing we retain the original $\eta$ throughout.

Let $\lambda=\Lambda/2=5G$.
For any filtration $Z$ set
\[
 c(Z)=H_\lambda(Z)-e_{t_0}(Z,\eta)+\delta\|Z\|,\qquad
 c_0(Z)=H_\lambda(Z)+\delta\|Z\|.
\]
By \eqref{chain:output},
$\delta\|Z\|/2\leq c(Z)\leq c_0(Z)$.
A shift $Z+a$ has step $Z(v-a)$ at $v$.
Heights do not increase under constant shifts and the excess is
\newref{WittVanishing/DigitHeight/DivisorPairing.lean\#L97}{shift invariant}, so $c(Z+a)\leq c(Z)+\delta|a|$.
For filtrations $U,V$ write
\[
 R(U,V)=\operatorname{mean}(U)-\operatorname{mean}(U\wedge V),\qquad
 \operatorname{gap}f(U,V)=f(U)+f(V)-f(U\wedge V)-f(U\vee V).
\]
We use the same letters for points in the cone and for their
representatives when taking a limit.

\begin{lem}\label{cut:submod}
For $Z=U\wedge V$ one has
\begin{align}
 c(Z)&+\operatorname{gap} b_w(\cdot,\xi)(U,V)
 +(\log t_0)\operatorname{gap}\langle\cdot,\eta\rangle(U,V)
 \leq 2(c(U)+c(V)).\label{cut:gap}
\end{align}
This inequality also holds with the term involving $b_w$ omitted.
\end{lem}
\begin{proof}
Since $t_0,w$ are coprime, the last inequality of \eqref{chain:output}
and \newref{WittVanishing/DigitHeight/DivisorPairing.lean\#L151}{the rule
for coprime divisors} give a local sum
$b=b_{t_0}(\cdot,\eta)+b_w(\cdot,\xi)$ of Lipschitz constant at most $G$.
Put $S'=U\vee V$. The \newref{Lift/Height/Lipschitz.lean\#L555}{local
submodularity estimate} with the two parameters $\lambda,G$ gives
\[
 H_\lambda(Z)+H_G(S')+\operatorname{gap}b(U,V)
 \leq H_{\lambda+4G}(U)+H_{\lambda+4G}(V).
\]
Since $\lambda+4G=9G$ and $\lambda=5G$, concavity gives
$H_{\lambda+4G}+H_G\leq2H_\lambda$, since
\eqref{digit:heightdef} is an infimum of affine functions of the
scale. Expand
$b_{t_0}(\cdot,\eta)=e_{t_0}(\cdot,\eta)+
(\log t_0)\langle\cdot,\eta\rangle$. After moving the excess terms
and subtracting $2(c(U)+c(V))$, the remaining height terms are
bounded above by
$\sum_{A\in\{U,V,S'\}}(e_{t_0}(A,\eta)-H_G(A))$, counting repetitions.
Apply \eqref{chain:output} to these three terms and use
$\|Z\|^2+\|S'\|^2\leq\|U\|^2+\|V\|^2$ by sorting against zero. Then
\[
 \delta\|Z\|+\tfrac12\delta(\|U\|+\|V\|+\|S'\|)
 \leq2\delta(\|U\|+\|V\|).
\]
This proves \eqref{cut:gap}. For the other assertion use the local sum
$b_{t_0}(\cdot,\eta)$ throughout.
\end{proof}

\subsection{Heights of the input filtrations}
The selected endpoints have $|\alpha_i|,|\beta_i|\leq 8h_i$.
Also $h_i/v_i\leq1$, so each shifted single reading has shift of
absolute value at most eight and unshifted norm at most two.
In the fixed range the true second readings $y_i/v_i$ and the
additional incidence readings at zero have heights at $\Lambda$
below $\delta_0$. Indeed \eqref{ordinary:small} with the integer
centre parameters gives $64J2^{1518}$ and $64J2^{1485}$ as upper
bounds. Here the width factor $s_i=zh_i$ is retained until after
division by $v_i$. The parameters $2M'/J$ in that bound are
$2^{4225}$ and $2^{4027}$, both larger than the corresponding
$\Lambda/J$. In the variable range the bound is $16JW^{-52}$
by the small integer estimate of Section~\ref{sec:digit}. The
incidence readings use a different pair from every denominator
block and are orthogonal to $\eta$.

For a true first-column average, first multiply each summand by
$\lambda_i/m_I$. By homogeneity in the first argument the bound
in \eqref{chain:output} is multiplied by the same coefficient.
All partial sums are orthogonal to $\eta$ in the true flat. Use the
\newref{Lift/Height/Lipschitz.lean\#L479}{local addition inequality}
with correction $b_{t_0}(\cdot,\eta)$ at each addition. The
parameter on the summands increases by at most
$2(\log t_0)\|\eta\|$ per addition. Since
$\|\eta\|\leq\sum_{i\in\mathcal O}\sqrt{2}A_0c_i s_i
\leq64U_*=D_\infty$ by \eqref{chain:input} and
$2^{11}A_0\leq U_*$, even $42$ increments fit between
$\lambda$ and $\Lambda$ by \eqref{chain:budget}.
Thus $H_\lambda-e_{t_0}$ is at most $32J_A$ before shifting.
The norm and shift cost at most $12\delta$, so each true
first-column group has $c\leq33J_A$.

For any subexpressions $U,V$ in the meet defining $\mathcal T$ we have
$\operatorname{gap}\langle\cdot,\eta\rangle(U,V)=0$.
Indeed, in the residue model their steps and the steps of $\zeta'$
belong to the distributive lattice of the
\newref{ModP/SpectralMeasure/Vector.lean\#L50}{same sheared tuple}.
In the realization of Section~\ref{law:joint}, the readings of the meet and join are the minimum
and maximum, whose sum equals the sum of the original readings.
Multiply by the reading of $\zeta'$ and integrate. For any of
these lattice expressions and $\zeta'$, their two-variable law is
determined by the dimensions of intersections of steps. For
readings $u,v$ the gap in the distance formula below averages the
indicator of $v<b<a\leq u$ or $u<a\leq b\leq v$. This region has area
$(u-v)^2/2$. Integrating the nonnegative indicators therefore gives
$d^2=\mathbb E (u-v)^2$ and polarization gives the inner product
$\mathbb E(uv)$. The simultaneous
maps of Section~\ref{sec:law} preserve these inner products and
finite meets and joins. Homogeneity gives the equality for $\eta$
in the arithmetic cone. In the fixed range apply
Lemma~\ref{cut:submod} without $b_w$ first to the at most twenty
window terms. A balanced binary tree of depth five costs at most
$4^5(\delta_0+12\delta)<J_A/8$. Now intersect with the two true
first-column averages successively. In the variable range every
term costs at most $33J_A$ and a balanced tree suffices. Thus
\begin{equation}\label{cut:input}
 c(\mathcal T)\leq
 \begin{cases}
 (6\cdot33+4/8)J_A & (W=2^{33}),\\
 4^5\cdot33J_A & (W\geq2^{256})
 \end{cases}
 \quad<\mathfrak B .
\end{equation}

\emph{Grid heights.}
For a rational grid centre $n/q$ use $qX_i+nV_i$ on the original
uniform pair. The true centre is subtracted only in the residue
model. The logarithms of the absolute values of nonzero coefficients
are at most $P^7$ by the grid estimates below. In the fixed range
use the grid entries of Proposition~\ref{ordinary:height} with
\[
 (M'/J,\ b)=(2^{2016},2^{-264}),\quad (2^{2013},2^{-132}),
\]
respectively. The height at $M'$ is at most $bJ$ per rational line
since $P^7<W^{u_0+3}$. For $y_i/v_i$ use \eqref{ordinary:small}
with the grid parameters, obtaining $64J2^{-284}$ or
$64J2^{-165}$. A grid distribution consists of the window and
two group conditions. Count this whole distribution as one leaf.
A weighted condition, possibly intersected with the window, or
a separate fixed factor also counts as one. Convexity for averages,
subadditivity for meets and joins, and invariance under constant
shifts give height at most $128bJ$ per leaf. Use the definition
of height \eqref{digit:heightdef} at $M'$ to choose for each such leaf a witness with
cost at most $256bJ$ and distance at most $256bJ/M'$.
The height of the witness at $\lambda$ is at most the same cost,
using the witness itself.

The operation $(U,V)\mapsto(U\wedge V,U\vee V)$ does not increase the
sum of squared distances between two pairs, by the
\srcref{Lib/ValuedLattice/RealFiltration/Metric.lean\#L367}{metric inequality}.
For an expression $Y$ with at most $2^{H_g}$ leaf occurrences,
replacing these by witnesses thus gives $Y^*$ with
\begin{equation}\label{cut:dist}
 d(Y,Y^*)^2\leq\mathcal E=2^{H_g+16}(bJ/M')^2,\qquad
 2^{17}PD_t\mathcal E\leq\mathfrak B/W^4 .
\end{equation}
In the two applications $\mathcal E=2^{-2544},2^{-2514}$,
respectively. Substituting $D_t<2^{X+1}J$ gives ratios in the
last inequality smaller than $2^{-3}$ and $2^{-65}$.

\emph{Norm of the whole expression.}
For a full norm row $[A]_{s,j}$, let $E$ be independent and
uniform modulo $m=9$ for either digit count or $m=3$ for one
digit. Write $f=\mathcal I(E)$. The proof of \eqref{chain:tail}
applies using $3s/2$ in place of $2s$, since the support is
$(s/2,3s/2]$ and the noise supplies one period per digit.
More precisely $[A+E]_{s,j}$ projects to zero given $A$, and
adding $(3s/2)f$ recovers the desired projection. The information
point has a constant representative of squared norm $\log m$ by
\newref{WittVanishing/DigitHeight/ProjectionsAndTails.lean\#L119}{the
information estimate}. Applying the
\newref{Model/Adelic/Defs.lean\#L60}{model tail bound} to $\theta f$
and using \newref{Model/Gaussian/Model/Basic.lean\#L79}{homogeneity}
and the projected sum inequality of Section~\ref{sec:chain} gives
\[
 \tau_{(3s/2)r/\theta}([A]_{s,j})
 \leq (3s/\theta)\tau_r(\theta f)
 \leq (3s/\theta)\exp((2^{17}\theta^2\log m+5-r)/2).
\]
Here $\theta>0$ is a local scaling factor. For $m=9$,
$\theta=1/4$ and $r=2^{18}/6$ this is below $s2^{-17000}$.
Hence truncation at $\pm 2^{18}$ costs less than $2^{-17000}$
per reading, including $y_i/v_i$ since $s_i/v_i\leq1$.
For $m=3$, $\theta=1/8$ and $r=2^{16}/12$ we also obtain
\begin{equation}\label{cut:single}
 \tau_{2^{16}h}(\xi')+\tau_{2^{16}h}(\xi)\leq 2h2^{-2000}.
\end{equation}

All constants added in \eqref{cut:averages} have absolute value
below ten for the leaves used below. The endpoint part is at
most eight, and $|c_I|/(Pm_I)<1$ and $|c|/(Ps_q)<1$ by the
thresholds in Sections~\ref{sec:graph} and~\ref{sec:path}.
There are at most $2^{H_g+14}$ readings counted with multiplicity.
Using nonexpansion and convexity, the distance to the expression
formed with truncated readings is less than one. Its norm is
at most $2^{18}+10$ by its constant bounds. The witness expression
has distance less than one from the exact expression. Thus even
with a final shift of absolute value below one its norm is below
$2^{19}$, and its $c_0$ is bounded by
\[
 256\cdot2^{H_g}bJ+2^{19}\delta<\mathfrak B.
\]
The ratios to $\mathfrak B$ are $3/128$ and $1/4+2^{-22}$.
The fixed factors $\mathcal W,Z(d),\xi+c^\circ+g/P$ for
$0\leq d,g\leq H_c$ have the same bound without replacement.
Their unshifted readings are small integer lines at $\lambda$,
with cost below $\delta_0$ and norm at most two.

In the variable range $P^7+1026<W^{44}$, so the exact
height at $JW^{44}$ is at most $128\cdot16JW^{-52}$ per leaf.
Use \eqref{chain:tail} with $n=\lceil2\log J\rceil$, dividing
the radius and error by $v_i$ for a scaled reading. Radius
$W^2$ suffices, and the total truncation distance is below one
since $4\cdot2^{H_g+14}/J^2<1$. Thus the exact expressions
and fixed factors satisfy
\[
 c_0\leq128\cdot16\cdot2^{H_g}JW^{-52}+4W^2\delta<\mathfrak B .
\]
Take $Y^*=Y$ and $\mathcal E=0$ in this case.

\subsection{A distance estimate for two ordered filtrations}
Let $V\leq Z\leq A$ and $Z\wedge B'\leq V$, and put
$\delta'=\operatorname{mean}(Z)-\operatorname{mean}(V)$.
If $\tau_R$ denotes distance to truncation at $\pm R$, then
\begin{equation}\label{cut:tail}
 d(Z,V)\leq\sqrt{2R\delta'}+\tau_R(A)+\tau_R(B').
\end{equation}
Indeed, put $X^-=X\wedge(-R)$, $X^+=X\vee R$ and
$X^0=(X\vee(-R))\wedge R$. Using the \srcref{Lib/ValuedLattice/RealFiltration/Sum.lean\#L288}{addition
formula for a meet and a join} twice gives $X=X^-\oplus(X^0\oplus X^+)$, with the
indicated parentheses. Addition in either argument is nonexpanding.
For the upper tail use $R\leq V^+\leq Z^+\leq A^+$.
For the lower tail use
$Z^-\wedge B'\leq V^-\leq Z^-\leq -R$ and
\[
 d(Z^-,Z^-\wedge B')\leq d(-R,B'\wedge(-R))\leq\tau_R(B').
\]
The difference of the means of the truncated filtrations is at most
$\delta'$ by modularity. The function
$F(X)=\langle X,Z^0\rangle-\langle X,V^0\rangle$ is increasing by
\srcref{Lib/ValuedLattice/RealFiltration/Inner.lean\#L37}{monotonicity
of the inner product difference}. Hence
$d(Z^0,V^0)^2=F(Z^0)-F(V^0)\leq F(R)-F(-R)\leq 2R\delta'$.
All the operations in this argument pass to the metric ultrapower.

\subsection{One intersection}
Here $s_i$ denotes the lower bound for the gap at the $i$th
intersection in Section~\ref{sec:strategy}.
For $0\leq\gamma<g\leq H_c<P$ and $g-\gamma\geq s_i>24$,
define the operation $\mathcal K$ on a filtration $Y_*$ by
\begin{equation}\label{cut:construction}
 \begin{aligned}
 O(g)&=\mathcal W\wedge(\xi+c^\circ+g/P),\\
 Y&=(Y_*\vee Z(H_c))\wedge\mathcal W,\qquad
 K=\mathcal K(Y_*)=(Y\wedge Z(\gamma))\vee(Y\wedge O(g)).
 \end{aligned}
\end{equation}
If $c_0(Y_*)\leq\mathfrak B$, the fixed factor bounds give
$c_0(Y)\leq3\mathfrak B$ and $c_0(K)\leq8\mathfrak B$ by
subadditivity of $c_0$, since
$Y\wedge O(g)=Y\wedge(\xi+c^\circ+g/P)$.

\begin{prop}\label{cut:one}
Suppose $c_0(Y_*)\leq\mathfrak B$, $X_0\leq\mathcal W$,
$X_0\leq\xi'+c^\circ$ and $c(X_0)\leq A\mathfrak B$.
Put $Z_1=X_0\wedge Y$, $V_1=X_0\wedge K=Z_1\wedge K$,
$E=D_tR(X_0,Y_*)$ and $d'=D_tR(Z_1,K)$. Then
\begin{equation}\label{cut:step}
 \begin{aligned}
 D_t R(X_0,V_1)&\leq E+d',\\
 c(V_1)+(s_i-24)d'/P
 &\leq(4A+32+64/12)\mathfrak B+2H_c E/P .
 \end{aligned}
\end{equation}
\end{prop}
\begin{proof}
As $X_0\leq\mathcal W$ and $Y\geq Y_*\wedge\mathcal W$,
$D_t R(X_0,Y)\leq E$. Adding the loss of mean from $Z_1$ to $V_1$
proves the first inequality. The
\newref{WittVanishing/DigitHeight/DivisorPairing.lean\#L129}{slope inequality
for the inner product} bounds the gap for a pair $X,X'$ from below by
$(c'-c)R(X,X')$ when $X\leq\zeta'+c$ and
$(X\vee X')\wedge(\zeta'+c')\leq X'$.
Apply it first with $X=X_0,X'=Y,c=l,c'=l-H_c/(s'P)$.
Indeed $X_0\vee Y\leq\mathcal W$, so
$(X_0\vee Y)\wedge Z(H_c)\leq Y$.
Then use $X=Z_1,X'=K,c=l,c'=l-\gamma/(s'P)$, since
$Z_1\vee K\leq Y$ and $Y\wedge Z(\gamma)\leq K$.
The factor multiplying the change of threshold is
$(s'2^XW^4)\log t_0=s'D_t$, where $X$ in this factor is the
integer exponent of Section~\ref{sec:strategy}. Applying
\eqref{cut:gap} first without and then with $b_w$ gives
\begin{align*}
 c(Z_1)&\leq(2A+6)\mathfrak B+H_c E/P,\\
 c(V_1)+\operatorname{gap}b_w(\cdot,\xi)(Z_1,K)
       &\leq2c(Z_1)+16\mathfrak B+\gamma d'/P .
\end{align*}
For the numerator put $\nu=\log w$. We apply the
\newref{Foundations/Filtration/QuotientVolume.lean\#L124}{local slope
inequality for the divisor pairing} with source $Z_1$, target $K$,
upper bound $Y$, reference filtrations $\xi',\xi$, and shifts
$c^\circ,c^\circ+g/P$. Its two laws for the pairing are monotonicity of
differences and translation of the second variable by a constant.
They hold at each scale and
\newref{Foundations/Filtration/QuotientVolume.lean\#L159}{pass to the limit}.
The required inequalities are $Z_1\leq\xi'+c^\circ$,
$Z_1\vee K\leq Y$ and $Y\wedge(\xi+c^\circ+g/P)\leq K$.
Using \eqref{chain:output} to bound the excess at $Y$ yields
\[
 \frac{g\nu d'}{PD_t}\leq\operatorname{gap} b_w(\cdot,\xi)(Z_1,K)
              +c_0(Y)+d(Z_1,V_1)\sqrt{2\nu J_B}.
\]

Since $g>0$, we have
$Z_1\wedge(\xi+c^\circ)\leq Y\wedge(\xi+c^\circ+g/P)\leq K$,
hence $Z_1\wedge(\xi+c^\circ)\leq V_1$. Subtracting $c^\circ$ from both
$Z_1,V_1$ gives \eqref{cut:tail} with $A=\xi'$, $B'=\xi$.
Write $R_0=2^{16}h$ in the fixed range. By \eqref{cut:single},
$D_t\leq\nu\leq2D_t$ and $PR_0J_B=64\mathfrak B$,
\begin{align*}
 d(Z_1,V_1)\sqrt{2\nu J_B}
 &\leq \sqrt{8R_0d'J_B}+4h2^{-2000}\sqrt{D_tJ_B}\\
 &\leq 24d'/P+PR_0J_B/12+\mathfrak B .
\end{align*}
Here $2\sqrt{(24d'/P)(PR_0J_B/12)}=\sqrt{8R_0d'J_B}$.
The tail bound uses $(4h2^{-2000})^2 2^{X+1}J J_B<\mathfrak B^2$
in both rows. In the variable range take $R_0=W$, use
\eqref{chain:tail} and bound the distance term by
\[
 d'/(2P)+32PR_0J_B+32\sqrt{D_tJ_B}/J^2
 \leq d'/(2P)+32J/W^3+32W^{16}/J<d'/(2P)+\mathfrak B .
\]
In both cases cancel the numerator gap and use
$g\nu/D_t-\gamma\geq s_i$. The constant terms are bounded by
$(2(2A+6)+16+3+1+64/12)\mathfrak B$, proving \eqref{cut:step}.
\end{proof}

\subsection{Returning to the same relative rank}
Recall $a_0=2^{-18}/P$. For any $U,V$ we have
$2a_0R(U,V+a_0)\leq d(U,V)^2$. Indeed, by the
\srcref{Lib/ValuedLattice/RealFiltration/Metric.lean\#L209}{distance formula},
$d(U,V)^2/2$ is the integral over the plane of the nonnegative
\srcref{Lib/ValuedLattice/RealFiltration/Metric.lean\#L131}{gap between steps}.
On the strip $a-a_0<b<a$, its value is
\[
 \operatorname{rk}(U(a)\bmod V(b))
 \geq\operatorname{rk}(U(a)\bmod V(a-a_0)),
\]
since $V(b)\subseteq V(a-a_0)$. Integrating first in $b$ over
this strip and then in $a$ gives $a_0R(U,V+a_0)$ as a lower
bound. This inequality passes to the metric ultrapower. We also use
$R(U,W')\leq R(U,V)+R(V,W')$, since the loss from $U\wedge V$
to $U\wedge V\wedge W'$ is at most $R(V,W')$ by modularity.
In particular $R$ is increasing in the first variable and decreasing
in the second. Constant shifts preserve meets, joins and relative
means when applied to both arguments, by the
\srcref{Lib/ValuedLattice/RealFiltration/LimitLattice.lean\#L133}{termwise shift formula}.

For the first application we prove in Section~\ref{sec:graph}
the exact containments
\begin{equation}\label{cut:graphs}
 \mathcal T\leq\Gamma_0,\qquad \mathcal T\wedge K_1\leq Y_1,\qquad
 K_1=\mathcal K_1(\Gamma_0),\qquad K_2=\mathcal K_2(Y_1).
\end{equation}
Here $\mathcal K_i$ uses the thresholds of the $i$th intersection.
For trace words we use only $\mathcal T\leq\Gamma$ and $K=\mathcal K(\Gamma)$
from Section~\ref{sec:path}. These relations and the relative
means for the exact trees pass to the arithmetic cone by
Section~\ref{sec:law}. The witnesses are taken there.

Put $e_0=\mathfrak B/W^4$. For either input graph $U$ and its
witness tree $U^*$, \eqref{cut:dist} and $1/(2a_0)=2^{17}P$ give
$D_t R(U,U^*+a_0)\leq e_0$. For $b\geq0$ we have
$\mathcal K(U^*+b)\leq\mathcal K(U^*)+b$ by monotonicity in the
fixed factors. Since the input occurs twice, the metric inequality
gives $d(\mathcal K(U^*),\mathcal K(U))^2\leq2\mathcal E$.
Consequently
\[
 D_t R(\mathcal K(U^*+b),\mathcal K(U)+b+a_0)\leq2e_0.
\]

Take $X_0=\mathcal T$, $A=1$, $Y_*=\Gamma_0^*+a_0$ in
Proposition~\ref{cut:one}, using \eqref{cut:input}. Here $E\leq e_0$.
With $K_1'=\mathcal K_1(Y_*)$ retain $V=\mathcal T\wedge K_1'$.
Since $36+64/12+2/W^4<42$ and $c(V)\geq0$, we obtain
\begin{equation}\label{cut:first}
 c(V)\leq42\mathfrak B,\qquad
 D_tR(\mathcal T,V)\leq e_0+42P\mathfrak B/(s_1-24).
\end{equation}
For trace words take $\Gamma$ in place of $\Gamma_0$. As
$V\leq K_1'$, the return to $K+2a_0$ costs at most $2e_0$
after multiplication by $D_t$. Increasing the shift to $4a_0$
can only decrease the loss.

In the first application $V\leq \mathcal T$ gives both required upper
bounds on the next source and
\[
 V\wedge(K_1+2a_0)\leq(\mathcal T\wedge K_1)+2a_0\leq Y_1+2a_0 .
\]
Hence $D_tR(V,Y_1+2a_0)\leq D_tR(K_1',K_1+2a_0)\leq2e_0$.
The replacement of $Y_1$ by $Y_1^*$ adds at most $e_0$ on passing
to $Y_1^*+3a_0$. Use \eqref{cut:step} again with $X_0=V$,
$A=42$, $Y_*=Y_1^*+3a_0$ and $E\leq3e_0$.
Since $4\cdot42+32+64/12+6/W^4<206$, the new loss, including
the return to $K_2+4a_0$, is at most
$5e_0+206P\mathfrak B/(s_2-24)$. Adding \eqref{cut:first}
and using $6\leq10$ gives, with the constants of
Lemma~\ref{strategy:rank},
\begin{equation}\label{cut:final}
 D_tR(\mathcal T,K_2+4a_0)\leq C^*
 \quad\text{or}\quad D_tR(\mathcal T,K+4a_0)\leq C^*,
\end{equation}
respectively.
\section{Interpolation on a rational graph}\label{sec:graph}

The true rational coordinates can be too large for the ordinary height
estimate. We replace them by values of the same rational map on a grid.
The grid is fixed over $\mathbb Q$, before we choose the residue
characteristic. We begin with interpolation in a single Witt vector.

\subsection{A two-variable multiplicity estimate}
Work over an algebraically closed field $k$ of odd characteristic $p$.
For the two coordinates $x,y$ of a Witt vector of length two, give $x$
weight one and $y$ weight $p$. The order at a point is the least weight
of a term following Witt translation by that point.

We recall the factorization argument used here and below.
Over a field, division with remainder gives the greatest common
divisor as a linear combination, so every irreducible univariate
polynomial is prime. If $A$ has unique factorization, the product
of two primitive polynomials in $A[X]$ is primitive. Indeed modulo
each prime of $A$ the two reductions are nonzero and their product
is nonzero. Clearing the denominators of a factorization over
$\operatorname{Frac}(A)$ and removing the common divisor of the
coefficients in each factor thus gives a factorization of the
primitive part over $A$. Two proportional primitive polynomials
differ by a unit, by comparing the minimum exponent of each prime
in their coefficients. This proves existence and uniqueness by
induction on the number of variables. Inverting elements just
removes their prime factors from the list of nonunits, as seen
by clearing the denominators of any two factorizations.

\begin{lem}\label{graph:trapezoid}
Suppose a nonzero polynomial has weighted degree at most $pH\delta$
and $y$-degree at most $K\delta$, where $\delta>0$. Suppose also that
its order at each of $b$ points with distinct first coordinates is
at least $p\delta$. If $K=0$, then $b\leq H$. If $H\geq K\geq1$ and
$8bH/K\leq p^2$, then $b<2HK$.
\end{lem}

\begin{proof}
The first assertion is univariate interpolation. To prove the second
we consider an irreducible factor $V$ involving $y$, of weighted
degree $d$ and $y$-degree $e$. Put
\[
 D_x=\partial_x-x^{p-1}\partial_y,\qquad G=D_x V.
\]
The derivative of the carry polynomial for addition of a constant $a$
is $x^{p-1}-(x+a)^{p-1}$. Thus $D_x$ commutes with Witt translations.
Also $D_x^p$ is a derivation, and its values on $x,y$ are $0,1$,
respectively. Indeed in the Leibniz rule all intermediate binomial
coefficients vanish, and $D_x^py=-(p-1)!=1$ by pairing units
with their inverses modulo $p$. Hence $D_x^p=\partial_y$.
If $G=0$, both partial derivatives
of $V$ vanish, so $V$ is a $p$th power over the algebraically closed
field, contrary to irreducibility. The weights of $G$ are at
most $d-1$, so $V,G$ are coprime, and $\deg_y G\leq e$.

Let $T(M',N')$ have basis $x^iy^j$ for $i+pj\leq M'$ and $j\leq N'$.
When $M'\geq pN'$ its dimension is
\[
 A(M',N')=(M'+1)(N'+1)-pN'(N'+1)/2 .
\]
Take $N'\geq2e$ and then $M'$ sufficiently large.
The subspaces $VT(M'-d,N'-e)$ and $GT(M'-d+1,N'-e)$
intersect in $VGT(M'-2d+1,N'-2e)$. Indeed if $VP=GQ$, then
$V\mid Q$ and the two actual degrees of $V$ bound both degrees of $Q/V$.
The reverse inclusion only needs upper bounds for $G$. Taking the
dimension of the sum gives a codimension of
\[
 A(M',N')-A(M'-d,N'-e)-A(M'-d+1,N'-e)
 +A(M'-2d+1,N'-2e)=(2d-1)e-pe^2 .
\]
Each finite set of polynomials is contained in one such truncation,
so
\begin{equation}\label{graph:intersection}
 \dim k[x,y]/(V,G)\leq (2d-1)e-pe^2 .
\end{equation}

Write $s_i$ for the order of $V$ at point $i$. When $s_i\geq2$,
let $l_i$ be the dimension of the quotient by $V,G$ and the
$(2s_i-1)$st power of the maximal ideal there.
The map from $k[x,y]/(V,G)$ to the sum of the local quotients
is onto. Indeed for each $i$, the product
$\prod_{j\ne i,\ s_j\geq2}(x-x_j)^{2s_j-1}$ vanishes in the other
quotients and is invertible at $i$ by a finite geometric series,
since the constant term there is nonzero. Hence
$\sum l_i$ is bounded by \eqref{graph:intersection}.
Translate point $i$ to zero and put $y=z^p$, a free extension
with basis $1,z,\ldots,z^{p-1}$. The extended power of the maximal
ideal lies in $(x,z)^{2s_i-1}$. The ordinary orders of $V,G$ are now
at least $s_i,s_i-1$. Modulo terms of degree at least $2s_i-1$,
multiples of the two polynomials span a space of dimension at most
$\binom{s_i}2+\binom{s_i+1}2$. It follows that
\[
 pl_i\geq\binom{2s_i}2-\binom{s_i}2-\binom{s_i+1}2=s_i(s_i-1).
\]
For $S=\sum_i s_i$, Cauchy's inequality yields
$S^2\leq b(S+p((2d-1)e-pe^2))$.

Suppose $b\geq 2HK$. Put $h=H/K$, $A=d/\sqrt{2h}$ and
$C=pe\sqrt{h/2}$. Then
\begin{align*}
 (A+C)^2-p((2d-1)e-pe^2)&=(A-C)^2+p^2e^2+pe,\\
 \sqrt b(A+C)&\leq (A-C)^2/2+b/2+\sqrt{2bh}\,pe\\
 &\leq (A-C)^2/2+p^2/16+p^2e/2 .
\end{align*}
The positive root of the quadratic bound for $S$ is strictly less
than $\sqrt b(A+C)$. A linear factor in $x$ contributes at most one
to its sum of orders, and $1\leq\sqrt{b/(2h)}$.
Adding over the factors with multiplicities, if any factor involves $y$,
we obtain
\[
 bp\delta<\sqrt b\big(pH\delta/\sqrt{2h}
               +pK\delta\sqrt{h/2}\big)=p\delta\sqrt{2bHK},
\]
a contradiction. When all the factors involve only $x$ the first
assertion gives the contradiction.
\end{proof}
\subsection{A common parametrization of the two triples}
Use the first row of Section~\ref{sec:strategy}, with
$F_0=2^{55}$, $\beta=2^{35}F_0$, $\kappa=2^{44}$ and $B=64F_0$. Use five parameters $r,s',v',U,A'$.
Their values at the integer solution are
\[
 r=a/m,\quad s'=b/m,\quad v'=(v-b)/(u-a),\quad
 U=t_{\rm ar},\quad A'=A_* .
\]
Here $u<a$, $b<v$, so $v'<0$, and $A_*$ is the quotient in \eqref{tube:remainder}. Set
\begin{align*}
 h'&=1+r^2+(s')^2,\qquad d=rs'(1+(v')^2)-h'v',\\
 C'&=h'(s'+v'r)-2rs'(r+v's'),\qquad W_0=3rs'd,\\
 \mathfrak x&=\frac{h'}{W_0}(rd,s'd,d,rd+C',s'd+v'C').
\end{align*}
The first equation gives $3m=h'/(rs')$. Substitution of the ratios
$(r+x,s'+v'x)$ into the second equation gives $x(dx-C')=0$
after multiplication by $rs'$. The true increment $x=(u-a)/m$ is
nonzero, so $\mathfrak x$ recovers $(a,b,m,u,v)$. The two equations
hold identically on this parametrization.

Let $\Pi$ be the polynomial giving \eqref{strategy:product}, chosen at
the original point, and use $M_*=-M_x$ from \eqref{tube:factors}. Write
\[
 \mathfrak x_Z=\Pi(\mathfrak x),\qquad
 \mathfrak x_A=A',\qquad
 \mathfrak x_B=U^{2F_0}-A'\mathfrak x_m\Pi(\mathfrak x).
\]
In the list of rational coordinates put $T=1/U$ and
$Y_l=\mathfrak x_l/U^{c_l}$, using the exponents of
\eqref{tube:remainder}--\eqref{tube:weights}. Put
\[
 X=T^{F_0/2},\quad M'=Y_m,\qquad
 J_j=T^{F_0/2-c_j}Y_j\quad(j=a,u).
\]
For each of the two choices $Z^\flat=Y_Z$ or $T^{F_0/2}Y_Z$ form
the six rows
$\mathbf A=(X,M',J_a,J_u,Y_A,Z^\flat)$.
For $s_1=1$, five direction parameters $s_2,\ldots,s_6$,
and a radius $d_0'$ put
\begin{equation}\label{graph:incidence}
 C_s(\mathbf A)=\sum_{i=1}^6 s_i\mathbf A_i,\qquad
 R=d_0'C_s(\mathbf A).
\end{equation}
The symbol $s$ includes the choice of the sixth row. Its entries
in this formula are independent of the gains in
Section~\ref{sec:strategy}. We use $d$ for the radius below,
where the polynomial $d$ of the parametrization is no longer
needed separately. The true centre of $R$ is zero.

Here are the graph degree weights $\widehat c_l$ and original
denominator weights $c_l$. A full row supplies one block at each
depth, a short row just the first. Each weight is used on every
block of its row.
\begin{center}
\begin{tabular}{llll}
\toprule
Centre&Components&$\widehat c_l$&$c_l$\\
\midrule
$T$&both&$1$&$1$\\
$Y_l$ for $l=a,b,m,u,v,A,Z$&both&$2F_0$&$c_l$\\
$Y_B$&first&$2F_0$&$c_B$\\
$Y_\zeta=1+M_*(\mathfrak x)/U^B$&first&$B$&$B$\\
$R$&both&$2F_0$&$0$\\
\bottomrule
\end{tabular}
\end{center}
The first four entries give the eighteen blocks of $\mathcal O$.
Take $D_i=1$ on these blocks and $D_i=8$ on the two blocks of $R$.
The numerator $Y_\zeta$ forms its own group. The other group has
seventeen weights one and two weights $1/8$, of sum $69/4$.
Use the width table of Section~\ref{sec:law} and the speeds
in \eqref{law:speeds}. For $s_i=zh_i$ we have $s_ic_i\leq4$ and
$2^{-353}\leq s_i\leq1$ by Section~\ref{sec:law}.
The original numerator bounds in \eqref{chain:input} follow
from \eqref{tube:weights} and its definitions, including when the
remainder is zero. For the distinguished block use
$\log M_*(\mathbf x)<26L$ and $D_t>64L$, whence
$t_{\rm ar}^B+M_*(\mathbf x)<e^Jt_{\rm ar}^B$.

\subsection{Grids and the two intersections}
Use initial intervals of positive integers on the five axes
$(r,s',v',U,A')$, negating the third interval. Their lengths are
\[
 2^{195},\quad 2^{195},\quad 2^{195},\quad 2^{215},\quad 2^{157}.
\]
Use the same convention without negation for each direction
coordinate $s_2,\ldots,s_6$ with length $2^{146}$, for $d$
with length $2^{150}$, and for a separate variable $z'$ with
length $2^{148}$. Both $W_0$ and $U$ are positive on the grid
and at the true parameters, since $r,s'>0$ and $v'<0$.
Choose the residue characteristic after these finite lists and
the true parameters, excluding all divisors of the denominators,
of the nonzero values of $W_0,U$ and of the integers specified
in Section~\ref{sec:tube}. All rational operations then take
place in the ring of length-two Witt vectors. In particular
$Y_A,Y_Z$ have their actual second components even though the
ring used for the two integral dependence conditions has only
their first components. The two extra variables are adjoined
after taking homogeneous components there.
A rational centre $n/q$ is represented by $nq^{-1}\bmod p^2$.
Write $\pi$ for the prescribed point. For the residue filtrations
subtract $\pi$ by Witt subtraction, including both components in
each full row.

For the arithmetic heights the integer pairs are taken before
this subtraction. Every grid parameter has absolute value below
$P^8$. The five coordinate numerators with common denominator
$W_0$, and $W_0$ itself, have degree at most ten and coefficient
sum in absolute value at most $2^{10}$ by the displayed
parametrization. Their evaluations have absolute value below
$2^{b_0}$ with $b_0=10(8\rho+2)+12$. Substitution into a
polynomial of degree $d'$ and absolute coefficient sum $2^{b'}$
gives numerator and denominator of absolute value at most
$2^{b'+d'b_0}$ after clearing $W_0^{d'}$.
Use $(d',b')=(17D_*,49D_*)$ and $(25,100)$ as upper bounds
for $\Pi,M_*$ by \eqref{tube:pi} and \eqref{tube:factors}.
For the remainder allow one further factor of $W_0$ in the
denominator and degree $2F_0$ in $U$ in the numerator.
In \eqref{graph:incidence} use a common denominator
$W_0^{17D_*+1}U^{2F_0}$, since $c_A,c_m,F_0/2+c_Z\leq2F_0$.
Thus allowing for six summands, two scalar multipliers, $A'$,
and all powers of $U$, the binary logarithms of all nonzero
numerators and denominators are bounded above by
\[
 (17D_*+26)b_0+49D_*+100+(2B+3)8\rho+4<P^7 .
\]
The same bound holds for natural logarithms. No intermediate
centre in the interpolation will be charged a height.

Fix a real level $t'$ and use physical units in this and the
following subsections. Write
\[
 X_i(\chi_i)=x_i(\chi_i)-\sigma(\alpha_i+u_i^{\rm mov}t'),\qquad
 Y_i=y_i-\sigma(\beta_i+v_i t')
\]
with $x_i,y_i$ now as in \eqref{law:readings}. Require $Y_i\geq0$
on every block, giving the window $\mathcal W(t')$.
For a centre $\chi$, the distribution with relaxations $c_I$ is
the part of this window satisfying
$\sum_{i\in I}\lambda_i X_i(\chi_i)\geq-c_I\Delta$ for both
groups, as in \eqref{cut:averages}. Thus the true input $\mathcal T(t')$
has centre zero and both relaxations zero.

Set $K_+=N/(\kappa\beta)=2^{37}$ and $K_R=2N/F_0=2^{117}$.
Let each graph include the join of the following two steps
within the window, where $l(i)$ is the row of $i$.
\begin{equation}\label{graph:heavy}
 \sum_i\widehat c_{l(i)}Y_i\geq7N\Delta,\qquad
 \sum_{i:\,j(i)=2}Y_i\geq K_+\Delta .
\end{equation}
To these add the distributions at every point of the five-axis
grid, using the following choices of $R$ before translation,
with the relaxations specified for the weighted sums.
\begin{center}
\begin{tabular}{llll}
\toprule
Graph&$R$&Numerator&Other group\\
\midrule
$\Gamma_0$&$0$&$5+1/64$&$5+19/64$\\
$\Gamma_{s,d}$&$d C_s(\mathbf A)$&$5+1/64$&$7+19/64$\\
$\Gamma_+$&all independent $z'$&$5+1/64$&$9+19/64$\\
\bottomrule
\end{tabular}
\end{center}
Let $\Omega$ be the join, within the same window, of
$Y_{R,0}+Y_{R,1}\geq K_R\Delta$ and $Y_{R,1}\geq K_+\Delta$,
where $Y_{R,0},Y_{R,1}$ are the two second-column readings of $R$.
In these upper steps we use $Y(q,c)$ of \eqref{cut:averages} with
the displayed coefficients and thresholds in units of $\Delta$.
In particular all $c/(Ps_q)$ are below one. For the first step
in \eqref{graph:heavy} use $s_q\geq B$ from the numerator,
for either second-degree step use $s_q\geq .71\cdot2^{-84}$
from $R$, and for the first step of $\Omega$ use $s_q\geq2^{-4}$.
The two group shifts $c_I/(Pm_I)$ are below one as well.

Use the operations $\mathcal K_i$ of \eqref{cut:construction},
with thresholds to be chosen in Section~\ref{sec:polar}. Put
\begin{equation}\label{graph:cuts}
 \begin{aligned}
 K_1&=\mathcal K_1(\Gamma_0),\qquad K_1^+=\mathcal K_1(\Gamma_+),\\
 U_s&=\Omega\vee\bigvee_d(K_1^+\wedge\Gamma_{s,d}),\qquad
 Y_1=\bigwedge_s U_s,\qquad K_2=\mathcal K_2(Y_1).
 \end{aligned}
\end{equation}
All directions in both families enter the meet. For later use the
right side of \eqref{pair:grid} divided by $\Delta$ is at most
\[
 14+20/64+2(101/100)\cdot20+20/256<55<62 .
\]
This applies to all three graph grids. In particular an order
$62\Delta$ in the original eighteen blocks suffices at every
choice of $R$ if it comes from a factor independent of $R$.
The other factors have nonnegative order. For the degree tests
the losses in units of $\Delta$ are at most
\[
 4(2+2F_0(15+16)+B)<N,\quad 4(8+8)=64,\quad
 4(1+(2+30F_0)/B)<6
\]
for the two steps of \eqref{graph:heavy} and the original
denominator, respectively. For $\Omega$ they are $64$ and $32$.
These follow by summing the weights times $4D_i$ as in
Section~\ref{pair:subdivide}.

\subsection{Simultaneous interpolation on the five axes}
We first prove a containment for $R=0$, and also for
$R=dC_s(\mathbf A)$ with fixed $s,d$. Use the centre given by
the true five parameters in each case. Start with the distribution
at that centre, with relaxations zero on both groups for $R=0$,
and zero and two, respectively, in the other case. Intersect it
with the individual steps $X_i(\chi_i)\geq-M$ at this centre.
We claim that this truncated source lies in the corresponding
graph $\Gamma_0$ or $\Gamma_{s,d}$.

Let $a'$ denote this source centre and let $b'$ vary independently
over the rows. For a vector $v$ in the truncated source and a
linear functional $\ell$ vanishing on the target graph consider
\[
 F(b')=\ell\left(\prod_i^{\rm ord}
 \big(\mathcal T_i(b')\mathcal T_i(a')^{-1}\big)v\right).
\]
Each factor reads the row of its block. Expand at zero and,
separately, at each grid centre in Witt increments. The expansions
represent the same polynomial by the translation rule of
Section~\ref{sec:pair}, since they agree on all points over the
infinite field. In each expansion insert the sum of grade projections
at the expansion centre immediately after each block, using the
same integer representative at both depths. By \eqref{eq:graded}
a nonzero term has monomial weight $e_i\leq k_i$ in the factor at
block $i$ of output grade $k_i$. The output has $Y_i\geq k_i$,
including at grade zero by the input window. All other blocks
preserve this step. In the expansion at zero, \eqref{graph:heavy}
therefore gives
\[
 \deg_{\widehat c} F<7N\Delta,\qquad
 \deg_{\rm second}F<K_+\Delta.
\]
Indeed a power of a second component can occur only in a block
of depth two and contributes its full exponent to $e_i$.
A terminal grade in any expansion is killed by the first step
since $R_*/\Delta=p/\Delta_0>7N$.

At a grid centre take any term with $\sum_i e_i<5\Delta$.
Use Section~\ref{pair:subdivide} on the source in its own
shear. Reading the lower endpoints costs at most $\Delta'$
per block. The projected movement costs $e_i+\Delta'$ there.
Thus the extra loss in group $I$ is less than
$(5+2|I|/256)\Delta$, covered by the table. The functional
kills each such term, so $F$ has order at least $5\Delta$
in the joint row increments at every grid centre.

\emph{Pullback and degrees.}
Use weights $(1/p,1)$ on each input axis. Witt addition preserves
the indicated lower bounds $1/p,1$ on the two components of an
increment because the carry is homogeneous of first degree $p$
in total. A product of a fixed vector by an increment has first
component a scalar multiple of its first component and second
component a linear combination of its second component and the
$p$th power of its first. For the difference of two products
expand by distributivity, and for units use
$X^{-1}-Y^{-1}=X^{-1}(Y-X)Y^{-1}$. These identities apply to
power series in the increments at a grid point since the
denominators there are units. Thus substitution in $F$ preserves
the lower bound $5\Delta$ on joint order. This uses Witt differences
both for the translation by $\pi$ and for the grid expansions.

For the five input axes in order put
\[
 (L_i)=(2^{-22},2^{-22},2^{-22},1,1/(2F_0)).
\]
Each unshifted centre is represented by a polynomial numerator
$n$ over $D=W_0^qU^{q'}$. In each of the first three variables
$q,\deg_i n\leq L_i\widehat c_l$, since
$10(17D_*+1)<2^{-22}2F_0$ and $10\cdot25<2^{-22}B$.
For $T$ use $q=0$. In $U$ we have
$q',\deg_U n\leq\widehat c_l$ by the denominators above,
using $U^{c_B}$ for $Y_B$, whose numerator contains $U^{2F_0}$.
In $A'$ the only varying rows are $Y_A,Y_B,R$ and the dependence
is at most linear. The degree of $W_0$ in each of its variables
is at most six.

Return to input weights $(1,p)$ for degree calculations.
The Witt components of an integer polynomial of degree $d_i'$
in one axis have weighted degrees at most $d_i',pd_i'$ in it.
This follows by evaluating the individual monomials, using the
product rule and then the degree $p$ of the carry. The second
component is jointly affine in all input second components.
For a quotient use
\[
 (n/D)_0=n_0/D_0,\qquad
 (n/D)_1=n_1/D_0^p-n_0^pD_1/D_0^{2p}.
\]
After subtracting a constant Witt centre the same denominators
$D_0,D_0^{2p}$ suffice, since the carry has degree less than $p$
in the variable first component. Put $c=L_i\widehat c_l$.
On each of the first three axes the two numerator degrees are at
most $6c,12pc$, on $U$ they are at most $c,2pc$, and on $A'$
they are at most $c,pc$ with denominator independent of $A'$.
Joint affinity in the second components is preserved.

Thus multiplying the pullback by
\[
 W_{0,0}^{14pL_1N\Delta} U_0^{14pN\Delta},
\]
where $W_{0,0}$ denotes the first component of $W_0$, clears
all denominators. Indeed the total power of $W_{0,0}$ required
in a monomial is at most $2pL_1$ times its graph degree,
and the analogous factor for $U_0$ is $2p$.
The numerator and the remaining powers of the denominators
together give weighted degree below $pH_i\Delta$ on axis $i$,
where
\[
 H_i=192L_iN\ (i\leq3),\qquad H_4=32N,\qquad
 H_5=8N/(2F_0).
\]
The respective coefficients before rounding up are at most
$(12+12)7$, $(2+2)7$ and $7$. The second degree on any axis
remains below $K_+\Delta$. The clearing factor is a unit at
all grid and target points.

At every grid tuple this one polynomial has joint order at least
$5p\Delta$. Fix the grid points of four axes and one increment
monomial of weight below $p\Delta$ on each of them. Its coefficient,
as a polynomial on the remaining axis, has order at least
$p\Delta$ at every grid value there. Its two degree bounds persist
since the four substitutions do not involve this axis.
For the first three axes, $U$ and $A'$ the ratios $2H_i K_+/b_i$
with $b_i$ the grid lengths are respectively $3/4,1/2,1/2$,
with $H_i\geq K_+\geq1$ and $8b_i H_i/K_+\leq 2^{357}<p^2$.
The first coordinates are distinct modulo $p$. By
Lemma~\ref{graph:trapezoid} with $\delta=\Delta$ the coefficient
vanishes identically. Thus all four-axis coefficients of the
specified weights vanish for every value of the released axis.
Now fix three such increments, release the next axis by the same
lemma, and continue. This proves that the cleared polynomial
vanishes identically. At the true parameters the translation
product is the identity, so $\ell(v)=0$. Linear separation gives
the claimed containment. For $R=0$ removal of the source cutoffs
by Section~\ref{pair:subdivide} proves $\mathcal T\leq\Gamma_0$.

\subsection{The incidence row and the first intersection}
Continue at a fixed real level, suppressing this level in the
notation. For each grid point $g$ in $\Gamma_0$ write $D_g$
for its distribution and $D_{g,M}$ for the truncation imposing
$X_i(\chi_i^g)\geq-M$ in its own shear. Replace only these
distributions by their truncations, keeping the two upper
steps, to form $\Gamma_{0,M}$. Truncate the true input in its
own shear to $\mathcal T^{(M)}$, and put
\[
 K_{1,M}=\mathcal K_1(\Gamma_{0,M}),\qquad
 A_M=\mathcal T^{(M)}\cap K_{1,M}.
\]
Fix $s$ including its family and a nonzero grid radius $d$.
Let $\mathbf A_*$ denote the six rows at the true parameters
and put $w'=d C_s(\mathbf A_*)$ in the Witt ring.
Consider the ordered product for just the two blocks of $R$,
moving from zero to a variable row. At $w'$ expand in increments,
inserting projections immediately after each block at the same
integer representative of $w'$. Fix any one projected product
$C$ of total increment weight below $8\Delta$ before choosing
a vector or a grid point.

When just these blocks move, a projected product of weight
below $b\Delta$ costs at most
$(b/8+21/256)\Delta$ in the second group. Indeed subdivide
its nineteen first readings in the source shear as above.
Each subdivision costs at most $\Delta'$ and only the two
moving blocks incur the additional $\Delta'$ in
\eqref{eq:graded}. The increment weights have multiplier $1/8$.
The singleton is unchanged, and every second-column step is
preserved. A terminal grade is absorbed by \eqref{graph:heavy}.
For $C$ the cost is below $2\Delta$. In the nonterminal case
the output of $\mathcal T^{(M)}$ still has a common first-reading lower
bound $-M-9\Delta$ at the true parameters with $R=w'$.
The five-axis containment just proved therefore gives
\[
 C\mathcal T^{(M)}\subseteq\Gamma_{s,d}.
\]

For $D_{g,M}$ the same operation retains the grid values of
all the original rows and moves $R$ to $w'$. In the nonterminal
case the resulting distribution still has the lower bound
$-M-9\Delta$. Hold the original rows fixed and now use an
independent Witt variable $z'$ for $R$. For a vector $v$ of
this intermediate distribution and a functional $\ell$ vanishing
on $\Gamma_+$ form
\[
 F_v(z')=\ell\left(\prod_{i\in R}^{\rm ord}
    \big(\mathcal T_i(z')\mathcal T_i(w')^{-1}\big)v\right).
\]
In the expansion at zero, \eqref{graph:heavy} bounds the ordinary
degree in weights $(1/p,1)$ by $7N\Delta/(2F_0)$ and the second
degree by $K_+\Delta$. Indeed both moving blocks have weight
$2F_0$ and all other second-column readings are nonnegative.
At each of the $2^{148}$ integer grid centres, insert the
projections there. Terms of weight below $16\Delta$ incur an
additional loss below $(2+21/256)\Delta$, so the two losses
together are below $4\Delta$. The relaxations of $\Gamma_+$
therefore suffice, and the terminal terms vanish as well.
Lemma~\ref{graph:trapezoid} applies with
\[
 \delta=16\Delta,\qquad H=7N/(32F_0),\qquad K=K_+/16,
 \qquad 2HK=7\cdot2^{145}<2^{148}.
\]
Here $H\geq K\geq1$ and $8\cdot2^{148}H/K\leq2^{232}<p^2$.
Thus $F_v$ vanishes identically. Evaluating at $w'$ proves
$CD_{g,M}\subseteq\Gamma_+$ for every $g$.

The two upper steps of $\Gamma_0$ are preserved by $C$. Indeed
all the second-column flags are split, as are their positive
linear combinations by
\srcref{Lib/CatZero/Opposite.lean\#L106}{addition of split flags}.
The same argument applies to $Z(H_c),Z(\gamma),\mathcal W$
and $O(g)$, the last using only the window and a centre of the
distinguished block. Applying
$C(U+V)=CU+CV$ and $C(U\cap V)\subseteq CU\cap CV$ successively
to \eqref{cut:construction} gives
\begin{equation}\label{graph:move}
 CK_{1,M}\subseteq K_1^+,\qquad
 CA_M\subseteq K_1^+\cap\Gamma_{s,d}.
\end{equation}
This uses the same operator on both inputs of the intersection,
allowing separate subdivisions on each original distribution.

For $v\in A_M$ and a functional annihilating $U_s$, use the
two-block product from zero to the variable $R$. Expansion at
zero now gives degrees at most $K_R\Delta,K_+\Delta$ by
$\Omega$. Substitute $R=D C_s(\mathbf A_*)$ for a variable Witt
radius $D$. Multiplication by a fixed vector $c=(c_0,c_1)$
sends $(D_0,D_1)$ to
$(c_0D_0,c_0^pD_1+c_1D_0^p)$, also on increments, so preserves
both degree bounds and all lower bounds on order, even if $c_0=0$.
At each radius $d$, \eqref{graph:move} kills all terms of
weight below $8\Delta$. Use Lemma~\ref{graph:trapezoid} with
\[
 \delta=8\Delta,\qquad H=K_R/8,\quad K=K_+/8,\quad
 2HK=2^{149}<2^{150},\qquad 8\cdot2^{150}H/K=2^{233}<p^2 .
\]
It gives zero also at $D=0$, proving $A_M\subseteq U_s$.

For nested subspaces, meeting or joining with a fixed subspace
does not increase the dimension difference, by modularity.
The input occurs twice in $\mathcal K_1$, so
\[
 0\leq\dim(\mathcal T\cap K_1)-\dim A_M
 \leq\dim \mathcal T-\dim \mathcal T^{(M)}+
      2\sum_g(\dim D_g-\dim D_{g,M})\longrightarrow0 .
\]
The grid is finite at the fixed stage. Since
$A_M\subseteq(\mathcal T\cap K_1)\cap U_s$, faithfulness of dimension
gives $\mathcal T\cap K_1\subseteq U_s$. Intersecting over both
families and all directions proves $\mathcal T\wedge K_1\leq Y_1$
at every real level, as required in \eqref{cut:graphs}.

Finally the five-axis grid has $G_0=2^{957}$ points. There
are $2\cdot2^{730}$ choices of direction including the family.
At each radius the two occurrences of $\Gamma_+$ contribute
$2\cdot2^{148}G_0$ distributions and $\Gamma_{s,d}$ contributes
$G_0$. The two upper steps per graph and the fixed factors
in \eqref{cut:construction} add fewer than $256$ leaves.
Counting $\Omega$ as two more per direction, the number of
leaves for the two input trees is at most
\[
 G_0+2+2\cdot2^{730}
 \big(2+2^{150}((2\cdot2^{148}+1)G_0+256)\big)<2^{1988}<2^{H_g}.
\]
These trees depend on the fixed class and apply at every time.
\section{Integral dependence at the common solution}\label{sec:tube}

The two equations with common maximum give two quadratic
parametrizations with the same discriminant. We need one choice of
its square root for a whole family of auxiliary polynomials. We first
specify the integers which enter the graph, then the ideals in a
polynomial ring, and finally the estimates at all real valuations of
that ring. All choices of test spaces will precede the choice of a
valuation.

\subsection{Integers attached to the solution}

We use the notation of Section~\ref{sec:descent} and the parameters
\[
 D_*=2^{26},\quad F_0=8D_*^2=2^{55},\quad S=2^{35},\quad
 k=S/64,\quad \beta=F_0 S,\quad B=\beta/k .
\]
We assume \(\log_2 L>8986\). Since \(jj'\le m\) for
\((j,j')=(a,b),(u,v)\), we have \(0\le A_i\le 1/2\).
We use exactly the selections in \eqref{strategy:select}.
In particular a selected fraction \(r'/q\in[0,1/2]\) in lowest terms
satisfies one of the following conditions.
\begin{equation}\label{tube:selection}
\begin{aligned}
  |A_i-r'/q|&<.45/D_*^2, & q&\le D_*,\\
  |A_i-r'/q|&<1/D_*^2, & q&\le 1024 .
\end{aligned}
\end{equation}
There is at most one fraction in each row on a given side. When both
rows apply, the fractions agree, since
\(.45/D_*^2+1/D_*^2<1/(1024D_*)\).
Write \(C_i,\widehat C_i\) for the corresponding ancestors in
tripled coordinates. Thus \(r'=0\) gives \(3j_i\). Otherwise we
start with weights \(r',q-r'\) on \(3j_i,3j'_i\), replace the
largest coordinate \(W\) by \(XY-W\) for the retained pair
\(X,Y\), and subtract the smaller weight from the larger. When the
weights reach \(1,1\) we perform the final exchange, whose output is
the ancestor.

For \(E=|q\log(3j_i)-r'L|\) the respective bounds
\[
 E\le .45L/D_*+2D_*,
 \qquad E\le qL/D_*^2+2q
\]
give \(L>2.1q(E+4q^2)\) in both rows.
Thus Lemma~\ref{descent:integer} applies to each selected fraction,
including \(r'=0\).

Let \(\mathcal I_e\) consist of the sides selected by the second
row, with denominators \(\widehat q_i\). Define
\[
 \mathcal E_q(C)=C(C^2-4)\big(C^{2q}-(C^2-4)^q\big),\qquad
 \Pi=\Pi_*\prod_{i\in\mathcal I_e}\mathcal E_{\widehat q_i}(\widehat C_i),
\]
where \(\Pi_*=(C_1C_2)^8\) when both first selections exist and
\(\Pi_*=1\) otherwise. For \(\mathbf x=(a,b,m,u,v)\),
the integer in \eqref{strategy:product} is \(Z=\Pi(\mathbf x)\). Each factor is a positive integer. From
Lemma~\ref{descent:integer} we obtain
\begin{equation}\label{tube:pi}
  \log Z<1.083\cdot10^{-7}L<L/64,\qquad \deg\Pi<17D_*,\qquad \log_2\|\Pi\|_1<49D_* .
\end{equation}
Indeed the main factor costs at most
\(16(.45L/D_*+2D_*+4D_*^2)\) in its logarithm.
For \(q_0=1024\) the other factors cost at most
\(2(2q_0+3)(q_0 L/D_*^2+2q_0+4q_0^2)\).
They add at most \(2q_0(2q_0+3)\) in degree and
\(2(2q_0+3)(3q_0+3)\) in the binary logarithm of the coefficient sum.

Define the following integer polynomials, also used on the graph.
\begin{equation}\label{tube:factors}
\begin{aligned}
 D_m&=9m^2-4, & N_j&=j^2+(j')^2-3mjj', & f_j&=N_j+m^2,\\
 D'&=mD_mN_aN_u, & D_e&=au\Delta_+\Delta_-, & M_x&=D'D_eD_w,\\
 \Delta_\pm&=(a\pm u)^2+(b\pm v)^2-3m(a\pm u)(b\pm v),\\
 D_w&=\prod_{j=a,u}\big(9j^2m^2-4(j^2+m^2)\big).
\end{aligned}
\end{equation}
At \(\mathbf x\) we have \(N_j=-m^2\), and \(u<a,\ b<v\)
give \(\Delta_->0,\ \Delta_+=-4m^2-\Delta_-<0\). The factors
of \(D_w\) are \((3jm-2j')^2\ge m^2\). Hence
\(M_*=-M_x\) is positive there. We use the same symbol \(M_*\)
for the polynomial and its integer value when the argument is clear.
The degrees of \(D',D_e,D_w\) are at most \(9,8,8\), and
\(\|M_*\|_1\le13\cdot 5^2\cdot20^2\cdot17^2<2^{100}\).
This gives \(\log M_*(\mathbf x)<26L\).

Take \(J=2^{-3963}L\), and apply \eqref{chain:moduli}--\eqref{chain:gcd}
with \(M_*(\mathbf x)\) as the positive integer. The resulting \(t_0\)
satisfies \((t_0,M_*(\mathbf x))=1\) and gives
\begin{equation}\label{tube:ar}
 t_{\rm ar}=t_0^{2^{3908}W^4},\quad
 f=\log_{t_{\rm ar}}m\in(F_0-1,F_0-.99),\quad
 64L<\log(t_{\rm ar}^B)<1.01\cdot64L.
\end{equation}

Put \(J_*=2F_0\) and \(\mu=\log_{t_{\rm ar}} Z\).
Use the quotient and remainder
\begin{equation}\label{tube:remainder}
 t_{\rm ar}^{J_*}=A_*mZ+B_*,\qquad 0\le B_*<mZ.
\end{equation}
Use \(x_l=l\) for \(l=a,b,m,u,v\), and let
\(x_Z=Z,\ x_A=A_*,\ x_B=B_*\).
For each of the five integers and for \(Z\), set
\(c_l=\max(1,\lceil\log_{t_{\rm ar}}x_l\rceil)\).
For the quotient and remainder use
\(c_A=J_*-\lfloor f+\mu\rfloor,\ c_B=\lceil f+\mu\rceil\).
All weights are positive by \eqref{tube:pi}, and
\(x_l\le t_{\rm ar}^{c_l}\) in every case. The original five
weights are at most \(F_0\), and the other weights at most \(2F_0\).
We use an extra variable indexed by \(U\) with \(x_U=t_{\rm ar}\)
and \(c_U=1\).
The inequalities \(m/3\le jj'\le m\), \(j\le j'\) imply
\(c_j\le F_0/2\le c_{j'}\), since
\(\log_{t_{\rm ar}}j'\ge(f-\log_{t_{\rm ar}}3)/2>F_0/2-1\).
By \eqref{tube:pi} and \(64L<\log(t_{\rm ar}^{64F_0})\),
\(\mu<F_0/64\).
Using \(\mu\le c_Z\le\mu+1\) in the floor formula gives
\begin{equation}\label{tube:weights}
 \begin{gathered}
 c_m=F_0,\quad F_0/2<c_A\le F_0+1,\quad c_B\ge F_0,\quad
 c_Z<F_0/64+1,\\
                 F_0<c_A+c_Z<F_0+3 .
 \end{gathered}
\end{equation}
These bounds include \(Z=1\) and \(B_*=0\).

\subsection{The polynomial ring and the equations of the graph}

Fix \(p>(256P)^{280}n!\) after all the rational sampling points are
specified. We omit the finitely many primes dividing any required
denominator, any required nonzero difference, or
\[
 t_{\rm ar}M_*(\mathbf x)\big(t_{\rm ar}^B+M_*(\mathbf x)\big).
\]
Work over \(K=\overline{\F}_p\). The polynomial ring \(\mathcal R\)
has the following independent variables, with the three indicated
degrees. A dash means there is no such variable.
\[
 \begin{array}{c|cc}
  &\text{component }0&\text{component }1\\ \hline
 T&(1/p,0,0)&(1,0,1)\\
 Y_l\ (l=a,b,m,u,v)&(c_l/p,1/p,0)&(c_l,1,1)\\
 Y_l\ (l=Z,A,B)&(c_l/p,1/p,0)&-\\
 Y_U&(1/p,0,0)&-\\
 Y_\zeta&(B/p,0,0)&-
 \end{array}
 \qquad \deg V=(0,1/p,0),\quad \deg B_+=(0,0,1/p).
\]
We use \(\bar T=T_0^p\) and the Witt laws of Section~\ref{sec:pair}.
For \(x_0\)
invertible, write \(\partial x=x_1/x_0^p\). In particular
\(\partial(xy)=\partial x+\partial y\).

In the fraction field set
\[
 \widetilde T=(T_0,T_1/B_+^p),\qquad
 \widetilde Y_l=(Y_{l,0}/V,Y_{l,1}/(VB_+)^p),\qquad
 y_l=\widetilde Y_l/\widetilde T^{c_l},\qquad U_0=Y_{U,0}/T_0 .
\]
For \(l=Z,A,B\) we take only the first component. All components
of \(y_l\) have three degrees zero. In particular
\[
 (y_l)_1=\frac{T_0^pY_{l,1}-c_lT_1Y_{l,0}^p}
                    {(VB_+)^p T_0^{p(c_l+1)}} .
\]
Set \(\mathfrak D_b=\widetilde T^B M_*(y)\),
\(\mathfrak D=\mathfrak D_b^k\), and
\begin{equation}\label{tube:hom}
\begin{aligned}
 \delta_b&=(\mathfrak D_b)_0^p V^{pS/k},&
 \upsilon_b&=Y_{U,0}^{pB}V^{pS/k},&
 \zeta_b&=Y_{\zeta,0}^p V^{pS/k},\\
 \delta&=\delta_b^k,&\upsilon&=\upsilon_b^k .
\end{aligned}
\end{equation}
The three entries in the first row belong to \(\mathcal R\), of
degrees \((B,S/k,0)\). In fact \(\delta_b\) is divisible by
\(\bar T^{39F_0}V^{39p}\), since \(M_*\) has degree at most 25.
Consequently \(\delta\) is divisible by
\(\bar T^{39\beta/64}V^{39pS/64}\). On the graph with
\(V=B_+=Y_{U,0}=1\), the equation
\(Y_{\zeta,0}=Y_{U,0}^B+(\mathfrak D_b)_0\) gives
\(\zeta_b=\upsilon_b+\delta_b\). We keep all three entries
before taking powers. Throughout, powers such as \(\delta^{1/8}\)
are integer powers of \(\delta_b\).

Consider the two Witt equations \(f_j(y)\) for \(j=a,u\) and
the two scalar equations
\[
 f_c=U_0^{J_*}-(y_Ay_my_Z+y_B)_0,\qquad
 f_Z=y_{Z,0}-\Pi(y_0).
\]
Here \(y_0\) denotes the five normalized first components.
Write \(E\) for any of these equations. In the scalar case write
\(E_0=E\) and omit every generator requiring \(E_1\). Define the ideal \(\mathfrak v_0\) by the five
generators obtained from \(f_a,f_u,f_c\) as follows.
\begin{equation}\label{tube:old}
 (T_0^{8F_0}V^4 E_0)^{pk},\qquad
 (T_0^{8pF_0}V^{4p}B_+^p E_1)^k .
\end{equation}
Their respective degrees are \((8kF_0,4k,0)\) and
\((8kF_0,4k,k)\). We also need the ideal \(\mathcal B\) with
six generators, from all four equations, given by
\begin{equation}\label{tube:all}
 V^{pS}B_+^{2p}(\mathfrak D E)_0^p,\qquad
 V^{pS}B_+^{2p}(\mathfrak D E)_1 .
\end{equation}
These have degrees \((\beta,S,2)\).

To see polynomiality in \eqref{tube:old}, the first component of
each monomial uses at most three \(y\)'s and denominator at most
\(T_0^{6F_0}V^3\). The second component uses the corresponding
\(p\)-fold degree and at most one variable of index \(1\), at a
further cost \(T_0^p B_+^p\). In \eqref{tube:all}, the exponent
\(\beta\) pays for all negative powers of \(\widetilde T\) term by
term in \(\mathfrak D E\), since \(25k+17D_*+6<S\).
The Witt carry is homogeneous of degree \(p\) in first components.
Thus \(V^{pS}B_+^{2p}\) also clears the remaining denominators.

On the graph of Section~\ref{sec:graph}, after setting
\(V=B_+=Y_{U,0}=1\), the two original equations hold in both
components. They follow by reducing the rational identities in
\(W_2(\F_p)\), where the denominators are units. The two scalar
equations hold by the definitions of the graph coordinates.
At any of these centres use Witt translation by increments with
orders \(1/p,1\) in components \(0,1\). Such lower bounds for
orders are preserved by addition of increments and multiplication
by regular Witt vectors, by the formulas for the carry and the
product. The identity
\(x^{-1}-y^{-1}=x^{-1}(y-x)y^{-1}\) gives the corresponding
assertion for units. Applying this to the Witt difference from the
value zero at the centre proves that the graph orders of
\eqref{tube:old} and \eqref{tube:all} are at least \(k\) and
one, respectively.

\subsection{The spaces tested at the two roots}\label{tube:spaces}

In computations with Witt vectors, \(m,j,j'\) will now denote
\(y_m,y_j,y_{j'}\). Adjoin a square root \(H\) of \(D_m\) and put
\begin{equation}\label{tube:torus}
 z=(3m+H)/2,\qquad s_i=(j_i z-j'_i)/m,\qquad
 X=(z,s_1,s_2),\qquad \mathbf Z_X=(\partial X_l)_{l=z,1,2}.
\end{equation}
We have \(H_0^2=D_{m,0}\) and \(H_1=D_{m,1}/(2H_0^p)\).
The identities
\[
 z^{-1}=(3m-H)/2,\qquad Q=z+z^{-1}=3m,\qquad
 H=z-z^{-1},\qquad
 s_i^{-1}=\frac{j'_i-j_i/z}{m V_i},\qquad V_i=-N_{j_i}/m^2
\]
hold before imposing the equations.

For defining the spaces only, use \(X=(z,s_1,s_2)\) as independent
Laurent variables, with \(Q=z+z^{-1}, H=z-z^{-1}\). The polynomials
are affine in the three additional variables \(\mathbf Z\),
\[
 \Phi(X,\mathbf Z)=R_0(X)+J_z(X)Z_z+J_1(X)Z_1+J_2(X)Z_2 .
\]
For every Laurent monomial \(z^l s_1^i s_2^j\) in these four
coefficients impose
\[
 |l+A_1 i+A_2 j|\le(c+\epsilon')p,\qquad
 |i|+|j|\le
 \begin{cases}
 cp&(\rho=2),\\
 (c+2)p&(\rho=1).
 \end{cases}
\]
Use the following orders \(s\) at eight centres and cutoffs \(l_0\)
for translation.
\begin{equation}\label{tube:probes}
\begin{array}{c|r|c|c|c}
 \rho&c&\epsilon'&s&l_0\\ \hline
 2&19&0&19p+\lfloor.1323p\rfloor&\lfloor.12415p\rfloor\\
 2&c&0&cp+d&\lfloor d-.00815p\rfloor\\ \hline
 1&23&.001&23p+\lfloor.153p\rfloor&\lfloor.069p\rfloor\\
 1&30&.11&30p+\lfloor.16p\rfloor&\lfloor.016p\rfloor\\
 1&46&.184&46p+\lfloor.201p\rfloor&\lfloor.004p\rfloor\\
 1&48&.158&48p+\lfloor.203p\rfloor&\lfloor.016p\rfloor\\
 1&60&.164&60p+\lfloor.21p\rfloor&\lfloor.016p\rfloor
\end{array}
\end{equation}
In the second row include \(c=19\) and all seventeen values \(C\) in
\eqref{orbit:bands}, with every integer \(.0082p\le d\le p\).
In particular \(c\le c_*=350000\) everywhere. The enlarged supports
are included to allow division in Section~\ref{sec:cover}.

For fixed \(i,j\), let \(I=|i|\), \(J'=|j|\), \(h'=I+J'\).
Let \(\sigma,\tau'\) denote the signs of the two exponents, with
either sign allowed for a zero exponent. Using the same symbols for
the coefficients of \(s_1^is_2^j\) and writing
\(J_\circ=\sigma J_1+\tau'J_2\), impose the divisibilities
in \(K[z,z^{-1}]\)
\begin{equation}\label{tube:Q}
\begin{aligned}
 Q^{(h'-p)_+}&\mid R_0,\ J_z,\\
 Q^{h'+(p-I)_+}&\mid J_1,\qquad
 Q^{h'+(p-J')_+}\mid J_2,\\
 Q^{h'+p}&\mid Q^pJ_z-H^pJ_\circ,\quad
 Q^pR_0-\mathcal C(z,z^{-1})J_\circ .
\end{aligned}
\end{equation}
The sign at a zero exponent is immaterial by the second line.
At the eight points \(Y=0\), where
\(Y=(H,s_1+s_1^{-1},s_2+s_2^{-1})\), all
\(D_i=X_i\partial_{X_i}Y_i\) are units. Set
\[
 J_i^*=J_i/D_i^p,\qquad
 R^*=R_0-\sum_{i=z,1,2}\mathcal C(X_i,Y_i-X_i)J_i^* .
\]
We require the following orders in the local parameters \(Y\).
\begin{equation}\label{tube:H}
 \ord J_i^*\ge s-p,\qquad \ord R^*\ge s,\qquad
 \ord\sum_{i=z,1,2}Y_i^p J_i^*\ge s+2p .
\end{equation}

All these conditions are linear. To see that there are tests,
restrict the support to the two inequalities with right side \(cp\)
and put \(b=cp\). For each \(i,j\) with \(h'\le b\) there are
at least \(8b\) coefficients. The first two lines of \eqref{tube:Q}
cost at most \(4(h'-p)_++4h'+2((p-I)_++(p-J')_+)\) conditions.
In the last line the expressions are already divisible by
\(Q^{\max(h',p)}\), so at most \(4\min(h',p)\) further conditions
are needed. At each centre the last expression in
\eqref{tube:H} already has order \(s\) after imposing the first
condition. Summing over \(i,j\) gives the dimension lower bound
\begin{equation}\label{tube:dim}
 \frac{16b^3+8b}{3}-4p^2(2b+1)
   -8\left\{3\binom{s-p+2}{3}+\binom{s+2p+2}{3}\right\}.
\end{equation}
Indeed \(\sum_{|i|+|j|\le b}8(b-|i|-|j|)=(16b^3+8b)/3\) and
\(\sum_{|i|\le p}(p-|i|)=p^2\).
For \(\alpha=(s-b)/p\), the quotient of \eqref{tube:dim} by
\(4p^3\) is greater than
\[
 \frac{4c^3-3(c+\alpha-1)^3-(c+\alpha+2)^3}{3}
 -2c-\frac{10^5 c^2}{p}.
\]
At the fixed level for \(c=19\) this gives a lower bound of
\(.0775\). For the five rows of enlarged support the bounds are
\(.417\), \(57.76\), \(8.75\), \(9.67\), and \(47.51\), in order.
This count allows zero-dimensional spaces at the variable levels.

Return to the Witt vectors in \eqref{tube:torus}. For each basis
element of every test space and each multi-index \(\nu\) with
\(d_\rho(\nu)=\rho\nu_z+\nu_1+\nu_2<l_0\), form
\begin{equation}\label{tube:translations}
 \Phi_\nu=[\mathbf v^\nu]\,
 \Phi\big(X_0(1+\mathbf v),\mathbf Z_X-\log_{<p}(1+\mathbf v)\big),
 \qquad
 \log_{<p}(1+v)=\sum_{j=1}^{p-1}\frac{(-1)^{j-1}}j v^j.
\end{equation}
All products and logarithms in the arguments are componentwise.
Writing \([v]=(v,0)\) and \(+_W\) for Witt addition, this is
the effect of multiplying \(X_l\) by \(1+_W[v_l]\).
Indeed \(\mathcal C(1,v)=-\log_{<p}(1+v)\) and
\((1+v)^p=1\) modulo terms of total degree at least \(p\).

On the two roots list in the same order the values
\[
 L_i^\pm=m_0^{a_\nu}H_0^{-(s-b_\nu)}\Phi_\nu^\pm,\qquad
 (a_\nu,b_\nu)=
 \begin{cases}
    (\nu_z,|\nu|)&(\rho=2),\\
    (l_0,l_0)&(\rho=1),
 \end{cases}
\]
where \(1\le i\le d_0\), using the corresponding sign for \(H_0\).
Choose \(2d_0-1\) distinct constants \(\xi\in K\) and set
\begin{equation}\label{tube:tests}
\begin{gathered}
 G_\xi=\left(\sum_{i=1}^{d_0}\xi^{i-1}L_i^+\right)
       \left(\sum_{i=1}^{d_0}\xi^{i-1}L_i^-\right),\qquad
 F_\xi=\delta^{1/8} B_+^{3p}G_\xi,\qquad
 \mathcal A=(F_\xi)_\xi .
\end{gathered}
\end{equation}
This is possible for any finite \(d_0\), since \(K\) is infinite.

\begin{lem}\label{tube:polynomial}
Every \(F_\xi\) lies in \(\mathcal R\), has degrees
\((\beta/8,S/8,3)\), and is divisible by \(B_+^p\).
\end{lem}

\begin{proof}
First count the weights of polynomials in the five normalized
Witt rows, \(H_0\), and the extra symbol \((D'_0)^{-1}\).
Give weight one to the first components and the two extra symbols,
and weight \(p\) to second components. The respective inverses of
\(m_0,D_{m,0},N_{j,0}\) have weights at most \(9,8,7\), by
multiplying the remaining factors of \(D'_0\) by its formal inverse.
Since
\[
 H_1=D_{m,1}H_0^p D_{m,0}^{-p}/2,\qquad
 (x^{-1})_1=-x_1 x_0^{-2p},
\]
component \(i\) of \(z^{\pm1},m^{-1},N_j^{-1},s_l^{\pm1}\)
has weight at most \(11p^i,19p^i,17p^i,32p^i\), respectively.
For the last estimate use \(s_l^{-1}=m(j/z-j')/N_j\).
The carry formula shows that bounds of the form \(ap^i\) combine
by taking the larger \(a\) under addition and adding the two \(a\)'s
under multiplication. Thus each \(\partial X_l\) has weight at
most \(64p\), and it uses the original second components at most
linearly.

From the supports and \(A_i\le1/2\) we have
\(|l|+|i|+|j|\le(2.5c_*+5)p\). Also \(s\le(c_*+1)p\)
and \(H_0^{-1}=H_0D_{m,0}^{-1}\). Hence the weight in \(G_\xi\)
is bounded by \(C_*p\), where
\[
 C_*=2\big(32(2.5c_*+5)+64+1+9(c_*+1)\big)=62300468<k/8 .
\]
The product is invariant under exchange of the roots, so we may
take its even part in \(H_0\). Replacing \(H_0^2\) by \(D_{m,0}\)
does not increase the weight. The factor \(M_*(y_0)^{kp/8}\)
now clears all formal inverse powers and gives a polynomial of weight
at most \((25k/8+C_*)p\), with at most two second components per
monomial. Thus the exponents in the denominators for \(T_0,V,B_+\)
are bounded respectively by
\[
 (F_0+1)(25k/8+C_*)p<\beta p/8,\quad
 (25k/8+C_*)p<Sp/8,\quad 2p.
\]
This leaves \(B_+^p\) as a factor, and the degrees follow from
\eqref{tube:hom} and the zero degrees of the \(y_l\).
\end{proof}

\subsection{Two integral dependence conditions}\label{tube:criteria}

Put
\[
 \kappa=2^{44},\qquad g_1=F_0/64,\qquad g_2=\kappa S/2,\qquad
 t_B=2g_2/F_0=2^{24},\qquad
 P_1=\bar T^{g_1}\delta^{13/8},\quad P_2=\bar T^{g_2}\delta^5.
\]
Both \(\delta^2/P_1,\delta^6/P_2\) belong to \(\mathcal R\) by
the divisibility of \(\delta_b\). Our first inclusion is
\begin{equation}\label{tube:I}
 \delta^{3/2}\upsilon\mathcal A\subseteq
           \overline{\mathfrak v_0+(P_1)},
\end{equation}
where the bar over an ideal denotes integral closure.

For the second condition adjoin an indeterminate \(C\) of three
degrees zero. Give \(C,Y_{B,0}\) each fourth degree \(1/p\) and
all other variables fourth degree zero. In \(\mathcal R[C]\)
let \(\mathcal B^C\) have the generators of \(\mathcal B\) with
the single generator for \(f_c\) replaced by
\[
 V^{pS} B_+^{2p}\mathfrak D_0^p
        \big[C(U_0^{J_*}-y_{A,0}m_0 y_{Z,0})-y_{B,0}\big]^p .
\]
It has fourth degree one and the remaining generators have fourth
degree zero. In particular all these generators are homogeneous.
Put \(\mathfrak v_1=\mathcal A+\mathcal B^C\) in this ring.
The condition is
\begin{equation}\label{tube:II}
 u_2=\delta^5\upsilon^\kappa B_+^{2p} C^{pt_B}
     \in \overline{\mathfrak v_1+(P_2)} .
\end{equation}
In Section~\ref{sec:polar}, simultaneous validity of
\eqref{tube:I} and \eqref{tube:II} will give two polynomial
representations. Here we prove \eqref{tube:I} and show that failure
of \eqref{tube:II} gives the required estimates at a single valuation.

For a finitely generated ideal \(I\) write \(|I|\) for the largest
absolute value of its generators at a real non-Archimedean valuation
bounded by one on the ambient ring. This is the maximum over the ideal.
The criterion we use is
\[
  u\in\overline I\quad\Longleftrightarrow\quad
  |u|\le |I|\ \text{at every such valuation}.
\]
Indeed in a monic relation of degree $d$ the coefficient of
$u^{d-j}$ belongs to $I^j$. If $|u|>|I|$, the term $u^d$ would
strictly dominate all others. Conversely apply the
\srcref{Lib/Valuation/AbsoluteValue/ValuativeCriteria.lean\#L221}
{ideal criterion} with both rings equal to the ambient ring, either $\mathcal R$ or $\mathcal R[C]$.
This polynomial ring over a field is a domain acting faithfully on
itself. To see it is Noetherian, order monomials by total degree
and then lexicographically. Each ideal has finitely many minimal
leading monomials for divisibility. Otherwise their exponent vectors
would contain an infinite sequence with no comparable pair. For
each coordinate in turn one can extract an infinite nondecreasing
subsequence by taking a repeated value or successively larger
values. This gives a comparable pair. Choose one polynomial per
minimal monomial. Cancelling the leading term by a multiple of a
chosen polynomial strictly decreases the monomial until the remainder
is zero. This proves finite generation. The largest generator value
bounds the entire ideal by the ultrametric inequality, so a maximizing
generator supplies the witness required by the criterion.

Write $\ell=\log|\cdot|$, with $\ell(0)=-\infty$. The kernel is prime
by multiplicativity. On the fraction field of the quotient set
$|a/b|=|a|/|b|$ and use the
\srcref{Lib/Valuation/AbsoluteValue/Real.lean\#L100}
{extension of real valuations} to adjoin $H_0$. The valuation is
trivial on $K$ since both a nonzero scalar and its inverse have
absolute value at most one. If any of \(\delta,\upsilon,B_+\)
vanishes, both left sides of the valuative comparisons are zero by
Lemma~\ref{tube:polynomial}. For \eqref{tube:II} the case \(C=0\) also gives zero. In the remaining cases \(T_0,V,Y_{U,0}\)
are nonzero, as are the first components of \(D',D_e,D_w\) by
\eqref{tube:hom}. In particular the inverses used in
\eqref{tube:torus} all exist.

To prove \eqref{tube:I} we may restrict to valuations with
\begin{equation}\label{tube:vfirst}
               |\mathfrak v_0|\le|\delta|^{3/2} ,
\end{equation}
because \(|\upsilon F_\xi|\le1\) everywhere.
If \eqref{tube:II} fails, there is a single valuation satisfying
\begin{equation}\label{tube:vsecond}
           \max\{|\mathfrak v_1|,|P_2|\}<|u_2|.
\end{equation}
We first derive estimates common to these two cases.

Write \(r_T=-\ell(T_0)\), \(v_0=-\ell(V)\),
\(b_+=-\ell(B_+)\), \(d_U=-\ell(Y_{U,0})\), and put
\(D_U=\beta d_U+Sv_0=-\ell(\upsilon)/p\).
For \eqref{tube:vsecond} also set \(b_C=-\ell(C)\).
For \((G,d)=(D',9),(D_e,8),(D_w,8)\), respectively, let
\(\sigma_a,\sigma_e,\sigma_w\) denote the values of
\(-\ell(T_0^{dF_0}V^d G(y)_0)\).
All these quantities are finite and nonnegative. The factorization of \(\delta\) gives
\begin{equation}\label{tube:rates}
\begin{aligned}
 M_0&=F_0r_T+v_0,\qquad M_1=(f+3)r_T+v_0,\qquad
 h=M_0+2^{-20}(\sigma_a+\sigma_e),\\
 R&=-\ell(\delta)/p
   =(39/64)SM_0+k(\sigma_a+\sigma_e+\sigma_w)\ge (39/64)Sh .
\end{aligned}
\end{equation}
For a Witt vector set
\[
 \|x\|'=\max\{\ell(x_0),\ell(x_1)/p-b_+\}.
\]
For a scalar use only \(\ell(x_0)\). The logarithmic size of a
sum is at most the larger size and that of a product is at most
the sum of the sizes. Also \(\|x^{-1}\|'=\|x\|'-2\ell(x_0)\)
for an invertible row. For $l\in\{a,b,m,u,v\}$ we have
\[
 \ell(y_{l,0})\le c_lr_T+v_0\le M_0,\qquad
 \|y_l\|'\le(c_l+1)r_T+v_0\le M_0+r_T\le M_1 .
\]

\begin{lem}\label{tube:bounds}
Under either \eqref{tube:vfirst} or \eqref{tube:vsecond},
\begin{equation}\label{tube:V}
                         \|V_i^{\pm1}\|'\le0.
\end{equation}
Under \eqref{tube:vfirst},
\begin{equation}\label{tube:f1}
  \max\{\|f_a\|',\|f_u\|',\ell f_c\}
       \le-50M_0-3\sigma_a/2 .
\end{equation}
Under \eqref{tube:vsecond} the four equations have size at most
\(-R\), where for the scalar quotient equation we use
\(f_c^C=U_0^{J_*}-y_{A,0}m_0 y_{Z,0}-y_{B,0}/C\).
Moreover
\begin{equation}\label{tube:budget}
\begin{gathered}
 \kappa D_U+2b_++t_B b_C<g_2 r_T,\qquad
 r_T>0,\qquad J_*d_U+2v_0<r_T,\qquad b_C<F_0 r_T/2,\quad b_+<2^{22}h,\\
 \ell(G_\xi)/p<-39R/8-\kappa D_U+b_+-t_B b_C
 \qquad\text{for all chosen }\xi.
\end{gathered}
\end{equation}
\end{lem}

\begin{proof}
Under \eqref{tube:vfirst} taking the powers out of
\eqref{tube:old} gives the common bound
\[
 -3R/(2k)+8F_0r_T+4v_0
 \le -(3\cdot39/2-8)M_0-3\sigma_a/2
\]
as required. In \eqref{tube:vsecond} we have
\(\ell(u_2)/p=-5R-\kappa D_U-2b_+-t_B b_C\).
Comparison with \(P_2\) and \(F_\xi\) gives \eqref{tube:budget},
using \(g_2/(2F_0)=2^{22}\). In the comparison with the generators of
\(\mathcal B^C\) the terms \(-2b_+\) cancel. Since
\(\ell(\mathfrak D_0)=-R+Sv_0\), the scalar equations give
\[
 \ell f_c^C<-4R-\kappa D_U-(t_B-1)b_C,\qquad
 \ell f_Z<-4R-\kappa D_U-t_B b_C .
\]
For \(j=a,u\) the two components give
\[
 \|\mathfrak D f_j\|'\le -5R+Sv_0-\kappa D_U-t_B b_C,\quad
 \|\mathfrak D\|'\le -(\beta-1)r_T+25k((F_0+1)r_T+v_0)\le25kv_0 .
\]
The second estimate uses the fact that at most one factor of
\(\widetilde T^\beta\) contributes a second component. Multiplying
by \(\mathfrak D^{-1}\) gives
\[
 \|f_j\|'\le-3R-(S-25k)v_0-\kappa D_U-t_B b_C\le -R .
\]
In particular \(\|f_j\|'\le-50M_0-3\sigma_a/2\) in both cases.

We show that the error stays small after division by \(m^2\).
Write \(r_m=-\ell m_0\). If \(r_m>0\), then
\(\ell D_{m,0}=0\), and both identities \(N_j=f_j-m^2\)
give \(\ell N_{j,0}\le-\min(3\sigma_a/2,2r_m)\).
Since \(\ell D'_0=9M_0-\sigma_a\),
\[
 \sigma_a\ge9M_0+r_m+2\min(3\sigma_a/2,2r_m).
\]
The first entry cannot be minimal, so \(\sigma_a\ge9M_0+5r_m\).
In a product only one factor can contribute a second component.
In particular \((m^{-2})_1=-2m_1 m_0^{-3p}\), giving
\(\|m^{-2}\|'\le2M_0+3(r_m)_+\).
Thus for \(M_0+\sigma_a>0\) we have
\(\|f_j/m^2\|'<0\). The row \(V_i=1-f_j/m^2\) then has
size at most zero and first component of absolute value one.
If \(M_0=\sigma_a=0\), each first factor in \(D'\) has logarithm
at most zero and their sum is zero. The same conclusion follows
from \(V_i=-N_j/m^2\). The inverse formula proves \eqref{tube:V}.
\end{proof}

\subsection{Uniform estimates near the finite poles}

For \eqref{tube:I} the variables \(m_0\) and \(H_0\) may have very
small absolute values. The divisibilities at \(Q=0\) and the orders at
\(Y=0\) will account for the poles at these two places, respectively.

\begin{lem}\label{tube:finite}
Assume \eqref{tube:vfirst}. Put \(C_g=603754472\). For every \(\xi\) in \eqref{tube:tests},
\begin{equation}\label{tube:global}
               \ell(G_\xi)/p\le C_g M_1+2b_+.
\end{equation}
\end{lem}

\begin{proof}
Set \(M'=M_1,\ r_m=-\ell(m_0),\ r_D=-\ell(H_0)\).
We bound \(\ell(L_i^\pm)/p\) by \((C_g/2)M'+b_+\) for
each of the two roots. The ultrametric inequality then proves
\eqref{tube:global}.

\emph{Case 1. Both \(r_m,r_D\le 100M'\).}
The inverse formula gives \(\|m^{-1}\|'\le201M'\). Since
\(H_1=D_{m,1}/(2H_0^p)\), we have \(\|H\|'\le102M'\) and
\(\|z^{\pm1}\|'\le102M'\). The two expressions in
\eqref{tube:torus} and immediately after it, together with
\eqref{tube:V}, give \(\|s_i^{\pm1}\|'\le305M'\).
Thus \(\ell(\partial X_i)/p-b_+\le610M'\). Translation multiplies
each Laurent monomial by a power series over the constant field
and adds such a series to each logarithmic derivative. Including
the normalizing factors, we obtain
\[
 \ell(L_i^\pm)/p
 \le \big((2.5c_*+5)305+610+1+100(c_*+1)\big)M'+b_+
 = (C_g/2)M'+b_+ .
\]

For the remaining cases use the quotient by all monomials of total
degree at least \(p\) in \(\mathbf v\). With logarithmic radii
\(-\boldsymbol\tau\) write
\[
 g\left(\sum a_\nu\mathbf v^\nu\right)
    =\max_\nu(\ell(a_\nu)-\boldsymbol\tau\cdot\nu).
\]
For any two such polynomials,
\(g(f_1f_2)\le g(f_1)+g(f_2)\).
In the rest of the proof \(\|\cdot\|'\) on translated rows uses
this Gauss bound in place of \(\ell\). Denote translation by a
superscript \(\sharp\). The increment of \(X_l\) under
multiplication by \(1+_W[v_l]\) is \(X_l[v_l]\), with second
component zero since \(v_l^p=0\). An inverse translates using
the finite geometric series. Every Witt sum of such increments
still has zero second component, since all carry terms have total
degree at least \(p\).

\emph{Case 2. \(r_m>100M'\).}
Here \(D_{m,0},z_0^{\pm1}\) have absolute value one and
\(\|z^{\pm1}\|'\le 2M'\). Take \(\boldsymbol\tau=(r_m,0,0)\).
We have \(Q^\sharp-Q=[e]\) with \(e\) involving only \(v_z\), so \(g(e)\le-r_m\).
The constant term of \(Q^\sharp_0\) has logarithm \(-r_m\),
so \(g(Q^\sharp_0)=-r_m\). Its inverse has Gauss bound at most
\(r_m\) by the finite geometric series.

For either \(\sigma=\pm1\) put \(A=Qs_i^\sigma\).
The two expressions \(3(j_i z-j'_i)\) and
\(3(j'_i-j_i/z)/V_i\) show \(\|A\|'\le3M'\), so
\(|\ell s_{i,0}|\le r_m+3M'\). Now
\[
 A^\sharp=(A+[e]s_i^\sigma)(1+_W[v_i])^\sigma .
\]
The increment \([e]s_i^\sigma\) has zero second component,
and its first component has Gauss bound at most \(3M'\).
Thus \(\|A^\sharp\|'\le3M'\).
For \(x=\ell A_0\), the product
\(A^\sharp_0=Q^\sharp_0s_{i,0}^\sigma(1+v_i)^\sigma\) has
\(g(A^\sharp_0)=x\) by the upper bound and the constant term.
Also \((A^\sharp_0)^p=A_0^p\), whence
\[
 g(\partial A^\sharp)/p-b_+\le3M'-x.
\]
For the sign giving \(\ell(s_{i,0}^\sigma)\ge0\) we have
\(x\ge-r_m\). Using
\(\partial A^\sharp=\partial Q^\sharp+\sigma\partial s_i^\sharp\)
and \(\|Q^\sharp\|'\le 2M'\), this choice bounds
\(g(\partial s_i^\sharp)/p-b_+\) by \(3M'+r_m\).
Returning to either sign, we obtain
\[
 g(\partial A^\sharp)/p-b_+\le3M'+\min(-x,r_m).
\]
For \(I\ge0\), separating \(x<-r_m\) and
\(-r_m\le x\le3M'\) now gives
\begin{equation}\label{tube:cost}
 I x+g(\partial A^\sharp)
 \le (p-I)_+ r_m+3(p+I)M'+p b_+ .
\end{equation}

Fix \(i,j\) and take the matching signs as in \eqref{tube:Q}.
Write \(A'_1=Qs_1^\sigma,\ A'_2=Qs_2^{\tau'}\).
Suppress \(\sharp\) temporarily on all the translated variables.
Substitute the signed differences
\(\partial A'_l-\partial Q\) for the corresponding
\(\partial s_l\), with their respective signs. Since
\(Q_0^p\partial Q=H_0^p\partial z+\mathcal C(z_0,z_0^{-1})\),
the term for these exponents in the translated polynomial equals
\[
 (A'_{1,0})^I(A'_{2,0})^{J'}
 \left[
 \frac{Q_0^pR_0-\mathcal C J_\circ+
       (Q_0^pJ_z-H_0^p J_\circ)\partial z}{Q_0^{h'+p}}
 +\frac{\sigma J_1\partial A'_1+\tau' J_2\partial A'_2}{Q_0^{h'}}
 \right].
\]
Here \(\mathcal C=\mathcal C(z_0,z_0^{-1})\) and the coefficients
are evaluated at \(z_0\). By \eqref{tube:Q} the coefficients of
\(1,\partial z\) in the first fraction are Laurent polynomials in
\(z_0\) of Gauss bound at most zero. In the second fraction the two
coefficients retain factors \(Q_0^{(p-I)_+}\) and
\(Q_0^{(p-J')_+}\), exactly absorbing the first term of
\eqref{tube:cost}. Since \(I+J'\le(c_*+2)p\), the total Gauss
bound is at most \(100(c_*+2)pM'+pb_+\), using also
\(g(\partial z^\sharp)/p\le 2M'+b_+\).
Reading the coefficient of \(\mathbf v^\nu\) costs \(\nu_zr_m\).
This is covered by \(m_0^{a_\nu}\), and \(H_0\) is a unit.

\emph{Case 3. \(r_D>100M'\).}
Now \(m_0,z_0\) are units and \(\|H\|'\le r_D+2M'\).
By \eqref{tube:V} we have
\(|\ell s_{i,0}|\le M'\) and
\(\|s_i^{\pm1}\|'\le r_D+4M'\).
Write \(Y_i=s_i+s_i^{-1}\) for \(i=1,2\) and
\(Y_z=H\). The identity \(s_i+V_i/s_i=j_i H/m\) implies
\[
 S_i=\frac{Y_i}{H}=\frac{j_i}{m}+
                      \frac{f_{j_i}}{m^2Hs_i}.
\]
We have \(\sigma_a\ge2r_D\), because the logarithm of \(D_{m,0}\)
is \(-2r_D\) and each other first factor of \(D'\) has logarithm
at most its degree times \(M_0\). Using
\(\|H^{-1}\|'\le3r_D+2M'\) and allowing just one second
component in the product gives
\[
 \|H^{-1}s_i^{-1}\|'\le
           \max(3r_D+3M',2r_D+4M').
\]
Thus \eqref{tube:f1}, \(\|m^{-2}\|'\le 2M_0\), and \(M'\le2M_0\)
give \(\|S_i\|'\le2M'\). Consequently
\(\ell Y_{i,0}\le-r_D+2M'\).
It follows that \(s_{i,0}\) is a unit reducing to a square root
of \(-1\), and \(z_0\) reduces to a square root of \(1\).

Use \(\boldsymbol\tau=(r_D,r_D,r_D)\). Then \(H^\sharp-H=[e_H]\) and
\(Y_i^\sharp-Y_i=[e_i]\) with
\(g(e_H),g(e_i)\le-r_D\). Since
\((S_{i,0}^\sharp)^p=S_{i,0}^p\), Witt multiplication gives
\[
 S_{i,1}^\sharp-S_{i,1}=
 \frac{\mathcal C(Y_{i,0},e_i)-S_{i,0}^p\mathcal C(H_0,e_H)}
      {H_0^p}.
\]
Hence \(g(S_{i,1}^\sharp)/p-b_+\le2M'\), and
\(g(H_1^\sharp)/p-b_+\le r_D+2M'\).
The three translated local parameters have Gauss bounds at most
\(-r_D+2M'\). Denominators regular and invertible at the centre
have inverses of Gauss bound at most zero, so the local orders in
\eqref{tube:H} apply with this radius.

Suppressing \(\sharp\) again, the translated value of \(\Phi\)
can be written
\[
 R^*+H_1 H_0^{-p}\sum_{i=z,1,2}Y_{i,0}^p J_i^*
       +H_0^p(J_1^* S_{1,1}+J_2^* S_{2,1}).
\]
This follows by first writing
\(Y_{i,1}=D_i^p\partial X_i+\mathcal C(X_{i,0},Y_{i,0}-X_{i,0})\),
with \(D_i\) at the first components, then expanding
\(Y_i=H S_i\) for \(i=1,2\). By \eqref{tube:H}, the three
Gauss bounds are at most
\[
 \begin{gathered}
 s(-r_D+2M'),\qquad
 (s+2p)(-r_D+2M')+p(2r_D+2M'+b_+),\\
 -pr_D+(s-p)(-r_D+2M')+p(2M'+b_+).
 \end{gathered}
\]
Each is bounded by \(-sr_D+(2s+6p)M'+pb_+\).
Coefficient extraction costs \(|\nu|r_D\le b_\nu r_D\).
Multiplication by \(H_0^{-(s-b_\nu)}\) thus leaves at most
\((2s+6p)M'+pb_+\), and \(m_0\) is a unit.
The cases exhaust the possibilities because \(Q_0^2-H_0^2=4\).
\end{proof}

\subsection{The first inclusion and the simultaneous valuation}

We use the quotient and remainder in \eqref{tube:remainder} to
obtain a sharper estimate when \(m_0\) has large absolute value.

\begin{prop}\label{tube:dichotomy}
The inclusion \eqref{tube:I} holds. If \eqref{tube:II} fails,
there is a valuation as in \eqref{tube:vsecond} and one choice of
\(H\) such that, with the same \(\ell,R,h,b_+\) as in
\eqref{tube:rates} and \eqref{tube:budget},
\begin{equation}\label{tube:W}
 \ell\Phi_\nu\le p(-39R/16+b_+/2+2^{20}h)
                  <p(-1.48Sh+b_+/2+2^{20}h)
\end{equation}
for every polynomial and every indicated translation coefficient
in \eqref{tube:probes}--\eqref{tube:translations}. Moreover \(h>0\),
 \(R\ge (39/64)Sh\), and for \(M_\nu=\ell m_0\),
\(\eta=3r_T+J_*d_U+2v_0\) we have
\begin{equation}\label{tube:slopes}
\begin{aligned}
 (F_0-3)r_T&<M_\nu=|\ell z_0|=\ell H_0\le M_0,
 &\eta&<4r_T,\\
 \left|\frac{\ell s_{i,0}}{\ell z_0}-A_i\right|&<.45/D_*^2,
 &|\ell s_{i,0}|&\le h,\\
 \ell(\partial X_l)&\le p(18\eta+b_+)\le p(72h+b_+)
 &&(l=z,1,2).
\end{aligned}
\end{equation}
The normalized first components satisfy
\begin{equation}\label{tube:quotient}
 \ell(y_{A,0}m_0 y_{Z,0})=J_*(r_T-d_U),\qquad
 \ell(y_{Z,0})>(\lfloor f+\mu\rfloor-F_0-1)r_T .
\end{equation}
All the estimates of Lemma~\ref{tube:bounds} in the second case
hold at this same valuation.
\end{prop}

\begin{proof}
\emph{The estimate away from the large root.}
Suppose \eqref{tube:vfirst} holds with
\(d_U+v_0/F_0\ge r_T/32\). Then \(C_g M_1+g_1 r_T\le D_U\).
Indeed \(3D_U/4\ge3\beta r_T/128\) covers
\((C_g(F_0+3)+g_1)r_T\), and \(D_U/4\ge Sv_0/4\) covers
\(C_g v_0\). This also treats \(r_T=0\).
By Lemma~\ref{tube:finite} we obtain
\begin{equation}\label{tube:G}
 \ell(G_\xi)/p\le D_U+2b_+-g_1r_T .
\end{equation}

\emph{The estimate at the large root.}
Now suppose \(d_U+v_0/F_0<r_T/32\), so \(r_T>0\).
This always holds under \eqref{tube:vsecond} by
\eqref{tube:budget}. Under \eqref{tube:vfirst}, using
\(\mu<F_0/64\) we have
\[
 \ell y_{B,0}\le(f+\mu+1)r_T+v_0<J_*(r_T-d_U).
\]
Under \eqref{tube:vsecond}, we have instead
\[
 \ell(y_{B,0}/C)<(F_0+F_0/32+1+1/2+F_0/2)r_T
      < (2F_0-1)r_T <J_*(r_T-d_U).
\]
In either case the appropriate scalar equation has negative
logarithm by Lemma~\ref{tube:bounds}. Its term \(U_0^{J_*}\)
has positive logarithm \(J_*(r_T-d_U)\), so
\(\ell(y_{A,0}m_0 y_{Z,0})=J_*(r_T-d_U)\).
Using \(c_A=J_*-\lfloor f+\mu\rfloor,\ c_Z\le\mu+1\) gives
\begin{equation}\label{tube:mass}
\begin{aligned}
 \ell m_0 &\ge (\lfloor f+\mu\rfloor-c_Z)r_T-J_*d_U-2v_0,\\
 b_0-\eta&\le\ell m_0\le b_0+\eta,\qquad b_0=fr_T>\eta .
\end{aligned}
\end{equation}
Here \(\eta=3r_T+J_*d_U+2v_0\), and for the last inequality
use \(J_*d_U+2v_0<F_0r_T/16\).
Here and below the upper bound uses \(\ell m_0\le M_0\).
For $l\in\{a,b,m,u,v\}$ we have
\(\|y_l\|'\le r_T\log_{t_{\rm ar}}x_l+\eta\).

Since \(\ell D_{m,0}=2\ell m_0>0\), the two roots for \(z_0\)
have logarithms \(\pm\ell m_0\). First choose the larger root.
The formula for \(H_1\), the estimate
\(\|D_m\|'\le 2(b_0+\eta)\), and the inverse bound give
\[
 \|z\|'\le b_0+3\eta,\quad
 \|z^{-1}\|'\le-b_0+5\eta,\quad
 \|m^{-1}\|'\le-b_0+3\eta .
\]
Using \(j_i j'_i\le m\) in the original integers gives
\(\|j_i\|'\le A_i b_0+\eta\) and
\(\|j'_i\|'\le(1-A_i)b_0+\eta\) in the normalized rows.
Substitution in \eqref{tube:torus} and the formula for \(s_i^{-1}\)
now gives
\begin{equation}\label{tube:partner}
 \|s_i\|'\le A_i b_0+7\eta,\qquad
 \|s_i^{-1}\|'\le-A_i b_0+9\eta .
\end{equation}
For example \(\|j_i/z\|'\le (A_i-1)b_0+6\eta\) in the numerator
of \(s_i^{-1}\), and \(\|V_i^{-1}\|'\le0\).
On the second root \(z\) becomes \(z^{-1}\), and \(s_i\)
becomes \(-V_i/s_i\). Since \(V_i,V_i^{-1}\) have size at most
zero, the three first logarithms differ from
\(\pm b_0(1,A_1,A_2)\) by at most \(9\eta\) for the respective
signs. Also \(\ell(\partial X_l)\le p(18\eta+b_+)\) on both roots.

For either sign, the support, the translation formula and the
normalizing factors give
\[
 \ell L_i^\pm
 \le\big((c+\epsilon')p+a_\nu+b_\nu-s\big)b_0+2^{32}p\eta+p b_+ .
\]
In fact \(9(2.5c_*+5)+18+c_*+2<2^{32}\) covers
the errors in the monomials, the logarithmic derivative and the
normalization. For the first two rows of \eqref{tube:probes},
\(a_\nu+b_\nu=d_2(\nu)<l_0\). For the other five it is
\(2l_0\). Hence \(s-(c+\epsilon')p-a_\nu-b_\nu\)
is at least \(.00815p-1\) in the first two rows and at least
\(p\) times \(.014,.018,.009,.013,.014\), respectively, less
one, in the other five. Since \(2(.00815-1/p)>1/62\), even
when the maximizing rows are different on the two roots we get
\[
 \ell(G_\xi)/p\le-b_0/62+2^{33}\eta+2b_+ .
\]
This implies \eqref{tube:G}, since
\[
 3\cdot2^{33}+F_0/64<.98F_0/62,\qquad
 2F_0\cdot2^{33}<\beta,\qquad 2^{34}<S,\qquad f>.98F_0 .
\]

\emph{The two conclusions.}
Under \eqref{tube:vfirst} both cases now give
\[
 \ell(\delta^{3/2}\upsilon F_\xi)/p
 \le-13R/8-g_1r_T-b_+\le\ell(P_1)/p .
\]
Together with the zero cases and the comparison outside
\eqref{tube:vfirst}, the valuative criterion proves \eqref{tube:I}.

If \eqref{tube:II} fails, work with the valuation in
\eqref{tube:vsecond}. For each \(\xi\), \eqref{tube:budget}
implies that at least one of the two factors of \(G_\xi\) has
logarithm at most \(p(-39R/8+b_+)/2\).
Of the \(2d_0-1\) directions, at least \(d_0\) use the same
root. Their Vandermonde matrix has trivial kernel, since a
polynomial of degree below \(d_0\) vanishing at these \(d_0\)
distinct parameters is divisible by the product of their linear
factors. The inverse has entries in the trivially valued field
\(K\), so every \(L_i\) on that root has this upper bound. Since \(\ell H_0=\ell m_0\le h\) and
\(s<2^{20}p\), removing the normalization proves
\eqref{tube:W}. Linear combinations over \(K\) extend it from
the bases to all the spaces, using \(R\ge(39/64)Sh\)
and \(h\ge F_0 r_T>0\). We also have
\[
 \ell(y_{Z,0})
 \ge(\lfloor f+\mu\rfloor-F_0)r_T-J_*d_U-2v_0
 >(\lfloor f+\mu\rfloor-F_0-1)r_T
\]
from the product equality and \eqref{tube:budget}.

It remains to check the precision of the slopes. The integer
\(\lfloor f+\mu\rfloor-c_Z>f-2>F_0-3\) is at least \(F_0-2\).
Equations \eqref{tube:mass} and \eqref{tube:budget} give
\[
 (F_0-3)r_T<M_\nu\le F_0r_T+v_0,\qquad |M_\nu-fr_T|<2.01r_T .
\]
For the larger root the first components of the two retained
coordinates have logarithms at most
\(A_i f r_T+1.5r_T\) and \((1-A_i)fr_T+1.5r_T\), since \(v_0<r_T/2\).
With \(\alpha=A_i\), the two expressions for \(s_i^{\pm1}\)
give
\[
\begin{aligned}
 \ell s_{i,0}-\alpha M_\nu
     &\le1.5r_T+\max\{\alpha(fr_T-M_\nu),
                 (1-\alpha)(fr_T-M_\nu)-2\alpha M_\nu\},\\
 \alpha M_\nu-\ell s_{i,0}
     &\le1.5r_T+(1-\alpha)(fr_T-M_\nu).
\end{aligned}
\]
In the second estimate use \(\alpha\le1/2\) and
\(\ell(V_{i,0})=0\). Both bounds are less than \(3.51r_T\).
Thus the error of the ratio is less than
\(3.51/(F_0-3)<.45/D_*^2\). Changing roots reverses both
logarithms. Also \(|\ell s_{i,0}|\le M_\nu\), since
\(A_i\le1/2\). This proves \eqref{tube:slopes} on the root selected
by the Vandermonde argument.
\end{proof}

Finally, write \(\pi\) for the integer point in the graph after
reduction. Set \(C=V=B_+=Y_{U,0}=1\),
\(T_0=t_{\rm ar}^{-1}\), \(Y_{l,0}=x_l t_{\rm ar}^{-c_l}\) and
\(Y_{\zeta,0}=1+t_{\rm ar}^{-B}M_*(\mathbf x)\). Use the second
components of the corresponding rational Witt vectors wherever
required. Then
\[
 \delta(\pi)=(t_{\rm ar}^{-\beta}M_*(\mathbf x)^k)^p\ne0,\qquad
 \upsilon(\pi)=1,\qquad \zeta_b(\pi)\ne0,\qquad u_2(\pi)=\delta(\pi)^5 .
\]
This gives the nonzero factors needed in Section~\ref{sec:polar}.
\addtocontents{toc}{\protect\columnbreak}
\section{Two representations of the same polynomial}\label{sec:polar}

Fix a stage at which \eqref{tube:I} and \eqref{tube:II} both hold.
We construct a polynomial with nonzero value at the true point
\(\pi\) whose translate passes all the tests of Section~\ref{sec:pair}.
The first intersection of Section~\ref{sec:cut} will be used inside
the second. Each use of two representations will involve an identity
of polynomials before the linear pairing is applied.

\subsection{Exponents and ordinary powers}
In this section \(F=F_0=2^{55}\) is the integer in
Section~\ref{sec:tube}. Keep \(S,\beta,k,B,\kappa,g_1,g_2,t_B,P_1,P_2\)
from that section and \(P=2^{173}, N=P/4\).
Use the following rational exponents, with \(m_0,m_1,a\) now
denoting numbers of factors in units of the layer size.
\begin{equation}\label{polar:parameters}
\begin{aligned}
 r&=62,& \lambda&=513/512,& m_0&=r/k,\\
 a_1&=\frac{119\beta m_0}{32g_1}=238S m_0,&
 m_1&=a_1+\lambda m_0,& a&=\frac{25\beta m_1}{4g_2}=25600m_1,\\
 e&=a+\lambda m_1,& B_\delta&=(2\kappa-5)a,&
 G_1&=4km_1,\qquad G=53\kappa ke/20 .
\end{aligned}
\end{equation}
For the two operations \(\mathcal K_i\) of \eqref{cut:construction}
use \((\gamma,g)=(\gamma_i,\theta_i)\) with
\[
 (\gamma_1,\theta_1)=(G_1-51,G_1-3),\qquad
 (\gamma_2,\theta_2)=(G-3km_1/16,G-280).
\]
Thus \(0<\gamma_i<\theta_i<H_c=7N/B+280\), and the gains are
\(48,\ 3km_1/16-280\), exactly \(s_1,s_2\) of
Section~\ref{sec:strategy}, since \(km_1=62(238S+\lambda)\).

Use the scale \(\Delta=p^\alpha\Delta_0,\ \Delta_0=n!/P\),
with \(\Delta_0\ge6144\) divisible by all fixed denominators,
and \(p>(256P)^{280}n!\). The rational graphs, prime and tests are
fixed before increasing \(\alpha\). Except where actual numbers are
specified, we write outer powers and bounds on degrees and orders
in units of \(\Delta\). For example \(P_1^{a_1}\) denotes the actual
power \(P_1^{a_1\Delta}\). Exponents inside a generator retain their
usual meaning. We write \(\bar A=A_0^p\) for a row \(A\).

Neither dependence condition uses \(Y_{\zeta,0}\) in its generators
or left side. Specialize this variable to zero in the monic relations
to obtain relations in the smaller rings. For finitely many elements
\(h_i\) integral over an ideal \(I\), choose monic relations of
degrees \(d_i\) with the coefficient at distance \(j\) from the
leading term in \(I^j\). With actual exponents one has
\[
 (h_1,\ldots,h_s)^u\subseteq I^{u-\sum_i(d_i-1)}
 \qquad (u\ge\textstyle\sum_i(d_i-1)).
\]
Indeed replace \(h_i^{d_i}\) by its relation whenever possible.
Every drop by \(j\) in total exponent contributes a factor in \(I^j\),
and the final exponents sum to at most \(\sum_i(d_i-1)\).
This includes products with repetitions.
The losses for the finite family in \eqref{tube:I} and the single
element in \eqref{tube:II} are fixed. Since
\[
 m_1-a_1-m_0=m_0/512>0,\qquad e-a-m_1-r=m_1/512-r>0
 \quad(a_1=944384),
\]
one choice of \(\alpha\) makes both losses smaller than the respective
differences times \(\Delta\).

Expand \(u_2^e\) by the ordinary powers obtained from \eqref{tube:II}.
Each product has either \(a\) factors \(P_2\) or at least \(m_1+r\)
factors from \(\mathcal A+\mathcal B^C\). For each product retain
the component of degrees
\[
             ((5+\kappa)\beta e,(5+\kappa)Se,2e,t_B e).
\]
The generators are homogeneous, so this amounts to taking the
complementary degrees in its coefficient. In particular every term
has \(Y_{B,0}\)-degree divided by \(p\) at most \(t_B e\).
Now set \(C=1\), obtaining
\begin{equation}\label{polar:decompose}
 q=(\delta^5\upsilon^\kappa B_+^{2p})^e=P_2^a w+x,\qquad
 x\in(\mathcal A+\mathcal B)^{m_1+r}.
\end{equation}
Keep this expansion into products, including their coefficients.
Each product \(L_0\) in \(x\) either contains at least \(r\)
generators from \(\mathcal B\) or can be written as
\(H'\prod_{i=1}^{m_1\Delta}f_i\), where the \(f_i\) are generators
of \(\mathcal A\). For each such list apply \eqref{tube:I} to get
\begin{equation}\label{polar:inner}
 q_1=(\delta^{3/2}\upsilon)^{m_1}\prod_{i=1}^{m_1\Delta}f_i
        =P_1^{a_1}w'+x',\qquad x'\in\mathfrak v_0^{m_0}.
\end{equation}
Take the component \((21\beta m_1/8,21Sm_1/8,3m_1)\) in the
same way. Only now set \(V=B_+=1\) in both identities.
By total second degree we mean the total degree in the components
of index \(1\). For \(w,x,L_0,H'\) this degree is at most
\(2e\), and \(q_1,w',x'\) at most \(3m_1\).
Adjoin \(Y_{\zeta,0},Y_{A,1},Y_{Z,1}\), using at the centres
the two components of the rational Witt vectors for \(A,Z\).
Keep \(Y_{U,0}\) until the degree estimates are made.

We call the first degree of Section~\ref{sec:tube} the main degree.
An ordinary row degree uses weights \(1/p,1\) for the two components.
The pole degree uses the multipliers \(c_l/B\) on the old integer
rows, \(1/B\) on \(T\), one on \(Y_\zeta\), and zero on
\(Y_U\) and the incidence row \(R\). Thus before introducing \(R\)
the main degree divided by \(B\) pays the pole degree, with a saving
for every power of \(Y_{U,0}\). For orders on the old graph use the
ordinary weights on the old rows. A polynomial of order at least
\(r\) there, independently of \(R\), will be called an old error
of order at least \(r\). We use the same terminology at smaller
orders, always recording the order. The generators in
\eqref{tube:old} and \eqref{tube:all} have orders at least \(k\)
and one by the Witt increment calculation there.

\subsection{Truncation in the two partner components}
For \(j=a,u\), with partners \(j'=b,v\) respectively, put
\begin{equation}\label{polar:lift}
\begin{aligned}
 X&=T^{F/2},& M'&=Y_m,& J_j&=T^{F/2-c_j}Y_j,& Y&=T^{F-c_{j'}}Y_{j'},\\
 D'_j&=2XY-3J_j M',&&&
 \Phi_j&=X(Y^2+M'^2+X^2J_j^2)-3J_j M'Y .
\end{aligned}
\end{equation}
All powers of \(T\) are nonnegative by \eqref{tube:weights}
and the preceding bounds. Substituting \(m=M'/X^2,\ j=J_j/X,\ j'=Y/X^2\)
in the equation gives \(\Phi_j=T^{5F/2}f_j(y)\).
Write \(V_j=Y_{j',1}\). The Witt multiplication and carry formulas give
\[
 (\Phi_j)_1=P_j V_j+R_j,\qquad
 P_j=(T_0^{F-c_{j'}}D'_{j,0})^p .
\]
Here subscripts \(a,u\) on the coefficients \(P_j\) distinguish
them from \(P_1,P_2\). Indeed a second component contributes
linearly with coefficient the \(p\)-th power of the first derivative
in its row, by the sum and product rules. Neither \(R_j\) uses
\(V_a,V_u\). The main degrees of \(P_j,R_j\) are
\(5F/2-c_{j'}\le2F,\ 5F/2\), respectively. In the integer rows
apart from \(T\) their ordinary degrees are at most \(2,3\),
and \(R_j\) has second degree at most one. At the true point
\[
 P_j(\pi)=
 \big(t_{\rm ar}^{-(5F/2-c_{j'})}(2j'-3jm)\big)^p\ne0
\]
by the factors of \(D_w(\mathbf x)\) and the excluded primes.
On the old graph \(\Phi_j\) vanishes in both components, so
\((\Phi_j)_1\) has order at least one by the Witt difference
calculation in Section~\ref{sec:tube}.

Use actual integers \(m'=2e\Delta,\ t'=r\Delta\) and put
\(\mathcal D=(P_aP_u)^{m'}\). On monomials in the two \(V_j\)
of total degree at most \(m'\) define
\begin{equation}\label{polar:truncate}
 \mathscr T(V^\eta)=
 \sum_{\substack{\nu\le\eta\\|\nu|<t'}}
 \binom{\eta}{\nu}\prod_{j=a,u}
 P_j^{m'-\eta_j}(-R_j)^{\eta_j-\nu_j}(\Phi_j)_1^{\nu_j}.
\end{equation}
Extend linearly over the coefficient ring without \(V_a,V_u\).
The unrestricted sum is \(\mathcal D V^\eta\) by the binomial
theorem, valid also when \(p\mid m'\). The omitted terms lie in
\(((\Phi_a)_1,(\Phi_u)_1)^{t'}\). No inversion of \(P_j\)
at grid points is needed. The retained sum has partner second
degree below \(t'\) and does not increase total second degree.
Its main degree increases by \(\deg\mathcal D\le8Fe\Delta\).
The additional ordinary degree away from \(T\) is at most
\((4+3)m'=14e\Delta\), since the powers of \(P_a,P_u\)
cost at most \(4m'\) and the remaining factors at most \(3m'\).
No \(Y_{B,0}\) is introduced.

If \(L_0\) has at least \(r\) factors from \(\mathcal B\), both
\(\mathcal D L_0\) and \(\mathscr T(L_0)-\mathcal D L_0\)
have old order at least \(r\) in layer units, hence so does
\(\mathscr T(L_0)\). Otherwise set \(J=\prod_i f_i\) as in
\eqref{polar:inner} and use
\[
 \mathscr T(L_0)-\mathscr T(H')J
  =(\mathscr T(L_0)-\mathcal D L_0)
   -(\mathscr T(H')-\mathcal D H')J .
\]
The right side proves old order at least \(r\), since the
denominator multiplier \(\mathcal D\) is fixed for all inputs.
For degrees use the two terms on the left. Their partner second
degrees are bounded by \(r+3m_1\). We apply the pairing to
this difference as a whole. The omitted terms of
\eqref{polar:truncate} serve only to prove the order.

\subsection{The nonzero value and the two expansions}
Since \(q,P_2\) are free of \(V_a,V_u\), the two identities
\begin{equation}\label{polar:two}
\begin{aligned}
 \mathcal D q&=P_2^a\mathscr T(w)+\mathscr T(x),\\
 \delta^{6a}\mathscr T(w)&=(\delta^6/P_2)^a
                            (\mathcal D q-\mathscr T(x))
\end{aligned}
\end{equation}
hold in the polynomial ring. Define a scalar in \(K\) and a polynomial
by
\begin{equation}\label{polar:top}
\begin{aligned}
 c_\pi&=(\delta^{B_\delta}P_2^a)(\pi),\\
 F_*&=\upsilon^{m_1}\zeta_b^G
       \big(\delta^{B_\delta}\mathscr T(x)+c_\pi\mathscr T(w)\big),\\
 L'&=\beta\big(B_\delta+m_1+(5+\kappa)e\big)+BG+8Fe,\\
 L_w&=L'-\beta B_\delta-(5\beta+g_2)a .
\end{aligned}
\end{equation}
The two summands of \(F_*\) have main degrees at most \(L',L_w\)
respectively. We use the scalar substitution only to preserve
the value at \(\pi\). Indeed \eqref{polar:two} gives
\[
 F_*(\pi)=\upsilon(\pi)^{m_1\Delta}\zeta_b(\pi)^{G\Delta}
     \delta(\pi)^{B_\delta\Delta}\mathcal D(\pi)q(\pi)\ne0 .
\]
Here \(q(\pi)=\delta(\pi)^{5e\Delta}\) and all factors are nonzero
by Section~\ref{sec:tube} and \eqref{polar:lift}.
This argument needs no vanishing of \(x(\pi)\). The scalar
\(c_\pi\) is a coefficient over the residue field. It has no effect
on the arithmetic centres. The space \(\mathscr L\) allows sums of
different main degrees.

Use \(\mathcal K_i\) as above and the graphs of
Section~\ref{sec:graph}. Our goal, at every selected time \(t_j\)
and corner there, is
\begin{equation}\label{polar:target}
 \mathcal T\wedge K_1\le Y_1,\qquad
 F_*(\pi+_W\cdot)\in\mathscr I\big(K_2(t_j-\epsilon)\big).
\end{equation}
The first assertion holds level by level at the actual speeds by interpolation in
Section~\ref{sec:graph}. For the second we give the expansions
and check their degrees and orders before taking any intersection.

Write \(\varepsilon=\zeta_b-\upsilon_b-\delta_b\), an old error
of order at least one, since it is the \(p\)-th power of a first
component vanishing on the graph. In the first summand of
\eqref{polar:top} reserve \(G_1\) factors of \(\zeta_b\) and expand
the other \(G-G_1\) factors as \(\delta_b+\upsilon_b+\varepsilon\).
Set aside terms containing at least \(r\) errors. In the second
summand one representation keeps all \(G\) factors of \(\zeta_b\).
For the other, again expand only \(G-G_1\) factors and set aside
the same high orders. Terms with at least \(k\kappa e\) factors of
\(\upsilon_b\) have pole degree at most
\begin{equation}\label{polar:secondpole}
 L_2=\frac{L_w-\beta\kappa e}{B}
     =G-(25/4-5\lambda-1)km_1+8Fe/B .
\end{equation}
The equality follows by \(g_2a=25\beta m_1/4\) and \(e=a+\lambda m_1\).
In the remaining terms there are at least \(6ka\) factors of
\(\delta_b\), since \(G-G_1-r-k\kappa e>6ka\).
Use the second identity in \eqref{polar:two}. The term with
\(\mathcal D q\) contains \(\upsilon^{\kappa e}\), so the same
bound \(L_2\) applies. This leaves a second occurrence of
\(\mathscr T(x)\).

For both occurrences use \eqref{polar:truncate} and its order
calculation. Apart from old errors of order at least \(r\), we
are left with terms containing \(\mathscr T(H')\prod_i f_i\).
Each still has \(\zeta_b^{G_1}\upsilon^{m_1}\) and enough pure
\(\delta_b\) factors to take out \(\delta^{3m_1/2}\). More precisely
the remaining pure power is \(\delta_b^{kv}\) with
\begin{equation}\label{polar:budget}
 v\ge v_{\min}=\min\{B_\delta,(G-G_1-r)/k-\kappa e-6a\}-3m_1/2 .
\end{equation}
Here \(kv\Delta\) is an integer. In the first occurrence we had
at least \(kB_\delta\) copies before the extraction. In the second,
out of \(G-G_1\) copies we have spent fewer than \(r+k\kappa e\)
on errors and \(\upsilon_b\), and \(6ka\) on \eqref{polar:two}. Thus \eqref{polar:inner}
replaces the indicated product together with the factors just
taken out by \(P_1^{a_1}w_1+\zeta_b^{G_1}x'\), where
\(w_1=\zeta_b^{G_1}w'\). Since \(km_0=r\), the term with \(x'\)
has old order at least \(r\).

One representation of \(w_1\) exhibits its numerator power \(G_1\).
For the second expand all its factors of \(\zeta_b\) as above.
If there are fewer than \(r\) errors and fewer than \(km_1\)
factors of \(\upsilon_b\), use \(G_1-r-km_1>2ka_1\) to substitute
\[
       \delta^{2a_1} w'=(\delta^2/P_1)^{a_1}(q_1-x').
\]
Again \(x'\) gives old order at least \(r\), while \(q_1\)
contains \(\upsilon^{m_1}\). Every remaining term of this
representation therefore saves at least \(\beta m_1\) in main
degree when estimating poles. The resulting bound is
\begin{equation}\label{polar:firstpole}
 L_1=G_1+\frac{(21/8)\beta m_1-(13\beta/8+g_1)a_1-\beta m_1}{B}
     =G_1-(119/32-13\lambda/8)r .
\end{equation}
In both representations the ordinary degree in integer rows apart
from \(T\) is at most \(7Sm_1\), by the second grading
\((21/8)Sm_1+64G_1<7Sm_1\). The total second degree is at most
\(3m_1\). Each complete term involves at most one such replacement.

\subsection{Elimination outside the first pair of representations}

Keep \(w_1\) intact. In each surviving term of either occurrence
of \(\mathscr T(x)\) keep the pure factors \(\delta_b^{kv}\)
of \eqref{polar:budget} and the powers of \(\upsilon_b\) separate.
The remaining coefficient has ordinary degree in the integer rows
apart from \(T\) bounded by
\[
 U=S\big((\kappa+5)e+3m_1+a+2r/k\big)+14e ,
\]
and second degree at most \(2e\). Indeed the product in \(x\)
uses at most \(S(\kappa+5)e\) by the second grading.
The factor \(P_1^{a_1}\) uses at most \(13Sa_1/8<3Sm_1\), and
\((\delta^6/P_2)^a\) at most \(Sa\). The fewer than \(r\)
errors \(\varepsilon\) use at most \(Sr/k\), and
\eqref{polar:truncate} adds at most \(14e\).
We expand into monomials keeping each indicated error as a whole.
New errors in the following substitutions will also be kept intact.

\emph{Remainders and the two choices for \(Z\).}
For each original occurrence of \(Y_{B,0}\) use
\begin{equation}\label{polar:remainder}
 E_B=T_0^{F+4}Y_{B,0}-T_0^{4+c_B-F}Y_{U,0}^{2F}
                +T_0^{4+c_B-c_A-c_Z}Y_{A,0}M'_0Y_{Z,0}.
\end{equation}
The powers are nonnegative by \eqref{tube:weights}. This is
\(-T_0^{F+4+c_B}f_c\), so \(E_B\) has old order at least \(1/p\).
Solve for \(Y_{B,0}\) using \(F+4\) powers of \(T_0\), leaving
at most one \(Y_{B,0}\) inside the error and none outside it.

For a given monomial after expansion, let \(z\) count the original
\(Y_{Z,0}\)'s outside the errors and \(w_0\) the new triples
\(Y_{A,0}M'_0Y_{Z,0}\) from \eqref{polar:remainder}, in actual
numbers. Keep the first two factors of every such triple until
polarization. Write \(A\) for the six-row tuple \(\mathbf A\) of
\eqref{graph:incidence}. We choose its last row by
\begin{equation}\label{polar:six}
 A=(X,M',J_a,J_u,Y_A,Z^\flat),\qquad
 Z^\flat=\begin{cases}
 Y_Z& (z\le w_0),\\
 T^{F/2}Y_Z&(z>w_0).
 \end{cases}
\end{equation}
Both families of grid points are already fixed. If \(z>w_0\),
the conversion costs \((z+w_0)F/2\le zF\) powers of \(T_0\),
paid from the original \(z\) first components. Every unit of
ordinary degree of these six rows then has main degree at least
\(F/2\). If \(z\le w_0\), each triple has main degree
\((c_A+F+c_Z)/p>2F/p\). Its excess over \(3F/(2p)\) covers
the deficit of one original \(Y_{Z,0}\). In this case too the
\emph{total} main degree of the factors to be polarized is at
least \(F/2\) times their ordinary degree.

\emph{The two quadratic equations.}
With the rows of \eqref{polar:lift}, define
\[
 D_j^*=(D'_j)^2-4X\Phi_j,\qquad
 W=D_a^*D_u^*=T^{6F}D_w,\qquad
 E=T^{14F}(-mD_m N_aN_u D_e)
\]
using normalized coordinates on the right. In fact
\(D_j^*=9J_j^2M'^2-4X^2(M'^2+X^2J_j^2)\), which uses no
partner. The factors \(m,D_m,N_a,N_u,\Delta_+,\Delta_-,au\)
have denominators dividing \(X\) to the respective powers
\(2,4,5,5,5,5,2\), totaling \(28\). This proves polynomiality
of \(E\) in the raised rows, with combined partner degree at most
eight from \(N_aN_u,\Delta_+\Delta_-\). Consequently
\[
 \delta_b^{kv}=\bar T^{(\beta-20kF)v}\bar W^{kv}\bar E^{kv}.
\]
This is an identity of first components to the indicated powers,
also when \(v\Delta\) itself is not integral, because every exponent
is a multiple of \(kv\Delta\) by an integer.

For \(A'=T^dY_l\) in the conversion, use the actual identities
\[
 T_1=\frac{X_1}{(F/2)T_0^{p(F/2-1)}},\quad
 Y_{l,0}=T_0^{-d}A'_0,\quad
 Y_{l,1}=T_0^{-pd}A'_1-\frac{2d}{F}
              T_0^{-p(d+F/2)} X_1(A'_0)^p .
\]
Here \(0\le d\le F/2\) and \(p>F\). To remove the raised partner
component \(Y_1\), write
\((\Phi_j)_1=\overline{D'_j}Y_1+R_{j,0}^{\circ}\), taking the
constant term in this new \(Y_1\), as distinct from the constant
term \(R_j\) in \(V_j\) in \eqref{polar:truncate}.
Writing \(i\) for the index other than \(j\) gives
\begin{equation}\label{polar:second}
 \bar W Y_1=\overline{D_i^*}
 \left[
    \big(\overline{D'_j}(\Phi_j)_1-4\bar X(\Phi_j)_0^pY_1\big)
                  -\overline{D'_j}R_{j,0}^{\circ}
 \right].
\end{equation}
The parenthesis in the bracket is an old error of order at least
one. In the other term \(R_{j,0}^{\circ}\) has at most \(2p\)
copies of \(Y_0\), since each ordinary monomial of \(\Phi_j\)
has at most two \(Y\)'s and a carry uses \(p\) first components.
Thus at most \(3p\) new \(Y_0\)'s occur. Each resulting term has
at most one second component. For the remaining first components use
\begin{equation}\label{polar:quadratic}
 X_0Y_0^2=3J_{j,0}M'_0Y_0-X_0((M'_0)^2+X_0^2J_{j,0}^2)+(\Phi_j)_0 .
\end{equation}
The last term has old order at least \(1/p\). With this term
kept as one error each replacement reduces by at least one the
number of \(Y_0\)'s still to be processed. At the end at most one
of each kind remains, outside the errors.

\emph{Clearing the denominators.}
A first component initially costs at most \(F/2\) powers of \(T_0\)
for conversion and \(F/2\) for \eqref{polar:quadratic}. For the
remainder use the \(F+4\) bound and for the new \(Z\)'s use
the payment from the original \(Z\)'s above. The new \(Y_A,M'\)
need no conversion. The inverse formula for any second component
costs at most \(Fp\) powers of \(T_0\). At most \(3p\) new partner
first components require quadratic elimination, or \(p\) in the
term with \(X_1\). Thus \(6Fp\) per second component suffices.
The factor \(\bar E^{kv}\) contributes at most \(8pkv\Delta\)
partner first components, costing a further \(4kFv\) in main degree.
The factor \(\bar W^{kv}\) supplies one copy per use of
\eqref{polar:second}. Indeed from \eqref{polar:parameters}
and \eqref{polar:budget} we have
\begin{equation}\label{polar:clear}
 kv>2e,\qquad
 \frac{(\beta-24kF)v-(F+4)U-12Fe}{\beta\kappa e}>.03124999.
\end{equation}
For instance substitution gives \(v_{\min}/(\kappa e)>1.649999999\)
and \(U/(S\kappa e)<1.000000001\), while
\(1-24k/S=5/8\). These imply both strict inequalities.
The substitutions therefore hold in the polynomial ring in each
complete term. Group the remaining \(T_0\)'s into powers of \(X_0\)
with a remainder of exponent below \(F/2\).

If the sum of the old error orders is at least \(r\), the
whole resulting term has old order at least \(r\). Otherwise
the errors together have pole degree at most \(r\).
Indeed \(\varepsilon\) has main degree \(B\),
\(E_B\) has \((F+4+c_B)/p\), the parenthesis in
\eqref{polar:second} has \(4F\), and \((\Phi_j)_0\)
has \(5F/(2p)\). These are bounded by \(B\) times the respective
orders. The two remaining partner first components and the
ungrouped power of \(T_0\) cost at most \(3F/B\) in layer units.
The other factors outside \(w_1\) are powers of \(Y_{U,0}\)
and monomials in the six rows. For the latter their ordinary
degree is at most \(2L'/F\) by the main degree estimate in
\eqref{polar:six}, and their second degree is at most \(2e\).

\subsection{Polarization of six rows in positive characteristic}
Here we use actual exponents. Set
\[
 K_R=2N/F=2^{117},\qquad K_+=N/(\kappa\beta)=2^{37},
 \qquad d_s=32\Delta,\qquad M_s=2^{146}.
\]
First treat the six rows \(A\) as independent variables.
Every monomial of ordinary degree \(\ell\le K_R\Delta\)
and second degree at most \(b\le2e\Delta\) belongs to the span of
\begin{equation}\label{polar:span}
 A^D W_0(C_s(A)),\qquad
 C_s(A)=A_1+_W\sum_{i=2}^6 s_i A_i,\qquad 1\le s_i\le M_s ,
\end{equation}
where the sum is in the Witt ring and \(s_i\) are integer Witt vectors.
Here \(A^D\) has ordinary degree below \(161\Delta\), \(W_0\)
is a monomial of one row, and the two ordinary degrees sum to
\(\ell\), with sum of second degrees at most \(2b\).

To prove this let a linear functional \(\Lambda_0\) vanish on
the indicated span. Fix \(\ell,b\) and induct on the actual second
degree \(b'\le b\) of the target. Divide its six first exponents
by \(p^{\alpha+1}\) and six second exponents by \(p^\alpha\).
The remainders give a monomial \(A^E\) of ordinary degree
below \(12p^\alpha<\Delta\). The sums \(h,l\) of the respective
quotients satisfy \(h+l\le K_R\Delta_0<p\). For each one-row
monomial \(W_0\) of ordinary degree \((h+l)p^\alpha\)
and second degree at most \((l+\min(h,l))p^\alpha\), put \(S_1=1\)
and consider
\[
              \Lambda_0\left(A^E W_0\left(\sum_{i=1}^6 S_i A_i\right)\right)
\]
as a polynomial in five Witt vectors \(S_i\).
At a grid point the argument of \(W_0\) is the Witt sum of
\(C_s(A)\) and \(\sum_{i=2}^6\epsilon_i A_i\), for the increments
\(\epsilon_i\). Take joint coefficients of ordinary degree below
\(d_s\) in each increment. The ordinary degrees of each component
of \(\epsilon_i A_i\) in its two sets of variables agree. Addition
uses only first components in the carry. Hence beyond \(A^E\)
the residual monomial in \(A\) has ordinary degree below \(5d_s\),
with the rest in \(C_s(A)\). Total ordinary degree is preserved,
and the sum of second degrees is at most
\(b'+\min(h,l)p^\alpha\le2b\). Thus every such joint coefficient
is zero under \(\Lambda_0\).

Apply Lemma~\ref{graph:trapezoid} one axis at a time, fixing the
low coefficients in the other increments. The ordinary degree
and second degree on the current axis are bounded by
\(K_R\Delta,\ 2b\le K_+\Delta\) respectively, since \(4e<K_+\).
The vanishing just proved gives order at least \(d_s\) in ordinary
units, or \(pd_s\) with weights \(1,p\). The first coordinates
of the grid are distinct. For
\(H=K_R/32,\ K'=K_+/32\) we have
\(H\ge K'\ge1,\ 2HK'=2^{145}<M_s,\ 8M_s H/K'<p^2\).
The lemma first makes each fixed coefficient identically zero
in the current axis, so the same reasoning releases all five axes.
Multiplication by a fixed Witt unit takes \(W_0\) to a linear
combination with the same ordinary degree and no larger second
degree. Factoring \(S_1\) out of the sum therefore proves the
identity for any unit \(S_1\). It holds for every \(S_1\) since
a polynomial over the infinite field \(K\) vanishing wherever
\(S_{1,0}\ne0\) vanishes identically.

Put
\[
 a_i=A_{i,0}^{p^{\alpha+1}},\quad b_i=A_{i,1}^{p^\alpha},\quad
 s_i=S_{i,0}^{p^{\alpha+1}},\quad u_i=S_{i,1}^{p^\alpha},
 \qquad j_0=\min(h,l).
\]
Choose the exponents of \(W_0\) to be \((h-j_0)p^{\alpha+1}\)
and \((l+j_0)p^\alpha\). Take the part of total degree
\(j_0p^\alpha\) in the \(S_{i,1}\). In each term \(j_0\)
factors come from the second components of the directions. Among
the other \(l\) factors every use of a carry makes the actual
second degree of the target less than \(b'\), so induction kills
it under \(\Lambda_0\). The rest is
\[
 \binom{l+j_0}{j_0} A^E
      (s\cdot a)^{h-j_0}(u\cdot a)^{j_0}(s\cdot b)^l .
\]
The scalar is nonzero since \(h+l<p\). For \(h\le l\) the two
sets of free direction variables separate the powers of \(a,b\),
and all relevant multinomial coefficients are nonzero. For
\(h>l\) put \(m''=h-l,\ E_+=a\cdot\partial_b,\ E_-=b\cdot\partial_a\).
The direction coefficients span, apart from \(A^E\), the image of
\(E_+^{m''}\) from bidegree \((l,h)\) to \((h,l)\).
Indeed apply it to \((u\cdot a)^l(s\cdot b)^h\), obtaining the
factor \(h!/l!\) and the displayed powers. These polynomials are
considered in the independent variables \(a,b\).

For a nonzero source vector \(v\) let \(q'\) be largest with
\(E_-^{q'}v\ne0\), so \(q'\le l\). The commutator
\([E_+,E_-]=\deg_a-\deg_b\) gives
\([E_-^t,E_+]=tE_-^{t-1}(-\deg_a+\deg_b+t-1)\)
by summing over the \(t\) positions. Thus for \(1\le i\le m''\),
by successive application to \(E_+^{i-1}v\),
\begin{align*}
 E_-^{q'+i+1}E_+^iv&=0,\\
 E_-^{q'+i}E_+^iv&=(q'+i)(m''+q'-i+1)
                         E_-^{q'+i-1}E_+^{i-1}v .
\end{align*}
Both factors are between one and \(h<p\). This proves injectivity,
and the dimensions agree by exchanging variables. Hence in all
cases \(\Lambda_0\) kills the target, proving \eqref{polar:span}
by linear duality. Only now substitute the six actual rows of
\eqref{polar:six}, using \(2L'/F<K_R\) as checked below.

\subsection{Degree bounds for complete products}
Resume the convention of dividing degree and order bounds by
\(\Delta\). Fix a term in \eqref{polar:span} with its family and
direction, restoring all the complementary factors, including \(w_1\).
At every prescribed radius \(1\le d\le2^{150}\) expand this same
polynomial by
\[
 C_s(A)=d^{-1}R+_W\Xi,\qquad \Xi=C_s(A)-_W d^{-1}R .
\]
Here \(d^{-1}\) denotes the Witt inverse. On the incidence graph
\(\Xi\) vanishes in both components. By the Witt increment rules
its first and second components have orders at least \(1/(8p),1/8\)
in actual units for the weights \(\lambda_i=1/D_i\). These follow
by using \(1/p,1\) on the old variables and \(1/(8p),1/8\)
on \(R\). The carry in the displayed addition uses only first
components. After expansion, terms with ordinary degree at least
\(8r\) in \(\Xi\) have incidence order at least \(r\).
The counts of old errors and of incidence errors are made separately.

For all complete terms, including the high orders set aside earlier
and both representations whenever used, the following are upper
bounds.
\begin{equation}\label{polar:degrees}
\begin{aligned}
 \deg T&\le L',&
 \deg Y_\zeta&\le G,\\
 \deg_{\rm int}&\le C_{\rm int}=2L'/F+7Sm_1,&
 \deg_+&\le C_+=4e+3m_1,\\
 \deg Y_B&\le C_B=t_B e+7Sm_1,&
 \deg_{bv,+}&\le C_{bv,+}=r+3m_1,\\
 \deg_{bv}&\le C_{bv}
   =U+7Sm_1+8k(B_\delta+G/k+10e)+6e .
\end{aligned}
\end{equation}
Here \(\deg_{\rm int}\) counts total ordinary degree in
\(Y_a,Y_b,Y_m,Y_u,Y_v,Y_A,Y_B,Y_Z,R\). In particular the
homogenizing variable \(Y_{U,0}\) has weight zero in this count.
The symbol \(+\) denotes second degree, over all rows unless
restricted to the two partners \(b,v\).

To verify these bounds, first consider complete terms before
elimination. Their main degree is at most \(L'\) since every
substitution to this point is homogeneous in each summand.
The second grading before specialization, with the increase
from \eqref{polar:truncate}, bounds the ordinary integer degree
by \((L'-8Fe)/F+14e\), allowing also \(7Sm_1\) for the
inner representations. Indeed for the factors preceding truncation
each unit of the second grading has \(F\) units of main degree
in the projected products of \eqref{polar:decompose} and
\eqref{polar:inner} as a whole. The factors \(P_i\) have an
additional \(g_1\) or \(g_2\) in main degree. Removing \(P_2^a\)
to get \(w\) leaves second grading at most
\((5+\kappa)Se-5Sa\), still covered by the first summand's
budget. For \(\delta^6/P_2\) use second grading \(S\), with the
deficit \(g_2\) per factor covered by the same subtraction in \(L_w\).
Equivalently, in the second summand use the larger bound
\((L_w+g_2a-8Fe)/F\) before the increase of \(14e\).
The error difference following \eqref{polar:truncate} uses the
same estimates for each of its two short terms.

In elimination the main degree is preserved until polarization.
The error \(E_B\) has main degree at least \(2F/p\) and at most
three integer first components in each monomial.
The error \(\varepsilon\) uses at most 25 ordinary integer degrees
for main degree \(B\). The other separated errors are in raised
rows, each of main degree at least \(F/2\) per ordinary unit.
For the polarized part use \eqref{polar:six} on the whole target
monomial. Each ordinary unit after \eqref{polar:span} and the
incidence expansion contributes at most \(F/2\) to the \(T\)
degree and at most one to \(\deg_{\rm int}\). This follows by
expanding the six actual rows and \(R\) using Witt multiplication
and addition, which preserve the ordinary homogeneous degree of
a row under multiplication by a constant and under row addition.
Thus the original main degree of each part pays the resulting
\(T\) degree and, separately, \(F/2\) times the ordinary integer
degree outside \(w_1\). The \(T\) degree of \(w_1\) is covered
by its own main degree, and \(7Sm_1\) covers its integer degree.
The outer second degree at most doubles from \(2e\), with \(3m_1\)
allowed separately for \eqref{polar:inner}. The numerator is absent
from the six rows and the ordinary powers, and the two expansions
use at most \(G\) original copies of \(\zeta_b\) altogether.

The fourth grading bounds the remainder degree in the outer
products by \(t_B e\). Neither truncation nor polarization
introduces \(Y_B\), and \eqref{polar:remainder} preserves at most
one original copy. The inner identity can add at most \(7Sm_1\).
For the two partners, \(U\) covers the outer coefficients including
truncation and \(7Sm_1\) covers either inner representation.
Allow separately up to eight ordinary partner degrees per copy
of \(\delta_b\) or \(\varepsilon\), from \(N_aN_u\) and
\(\Delta_+\Delta_-\). The count \(k(B_\delta+G/k+10e)\)
includes all pure factors and also allows the powers in \(q\),
\((\delta^6/P_2)^a\) and \(P_1^{a_1}\), since
\(5e+a+13a_1/8<10e\). The factor \(W\) uses no partner.
Each second component processed by \eqref{polar:second} gives
at most three ordinary partner degrees even inside the error,
costing at most \(6e\) more, and \eqref{polar:quadratic} never
increases partner degree. The second degree in the partners
after truncation, including the short difference or the single
inner replacement, is at most \(r+3m_1\). These substitutions
do not increase it, and neither partner occurs in the six rows.
This proves \eqref{polar:degrees}.

We may now put \(Y_{U,0}=1\) and translate by \(\pi\).
In each full row the second component of the translation is
\(\pi_1+h_1+\mathcal C(\pi_0,h_0)\), with carry of degree
less than \(p\) in \(h_0\). Thus ordinary degree in each row,
second degree and all pole bounds are preserved as upper bounds.
Orders at a graph centre become orders at its translate by
\(-_W\pi\). In particular the original numerator zero becomes
\(-\pi_\zeta\).

For clarity the following table gives the strict upper bounds
obtained by dividing each degree bound plus the indicated reserve
by \(h_iN\) from Section~\ref{sec:law}. For the rows grouped with
\(R\) we use the largest required reserve. Each comparison is by
substitution in \eqref{polar:parameters}, \eqref{polar:top}
and \eqref{polar:degrees}.
\begin{center}
\begin{tabular}{lrrr}
\toprule
Degree & Bound & Reserve & Ratio below\\
\midrule
\(T\) & \(L'\) & 6 & .993889666\\
\(Y_a,Y_u,Y_m,Y_A,Y_Z,R\) & \(C_{\rm int}\) & 48 & .993889666\\
\(Y_b,Y_v\) & \(C_{bv}\) & 6 & .842906990\\
\(Y_B\) & \(C_B\) & 3 & .980068000\\
Second, except \(b,v\) & \(C_+\) & 24 & .991083189\\
Second, \(b,v\) & \(C_{bv,+}\) & 3 & .978973292\\
\(Y_\zeta\) & \(G\) & 3 & .932334196\\
\bottomrule
\end{tabular}
\end{center}
This puts the translates of all complete terms in \(\mathscr L\).
The same substitutions give
\begin{equation}\label{polar:heavy}
 L'+2F C_{\rm int}+BG<5.435616N,\qquad
 C_{\rm int}+280\cdot8<K_R,\qquad C_++280\cdot8<K_+ .
\end{equation}
The loss in the first test of \eqref{graph:heavy} is at most
\(4(2+2F(15+16)+B)<8B\), which fits below \(7N\)
after \eqref{polar:heavy}. The losses for the second test and for
\(\Omega\) are at most \(64\). For the pole test the loss is
\(4(1+(2+30F)/B)<6\). The pole degree is at most the first
bound of \eqref{polar:heavy} divided by \(B\), since
\(c_l\le2F\) on the integer rows. Consequently all complete
terms pass the degree tests of \eqref{graph:heavy}, \(\Omega\)
and \(Z(H_c)\) by \eqref{pair:order} and its upper step criterion.

\subsection{Pole bounds and the order of the intersections}
Consider a term for which both order counts are small, with old
errors totaling less than \(r\) and ordinary degree in \(\Xi\)
less than \(8r\). Outside \(w_1\) its pole degree is at most
\[
 E_1=r+\frac{F+1}{B}(8r+161)+\frac{3F}{B}.
\]
Indeed the errors and the remaining first components have already
been counted after \eqref{polar:clear}. Since the six rows have main
degree per unit at most \(F+1\) by \eqref{tube:weights} and
\(R\) has pole degree zero, each unit of ordinary degree
in the residual monomial of \eqref{polar:span} or in
\(\Xi\) costs at most \((F+1)/B\). Powers of \(Y_{U,0}\) likewise cost
zero. With \eqref{polar:firstpole} and \eqref{polar:secondpole}
the two margins are
\begin{align*}
 \gamma_1-6-L_1-E_1
    &=(119/32-13\lambda/8)r-57-E_1>.30322265,\\
 \gamma_2-280-L_2
    &=(25/4-5\lambda-1-3/16)km_1-280-8Fe/B\\
    &>26733954576612 .
\end{align*}
Thus the respective low pole representations meet the strict
bounds for \(Z(\gamma_1), Z(\gamma_2)\). The numerator orders
\(G_1,G\) suffice for \(O(\theta_1),O(\theta_2)\), respectively.
Indeed the numerator step requires the original first-column reading
at its zero to be at least \(-\theta_i\Delta\) after shifting the
corner. In \eqref{pair:grid} the extra cost for this singleton
is at most \(2(101/100)+1/256<3\). The numerator powers give the
stated ordinary orders because \(\zeta_b=Y_{\zeta,0}^p\) after
specialization.

Fix the corner and the grading tuple throughout. Use the ordered
operator of \eqref{pair:operator} with the unit-speed readings at
\(-\epsilon\). Say that a polynomial annihilates a space if its
translate maps that space into \(H_A\) under this pairing. We
apply the linearity rules following \eqref{pair:operator} only
after multiplying back the full complementary factors. Write
\[
 Y^+=(\Gamma_+\vee Z(H_c))\wedge\mathcal W,\qquad
 Y^{(2)}=(Y_1\vee Z(H_c))\wedge\mathcal W
\]
for the intermediate spaces in \eqref{cut:construction}. We use
the same unit-speed readings in all these spaces.

First every complete term with old order at least \(r\) annihilates
\(\Gamma_+\) and \(Z(H_c)\), hence \(Y^+\) and \(K_1^+\).
Indeed the order is supplied by factors on the eighteen old
blocks, independently of the centre in \(R\). The cost in
\eqref{pair:grid} for all three grids is below \(55<r\) by
Section~\ref{sec:graph}. The other tests follow from
\eqref{polar:heavy}. Such a term also annihilates \(\Omega\),
so by \eqref{graph:cuts} it annihilates every \(U_s\) and \(Y_1\).

Next fix one complete direction term prior to the expansion in a
radius. At each radius the terms of incidence order at least \(r\)
annihilate \(\Gamma_{s,d}\). For each remaining term of low old
order, the first representation of \(w_1\) annihilates
\(O(\theta_1)\). Its second representation is a sum of terms
annihilating \(Z(\gamma_1)\) and old errors annihilating \(Y^+\).
Thus the same complete polynomial annihilates
\(Y^+\wedge O(\theta_1)\) and \(Y^+\wedge Z(\gamma_1)\), hence
\(K_1^+\). For this radius the fixed direction term therefore
annihilates \(K_1^+\wedge\Gamma_{s,d}\). The term was fixed
before the radius was varied and also annihilates \(\Omega\).
It follows that it annihilates \(U_s\). We may now sum over
directions and both families to conclude that both occurrences
of \(\mathscr T(x)\), with their respective outer factors,
annihilate \(Y_1\). They also annihilate \(Z(H_c)\), hence
\(Y^{(2)}\).

Finally the second summand of \eqref{polar:top} in its first
representation annihilates \(O(\theta_2)\). Its other representation
has terms annihilating \(Z(\gamma_2)\) by \eqref{polar:secondpole},
and terms annihilating \(Y^{(2)}\) by the preceding two paragraphs.
It therefore annihilates both branches of \(K_2\).
The first summand already annihilates \(Y^{(2)}\).
Adding gives the desired conclusion for the unit-speed space.
By \eqref{cut:averages} the actual first-column group averages
have speed one and the second-column speeds satisfy \(v_i\le1\).
The actual step \(K_2(t_j-\epsilon)\) is therefore contained
in that space, as shown in Section~\ref{sec:cut}. This holds for
every grading tuple and proves \eqref{polar:target}. The constant
term needed in \eqref{pair:conclusion} is \(F_*(\pi)\), whose
nonvanishing was proved for the sum in \eqref{polar:top}.
\section{Trace words and simultaneous approximations}\label{sec:path}

\emph{Proof of Proposition~\ref{strategy:path}.}
Assume $\log_2 L>8926$. We apply the second row of
Lemma~\ref{strategy:rank}. On the residue side we construct one
polynomial from the four pairs of extreme terms of the two words.
Its two representations give simultaneous tests on the two parts
of a single intersection. On the arithmetic side we estimate the
relative rank for that same intersection.

\subsection{The nine integers and their rational parametrization}
Suppose to the contrary that
\begin{equation}\label{path:assume}
 (24D+8)D\,\mathcal A\leq(1-\kappa)L,\qquad
 \mathcal A=E_1+E_2+8D^2,\qquad
 \begin{cases}
 \kappa=1/6,&1\leq D\leq D_*,\\
 \text{or }\kappa=1/32,&1\leq D\leq 8 .
 \end{cases}
\end{equation}
Here $D$ bounds both denominators. We can replace it by the larger
denominator since the left hand side is increasing in $D$.
We have $L>10D(E_i+4D^2)$ on both sides by \eqref{path:assume}.
Use the letters $d_i,V_i,Y_i,q_i,k_i$ of Section~\ref{sec:descent}
for the two triples, with the empty sequence of exchanges when
$q_i=1$. Define
\[
 \Delta_i=d_i^2-4,\qquad H_i=V_i^2-d_iV_iY_i+Y_i^2,\qquad e_i^2=\Delta_i .
\]
Write $M_i(d_i,V_i,Y_i)$ for the polynomial giving the final trace by
the reverse exchanges. If the word has one letter, $M_i=V_i$.
Otherwise the first exchange gives $V_iY_i-d_i$, and every subsequent
one replaces a coordinate by the product of the other two minus that
coordinate. By induction on concatenation, a trace of length $l$
has degree at most $l$ and sum of absolute coefficients at most
$2^{2l-1}$. Indeed the displaced coordinate has degree bound at most
$l-1$, and the two factors have lengths summing to $l$.
At our point $M_1=M_2=3m$ and $H_i=-d_i^2$.
These identities will be imposed as relations in the auxiliary
polynomial ring.

For the degree estimates number the words so that $q_1\leq q_2$.
This numbering permutes the associated functions together with the
words. The parametrization below keeps the original order of the two
triples. Put
\[
 H=D_*=2^{26},\quad u_i=2^{\lfloor\log_2q_i\rfloor},
 \quad u_\flat=u_1,\quad w_i=H/u_i,\quad K_\flat=H/u_\flat .
\]
In particular $w_i\leq K_\flat$ and $q_iw_i<2H$. In this section use
\begin{gather*}
 F_0=2^{65}=8192H^2,\quad B=16F_0=2^{69},\quad S=16H,
 \quad k=32K_\flat,\quad \beta=kB,\quad g=512H,\\
 P=2^{150},\quad N=P/4,\quad X=3787,\qquad J=L2^{-3783}.
\end{gather*}
Thus $\log_2J>5143$. Choose $W$ as in Section~\ref{sec:chain}.
Let $t_0=2^{h_0'}$ with $h_0'$ the least positive integer such that
$W^4h_0'\log2>1.001J$. Since $J>1000W^4$, we have
$1.001J<W^4\log t_0<1.01J$. Take
\[
 t=t_{\rm ar}=t_0^{2^{3718}W^4},\qquad
 F=\frac{L}{\log t}\in\left(\frac{100F_0}{101},\frac{1000F_0}{1001}\right),
 \qquad N_0=4\lceil F/u_\flat\rceil\leq4F_0/u_\flat .
\]
In addition to the six integers $d_i,V_i,Y_i$ we use $U=t$ and the
quotient $A$ and remainder $C$ in
\begin{equation}\label{path:quotient}
 Z=V_1V_2d_1d_2\Delta_1\Delta_2,\qquad
 \xi_Z=\log_t Z,\qquad t^{N_0}=AZ+C,\qquad 0\leq C<Z .
\end{equation}
Here $Z$ and $C$ are local to this section. Give each of the six
coordinates $l$ the weight $c_l=\max(1,\lceil\log_t l\rceil)$ and set
\[
 c_U=1,\qquad
 c_A=N_0-\lfloor\xi_Z\rfloor,\qquad
 c_C=\max(1,\lceil\xi_Z\rceil).
\]
The bound \eqref{descent:asymptotic} gives
$\log V_i\leq L/q_i+\log d_i+3$, $\log V_i\geq L/q_i-3$.
Also $Y_i\leq V_i\leq d_iY_i$ by the Markov equation.
By \eqref{descent:bound} and \eqref{path:assume} we have
$\sum_i\log d_i\leq\mathcal A$ and $q_i\mathcal A/L\leq 1/32$.
Since $F/H>2^{38}$ and $\log t>1$, this gives
\begin{equation}\label{path:weights}
 \begin{aligned}
 c_l+1&\leq (1+1/32)F/q_i+5<1.1F/q_i
                  &&(l=d_i,V_i,Y_i),\\
 F/H-3\leq\xi_Z&\leq 2F/u_\flat+(4\mathcal A+6)/\log t
                        <2.13F/u_\flat,\\
 F_0/(2H)&<c_A,c_C\leq4F_0/u_\flat,\qquad c_A+c_C\leq N_0+1 .
 \end{aligned}
\end{equation}
Indeed $N_0-\xi_Z>1.87F/u_\flat$ and $\xi_Z\geq\log_t V_i$.
The weights of the quotient and remainder also apply if $C=0$.

The four relations used below are
\begin{equation}\label{path:relations}
 H_i+d_i^2=0\ (i=1,2),\qquad M_1-M_2=0,\qquad U^{N_0}-AZ-C=0 .
\end{equation}
At the prescribed point the rational coordinates are
\[
 T=1/t,\qquad X_l=l/t^{c_l},\qquad X_U=1,\qquad
 Z_\zeta=1+t^{-B}.
\]
Here $l$ ranges over the six coordinates and $A,C$.
The distinguished coordinate $Z_\zeta$ has weight $B$. Its numerator
$w=t^B+1$ is coprime to $t_0$. We have
\[
 16L=2^XJ<D_t=\log(t^B)<1.01\cdot2^XJ,\qquad
 D_t\leq\log w\leq D_t+1 .
\]

We need the identities \eqref{path:relations} on a rational graph
through the prescribed point. The independent parameters are
$(r,s,z,U,A)$ with first three values $a/m,b/m,(v-b)/(u-a)$ at that
point. Put
\[
 h_0=1+r^2+s^2,\qquad D_0=rs(1+z^2)-h_0z,\qquad
 K_0=h_0(s+zr)-2rs(r+zs),\qquad W_0=3rsD_0 .
\]
The five coordinates representing $(3a,3b,3m,3u,3v)$ are
\begin{equation}\label{path:param}
 \frac{3h_0}{W_0}
 (rD_0,sD_0,D_0,rD_0+K_0,sD_0+zK_0).
\end{equation}
Indeed $3m=h_0/(rs)$, and substitution of $(r+x,s+zx)$ in the
second equation gives $x(D_0x-K_0)/(rs)=0$. At the prescribed point
$x\ne0$. Apply to \eqref{path:param} the two fixed sequences of
exchanges and the same permutations as at the integer point. This
gives the six rational functions $d_i,V_i,Y_i$. The exchanges are
involutions, so both reverse words give the third coordinate of
\eqref{path:param} identically. Use \eqref{path:quotient} to define
$Z$, set $C=U^{N_0}-AZ$ and divide the coordinates by $U$ to the
indicated powers. Complete the graph with $T=1/U$, $X_U=1$ and
$Z_\zeta=1+U^{-B}$.

All rational grids used below are fixed before the residue
characteristic is chosen. At a point where each parameter is taken
either from its grid or from the prescribed point we have
$r,s,U>0$ and $z<0$. Indeed $3abm-a^2-b^2$ is strictly increasing
in each of $a,b$ on $[1,m]^2$, so the differences $u-a,v-b$ have
opposite signs. Thus $W_0>0$ also on these mixed grids. Choose
an odd prime $p$ sufficiently large that all parameters and centres
are integral at $p$ and that $U,W_0$ are units at all these points.
At the prescribed point also exclude
the prime divisors of $tw$, $d_i,H_i,\Delta_i$ and the numerator and
denominator of
\[
 \prod_{\varepsilon,\nu\in\{+,-\}}
 (b_1^\varepsilon-b_2^\nu).
\]
This product is nonzero by Lemma~\ref{descent:separation}.
To see that it is rational, first form it in
$\Q[\mathsf e_1,\mathsf e_2]/(\mathsf e_1^2-\Delta_1,\mathsf e_2^2-\Delta_2)$ with $e_i=\mathsf e_i$.
The $\mathsf e_i$ are units there. Each separate sign change permutes the
factors. In the basis $1,\mathsf e_1,\mathsf e_2,\mathsf e_1\mathsf e_2$ only the constant can
therefore occur, even if the quadratic fields coincide. These
exclusions are finite.
We evaluate integral rational coordinates at $p$ in the Witt ring
of length two, or in its first component when only that component
is used. Denote this evaluation at the prescribed point by $\pi$.

\subsection{A single polynomial for the four ratios}
Work over $\mathbb K=\overline{\mathbb F}_p$. For a Witt vector
$X=(X_0,X_1)$ assign weights $1,p$ to its entries. The carry in the
second component of a sum is
\[
 C_p(X_0,Y_0)=\big(X_0^p+Y_0^p-(X_0+Y_0)^p\big)/p,
\]
where the coefficients are computed in $\mathbb Z$ before reduction.
The second component of a product is $X_1Y_0^p+X_0^pY_1$. Thus
$\partial X=X_1/X_0^p$ is additive on products of units.
The two signs of each root $e_i$ extend to Witt roots, with
$(e_i)_1=(\Delta_i)_1/(2(e_i)_0^p)$. As in
Section~\ref{sec:descent}, write
\[
 \lambda_i^\pm=(d_i\pm e_i)/2,\quad
 H_i^\pm=\lambda_i^\pm V_i-Y_i,\quad
 B_i^\pm=\pm H_i^\pm/e_i,\quad
 b_i^\pm=(B_i^\pm)^{q_i}(\lambda_i^\mp)^{k_i}.
\]
Then $H_i^+H_i^-=H_i$, so these expressions and each ratio
$z=b_1^\varepsilon/b_2^\nu$ are units at $\pi$. Our choice of $p$
ensures $z_0\ne 1$ for every sign pair there. We use $z$ locally
for this ratio, independently of the graph parameters.

Let $E=2D$ and $b_0=\lceil p/(E+1)\rceil$. We require $p>E(E+1)$,
so $b_0\leq p/(2D)$. The map
\[
 \mathbb K[X,Y]_{\deg_X<b_0,\ \deg_Y\leq E}
 \longrightarrow \mathbb K[s]/(s^p),\qquad
 R\longmapsto R(\exp(s),-s)
\]
is onto, with the exponential truncated in degrees below $p$.
Indeed, a nonzero linear functional on the target gives a nonzero
polynomial $h(T)$ of degree less than $p$ by evaluation on
$\exp(Ts)$. If it annihilates the image, then $h^{(j)}(l)=0$
for $0\leq j\leq E$ and $0\leq l<b_0$, since
$\exp(s)^l=\exp(ls)$ modulo $s^p$. The sum of multiplicities would
be at least $b_0(E+1)\geq p$.

Choose preimages $Q_j$ of $(1-\exp(s))^j$, $0\leq j\leq p$, with
$Q_0=1,Q_p=0$. Each polynomial $(1-X)Q_j-Q_{j+1}$ for $j<p$ is in
the kernel on enlarging the degree bound to $\deg_X\leq b_0$.
Multiplication by $(1-X)^{p-1-j}$ and summation gives $(1-X)^p$.
For each of the four pairs $(z_0,\partial z)$ at $\pi$, evaluation
is therefore nonzero on the enlarged kernel. The union of four proper
linear subspaces cannot exhaust a vector space over $\mathbb K$.
Indeed the product of four nonzero linear forms vanishing on the
respective subspaces is a nonzero polynomial. Over an infinite field
one can successively specialize its variables to keep a nonzero
coefficient, since there are only finitely many roots to avoid.
We can choose a single $R_b$ in that kernel nonzero at all four pairs.

We now regard the six coordinates as independent Witt vectors.
Set
\begin{equation}\label{path:test}
 \begin{aligned}
 D_{\varepsilon\nu}&=\Delta_1\Delta_2 H_1^\varepsilon H_2^\nu,
 &m_b&=Db_0+pE,\\
 G&=\prod_{\varepsilon,\nu}
 \left[(D_{\varepsilon\nu})_0^{m_b}
 R_b(z_0,\partial z)\right],&z&=b_1^\varepsilon/b_2^\nu .
 \end{aligned}
\end{equation}
Then $G$ is a polynomial of weighted degree at most $84Dp$, with
$G(\pi)\ne0$. To verify this, first adjoin the first components of
both square roots and give them degree one. The degree of
$(D_{\varepsilon\nu})_0$ is at most eight. Its $D$th power clears the
denominator $(e_1)_0^{q_1}(H_2^\nu)_0^{q_2}$ of $z_0$.
Inverses of the $\lambda_i^\pm$ are given by the other sign.
The increase in degree beyond $8D$ is at most
$q_1-q_2+k_1+k_2\leq2D$. On one side, omitting the index $i$, we have
\[
 \partial e=\frac{(\Delta_i)_1}{2(\Delta_i)_0^p},\qquad
 (\lambda_0-\lambda_0^{-1})^p\partial\lambda
       =d_1-C_p(\lambda_0,\lambda_0^{-1}),
\]
where $d_1$ here denotes the second component of $d$.
In particular $e_0^p\lambda_1$ and $e_0^p(H^\pm)_1$ have degrees at
most $2p$ and $3p$. Writing $-\varepsilon,-\nu$ for the opposite signs, we have
\[
 \partial z=q_1\partial(B_1^\varepsilon)-q_2\partial(B_2^\nu)
 +k_1\partial(\lambda_1^{-\varepsilon})-k_2\partial(\lambda_2^{-\nu}).
\]
For $\partial H^\pm$ one can clear by $e_0^p(H^\pm)_0^p$,
for $\partial e$ by $(\Delta_i)_0^p$, and for $\partial\lambda$
by $e_0^p$. In each case the degree of the cleared numerator
is at most the degree of the clearing factor. Thus
$(D_{\varepsilon\nu})_0^p\partial z$ is a polynomial of degree at
most $8p$. Clearing each monomial in \eqref{path:test} now gives
a degree bound of $4(10Db_0+8pE)\leq84Dp$.
The two independent changes of sign permute the factors in
\eqref{path:test}. The algebra of the two first components is free
with basis $1,(e_1)_0,(e_2)_0,(e_1)_0(e_2)_0$ over the base ring.
Every denominator used becomes a nonzero element of the base ring
after multiplication by its other conjugates, so localization is
injective. Since $p$ is odd, only the coefficient of $1$ can survive
in the invariant product. This proves polynomiality also at points
where a denominator vanishes.

\subsection{The graded ideal}
Use both components of $T$ and the six rows $X_l$ with
$l\in\{d_i,V_i,Y_i:i=1,2\}$. Use just the first component of
$X_A,X_C,X_U,Z_\zeta$. Add a variable $V_*$. The ordinary
degree on a row has weights $(1/p,1)$, or weight $1/p$ for a single
component. The first grading multiplies the ordinary degrees by
$1,c_l,c_A,c_C,1,B$, respectively, and assigns degree zero to $V_*$.
For the second grading use
\[
 \begin{array}{c|ccccc}
 &V_*&T_1,X_{l,1}&X_{l,0}\ \text{on side }i&X_A,X_C&T_0,X_U,Z_\zeta\\
 \hline
 \text{degree}&1/p&K_\flat&w_i/p&K_\flat/p&0 .
 \end{array}
\]
In a localization put
\[
 \widetilde T=(T_0,T_1/V_*^{pK_\flat}),\qquad
 \widetilde X_l=(X_{l,0}/V_*^{w_i},X_{l,1}/V_*^{pK_\flat}),\qquad
 l=\widetilde X_l/\widetilde T^{c_l}.
\]
For $A,C$ use only the first component with exponent $K_\flat$
on $V_*$, and take $U_0=X_U/T_0$. The components of the six
quotients have bidegree zero. Define
\begin{gather*}
 \bar T=T_0^p,\quad
 \delta_b=\bar T^B V_*^{pS},\quad
 \upsilon_b=X_U^{pB}V_*^{pS},\quad
 \zeta_b=Z_\zeta^p V_*^{pS},\quad
 \epsilon_b=\zeta_b-\delta_b-\upsilon_b,\\
 \delta=\delta_b^k,\qquad \upsilon=\upsilon_b^k,\qquad f=\delta G .
\end{gather*}
Let $J'$ be generated by seven polynomials. For each of the first three left
sides $F_{\rm rel}$ of \eqref{path:relations} take
\[
 V_*^{pS}\big((\widetilde T^B F_{\rm rel})_0\big)^p,
 \qquad V_*^{pS}(\widetilde T^B F_{\rm rel})_1 .
\]
For the last left side take only the first expression.
The expression $\epsilon_b$ is reserved for a separate expansion.

The seven generators and $\delta_b,\upsilon_b,\zeta_b,\epsilon_b$
are homogeneous of bidegree $(B,S)$. To see polynomiality, write
each monomial in a relation after multiplication by $\widetilde T^B$
as a product of powers of the numerators and
$\widetilde T^{B-\sum c_ln_l}$, with $n_l$ the multiplicities in
the monomial. For a term of $M_i$ the sum is bounded by $1.1F$
using \eqref{path:weights} and the degree $q_i$. A term of a
surface equation needs at most $3.3F$, and the quotient relation
at most $N_0+8.8 F_0/u_\flat<B$. In the second grading the powers
of $V_*$ needed in a second component, divided by $p$, are bounded
by $q_iw_i+K_\flat$ for a trace and by $3w_i+K_\flat$ for a
surface. Indeed a product uses just one second component, and
the carries in a sum use only homogeneous polynomials of degree
$p$ in the first components. The latter observation also covers
a carry involving both traces. The quotient relation needs at most
$K_\flat+4(w_1+w_2)$. All these bounds are at most $S$.

The polynomials $\delta,\upsilon,f$ have bidegree $(\beta,kS)$.
For $f$ use
\[
 T_0^{p(c_l+1)}l_1=
 T_0^p X_{l,1}/V_*^{pK_\flat}
 -c_l T_1 X_{l,0}^p/V_*^{p(w_i+K_\flat)}.
\]
The degree $84Dp$ in weights $(1,p)$, together with
$84D\cdot1.1F/u_\flat<\beta$ and $168DK_\flat<kS$, clears
both denominators.

\begin{lem}\label{path:closure}
In the polynomial ring of these variables,
\begin{equation}\label{path:incl}
 \mathfrak h=\delta^3\upsilon f\ \in\ \overline{(J')^k+(P_1)},
 \qquad P_1=\bar T^g\delta^4 .
\end{equation}
\end{lem}

\begin{proof}
Use the valuative criterion of Section~\ref{tube:criteria}. Take any
multiplicative non-Archimedean seminorm bounded by one on the ring
and write $\ell$ for its logarithm. We work over the fraction field
after quotienting by the kernel and extend to a field containing
both square roots when needed. If $T_0,V_*$ or $X_U$ has value zero,
$\mathfrak h$ has value zero. If any generator $j$ of $J'$ satisfies
$|j|>|\delta_b|^3$, then $|\mathfrak h|\leq|\delta|^3<|j^k|$.
In the remaining case put
\begin{gather*}
 r=-\ell(T_0),\quad v=-\ell(V_*),\quad d_U=-\ell(X_U),\qquad
 R=Fr,\quad R_b^*=Br+Sv,\\
 v'=K_\flat v,\qquad w_0=r+v'.
\end{gather*}
All three of $r,v,d_U$ are nonnegative. Write
$\|X\|=\max(\ell(X_0),\ell(X_1)/p)$ in this proof. On sums this is
bounded by the maximum. By the formula for the second component,
\[
 \|XY\|\leq\max(\|X\|+\ell Y_0,\ell X_0+\|Y\|),\qquad
 \|X^{-1}\|=\|X\|-2\ell X_0
\]
when the indicated inverse exists. The components of $\widetilde T^B$
are $T_0^B,BT_0^{p(B-1)}T_1/V_*^{pK_\flat}$, so
$\|\widetilde T^B\|\leq v'$. Each generator has logarithm at most
$-3pR_b^*$. Dividing out the displayed powers of $V_*$ and then
multiplying by $\widetilde T^{-B}$ gives
\begin{equation}\label{path:relerror}
 \|F_{\rm rel}\|\leq -3R_b^*+Sv+2Br+v'\leq-R_b^*
\end{equation}
for the first three relations and the same bound on the first
component of the last relation. We also have
$\ell(l_0)\leq c_lr+v'$ and $\|l\|\leq(c_l+1)r+2v'$.
Since $\mathfrak h=\delta^4\upsilon G$ and $kSv=512Hv'$,
it suffices to show
\begin{equation}\label{path:aim}
 \ell(G)/p\leq\beta d_U+512Hv'-gr .
\end{equation}

\emph{The unrestricted degree estimate.}
The bound for $G$ and \eqref{path:weights} give
$\ell(G)/p\leq84D(1.1R/u_\flat+2v')$.
This implies \eqref{path:aim} when $r=0$, $d_U\geq r/5$ or
$v'\geq R/(2u_\flat)$, since
\[
 5(92.4DF/u_\flat+g)<\beta=512HF_0/u_\flat,\qquad
 84\cdot4.2D+2gu_\flat/F<512H .
\]

\emph{Bounds for all factors of the divisor.}
Assume henceforth $r>0$, $d_U<r/5$, $v'<R/(2u_\flat)$.
For the next estimates write $d_i^{\rm int},V_i^{\rm int}$ for the
original integers. Put
\[
 a_i=r\log_t d_i^{\rm int},\quad v_i=r\log_t V_i^{\rm int},
 \qquad\theta=a_1+a_2,\qquad \sigma_0=9w_0+N_0d_U .
\]
Then $\theta\leq R\mathcal A/L$. In particular
\[
 2\sigma_0\leq\big(18+9F/u_\flat+8F_0/(5u_\flat)\big)r<Br ,
 \qquad N_0(r-d_U)>\xi_Zr+w_0,
\]
where the second inequality follows from $3.2>2.13+1/2+H/F$.
The last relation and \eqref{path:relerror} show that
the term $U_0^{N_0}$ strictly exceeds both the remainder and the
error in absolute value. Hence
\[
 \ell(Z_0)=N_0(r-d_U)-\ell(A_0)\geq \xi_Zr-w_0-N_0d_U ,
\]
where $A_0$ is the first component of the quotient. Each first
component from a six-coordinate row has logarithm at most its
real weight $r\log_t l^{\rm int}$ plus $w_0$, and the corresponding
Witt vector has size at most that weight plus $2w_0$. In particular
$\|\Delta_i\|\leq2a_i+4w_0$.
Since both integer discriminants are at least $5/9$ times the
respective squares and $t>81/25$, we have
$\xi_Zr>v_1+v_2+3\theta-r$. The upper errors for the first
components of $V_i,d_i,\Delta_i$ are $w_0,w_0,2w_0$ on each side.
Subtracting those of the other factors from the product bound costs
at most $7w_0$ for a single retained factor and at most $6w_0$ when
we retain $d_i,V_i$ together. Thus
\begin{equation}\label{path:factors}
 \ell((V_i)_0)\geq v_i-\sigma_0,\qquad
 \ell((d_i)_0)\geq a_i-\sigma_0,\qquad
 \ell((\Delta_i)_0)\geq2a_i-\sigma_0 .
\end{equation}
For the joint bound we obtain
\begin{equation}\label{path:joint}
 \ell((d_i)_0)+\ell((V_i)_0)\geq a_i+v_i-\sigma_0+w_0 .
\end{equation}
Since $2\ell((d_i)_0)>-R_b^*$, the first two relations give
$\ell((H_i)_0)=2\ell((d_i)_0)$ and $\|H_i\|\leq2a_i+4w_0$.
The inverse formula and the formula for $(e_i)_1$ now give
\[
\begin{aligned}
 \|\Delta_i^{-1}\|&\leq-2a_i+4w_0+2\sigma_0,&
 \|H_i^{-1}\|&\leq-2a_i+4w_0+4\sigma_0,\\
 \|e_i\|&\leq a_i+4w_0+\sigma_0/2,&
 \|e_i^{-1}\|&\leq-a_i+4w_0+3\sigma_0/2 .
\end{aligned}
\]
Here $\ell((e_i)_0)\geq a_i-\sigma_0/2$ by \eqref{path:factors}.

\emph{Choice of the dominant terms.}
All the first components of $H_i,\Delta_i$ are nonzero, so we may
use the two Witt roots and all the units in \eqref{path:test}.
Independently on each side we can designate a sign as positive so that
\begin{equation}\label{path:sign}
 \ell((B_i^+)_0)\geq v_i-\sigma_0 .
\end{equation}
If $a_i>\sigma_0$, take the larger first component in absolute
value in the pair $\lambda_i^\pm$. Their product is one and their
sum is $d_i$, whose first component has positive logarithm.
The larger component has the same logarithm as $(d_i)_0$ and
$(e_i)_0$. By \eqref{path:joint}, $\lambda_i^+V_i$ has first
component of logarithm strictly greater than $v_i+w_0$, an upper
bound for $\ell((Y_i)_0)$. Thus $\ell((B_i^+)_0)=\ell((V_i)_0)$.
If $a_i\leq\sigma_0$, take the larger first component in
$B_i^++B_i^-=V_i$. This gives \eqref{path:sign} in either case.

To record the errors, for each unit $X$ we give a number $b$
and upper bounds on $(\|X\|-b)/\sigma_0$ and
$(\|X^{-1}\|+b)/\sigma_0$ in the last two columns.
\begin{equation}\label{path:bvalues}
 \begin{array}{c|r|cc}
 X&b& X & X^{-1}\\ \hline
 \lambda_i^+& a_i &1&3\\
 B_i^+ &v_i&3&5\\
 B_i^- &-v_i&8&8\\
 b_i^+ &R&7D&7D\\
 b_i^- &-R&12D&12D
 \end{array}
\end{equation}
Indeed $\|\lambda_i^\pm\|\leq a_i+4w_0+\sigma_0/2\leq a_i+\sigma_0$
and $\ell((\lambda_i^\pm)_0)\leq a_i+w_0$.
For $\lambda_i^-=(\lambda_i^+)^{-1}$ use the inverse formula when
$a_i>\sigma_0$ and $a_i+\sigma_0\leq-a_i+3\sigma_0$ otherwise.
The product estimate with only one second component gives
\[
 \|H_i^+\|\leq a_i+v_i+5w_0+\sigma_0/2,\qquad
 \|B_i^+\|\leq v_i+9w_0+2\sigma_0\leq v_i+3\sigma_0 .
\]
Use \eqref{path:sign} for the inverse. From $B_i^+B_i^-=-H_i/\Delta_i$
both errors for $B_i^-$ are at most $8w_0+7\sigma_0<8\sigma_0$.
Finally $|q_iv_i-k_i a_i-R|\leq3q_ir$ by \eqref{descent:asymptotic},
so the last two rows follow from $k_i<q_i\leq D$ and $9r\leq\sigma_0$.

For a unit $X$, $\ell(\partial X)/p\leq\|X\|-\ell(X_0)$.
For $H_i^+=B_i^+e_i$ the right side is at most $5w_0+2\sigma_0$.
For $H_i,\Delta_i,e_i$ it is at most $4w_0+2\sigma_0$.
The larger first component of the two $\lambda_i^\pm$ has
logarithm at least $\max(0,a_i-\sigma_0)$, and the two derivatives
are negatives of each other. By additivity of $\partial$ on products,
including $H_i^+H_i^-=H_i$, we get $\ell(\partial z)\leq3p\sigma_0$
for all four ratios.

\emph{Comparison of the traces.}
The first two relations need only hold up to the errors in
\eqref{path:relerror}. We therefore use the following matrices
of determinant exactly one, suppressing $i$ for a moment,
\[
 C_*=\begin{pmatrix}B^+&B^+\\ B^--(B^+)^{-1}&B^-\end{pmatrix},
 \qquad \operatorname{diag}(\lambda^-,\lambda^+)C_* .
\]
Their traces are $V,Y$ and their quotient has trace $d$. Hence the
trace of the word is exactly $M_i$. For the first matrix the row bounds
are $\pm v_i+8\sigma_0$, and for the second they are
$\pm(v_i-a_i)+11\sigma_0$. The product using only the upper rows is
$b_i^+$. Each other cyclic summand uses a lower row at least once
and thus saves at least
$2(v_i-a_i)\geq2R/q_i-2a_i-6r>0$, by \eqref{path:assume},
using $a_i\leq R/(24D^2)$ for the strict inequality. Since
$3q_ir+6r\leq D\sigma_0$, this gives
\[
 \|M_i-b_i^+\|\leq R-2R/q_i+2a_i+12D\sigma_0 .
\]
The error in $M_1-M_2$ is at most $-R_b^*\leq-R\leq R-2R/D$.
Bound the difference $b_1^+-b_2^+$ by the maximum of the
three errors and multiply by $(b_2^+)^{-1}$ using
\eqref{path:bvalues} to obtain
\begin{equation}\label{path:trace}
 \|b_1^+/b_2^+-1\|\leq B_{\rm tr}=-2R/D+2\theta+19D\sigma_0 .
\end{equation}

\emph{Gain from the kernel polynomial.}
If $B_{\rm tr}<0$, write $b_1^+/b_2^+=1+U'$ in Witt coordinates.
Then $\ell(1+U'_0)=0$ and the second component is
$U'_1+C_p(1,U'_0)$. In the truncated power series ring we have
\[
 C_p(1,X)/(1+X)^p\equiv-\log(1+X)\pmod{X^p}
\]
by the binomial formula. It follows that
\[
 (1+U'_0)^{pE}
 R_b\left(1+U'_0,\frac{U'_1+C_p(1,U'_0)}{(1+U'_0)^p}\right)
\]
has no term of weight less than $p$ in $(U'_0,U'_1)$. Indeed a term
involving $U'_1$ has weight at least $p$, and setting $U'_1=0$ gives
zero modulo $(U'_0)^p$ by substitution of $s=\log(1+U'_0)$ in the kernel
identity. Thus the logarithm of the absolute value of this factor
$R_b$, divided by $p$, is at most $B_{\rm tr}$.

For the signs $(++,+-,-+,--)$ the general bounds on $\ell(z_0)$
are the entries of $(0,2R,-2R,0)$ plus $24D\sigma_0$, by
\eqref{path:bvalues}. For a general evaluation the logarithm of $|R_b(z_0,\partial z)|$
is bounded above by $b_0\max(0,\ell(z_0))+3pE\sigma_0$.
When $B_{\rm tr}\geq0$ we may add $pB_{\rm tr}$ to the sum of
these four nonnegative bounds. When $B_{\rm tr}<0$ we use the
stronger bound $pB_{\rm tr}$ for the first evaluation and the
general ones for the other three.
The product of the clearing factors is
$(\Delta_1\Delta_2)_0^{4m_b}(H_1H_2)_0^{2m_b}$.
Its logarithm divided by $p$ is at most
$(2D+1/2)(12\theta+48w_0)$. We obtain
\begin{align*}
 \ell(G)/p
 &\leq B_{\rm tr}+(b_0/p)(2R+96D\sigma_0)+12E\sigma_0
                         +(24D+6)\theta+120Dw_0\\
 &\leq -R/D+(24D+8)\theta+(43D+48)\sigma_0+120Dw_0\\
 &\leq -\kappa R/D+(507D+432)w_0+(43D+48)N_0d_U\\
 &\leq -gr+512Hv'+\beta d_U .
\end{align*}
The second line uses $b_0/p\leq1/(2D)$ and $E=2D$.
The third uses \eqref{path:assume} and the value of $\sigma_0$.
For the last one,
\[
 507D+432<512H,\quad
 (43D+48)N_0\leq(43H+48)4F_0/u_\flat<\beta,\quad
 (507D+432+g)D<\kappa F .
\]
For $\kappa=1/6$ the left side of the last comparison is at most
$1019H^2+432H$ whereas $F/6>819200H^2/606$.
For $\kappa=1/32$ use $D\leq8$. This proves
\eqref{path:aim} and finishes the valuative argument.
\end{proof}

\subsection{Two representations of one polynomial}
Use a stage $(n,p)$ of Section~\ref{sec:law}. Take $n!$ sufficiently
divisible that $\Delta_0=n!/P$ clears the fixed denominators,
including those of all the parameters below, with $k\mid\Delta_0$.
Require $p>(256P)^{280}n!$ in addition to the finite exclusions above.
Fix the kernel polynomial and a monic equation for \eqref{path:incl}
of degree $d_*$. Now choose $\alpha$ sufficiently large that
$\Delta=p^\alpha\Delta_0>kd_*$. We measure degrees and orders in
units of $\Delta$ unless actual powers or orders are displayed.
Put
\begin{equation}\label{path:parameters}
 \begin{aligned}
 m_0&=277,\qquad a_*=1344B/g,\qquad e_*=a_*+278/k,\\
 G_*&=6ke_*,\qquad L_*=11\beta e_*,\qquad H_c=N/B+240,\\
 g_c&=G_*-10,\qquad \gamma_c=G_*-58 .
 \end{aligned}
\end{equation}

Write $I=(J')^k+(P_1)$. The monic equation gives
$\mathfrak h^l\in I^{l-d_*+1}$ for every integer $l\geq d_*-1$.
Indeed each term lowering the exponent by $j$ contributes a coefficient
in $I^j$, and if the new exponent is below $d_*-1$ the coefficient
alone suffices. Apply this to $l=e_*\Delta$. In an expansion of
$I^{l-d_*+1}$, a product containing fewer than $a_*\Delta$ factors
$P_1$ has at least
\[
 k(e_*\Delta-d_*+1-a_*\Delta+1)
   =278\Delta-k(d_*-2)>277\Delta
\]
factors from $J'$. Hence
\begin{equation}\label{path:split}
 q_*=\mathfrak h^{e_*\Delta}=P_1^{a_*\Delta}W_1+x,\qquad
 x\in(J')^{m_0\Delta},\qquad \upsilon_b^{ke_*\Delta}\mid q_* .
\end{equation}
Project this identity, including an expansion of $x$ in products of
generators, onto the bidegree of $q_*$. This gives bihomogeneous
coefficients. We may take them independent of $Z_\zeta$, by setting
$Z_\zeta=0$ in that identity, since $q_*,P_1$ and the generators
are independent of it.

After the specialization $V_*=X_U=1$, call an expression a graph
error if it has order at least $m_0\Delta$ in the Witt increments
at every graph centre, using weights $(1/p,1)$ on the components.
The generators of $J'$ and $\epsilon_b$ all have order at least
one there. The first-component expressions are $p$th powers of
polynomials vanishing at the centre. For $\epsilon_b$ this follows
from $Z_\zeta=1+U^{-B}$ and $T=1/U$. For the second components
consider first the entire Witt increment. Each coordinate
increment has orders at least $1/p,1$ in its two components. Addition
preserves these lower bounds by homogeneity of the carry. For
multiplication, expand the difference into the two products with
one increment and the product of the increments. Each has these same
lower bounds. The full relation has value zero by
\eqref{path:relations}, so the second component of its increment is its
second component after translation. In particular $x$ is a graph
error and $x(\pi)=0$. The factors $q_*(\pi)$ and $P_1(\pi)$ are
nonzero by \eqref{path:test} and the prime exclusions. We conclude
$W_1(\pi)\ne0$ from \eqref{path:split}.

Use the polynomial
\begin{equation}\label{path:top}
 G^\circ=\zeta_b^{G_*\Delta} W_1 .
\end{equation}
Its value at $\pi$ is nonzero since $p\nmid tw$. Its order along
$Z_\zeta=0$, with all other rows of weight zero, is at least
$G_*\Delta$. To obtain a second representation, keep both auxiliary
variables until the following expansion is finished. Write
$\zeta_b=\upsilon_b+\delta_b+\epsilon_b$. Terms with at least
$m_0\Delta$ factors $\epsilon_b$ give graph errors. Terms with at
least $ke_*\Delta$ factors $\upsilon_b$ lose at least $\beta e_*$
units of first degree when we set $X_U=1$. Every other term has
at least $5ka_*\Delta$ factors $\delta_b$, since
$G_*-ke_*-m_0=5ka_*+5\cdot278-277$. Use the identity
\[
 \delta_b^{5ka_*\Delta} W_1
       =(\delta^5/P_1)^{a_*\Delta}(q_*-x).
\]
Here $\delta^5/P_1=T_0^{p(\beta-g)}V_*^{pkS}$ is a polynomial.
This substitution preserves both degrees. The $x$ term gives a graph
error and $q_*$ contains $\upsilon_b^{ke_*\Delta}$. Thus after
$V_*=X_U=1$, apart from graph errors, the degree using the first
weights divided by $B$ is at most
\begin{equation}\label{path:pole}
 \frac{L_*-(4\beta+g)a_*-\beta e_*}{B}
       =G_*+4\cdot278-1344=G_*-232 .
\end{equation}
Indeed the first degree of $q_*$ is $5\beta e_*$, and
$BG_*+5\beta e_*=L_*$. The subtracted $(4\beta+g)a_*$
is the degree of $P_1^{a_*\Delta}$ in \eqref{path:split}.

For every complete product in the two representations, the two
degrees before specialization are bounded by $L_*$ and
$L_*S/B=L_*H/F_0$. The latter follows from the second degree
$5kSe_*$ of $q_*$ and $S G_*$ from the numerator.
On side $i$ the second degree dominates $w_i$ times ordinary
degree, since $K_\flat\geq w_i$. It also dominates $K_\flat$ times
the degree in each second component. Consequently
\begin{equation}\label{path:rows}
\begin{array}{c|cc}
 \text{row}&\text{ordinary degree}&\text{degree in the second component}\\
 \hline
 T & L_* & u_\flat L_*/F_0\\
 X_{d_i},X_{V_i},X_{Y_i} & u_i L_*/F_0 & u_\flat L_*/F_0\\
 X_A,X_C & u_\flat L_*/F_0 & \text{--}\\
 Z_\zeta & L_*/B & \text{--}
\end{array}
\end{equation}
where the entries are upper bounds. Directly,
\begin{equation}\label{path:slack}
 \begin{aligned}
 \frac{u_\flat L_*}{N}&=\frac{11B(32Ha_*+278u_\flat)}N
 \leq\frac{14784}{16384}+\frac{11\cdot278BH}N<.903,\\
 0&<\gamma_c<g_c<H_c,\qquad g_c-\gamma_c=48 .
 \end{aligned}
\end{equation}
For the second line use $G_*=6L_*/(11B)$. In particular the degree
with the first weights divided by $B$ is bounded by $N/B=H_c-240$.
Translation by a constant Witt vector adds to the second component
a polynomial in the first of degree smaller than $p$. It preserves
these upper bounds, including weighted bounds with the same
nonnegative coefficient on both components of a row.

\subsection{Interpolation on the trace graph}
There are seven full rows, $T$ and the six trace coordinates, and
three rows with a first component only, $X_A,X_C,Z_\zeta$. This
gives seventeen active blocks. Complete them to twelve rows with
twenty-four blocks, using the identity operators and imposing no
conditions on unused blocks. In the next calculations $i$ indexes
blocks, and $c_{l(i)}$ is the weight of the corresponding row.
Take $D_i=1$, so the error at each block is $\Delta$. The widths
in the two groups are
\begin{equation}\label{path:bands}
 (2/B),\qquad
 \left(1,\underbrace{1/F_0,\ldots,1/F_0}_{12},
           \underbrace{u_2/F_0,u_2/F_0,u_2/F_0}_{3}\right).
\end{equation}
The first group is the numerator. In the other group the first
block is the first component of $T$. The next twelve are the seven
second components, the quotient and remainder, and the three
first components on side one. The final three are the first
components on side two. In particular we use the actual $u_2$.
The degrees $n_i=h_iN\Delta$ of Section~\ref{sec:pair} use these
widths, and $\min_i h_iN=2^{80}$. Thus \eqref{path:rows}
and \eqref{path:slack} leave more than $6\Delta$ in every
ordinary row bound and more than $3\Delta$ in every second
component bound. The arithmetic widths are $s_i=zh_i$ with the
common $z=(24/25)^j$, $0\leq j\leq251$, of Section~\ref{sec:law}.

Use the same tuple throughout and shear each block by its prescribed
centre $b_{*,i}$. In the new coordinates this centre is zero, the other
centres become $b_i-b_{*,i}$ and the original zero of the numerator
becomes $-b_{*,\circ}$.
To make the real steps explicit, use the common class of
Section~\ref{sec:law}, with normalized lower endpoints
$\alpha_i,\beta_i$ at time zero. Set
\[
 u_i^{\rm mov}=\frac{|I|h_i}{\sum_{l\in I}h_l}\quad(i\in I),
 \qquad
 v_\circ=1,\qquad v_i=\min(1,h_iB/4096)\quad(i\ne\circ).
\]
At any real level $t'$ take the shifted physical readings
\[
 X_i(\chi)=x_i(\chi)-\sigma(\alpha_i+u_i^{\rm mov}t'),
 \qquad Y_i=y_i-\sigma(\beta_i+v_it'),\qquad \sigma=P\Delta .
\]
Here $X_i$ denotes a reading, distinct from the polynomial
coordinates above. For each group the average of $u_i^{\rm mov}$ is one.
The steps of the common window $\mathcal W$ require all $Y_i\geq0$.
Write $\mathcal T$ for this window with the two additional conditions
that the group averages of $X_i(0)$ are nonnegative. These steps are
independent of the representative of the class because only
the sums of $\alpha_i$ within groups and the individual $\beta_i$
occur. In speaking of inequalities on a common flat we use the
corresponding subspaces as in Section~\ref{sec:law}.

Take the five grids of \eqref{path:param} with the other two parameters
$U,A$ included, in the order $(r,s,z,U,A)$. Use the first $B_i$
positive integers on each axis, with their negatives on the third.
Here
\[
 \rho=150,\quad (\ell_i)=(33,33,33,29,-38),\quad
 L_i=2^{\ell_i},\quad B_i=2^{2(\rho+8+\ell_i)-{\bf1}_{i=5}} .
\]
In this display $i$ runs over the axes. The five grid lengths have
binary logarithms $382,382,382,374,239$. At each point of this
grid use $\mathcal W$ with the two averages of the $X_i$ at the
grid centres bounded below by $-25\Delta/4$. Take $\Gamma$ to be
the join of these distributions together with the step in
$\mathcal W$ given by
\[
 \sum_{i\ \mathrm{active}} (c_{l(i)}/B)Y_i\geq H_c\Delta .
\]
This is the weighted step $Z(H_c)$ intersected with $\mathcal W$
in the notation of Section~\ref{sec:cut}. We claim
\begin{equation}\label{path:grids}
 \mathcal T\leq\Gamma .
\end{equation}

Indeed, fix all but the $i$th parameter. Write a row of weight $c_l$
as $n/S_i^q$ with $S_i=W_0,W_0,W_0,U,1$, respectively. We can
take $q,\deg n\leq L_i c_l$ and $\deg S_i\leq6$. On the first
three axes the degrees in \eqref{path:param} are at most ten.
The descent polynomials for the retained entries have degrees bounded
by $D$ as in Lemma~\ref{descent:integer}, since the retained degrees
increase only by addition. The product $Z$ has degree at most eight
in the six coordinates, so a common denominator $W_0^{8D}$ suffices
and $80D<2^{33}$.
On the $U$ axis the numerator degree in the remainder is
$N_0\leq4F_0<2^{29}c_C$ by \eqref{path:weights}. On the last axis
only $A,C$ depend on the parameter, and each is linear before
division by $U$ to its fixed power. Here
$2^{-38}\min(c_A,c_C)>1$. For a constant row use $q=0$.

Use the one-axis movement at a fixed real level as in
Section~\ref{sec:graph}. Let a linear functional vanish on the
weighted step with the window, and on every grid step of the
current axis with the two group averages relaxed by an additional
$5\Delta/4$. First intersect the source with lower cutoffs on
all individual $X_i$ at the source centre. Apply to a vector of
this truncated source the ordered product of the translations
from the source to variable centres, then the functional.
In the expansion about zero, insert each grade projection
immediately after the corresponding movement coefficient. These
projections and the other blocks preserve the nonnegative windows.
Output grades $k_i$ with $\sum c_{l(i)}k_i\geq BH_c\Delta$
give zero by the weighted step. All remaining terms satisfy
\[
 \sum_{i\ \mathrm{active}} c_{l(i)} k_i
      <(N+240B)\Delta<2N\Delta .
\]
No terminal grade $p^{\alpha+1}$ occurs since $2N\Delta<p^{\alpha+1}$.
Each block has ordinary weighted degree at most its grade.

For the expansion at a grid point project instead at that centre,
again immediately after each block. Consider a term of total order
less than $\Delta/8$ in the independent row increments.
Subdivide the source averages as in Section~\ref{sec:pair}.
At each block the loss is at most $\Delta/256$ for subdivision,
less than $\Delta/8$ for the increment and at most $\Delta/256$
for movement. A terminal output lies in the weighted step.
Otherwise the projected term satisfies the relaxed group bounds
since $1/8+2/256<5/4$. All other blocks preserve each required
input or output bound. The functional therefore kills the term.
In both expansions summation over grades restores the same ordered
product without interchanging two operators.

In the original weights $(1,p)$ on the input axis, put $Q'=S_i^q$.
The formula
\[
 (n/Q')_0=n_0/Q'_0,\qquad
 (n/Q')_1=n_1/(Q'_0)^p-n_0^pQ'_1/(Q'_0)^{2p}
\]
bounds the numerator degrees after translation by $6L_i c_l$ and
$12pL_i c_l$. Multiplication by $S_{i,0}^{4p L_iN\Delta}$ clears
the denominators of the polynomial just obtained. Its weighted degree
is at most $48pL_iN\Delta$, allowing $24pL_iN\Delta$ each for
numerators and the remaining denominator factors. Here constant
Witt translation uses the same denominators, since its carry has
degree less than $p$ in the first component. The cleared polynomial
has order at least $p\Delta/8$ at each grid point, by the increment
calculation after \eqref{path:split} and the identity
$Q'^{-1}-Q^{-1}=-(Q'-Q)Q'^{-1}Q^{-1}$ at unit denominators.
Thus substitution of the graph preserves the ordinary lower bounds
on increment orders, which are multiplied by $p$ in the weights
$(1,p)$. The degree in the second component is at most
$48L_iN\Delta$. Use Lemma~\ref{graph:trapezoid} with
$H=K=384L_iN$ and $\delta=\Delta/8$. Both parameters are at
least one. The ratios $2HK/B_i$ are $9/32$ on the first four axes
and $9/16$ on the last. Since $B_i<P^8<p$ and $8B_i<p^2$,
the first coordinates of the grid are distinct modulo $p$ and
the lemma forces the polynomial to vanish identically. At the
source the translation is the identity and the clearing factor
is a unit. This proves the desired inclusion on the truncated
source by separation by linear functionals. Removing the cutoffs
by the dimension estimate of Section~\ref{sec:pair}
proves the one-axis inclusion for the full source. Repeat on the
next axis at every intermediate grid point. The weighted step
is unchanged. After five axes the total relaxation is $25\Delta/4$
in each group, proving \eqref{path:grids}.

\subsection{The common relative rank}
All seventeen blocks enter the denominator. Set
$\omega_i=c_{l(i)}/B$, where $c_T=1$ and $c_\circ=B$. Then
\[
 s'=\sum_i\omega_i v_i\geq1,\qquad
 \sum_i\omega_i\leq 1+\frac{2+13.2F_0+4F_0+1}{B}
          <1+22F_0/B .
\]
The two components of a full row have the same coefficient.
Use the exact operation of Section~\ref{sec:cut} with the single
graph $\Gamma$. At level $t'$ the step of $Z(d)$ imposes
$\sum_i\omega_i Y_i\geq d\Delta$ and that of $O(g_c)$ imposes
the window and the numerator lower bound $-g_c\Delta$ at the
translated numerator zero. Write
\[
 Y=(\Gamma\vee Z(H_c))\wedge\mathcal W,\qquad
 K=(Y\wedge Z(\gamma_c))\vee(Y\wedge O(g_c)).
\]
For each time $t_j=8a_0j$ of Section~\ref{sec:law}, use the
physical corner with lower endpoints
$\sigma(\alpha_i+u_i^{\rm mov}t_j)$ and
$\sigma(\beta_i+v_it_j)$. Compare at level $t_j-\epsilon$,
where $\epsilon=16a_0$. For the tests in Section~\ref{sec:pair}
we may increase every shifted reading at this corner by
$\sigma\epsilon$ from its value at $t_j$, using unit speed.
Indeed the averages of the first readings then agree with the
actual group averages, as does the numerator reading. A second
reading is increased by $\sigma\epsilon$ in place of
$\sigma v_i\epsilon$ with $v_i\leq1$. The actual second-column
conditions thus imply the unit-speed conditions. All the operations
forming $K$ are monotone, so the actual step is contained in the
step tested at unit speed.

Use $\mathscr I$ of Section~\ref{sec:pair} at this corner with the
same ordered projections and grades for every representation.
For the graph test all multipliers are one. The sum of the
relaxations in units of $\Delta$ is $17\cdot25/4$. With
$z_*=101/100$ the order required, including subdivision, is
bounded by
\[
 17(25/4+2z_*+1/256)<141<277 .
\]
For the numerator alone $2z_*+1/256<10$ suffices. For the
weighted steps, tested at zero with the nonnegative multipliers
$\omega_i=c_{l(i)}/B$,
the degree allowance is $4\sum_i\omega_i<9.5$.
Each complete graph error in the second representation of
\eqref{path:top} therefore annihilates the grid distributions
in the sense of $\mathscr I$, and also the weighted step
$Z(H_c)$ by its degree bound $H_c-240$. Hence it belongs to
$\mathscr I(Y)$ at the indicated level. Each complete low-degree
term belongs to $\mathscr I(Z(\gamma_c))$ by \eqref{path:pole}.
The full polynomial belongs to $\mathscr I(Y\wedge Z(\gamma_c))$
by linearity, since
$\mathscr I(D_1)+\mathscr I(D_2)\subseteq\mathscr I(D_1\cap D_2)$.
Its first representation gives membership in $\mathscr I(O(g_c))$
by the order $G_*\Delta$ at $-b_{*,\circ}$. Using
$\mathscr I(D_1+D_2)=\mathscr I(D_1)\cap\mathscr I(D_2)$ gives
\begin{equation}\label{path:annihilator}
 G^\circ(\pi+_W\cdot)\in \mathscr I\big(K(t_j-\epsilon)\big),
 \qquad G^\circ(\pi)\ne0 .
\end{equation}
Here and in the two degree tests each product includes all its
complementary factors, and the polynomial in the pairing has
the true centre translated to zero.

For \eqref{path:bands} put $r'=1/P-2\epsilon$, $n_t=2^{97}$
and $l_t=8a_0n_t=2/B$. With $d=\log_2 u_2\in\{0,\ldots,26\}$
and $(A_i,B_i)=(2.4,1.5)$ the trace row of \eqref{law:count}
has $r_i=r_*=r'$ and $m_I=|I|$. Its estimates
$X_C\le2^{1607}$, $Y_C<.823\cdot2^{1831}$ and $E_C\le2^{-82288}$
combine with \eqref{law:traceprob} to give the class in
Proposition~\ref{law:class} with $V=1845$.
In the class at a fixed time all second endpoints are fixed, as are
the sums of the first endpoints in each group. A distinct corner
therefore has some first endpoint higher by at least
$\sigma r'=\Delta-2\sigma\epsilon$. Thus \eqref{path:annihilator}
gives \eqref{pair:conclusion} for every corner in the class.
By Corollary~\ref{law:lower}, summing the rank increments at each time
and integrating on the disjoint interiors of $[t_j-8a_0,t_j]$
gives
\begin{equation}\label{path:rank}
 \mathscr R=R(\mathcal T,K+4a_0)\geq\frac{3}{16P\,2^{1845}} .
\end{equation}
Indeed $8a_0+4a_0<\epsilon$, and the total lower bound
$3\cdot2^{11-1845}$ is multiplied by $8a_0=2^{-15}/P$.
The exponent $\alpha$ was chosen after the relations at each
stage. The normalized endpoints, widths and sums range over fixed
finite sets, so we may keep the selected data on a set of stages
in the ultrafilter. The exact inclusion \eqref{path:grids}
and the mean difference \eqref{path:rank} transfer to the arithmetic
cone before any height witnesses are chosen.

\emph{Arithmetic cost.}
For all seventeen blocks \eqref{chain:input} follows from
\eqref{path:weights} and \eqref{path:bands}. Indeed $s_i c_{l(i)}\leq4$,
$s_i\geq2^{-68}(24/25)^{251}>2^{-353}$ and the integer
numerator is at most $t^{c_{l(i)}}$ except at the distinguished block.
There $s_\circ\leq2^{-68}$ and the numerator $t^B+1$ is at most
$e^Jt^B$ and coprime to $t_0$.
Use the original pairs of independent uniform representatives
modulo $3^{512}$ as in \eqref{chain:points}. For each grid centre
$n/q$ in lowest terms we read $qX_i+nV_i,V_i$ on this same pair. The exclusions
on $p$ ensure that all these transformations are invertible modulo
$p$. In particular, subtracting the prescribed centre in the
residue model incurs no change in the integer coefficient estimates
at the grid. The common weight in both $Z(H_c)$ and $Z(\gamma_c)$
is given by
\[
 \eta=\bigoplus_i 2^{3718}W^4 c_{l(i)}y_i
     =s'2^XW^4\zeta',\qquad
 \zeta'=\bigoplus_i\frac{\omega_i v_i}{s'}(y_i/v_i)
\]
in normalized units. The weighted step uses this average, with the
endpoint shift and $d/(s'P)$ subtracted. Each $s_i/v_i\leq1$.
The $y_i$ use two digits even on the distinguished block, whose
first reading uses only one.

The grid has $\prod_iB_i=2^{1759}$ points. One occurrence
of $\Gamma$ including the window and weighted step has fewer than
$2^{1760}$ leaves. The arithmetic estimate charges the two uses of
the input separately. The five grid
parameters have absolute values less than $P^8$. The numerators and
common denominator in \eqref{path:param} have binary logarithms
of absolute values bounded by $10(8\rho+2)+12$ whenever nonzero.
Substitution of the descent polynomials of degree at most $D$ and
coefficient sum at most $2^{3D}$, and then of $Z$ with common
denominator $W_0^{8D}$, gives the bound $2^{12}D(8\rho+2)$.
The terms $U^{N_0},U^{c_l},U^B$, multiplication by $A$ and
subtraction add at most $4B(8\rho+2)$. Thus all coefficients of
each rational line have logarithm of absolute value less than
$2^{20}B^3(8\rho+2)<P^7<W^{119+3}$. The intermediate grids with some
prescribed coordinates were used only for the inclusions
\eqref{path:grids}.

For $W=2^{33}$, the four pairs $(L',H')$ in the trace applications
of Sections~\ref{sec:ordinary} and~\ref{sec:chain} are
\[
 (2046,165),\quad(4059,-1485),\quad(1625,561),\quad(1595,540).
\]
The four values of $2(L'+H')$ are $4422,5148,4372,4270$.
The respective bounds $2L'+3H'+210$ are $4797,3873,5143,5020$,
all strictly below $\log_2J$. In particular for the numerator
the distance $Z_B/\lambda_B=2^{-2195}$ is used in the excess
estimate before using $h/K_B=2^{-2189}$ at the finite marks,
where $h=2^{-68}$.
The grid height scale is $JW^{61}$, with cost at most $JW^{-4}$
per line. Thus with $\mathfrak B=2^{1638}J$ the squared error
and its contribution as in Section~\ref{sec:cut} satisfy
\[
 \mathcal E=2^{1760+16}W^{-8-122}=2^{-2514},\qquad
 2^{17}P D_t\mathcal E W^4/\mathfrak B<2^{-65}.
\]
For $\log J>2^{22}$ we have $P<W$, $2^{3788}<W^{18}$,
$2^{1760+14}<W^8$ and $P^7+1026<W^{44}$. Hence the second
range in Proposition~\ref{chain:prop} and the exact grid height
estimate of Section~\ref{sec:cut} apply.

Finally \eqref{path:grids} gives the input inclusion required for
the single intersection in Section~\ref{sec:cut}. The gain in
\eqref{path:slack} is $s_1=48$. Applying Proposition~\ref{cut:one}
and the return to the exact output in that section gives
\[
 D_tR(\mathcal T,K+4a_0)
 \leq \mathfrak B\left(3W^{-4}+\frac{42P}{48-24}\right).
\]
This contradicts \eqref{path:rank} by the second row of
Lemma~\ref{strategy:rank} for both values of $\kappa$.\qed

\section{A common factor of the maximal minors}\label{sec:orbit}

We use the single root and valuation of Proposition~\ref{tube:dichotomy}.
If a slope has no rational representation of the required size,
a resultant calculation first selects a surface using only one
space of forms. On this surface the tested eigenvector columns with
sufficiently many small Taylor coefficients and the same translation
weights lie on a common line. We use this twice,
first to constrain the width of the surface, then to count its
multiplicity in a determinant constructed from several levels.

\subsection{The three groups of orders}
In this section let $p>2^{2000}$, $k=\overline{\mathbb F}_p$ and
$X=(z,t,w)$. Thus $k$ denotes the field written $K$ in
Section~\ref{sec:tube}. The coordinates $t,w$ correspond to the two pairs
$(j_i,j'_i)$. We use the notation
\[
 Q=z+z^{-1},\qquad H=z-z^{-1},\qquad
 Y=(H,t+t^{-1},w+w^{-1}),\qquad E_i=X_i\partial_{X_i},\qquad
 \delta_i=E_i Y_i .
\]
The index $i$ here ranges over $z,t,w$. Let $\mathcal G$ be the group
generated by the three independent sign changes of $X$ and simultaneous
inversion of all its coordinates. For a nonzero Laurent polynomial
$G=\sum g_{ij}(z)t^iw^j$ define $S(G)=S_{A_1,A_2}(G)$ by
\begin{equation}\label{orbit:S}
\begin{aligned}
 S(G)={}&\frac12\sum_{\epsilon=\pm1}
  \max_{(l,i,j)\in\operatorname{supp}G}\epsilon(l+A_1i+A_2j)\\
 &+\frac18\sum_{\substack{\xi^2=-1\\ \sigma,\tau=\pm1}}
 \max_{g_{ij}\ne0}\big(\sigma i+\tau j-\ord_{\xi}g_{ij}\big)
 -\frac18\sum_{Y(y)=0}\ord_y G .
\end{aligned}
\end{equation}
In the last sum we use the total order of vanishing in the three
local parameters. They may be taken to be the entries of $Y$, since
$\delta_i$ is a unit at each of these eight points. We shall also use
\eqref{orbit:S} with other real weights in place of $A_1,A_2$.

Each individual quantity being averaged is additive on products and
bounded on sums by the larger of the two values, with value $-\infty$
at zero. For the middle group, substitute
$t=(z-\xi)^{-\sigma}u$ and $w=(z-\xi)^{-\tau}v$ and take the pole
order at $z=\xi$ over $k(u,v)$. The other two assertions follow by
multiplying the extreme homogeneous parts. The individual functions
therefore extend to rational functions. Their sum with the indicated
weights is $\mathcal G$-invariant and vanishes on every Laurent monomial.

\begin{lem}\label{orbit:positive}
For all real weights $A_1,A_2$ and every nonzero Laurent polynomial
$G$ one has $S(G)\ge0$.
\end{lem}

\begin{proof}
The product of the $16$ images of $G$, counted with multiplicity, is a
Laurent polynomial $\Phi(Z,T,W)$ in $Z=z^2$, $T=t^2$, $W=w^2$.
Let $b$ be the width of the support of $\Phi$ in the direction
$(1,A_1,A_2)$ in these new coordinates. The middle group of orders
for the product takes two values, say $2h_+$ for equal signs and $2h_-$
for opposite signs. The last group has common vanishing order $s$.
This follows by applying sign changes and inversion. Thus
\[
                  16S(G)=b+h_++h_--s .
\]
Write $\Phi=\sum a_{ij}(Z)T^iW^j$ and let $r$ be the least order at
$Z=1$ of its nonzero coefficients. At $Z=-1$ the order of $a_{ij}$
is at least $2|i\pm j|-2h_\pm$ for either choice of sign. Its $Z$-width
is at most $b$. Comparing the sum of its orders at $1,-1$ with this
width gives
\[
                     2|i\pm j|\le b-r+2h_\pm .
\]
Set $Z=1$ after dividing by $(Z-1)^r$. The restriction is nonzero.
The substitution $T=-uv$, $W=-u/v$ is injective on Laurent monomials.
After multiplication by a monomial we obtain a polynomial of bidegree
at most $(b-r+2h_+,b-r+2h_-)$ vanishing to order at least $s-r$ at
$(1,1)$ and $(-1,-1)$. Substitute $v=(u+\lambda)/(1+\lambda u)$
for an indeterminate $\lambda$. The result is nonzero since
$\lambda=(v-u)/(1-uv)$. Clearing the denominator gives a polynomial in
$u$ of degree at most the sum of the two degrees. Its two orders give
$2(s-r)\le 2(b-r)+2(h_++h_-)$, as desired.
\end{proof}

\subsection{The statement at the chosen root}
At the root of \eqref{tube:W}, write
$x=(x_z,x_t,x_w)=X_0$ and $Z^*=(Z_z^*,Z_t^*,Z_w^*)=\mathbf Z_X$
in the notation of \eqref{tube:torus}. The logarithm of
the absolute value is denoted by $\ell$, trivial on $k^\times$, with
$\ell(0)=-\infty$. In particular,
\begin{equation}\label{orbit:point}
\begin{gathered}
 h>0,\qquad |\ell(x_i)|\le h,\qquad \ell(x_z)\ne0,\qquad
 R\ge(39/64)Sh,\qquad b_+<2^{22}h,\\
 \theta_1=\ell(x_t)/\ell(x_z),\qquad
 \theta_2=\ell(x_w)/\ell(x_z),\qquad
 |\theta_i-A_i|<.45/D_*^2 .
\end{gathered}
\end{equation}
A rational $\theta_i$ of denominator at most $D_*$ necessarily belongs
to $[0,1/2]$. Otherwise its distance to this interval would be at least
$1/(2D_*)$.

For a Laurent polynomial, we use its unique ordinary representative
up to a scalar obtained by shifting each minimum exponent to zero.
An orbit product is the ordinary representative of the product of
the distinct Laurent primes in one $\mathcal G$-orbit, taken up to
Laurent units. From this section on, $d_U$ denotes the total
degree of $U$ in this normalization. Centering the support means subtracting the midpoint of
the exponent range in each coordinate. We write $B_U$ for the largest
$|i|+|j|$ over the two last coordinates of this centred support.

Here $S=2^{35}$ without an argument is the integer of
Section~\ref{sec:tube}. Put
\[
 D=D_*=2^{26},\qquad \gamma=5S/4,\qquad g_0=\gamma/3408 .
\]
The following table specifies both the values of $C$ used in the
proof and the strict upper bounds $\epsilon_B$ for the pole sum when
$B=B_U$. The two ends of each interval are included.
\begin{equation}\label{orbit:bands}
\begin{array}{r|rr@{\qquad}r|rr}
 B&C&\epsilon_B&B&C&\epsilon_B\\ \hline
 1\text{--}8&235500&.00020&129\text{--}144&19750&.00227\\
 9\text{--}16&144000&.00032&145\text{--}160&17750&.00251\\
 17\text{--}32&80750&.00056&161\text{--}176&16250&.00276\\
 33\text{--}48&56000&.00080&177\text{--}192&14750&.00300\\
 49\text{--}64&42750&.00105&193\text{--}208&13750&.00325\\
 65\text{--}80&34750&.00129&209\text{--}224&12750&.00349\\
 81\text{--}96&29000&.00154&225\text{--}240&12000&.00374\\
 97\text{--}112&25000&.00178&241\text{--}245&11750&.00382\\
 113\text{--}128&22000&.00202&&&
\end{array}
\end{equation}

\begin{prop}\label{orbit:main}
At the point of \eqref{orbit:point} supplied by
Proposition~\ref{tube:dichotomy}, either both $\theta_i$ are rational
with denominators at most $D_*$ or there is an irreducible
noncoordinate polynomial $V\in k[z,t,w]$ depending on $t$ or $w$
whose orbit product $U$ satisfies
\begin{equation}\label{orbit:conclusion}
\begin{gathered}
 d_U<3400,\qquad 1\le B_U\le245,\qquad
 0\le S(U)<\epsilon_{B_U}\le .00382,\\
 \ell(U(x))<-g_0d_U h,\qquad \ell(V(x))<-g_0(\deg V)h .
\end{gathered}
\end{equation}
When the first alternative fails we can choose this $V$ so that
Lemma~\ref{orbit:normal} below holds as well.
\end{prop}

We give the proof in stages. To include the levels used to complete
a determinant, let $C=c_0=19$ or any $C$ in \eqref{orbit:bands}
and put $b=Cp$.
For an integer $s>p$ let $\mathcal V_s(C)$ consist of forms
\[
 P=R_0+J_zZ_z+J_tZ_t+J_wZ_w,\qquad
 |i|+|j|\le b,\qquad |l+A_1i+A_2j|\le b
\]
where the inequalities hold for every monomial $z^lt^iw^j$ in any of
the four Laurent coefficients. For each $(i,j)$ put $m'=|i|+|j|$,
$\sigma=\operatorname{sgn}i$, $\tau=\operatorname{sgn}j$, taking
either sign at zero, and $J_{\sigma\tau}=\sigma J_t+\tau J_w$.
For the corresponding coefficients in $k[z^{\pm1}]$ impose
\begin{equation}\label{orbit:mcond}
\begin{aligned}
 Q^{(m'-p)_+}&\mid R_0,J_z,\qquad
 Q^{m'+(p-|i|)_+}\mid J_t,\qquad Q^{m'+(p-|j|)_+}\mid J_w,\\
 Q^{m'+p}&\mid Q^pR_0-\mathcal C(z,z^{-1})J_{\sigma\tau},
           \quad Q^pJ_z-H^pJ_{\sigma\tau}.
\end{aligned}
\end{equation}
Here $\mathcal C(u,v)$ is the reduction of
$(u^p+v^p-(u+v)^p)/p$ and $a_+=\max(a,0)$. At $Y=0$ put
$J_i^*=J_i/\delta_i^p$ and
$R_0^*=R_0-\sum_i\mathcal C(X_i,Y_i-X_i)J_i^*$. The remaining conditions are
\begin{equation}\label{orbit:center}
 \ord J_i^*\ge s-p,\qquad \ord R_0^*\ge s,\qquad
 \ord\sum_iY_i^pJ_i^*\ge s+2p
\end{equation}
at each of the eight centres. All these conditions are linear.

Write $\ell_h=\ell/h$ and $b_*=2^{22}$. We have
$\ell_h(Z_i^*)\le (72+b_*)p$ by \eqref{tube:slopes}.
Let $d_\rho(I)=\rho i_z+i_t+i_w$. By \eqref{tube:W} we have
\begin{equation}\label{orbit:small}
 \ell_h\big([v^I]P(x(1+v),Z^*-\log_{<p}(1+v))\big)
 \le p(-1.35S+b_*/2+2^{20})\qquad(d_\rho(I)<l_0).
\end{equation}
For $\mathcal V_s(C)$ the parameters used here are
\[
\begin{array}{c|c|c|c}
 C&s&l_0&\rho\\ \hline
 c_0&c_0p+\lfloor .1323p\rfloor&\lfloor .12415p\rfloor&2\\
 c_0\text{ or any }C\text{ of \eqref{orbit:bands}}
    &Cp+d',\quad .0082p\le d'\le p&\lfloor d'-.00815p\rfloor&2 .
\end{array}
\]
All integer $d'$ in the displayed range are included. We also have
\eqref{orbit:small} with $\rho=1$ for the five spaces of
\eqref{tube:probes} with enlarged support. The same $x,Z^*$ work
throughout.

\subsection{Differentiation and the last nonzero level}
View an affine form $P$ as the column $(R_0,J_z,J_t,J_w)^{\mathsf T}$.
To estimate a column we use its original coordinates for the first group
in \eqref{orbit:S}. For the other two groups we use, respectively,
\[
 \begin{aligned}
 L_{\sigma\tau}P
 &=\big(R_0-Q^{-p}\mathcal C(z,z^{-1})J_{\sigma\tau},\
 J_z-(H/Q)^pJ_{\sigma\tau},\ J_t,\ J_w\big)^{\mathsf T},\\
 L_0P
 &=\big(R_0^*,\ H^{-2p}\textstyle\sum_iY_i^pJ_i^*,\
 H^pJ_t^*,\ H^pJ_w^*\big)^{\mathsf T}.
 \end{aligned}
\]
Here the signs in $L_{\sigma\tau}$ are those of the order being evaluated.
The component bounds for the three groups are $b,0,-s$. To see the
middle bound, use \eqref{orbit:mcond} first with the matching signs.
Changing the sign of $i$ reduces the required order by $2|i|$.
The extra term has order at least
$m'-\min(p,|i|)$ by the bound on $Q^{-p}J_t$.
The same argument applies to $j$. For the last group, the four bounds
are equivalent to \eqref{orbit:center}, since the last three components
also determine $H^p J_z^*$ without loss of order.

Put $\mathcal D_i=E_i-\partial_{Z_i}$. A single differentiation by
$\mathcal D_i$ preserves the bound $b$ and increases the other two
bounds by at most one. Indeed,
\[
 E_z\mathcal C(z,z^{-1})=H^p-Q^{p-1}H,\qquad
 E_i\mathcal C(X_i,Y_i-X_i)=\delta_i^p-Y_i^{p-1}\delta_i .
\]
These identities follow by differentiating the integral polynomials
before reduction. In the middle group the first component for
$\mathcal D_z P$ is the $E_z$-derivative of the first component
minus the second component and $(H/Q)J_{\sigma\tau}$. For
$\mathcal D_t,\mathcal D_w$ one subtracts only $J_t,J_w$, respectively.
In the last group the new first component is
$E_iR_0^*-Y_i^{p-1}\delta_iJ_i^*$. The other components in both groups
are differentiated by $E_i$ since their multipliers are $p$-th powers.
In the middle group this operation increases a pole order by at most
one, as is also seen from the substitution used after \eqref{orbit:S}.
In the last group one recovers $J_i^*$ from the last three components
at a cost of at most $p$ orders, offset by $Y_i^{p-1}$. Thus these rules
apply to every iterate.

Let $\mathscr E_s$ be the $k(X)$-span of $\mathcal D^I P$ with
$P\in\mathcal V_s(C)$ and $|I|\le3$, and put $r(s)=\dim_{k(X)}\mathscr E_s$.
The span is stable under every $\mathcal D_i$. Indeed, if the dimension
increases at each of the three steps, the span is already four-dimensional.
At the first equality of two successive dimensions the product rule
gives stability. In characteristic $p$ we have
\[
              \mathcal D_i^p-\mathcal D_i=\partial_{Z_i}.
\]
Here $E_i^p=E_i$ on Laurent monomials and hence on the fraction field,
and $\partial_{Z_i}^p$ vanishes on affine forms. Consequently every
nonzero $\mathscr E_s$ contains $e_0=(1,0,0,0)^{\mathsf T}$. We use
this identity over the function field only.

For $s>b$, Lemma~\ref{orbit:positive} rules out a nonzero form with
only its constant component. If $s>b+p$, apply the same lemma to
$J_t,J_w$, for which the three bounds are $b,0,p-s$. Both vanish.
The two local changes of coordinates now give the same bounds or
better for $J_z$, and finally $R_0=0$. Thus $r(s)=0$ for $s>b+p$.
For $s>b$ the absence of a nonzero pure constant form in
$\mathcal V_s(C)$ also shows that $r(s)$ is either zero or at least two.

Write $D_3(n)=\binom{n+2}{3}$ and $B_n=\binom{n+2}{2}$. The linear
count in \eqref{tube:dim} gives
\begin{equation}\label{orbit:count}
 \dim_k\mathcal V_s(C)\ge
 \frac{16b^3+8b}{3}-4p^2(2b+1)
             -8\{3D_3(s-p)+D_3(s+2p)\}.
\end{equation}
In particular the right side at the indicated level for $c_0$ exceeds
$.0775\cdot4p^3$. Write $\mathcal V_s=\mathcal V_s(C)$ when $C$
is fixed.

At each centre we may choose $r(s)$ coordinates of $L_0\mathscr E_s$
so that every other coordinate is a linear combination of the chosen
ones with coefficients of nonnegative order. In a basis matrix, choose
a nonzero maximal minor of least order and apply Cramer's rule.
The comparison of orders is in $k(X)$, so regularity of the quotients
at the centre is unnecessary. If the chosen coordinates of a column
have order at least $s+1$, so do all the others. The numbers of linear
conditions for increasing the orders of the four coordinates from $s$
to $s+1$ are at most
\[
                     B_s,\quad B_{s+2p},\quad B_{s-p},\quad B_{s-p}.
\]
For the second we count the homogeneous terms of the regular numerator
after multiplication by $H^{2p}$. For each of the last two we divide
by $H^p$ first. Applying this separately at the eight centres gives
\begin{equation}\label{orbit:jump}
 \begin{aligned}
 \dim_k(\mathcal V_s/\mathcal V_{s+1})
   &\le8\{r(s)B_{s-p}+B_s+B_{s+2p}-2B_{s-p}\},\\
 \dim_k(\mathcal V_s/\mathcal V_{s+1})
   &\le8r(s)B_{s+2p}.
 \end{aligned}
\end{equation}

\subsection{The minors at the eight sign changes}
The group $\mathcal G$ acts on affine forms by leaving $Z$ fixed under
the three sign changes and replacing $Z$ by $-Z$ under inversion.
The spaces $\mathcal V_s(C)$ are stable under this action. A sign
change of $X_i$ changes the signs of
$Y_i,\delta_i,\mathcal C(X_i,Y_i-X_i)$ together. Inversion changes
the sign of $H$ and leaves $Y_t,Y_w$ unchanged. It leaves $\delta_z$
unchanged and reverses $\delta_t,\delta_w$. Thus under inversion the
transformed $J_i^*$ have the same signs as the transformed $Y_i$,
and \eqref{orbit:center} is preserved. In \eqref{orbit:mcond} inversion
changes the partner exponents and the corresponding $J$'s by the same
sign, where the partner variables are $t,w$. It fixes $Q,\mathcal C(z,z^{-1})$
and negates $H$. Negating $z$ changes the signs of $Q,H,\mathcal C(z,z^{-1})$
together. These observations give the required invariance.
This argument applies also to the five spaces with enlarged support.

Since $p$ is odd, the projections $(1\pm g)/2$ for the four commuting
involutions give a basis of simultaneous eigenvectors over $k$. Each
$\mathcal D_i$ commutes with the sign changes and anticommutes with
inversion. Its iterates applied to a basis vector are therefore again
eigenvectors when nonzero. For any $r(s)$ independent columns chosen
from this spanning family, every nonzero minor of order $r(s)$ is
itself an eigenvector in the Laurent ring. Indeed, the action multiplies
each column and each selected coordinate row by a sign.

Let $F$ be the ordinary representative of such a minor, and write
$r=r(s)$. If $(i_F,j_F)$ is the midpoint of the exponent ranges of
$t,w$, then
\begin{equation}\label{orbit:degree}
 \deg F\le 5.5rb\le22Cp,\qquad
 \max_{\operatorname{supp}F}(|i-i_F|+|j-j_F|)\le rb.
\end{equation}
Each original column has $|l|\le1.5b$ and
$l+i+j\le b+(1-A_1)i+(1-A_2)j\le2b$.
The shift to nonnegative exponents costs at most $3.5rb$ in total
degree. The inversion symmetry centres the original support at zero.

Unique factorization in the Laurent ring gives
$F=c_F\prod_U U^{x_U}$, where $c_F\in k^\times$ and $U$ runs over
distinct orbit products. The multiplicities are constant along each
orbit. Each $U$ changes by a scalar under every sign change since
its minimum exponents are zero. Comparing a term of exponent zero
in the affected variable shows that this scalar is $1$. All three
exponents are therefore even. Inversion acts up to a monomial and
a scalar, so the centred support is symmetric about zero and the
centre has integral coordinates. The total degree of the ordinary
representative and every directional width are additive on products.
For the degree this follows from the product of the highest homogeneous
parts, and for widths it follows from the products on the two extreme
faces.

We also use the effect of arbitrarily many derivatives on the
translated form. Write $\widetilde P(v)=P(x(1+v),Z^*-\log_{<p}(1+v))$.
We have
\begin{equation}\label{orbit:iterate}
 (1+v_i)\partial_{v_i}\widetilde P
   =\widetilde{\mathcal D_iP}+v_i^{p-1}\widetilde{\partial_{Z_i}P}
\end{equation}
since $(1+v_i)\partial_{v_i}\log_{<p}(1+v_i)=1-v_i^{p-1}$.
At every step subtract the weight of the differentiated variable
from the cutoff. The error has no terms below the new cutoff, since
$l_0<p$. Thus after applying $\mathcal D^J$ the bound in
\eqref{orbit:small} still holds for $d_\rho(I)<l_0-d_\rho(J)$,
by induction, and the Laurent support has not grown.
For eigenvectors and their iterates the same estimates hold after
any sign changes of $x$, keeping $Z^*$ fixed.

\subsection{A criterion using initial forms}
Assume that one of the $\theta_i$ fails to be rational of denominator
at most $D_*$. Retain the corresponding variable $W$ together with
$z$ and denote the other variable by $Y'$.
For a Laurent polynomial $G$ let $\omega_-(G),\omega_+(G)$ be the
least and greatest $\ell_h$ of its nonzero terms evaluated at $x$,
and put $\Delta(G)=\omega_+(G)-\omega_-(G)$. We also allow a common
scalar multiplying a Laurent polynomial over $k$. These three
quantities are additive on products by the extreme face calculation.
For $g>0$ and $\rho=1$ or $2$ use the logarithmic Gauss norm
\[
 \mathcal N_g(G)=\max_I\big\{
   \ell_h([v^I]G(x(1+v)))-g d_\rho(I)\big\}.
\]
The same notation will be used for a subset of the variables,
with their corresponding weights. We indicate sign changes of the
centre as needed. The maximum exists for nonzero Laurent polynomials
since all coefficient logarithms are at most $\omega_+(G)$.
These norms are additive on products. In each series take the
lexicographically largest index realizing the maximum. At the sum
of these indices just one pair contributes with maximal weight.
On a monomial the norm is its weight.

\begin{lem}\label{orbit:initial}
If $R_1(z,W)$ is a nonzero Laurent polynomial over $k$ times a common
nonzero scalar, of $W$-width $w_1$, then at some sign choice of
$(x_z,x_W)$ we have
\begin{equation}\label{orbit:trigger}
 \mathcal N_g(R_1)\ge\omega_-(R_1)-g w_1/(2D).
\end{equation}
\end{lem}
\begin{proof}
Otherwise divide $R_1(x_z z,x_W W)$ by a coefficient of largest
absolute value and reduce in the residue field. At all four points
$(\pm1,\pm1)$ the resulting nonzero polynomial has every Taylor
coefficient of weighted order at most $w_1/(2D)$ zero. Indeed
before division these coefficients had logarithms strictly below
$\omega_-(R_1)$. The surviving exponents lie on a line of constant
weight for $(\ell_h(x_z),\ell_h(x_W))$. A single term cannot vanish,
which also excludes $w_1=0$ since $\ell(x_z)\ne0$.

Let $(a,q)$ be the primitive direction of the line with $q>0$.
Up to a Laurent monomial the reduction is a polynomial in $z^aW^q$
of degree at most $w_1/q$, and the slope is $-a/q$. The four points
give both $1$ and $-1$ in this coordinate by primitivity. If
$p\nmid q$, varying $W$ alone gives multiplicity greater than
$w_1/(2D)$ at each value, since the derivative in that variable
is a unit. Thus $q<D$. If $p\mid q$, then $p\nmid a$, and varying
$z$ alone gives multiplicity greater than $w_1/(4D)$ at each value,
so $q<2D<p$. Both cases are impossible by our choice of $W$.
\end{proof}

\subsection{The determinant at the fixed level}
Fix $C=c_0=19$, $s=b+\lfloor.1323p\rfloor$ and a nonzero
maximal minor made from the eigenvectors and their iterates of
order at most three. Take its ordinary representative $F$ as in
\eqref{orbit:degree}. Here $2\le r=r(s)\le4$.
The projection of $\mathscr E_s$ to the three linear coordinates has
rank $r-1$ since $e_0\in\mathscr E_s$. Every nonzero maximal minor thus
uses the constant row. The other selected rows span all three linear
rows over $k(X)$. Replacing the constant row by the values of the
complete affine forms at any common $Z$ leaves the determinant unchanged.
This is an identity of Laurent polynomials with polynomial dependence
on $Z$. Specialization therefore needs no rank condition at $x$.
For this minor take $\rho=2$. Each other row has every translated
coefficient of logarithm at most $2.5b$ in the units $\ell_h$.
The shift to the ordinary representative costs at most $3.5rb$.
By \eqref{orbit:iterate}, at any sign choice
\begin{equation}\label{orbit:taylor}
 \ell_h([v^I]F(x(1+v)))\le
 p(-1.35 S+b_*/2+2^{20}+22c_0)
 \qquad(d_2(I)<\lfloor .12415p\rfloor-6).
\end{equation}
For all other coefficients we use $\omega_+(F)$. Since
$\omega_-(F)\ge-22c_0p$ and
$1.35 S-b_*/2-2^{20}-44c_0>\gamma$, it follows that
\[
 \mathcal N_\gamma(F)\le
 \omega_+(F)-\gamma(.12415p-7).
\]
Before the shift, every exponent of the determinant has absolute
weight at most $rb(1+.45/D^2)$ by \eqref{orbit:point} and the two
support inequalities. Consequently $\Delta(F)\le8.1c_0p$.

For each orbit product write
\[
 m_U=\deg_{Y'} U,\qquad w_U=\deg_W U,\qquad
 K_U=\left(\frac{\omega_-(U)-\mathcal N_\gamma(U)}{\gamma}
                     -\frac{w_U}{2D}\right)_+ .
\]
The norms of $U$ are the same at all sign changes. By additivity,
$\sum x_U w_U\le8c_0p$ and
\begin{equation}\label{orbit:mass}
 \mathfrak a:=\sum_U x_U K_U
 \ge p\left(.12415-\frac{20}p-\frac{8.1c_0}{\gamma}
                      -\frac{4c_0}D\right)>.1241p.
\end{equation}
We also have
\begin{equation}\label{orbit:horizontal}
                             K_U\le m_U/2 .
\end{equation}
Set $a_*=x_{Y'}$.
To prove it substitute $Y'=a_* X'$ and take the first $m_U/2+1$
Taylor coefficients in $X'$ at both $1$ and $-1$. They determine all
coefficients in $X'$ by linear algebra over $k$. Indeed the kernel
would have the sum of its two orders greater than $m_U$. At each sign
choice of the retained variables, their two-variable Gauss norms
are at most $\mathcal N_\gamma(U)+\gamma m_U/2$. Thus the same
bound holds for the highest coefficient, including its factor
$a_*^{m_U}$. Its least monomial weight is at least $\omega_-(U)$
and its $W$-width is at most $w_U$. Lemma~\ref{orbit:initial}
now gives \eqref{orbit:horizontal}, also when $m_U=0$.

\subsection{Resultants at two points}
For polynomials $f,g$ of degrees $m,n$ in one variable, the
Sylvester matrix represents
\[
  (A,B)\longmapsto Af+Bg,\qquad
  \deg A<n,\quad \deg B<m,\quad \deg(Af+Bg)<m+n .
\]
Use decreasing powers in each basis. Over the fraction field, if
$f,g$ are coprime, $Af=-Bg$ forces $f\mid B$, hence $B=A=0$.
A common factor $D'$ of positive degree gives the kernel vector
$(g/D',-f/D')$. Thus the determinant detects common factors.
For $m+n>0$ applying the adjugate to the constant polynomial one
expresses the determinant as $Af+Bg$ with coefficients given by
minors. If $f=(X-c)f_1$, use the basis of multiples of $X-c$ in
decreasing degree followed by $1$, both for $B$ and for the output.
Both basis changes have determinant one. The last row is zero except
for $g(c)$ in the last column, and deleting that row and column gives
the matrix for $f_1,g$. This proves the linear factor identity
over a coefficient ring, even with a formal degree $n$ at least
the actual degree of $g$. Increasing that formal degree by one
multiplies the resultant by the leading coefficient of $f$, by
expansion along the highest output degree.

For two different orbit products $U,V'$ take
$R_{UV'}=\operatorname{Res}_{Y'}(U,V')$ and write $W_{UV'}$ for its
$W$-width. For two copies of $U$ replace the second copy by
\[
       \mathcal E_U U=(\xi_0+\xi_z E_z+\xi_t E_t+\xi_w E_w)U
\]
and use the same notation $R_{UU},W_{UU}$ for the resulting
polynomial and width. The constants $\xi_i\in k$ can be chosen so that
$\mathcal E_U U$ has the same support as $U$ and is prime to it.
For the first property we exclude finitely many hyperplanes.
For the second, each irreducible factor of $U$ has a nonzero partial
derivative since $k$ is perfect. This derivative is nonzero modulo
the factor by degree, and multiplication by the coordinate preserves
this property. As $U$ is squarefree, the corresponding Euler derivative
of $U$ is also nonzero modulo the factor. This excludes only finitely
many proper linear subspaces. The resultants are nonzero by coprimality,
with the convention that the resultant of two polynomials of degree
zero in $Y'$ is $1$.

Choose $\eta_U=1$ when we can make this choice with $\xi_z=0$,
and use such a choice. Otherwise put $\eta_U=2$. In multiplicative
coordinates an Euler derivative costs at most the weight of the
variable times $\gamma$. Thus
$\mathcal N_\gamma(\mathcal E_U U)\le
\mathcal N_\gamma(U)+\eta_U\gamma$. Put
\[
 L_{UV'}=
 \begin{cases}
 K_{V'},&V'\ne U,\\
 (K_U-\eta_U)_+,&V'=U .
 \end{cases}
\]
We claim that
\begin{equation}\label{orbit:two}
 K_U L_{UV'}\le\frac{W_{UV'}}{4D}
    +\frac{m_{V'}\Delta(U)+m_U\Delta(V')}{2\gamma}.
\end{equation}
Only $K=K_U>0$ and $L'=L_{UV'}>0$ need be considered.
By \eqref{orbit:horizontal}, $m=m_U$ and $n=m_{V'}$ are positive
even integers with $K\le m/2$ and $L'\le n/2$.

After substituting $Y'=a_*X'$, transpose the Sylvester matrix so that the multipliers index the rows.
In each family of rows replace the monomial multipliers by
\[
                    (X'^2-1)^s X'^\epsilon,\qquad
                    \epsilon=0,1 ,
\]
where $2s+\epsilon$ ranges from zero to $n-1$ in the first family and
to $m-1$ in the second. Set $t_0=\lceil K\rceil+\lfloor L'\rfloor$.
For the columns use the first $t_0$ Taylor coefficients at each of
$1,-1$ and the coefficients of degrees $2t_0,\ldots,m+n-1$.
Since $2t_0\le m+n$, these changes of basis are invertible over $k$.
The row change is triangular and the column change is invertible by
the two multiplicities at $1,-1$.

At each of the four retained sign choices, an entry in a Taylor
column of order $j<t_0$ from the first family has two-variable
Gauss norm at most
\[
 \omega_+(U)-\gamma(K+s-j)_+ .
\]
Indeed the entry is zero for $j<s$. Otherwise apply the norm bound
to the Taylor coefficients at $1$ or $-1$ through order $j-s$,
and also use the direct monomial bound $\omega_+(U)$ which applies
to all columns. The second family has the same estimates with
$L',V'$ in place of $K,U$, by the definition of $\eta_U$ for the
self-intersection. The row multipliers introduce no factors of $a_*$.

To bound a term of the determinant from its $2t_0$ Taylor columns,
we may use the $2t_0$ smallest entries of the multiset of row weights
$K+s,L'+s$. These numbers occur in pairs. We can take $i$ pairs from
the first family and $j$ pairs from the second with $i+j=t_0$.
After subtraction of the column indices the total remaining weight is
at least
\[
 2\left(iK+jL'+\binom i2+\binom j2-\binom{t_0}2\right)
 =2\big(KL'-(K-j)(L'-i)\big)\ge2KL' .
\]
In fact, if $i\le\lfloor L'\rfloor$ then $j\ge\lceil K\rceil$.
Otherwise $i>L'$ and $j<K$. Thus only the number of columns
has been rounded. The determinant is $a_*^{mn} R_{UV'}$ up to a
nonzero scalar in $k$. Indeed in every Sylvester term the total
$Y'$-degree is
$\binom{m+n}2-\binom n2-\binom m2=mn$ by subtracting row shifts.
Thus each of its nonzero terms has weight at least
$n\omega_-(U)+m\omega_-(V')$, while its Gauss norm is at most
$n\omega_+(U)+m\omega_+(V')-2\gamma KL'$ at all four points.
Applying \eqref{orbit:trigger} gives \eqref{orbit:two}.

\subsection{The width of the product of resultants}
For two nonzero minors $F=\prod U^{x_U}$ and
$P'=\prod (V')^{y_{V'}}$ as in \eqref{orbit:taylor}, omit the scalar
factors and allow $P'=F$. Write $a,b'$ for their centred radii in
the two last coordinates as in \eqref{orbit:degree}. We show that
\begin{equation}\label{orbit:width}
                  \sum_{U,V'}x_Uy_{V'}W_{UV'}\le4ab'.
\end{equation}

Introduce an indeterminate $\chi$ and set
\[
                P'_\chi=\prod_{V'}(V'+\chi\mathcal E_{V'}V')^{y_{V'}}.
\]
This has the same Newton polytope as $P'$ over $k(\chi)$, since
the extreme face polynomials of the factors multiply without
cancellation. The lowest coefficient in $\chi$ of
$\operatorname{Res}_{Y'}(F,P'_\chi)$ is, up to a scalar,
$\prod_{U,V'}R_{UV'}^{x_Uy_{V'}}$.
Indeed, for different orbit products the constant coefficient is the
nonzero resultant. For two copies of $U$ one obtains
$\chi^{m_U} R_{UU}$ by evaluating the second polynomial at the
roots of the first. Explicitly, over the fraction field in $z,W$,
if $u$ is the leading coefficient of $U$, then
\[
           \operatorname{Res}(U,B')=u^{\deg_{Y'}B'}
                         \prod_{U(\alpha)=0}B'(\alpha).
\]
Both second polynomials have degree $m_U$. The product counts
multiplicities, as is seen by computing the determinant of multiplication
by $B'$ modulo the monic associate of $U$ on the powers of
$Y'-\alpha$ at each root. Factors constant in $Y'$ contribute the
corresponding powers. This also proves the multiplicativity used
in the formula for the lowest coefficient. Its $W$-width is exactly
the left side of \eqref{orbit:width}.

Let $m,n$ now be the $Y'$-degrees of $F,P'_\chi$. They are even,
and the centres of the two $Y'$-ranges are $m/2,n/2$. In a term
of the ordinary Sylvester determinant, let $s$ be the row shift
and $j$ the chosen column, starting at zero. The first group of rows
has shifts $0,\ldots,n-1$ and the second has $0,\ldots,m-1$.
The chosen column numbers form a permutation of $0,\ldots,m+n-1$.
Relative to the sum of the row centres in the $W$-direction,
the displacement in that direction is at most
\[
     na+mb'-\sum_{\rm first}|j-s-m/2|-\sum_{\rm second}|j-s-n/2|.
\]
Subtract $(m+n-1)/2$ from both the column numbers and the shifted
row centres. The triangle inequality bounds the sum of the absolute
values from below by
\[
            (m+n)^2/4-n^2/4-m^2/4=mn/2 .
\]
Here $q$ consecutive integers have total distance $q^2/4$ from
their midpoint for even $q$. The displacement is thus at most
$na+mb'-mn/2=2ab'-2(a-m/2)(b'-n/2)\le2ab'$.
This remains valid if one degree is zero. Taking the difference
of the two extreme values proves \eqref{orbit:width}.

This last width argument also applies to two arbitrary polynomials
in $Y'$ of even formal degrees $m,n$ with Laurent coefficients in
$z,W$, provided their partner supports lie in diamonds of radii
$a,b'$ centred at $Y'$-exponents $m/2,n/2$ and any fixed
$W$-exponents, with $a\geq m/2$ and $b'\geq n/2$.
If the resultant is nonzero its $W$-width is at most $4ab'$,
including when the second polynomial is padded with zeros.

For example, one cannot drop the condition $b'\ge n/2$ for a
padded polynomial. Take $f=(1+W^4)(1+Y'^2)$ and $g=Y'^2$ with
formal degrees $2,4$. In the $(W,Y')$ exponent plane the four
vertices of the first support have distance $2+1=3$ in the
$\ell^1$ norm from $(2,1)$. The second support consists of $(0,2)$
and fits in the diamond of radius $1$ centred there.
With the actual degrees the resultant is $f(0)^2=(1+W^4)^2$,
where $f(0)$ means evaluation at $Y'=0$. Padding the second degree
twice multiplies this by the square of the leading coefficient
of $f$. Thus $(1+W^4)^4$ has width $16>4\cdot3\cdot1$.

\subsection{Selecting the orbit}
Apply \eqref{orbit:width} with $P'=F$. Summing \eqref{orbit:two}
with weights $x_Ux_{V'}$, using $\sum x_U m_U\le8c_0p$ and the
bound for $\Delta(F)$, gives
\begin{equation}\label{orbit:cross}
 \mathfrak a^2-\sum_U x_U^2 K_U\min(K_U,\eta_U)
 \le p^2\left(\frac{16c_0^2}D+\frac{65c_0^2}{\gamma}\right)
 <.007(.1241p)^2 .
\end{equation}
The first error comes from the radius $4c_0p$ and the second uses
$8\cdot8.1<65$. By \eqref{orbit:mass} there is a $U$ such that
\[
 x_U\min(K_U,\eta_U)>.993\,\mathfrak a>.993\cdot.1241p,
\]
as seen by averaging with weights $x_U K_U/\mathfrak a$.
First use $\eta_U\le2$ and $x_Ud_U\le418p$ to get $d_U<p$.
Since $K_U>0$, \eqref{orbit:horizontal} gives $m_U>0$. Every factor
in the orbit therefore involves $Y'$ and has nonzero partial
derivative in $Y'$. It follows that the choice of $\eta_U$ already
made gives $\eta_U=1$.

Write $B=B_U$ locally, and put
\[
 D_1=\max\{d_U,5.5 B,2.7\Delta(U)\}.
\]
The widths in $i+j$ and $i-j$ give $x_U B\le76p$.
Also $x_U D_1\le418p$ since $2.7\cdot8.1<22$. Hence
\begin{equation}\label{orbit:first}
 1\le B\le616,\qquad D_1<3400,\qquad
 \ell_h(U(x))<-g_0D_1 .
\end{equation}
Indeed $76/(.993\cdot.1241)<617$ and
$418/(.993\cdot.1241)<3392$. For the last bound use
$\ell_h(U(x))\le\mathcal N_\gamma(U)\le d_U-\gamma K_U$
and $\gamma(.993)(.1241)>418(1+g_0)$.
By additivity of total degree we can fix an irreducible
$V\mid U$ with $\ell_h(V(x))<-g_0\deg V$. We keep this $V$ and
$U$ for the rest of the proof.

\subsection{Two roots on each polydisc}
Put $T_Y=E_{Y'}U$. This polynomial is prime to $U$ by squarefreeness
and the nonvanishing of each factor's $Y'$-derivative. We have
\begin{equation}\label{orbit:derivative}
                    \ell_h(T_Y(x)^{-1})\le 2^{15}D_1 .
\end{equation}
In fact, suppose $\ell_h((\partial_{Y'}U)(x))<-2^{14}d_U$.
The resultant of $U,\partial_{Y'}U$ in $Y'$ is nonzero. Both
partner degrees of these polynomials are at most $2B<1234$, so the
resultant and the multipliers in the adjugate identity have degree
at most $M=2\cdot1234d_U$. Each cofactor uses one fewer row and
the power of $Y'$ in its multiplier has degree at most $d_U$.
By \eqref{orbit:first} the logarithm of the resultant at $x_z,x_W$
is less than $-2^{14}d_U+M<-M$, while each nonzero monomial there
has logarithm at least $-M$. Hence two monomials of greatest
weight agree in weight. Their $W$-exponents differ since
$\ell(x_z)\ne0$. The difference has absolute value at most
$2\cdot1234^2<D$ by expansion of the determinant, contradicting
the choice of $W$. This proves \eqref{orbit:derivative} since
$|\ell_h(x_{Y'})|\le1$.

Put
\[
 G=12400000,\qquad G'=12450000,\qquad
 \Gamma=G D_1,\qquad \Xi=G'D_1 .
\]
Use the completion of the valued field containing $x,Z^*$.
For either $\rho$ let $\mathscr A$ consist of the power series
$\sum c_{ij}u^iv^j$ in two free variables over this completion
for which $\ell_h(c_{ij})-(\rho i+j)\Xi$ tends to $-\infty$ as
$i+j\to\infty$. The maximum of these weighted logarithms is denoted
by $\mathcal N$. This gives a complete multiplicative norm in
logarithmic notation. Completeness follows by coefficientwise limits,
since the tails are uniformly small in a Cauchy sequence, and the
largest-index argument above gives multiplicativity. In particular
$\mathscr A$ is a domain. Differentiation in a free variable costs
at most $2\Xi$.

For any independent choices of signs, put
$z=\pm x_z(1+u)$ and $W=\pm x_W(1+v)$.
There is $Y^\circ$ in $\mathscr A$ with
\begin{equation}\label{orbit:branch}
 U(z,Y^\circ,W)=0,\qquad
 \mathcal N(Y^\circ/x_{Y'}-1)\le-\Gamma,\qquad
 \mathcal N(T_Y(z,Y^\circ,W)^{-1})\le2^{15}D_1 .
\end{equation}
We order the variables as $z,Y',W$ here and below. Expand
$U(z,x_{Y'}(1+y),W)-T_Y(x)y$ as a polynomial in $y$ over
$\mathscr A$. The constant and linear coefficients have logarithmic
norm at most $3d_U-\Xi$ by sign invariance, \eqref{orbit:first}
and $g_0>G'$. Every higher coefficient has bound $3d_U$.
Multiplying by $-T_Y(x)^{-1}$ gives a strict contraction into
the ball $\mathcal N(y)\le-\Gamma$, since both $\Xi-\Gamma$ and
$\Gamma$ exceed $(2^{15}+3)D_1$. In a difference of values each
higher term contains an additional factor from the ball after
factoring out the difference of the arguments. Iterating gives
the desired root, and the change of $T_Y$ from $T_Y(x)$ has norm
at most $3d_U-\Gamma$ in logarithmic notation. A geometric series
gives the inverse bound. As all exponents of $Y'$ in $U$ are
even, $-Y^\circ$ gives another root with the same inverse estimate.
The two roots are distinct and may lie on different orbit factors.
The free coordinates $z,W$ remain algebraically independent, so each
substitution embeds the function field of some orbit factor into
the fraction field of $\mathscr A$. Indeed the orbit factors stay
distinct and irreducible in $k(z,W)[Y']$, since they are primitive
in $Y'$ and all involve it.

\subsection{A common line over the function field}
For $19\le C\le235500$ define
\begin{equation}\label{orbit:threshold}
 z_B(C)=\left(\frac{4.02B}D+\frac3G\right)C,\qquad
 L_r(C,B)=\frac{.062}B+\frac r4 z_B(C),\qquad
 a_B=.0082+\frac{.062}B .
\end{equation}
Write $k(V)$ for the fraction field of $k[z,t,w]/(V)$ and
$\nabla_E V=(E_z V,E_t V,E_w V)$. A superscript $[p]$ raises each
entry to its $p$th power. We use the original order of coordinates
for such vectors.

\begin{lem}\label{orbit:line}
Let $Cp$ be an integer. Take any finite family of columns
$\mathcal D^J P$, with $P$
a simultaneous eigenvector in a tested space, allowing different
levels with the same $\rho$. Assume that both support bounds of
every initial column are at most $Cp$, and the columns lie in
a $k(X)$-space of dimension at most $r\le4$ stable under all
$\mathcal D_i$. Suppose each column satisfies
\[
          (l_0-d_\rho(J))/p>L_r(C,B)+.00001 .
\]
Over $k(V)$ the four-component columns have rank at most one.
The vector of three linear coefficients of each column lies in
$k(V)(\nabla_E V)^{[p]}$.
\end{lem}

\begin{proof}
Use the ring of Laurent fractions regular at the generic points
of all factors of $U$, so that $T_Y$ is a unit there. Define for
$i=z,W$
\[
 f_i=-E_iU/T_Y,\qquad D_i=E_i+f_i E_{Y'},\qquad
 \mathcal D_i^\top=\mathcal D_i+f_i\mathcal D_{Y'} .
\]
Since $D_i U=0$, at each orbit prime $V'$ the product rule and
invertibility there of $U/V'$ show $D_i V'\in(V')$ locally.
Consequently $\mathcal D_i^\top$ induces a derivation on
$k(V')[Z_z,Z_t,Z_w]$, with $f_i=-E_i V'/E_{Y'}V'$ in $k(V')$.

On $k(V)$ we have $D_i^p=D_i$. Indeed $D_i^p$ is a derivation
by the binomial rule, and the two sides restrict to the same Euler
derivation of $k(z,W)$. Their difference is zero on $Y'$ as well,
by differentiation of $V=0$ and $\partial_{Y'}V\ne0$ there.
Since $D_iY'=f_iY'$, we obtain
\[
              D_i^{p-1}f_i+f_i^p=(D_i^pY')/Y'=f_i .
\]
For the first equality, expand $(D_i^nY')/Y'$ as a sum over
partitions of an $n$-element set, each block of size $j$ contributing
a factor $D_i^{j-1}f_i$. The product rule proves this by induction,
as the new element either forms a singleton or joins one of the
blocks. For $n=p$, cyclic permutation preserves the product. The
fixed partitions have just one block or all blocks of size one,
since blocks of an invariant partition are cosets of a subgroup
of a cyclic group of prime order. All other orbits contribute zero.
Checking the three logarithmic variables now gives
\begin{equation}\label{orbit:pcurvature}
   (\mathcal D_i^\top)^p-\mathcal D_i^\top
       =\partial_{Z_i}+f_i^p\partial_{Z_{Y'}} .
\end{equation}

Suppose the conclusion of the lemma fails. If some vector of
linear coefficients lies outside the indicated normal line, one
of the two right sides in \eqref{orbit:pcurvature} sends that column
to a nonzero constant over $k(V)$. If every such vector is on the
line but the full rank is at least two, a linear combination already
gives a nonzero constant. In either case the span of the given
columns and their iterates under at most three successive
$\mathcal D_i^\top$ contains $e_0$. Indeed the spans either increase
strictly three times, giving dimension four, or stabilize at the
first equality by the product rule. In the latter case the stable
span contains the result of \eqref{orbit:pcurvature}. Write $r'$
for the dimension after these three steps. We have $r'\le r$, since
the iterates before reduction lie in the given stable space, all
minors of order $r+1$ vanish, and all denominators are units at $V$.

Take $r'$ basis columns among these iterates. The three linear rows
have rank $r'-1$, so select $r'-1$ independent ones and adjoin the
constant row. The resulting minor stays nonzero on every orbit
factor. To see this, sign changes preserve the $f_i$. For simultaneous
inversion $\iota$, write $\iota U=cX^{-m}U$ with $m$ an exponent
vector. Then
\[
   \iota(E_jU)=-cX^{-m}(E_jU-m_j U).
\]
Thus $\iota f_i=f_i$ after restriction to each factor. This
restricted identity suffices at each step because the derivations
preserve the prime ideals locally. Under the induced maps between
function fields the tangential operators commute with signs and
anticommute with inversion, the latter acting by $Z\mapsto-Z$.
The initial columns are eigenvectors. Hence the matrices on the
different factors agree under these maps up to signs on their rows
and columns. This preserves the chosen minor and the rank of the
linear rows. In particular on either analytic root we may replace
the constant row by the full affine values at any common $Z$,
since all the linear rows belong to the span of the selected ones.

We estimate this minor. A tangential iterate of length $j\le3$
has denominator $T_Y^{2j}$ and each numerator has support contained
in the sum of its starting support and $2j$ copies of the support
of $U$. In fact the contribution of $D_i$ on a numerator $N$,
over the denominator $T_Y^{2j+2}$, is
\[
 T_Y^2 E_i N-T_Y(E_i U)E_{Y'}N
       -2j N\big(T_Y E_iT_Y-(E_i U)E_{Y'}T_Y\big).
\]
The two derivatives in $Z$ cost at most the same two support
summands, using multipliers $T_Y^2$ and $T_Y E_iU$.
Clear each column with $T_Y^6$ and then multiply the minor by the
Laurent monomial shifting out $6r'$ times the centre of the support
of $U$. Let $P_1$ be the resulting Laurent polynomial, and let
$\mu$ be the weight of the shift. With $u_\pm=\omega_\pm(U)$ put
\[
 A=r'Cp+24B,\qquad
 v_\pm=\mu+6r'u_\pm\ \pm\,1.01r'Cp .
\]
The partner exponents of $P_1$ lie in $|i|+|j|\le A$.
All its term weights lie in $[v_-,v_+]$, since an initial term
has absolute weight at most $(1+.45/D^2)Cp$.

Let $\lambda$ be the least of the remaining cutoffs
$(l_0-d_\rho(J))/p$, so $\lambda\le.99185$.
At both roots of \eqref{orbit:branch}, and for each sign choice
of the free coordinates, we claim
\begin{equation}\label{orbit:estimate}
 \mathcal N(P_1(z,\pm Y^\circ,W))
    \le v_+-\lambda\Gamma p+(72+b_*)p+2^{50}.
\end{equation}
For each of the eight signed copies of $x$ use the relative increments
$\psi_z=u,\ \psi_W=v,\ \psi_{Y'}=Y^\circ/x_{Y'}-1$ from that
signed centre. Put $\widehat Z_i=Z_i^*-\log_{<p}(1+\psi_i)$
and use a hat for the substitution, including the chosen signs of
the coordinates. In a starting column $\mathcal D^JP$ the low terms
satisfy \eqref{orbit:small} by \eqref{orbit:iterate}, and
$1.35 S-b_*/2-2^{20}>3400G$.
For the remaining terms the coefficients before substitution have
logarithm at most $1.01Cp+(72+b_*)p$ by the support bound, the
binomial series and affinity in $Z$. These terms lose at least
$\lambda\Gamma p$ on substitution, since
$\mathcal N(\psi_i)\le-\Gamma$ times the weight of $i$. This
proves convergence even when $\psi_{Y'}$ has nonzero constant
coefficient, and gives a full value bound of
$1.01Cp+(72+b_*)p-\lambda\Gamma p$.

Write $\mathcal L_z=(1+u)\partial_u$ and
$\mathcal L_W=(1+v)\partial_v$. Differentiating $U=0$ gives
$\mathcal L_i\widehat Y'=\widehat f_i\widehat Y'$.
The chain rule for an affine column $A_0$ gives
\[
 \mathcal L_i\widehat A_0-\widehat{\mathcal D_i^\top A_0}
 =\psi_i^{p-1}\widehat{\partial_{Z_i}A_0}
   +\widehat f_i\psi_{Y'}^{p-1}\widehat{\partial_{Z_{Y'}}A_0}.
\]
For iterates of length $j\le2$, the logarithmic norm of the
right side is at most
\[
 1.01Cp-(p-1)\Gamma+2^{45}.
\]
Indeed before clearing denominators each coefficient costs at most
$1.01Cp+2j(d_U+2^{15}D_1)$, and the extra $\widehat f_i$ costs at
most $d_U+2^{15}D_1$ by \eqref{orbit:branch}. Since
$\lambda\le.99185$ and $p>2^{2000}$, the error fits inside the
full value bound above. Up to three differentiations thus cost at
most $6\Xi$ in addition to that bound. After multiplying by $T_Y^6$,
the full value column costs at most
$1.01Cp+6u_++(72+b_*)p-\lambda\Gamma p+6\Xi$,
and the separate coefficients of any cleared column cost at most
$1.01Cp+6u_+$. Here evaluation of a monomial at a root preserves
its logarithmic norm because the relative increments are small.
Replace the constant row by the full values. Each term of the
determinant uses this bound just once. Including the shift, and
using $6\Xi<2^{39}$, proves \eqref{orbit:estimate}.

In the variable $y$ take the resultant of
\[
 U(z,x_{Y'}y,W),\qquad
 (x_{Y'}y)^A P_1(z,x_{Y'}y,W)
\]
with formal degrees $m=m_U$ and $n'=2A$, padding the second
polynomial with zero coefficients. This resultant $R_*$ is nonzero.
Indeed $U$ has no factor $Y'$ and the minor is nonzero on every
orbit factor, with clearing and shifting by units at each generic
point. Padding only multiplies by powers of the leading coefficient
of the first polynomial. Each determinant term has total $y$-index
$mn'$, so $R_*$ is $x_{Y'}^{mn'}$ times a Laurent polynomial over
$k$. With $\omega=\ell_h(x_{Y'})$, its least term weight is at
least $n'u_-+m(v_-+A\omega)$. Its $W$-width is at most $4BA$
by the width argument following \eqref{orbit:width}, applied with
the second formal centre $A$. Indeed $m\leq 2B$ and $n'=2A$,
and the shift by $A$ centres the second support at $(A,0)$.

At each choice of the two free signs, divide the first polynomial
successively by $y-Y^\circ/x_{Y'}$ and $y+Y^\circ/x_{Y'}$ in
$\mathscr A[y]$. The roots have logarithmic norm zero, so synthetic
division leaves the coefficient bound $u_+$ unchanged. Each linear
factor contributes the value of the second polynomial at the
corresponding root. Using \eqref{orbit:estimate} twice and the
ordinary coefficient bounds in the remaining determinant gives
\[
 \mathcal N(R_*)\le n'u_++m(v_++A\omega)
                   -2\lambda\Gamma p+2(72+b_*)p+2^{51}.
\]
Combining this with Lemma~\ref{orbit:initial} at $g=\Xi$ yields
\begin{equation}\label{orbit:cost}
 \lambda\le\frac{\Xi BA}{\Gamma Dp}
 +\frac{n'\Delta(U)+m(v_+-v_-)}{2\Gamma p}
 +\frac{72+b_*}{\Gamma}+\frac{2^{50}}{\Gamma p}.
\end{equation}
Use $G'/G<1.005$, $m\le2B\le2D_1/5.5$,
$\Delta(U)\le D_1/2.7$. The right side is at most
\[
 \frac{1.005r'BC}D+
 \frac{r'C}{4G}\left(\frac4{2.7}+\frac{8\cdot1.01}{5.5}\right)
 +\frac{72+b_*}{5.5GB}+\frac{2^{28}}p .
\]
Indeed the coefficient of $1/p$ is bounded by
\[
 \frac{24G'\cdot616^2}{GD}
 +\frac{24\cdot616+12\cdot1232}{2.7 G}
 +\frac{2^{50}}G<2^{28}.
\]
The parenthesis in the preceding bound is less than $3$,
and $(72+b_*)/(5.5G)<.062$. This contradicts
$\lambda>L_r(C,B)+.00001$, proving the lemma.
\end{proof}

\subsection{From a common line to multiplicity}
Work in $k(V)[[s']]$ and write $\pi$ for the substitution
$Y'\mapsto\overline{Y'}(1+s')$, $z,W\mapsto\bar z,\overline W$,
with bars denoting restriction to $V$. Then
$\ord_{s'}\pi(A)=\ord_V A$ for a nonzero Laurent polynomial $A$.
In fact $E_{Y'}V\ne0$ on $V$ gives order one for $\pi(V)$, and a
polynomial prime to $V$ has a nonzero constant term there.

For a set of $m$ eigenvector columns $A_i$ consider the single row
operation on all of them given by
\[
 M(s')=I-\log_{<p}(1+s')e_0e_{Y'}^{\mathsf T},
\]
where $e_{Y'}$ indexes the coefficient of $Z_{Y'}$.
For $0\le j<p$ we have
\[
 \left.((1+s')\partial_{s'})^j
       \big(M(s')\pi(A_i)\big)\right|_{s'=0}
       =\overline{\mathcal D_{Y'}^j A_i}.
\]
Indeed at each step the difference from applying $\mathcal D_{Y'}$
has a factor $(s')^{p-1}$ by \eqref{orbit:iterate}, and fewer than
$p-1$ further differentiations cannot leave a constant term.
The passage from coefficients of orders $0,\ldots,j$ to these
Euler derivatives is triangular with diagonal entries $a!$
for $0\le a\le j$, all nonzero.

Suppose for integers $0\le k_i<p$ that all
$\overline{\mathcal D_{Y'}^j A_i}$ for $j<k_i$ jointly span a
space of dimension at most one. The corresponding low coefficients
of the transformed columns all lie on a single line. In the exterior
product of the columns each nonzero term can use such a coefficient
from at most one column. Every coordinate minor of order $m$ has
order at least
\begin{equation}\label{orbit:wedge}
                         \sum_i k_i-\max_i k_i .
\end{equation}
Applying $\bigwedge^m M(s')^{-1}$ preserves this common lower bound.
Each original minor is an eigenvector, so every prime in the orbit
occurs to at least the same order. In particular the bound applies
to $\ord_U$, the largest exponent of $U$ dividing the minor.
Only the individual $k_i$ need be less than $p$.

For the applications to the weighted tests start with columns
from level $s_i=Cp+t_i p$, already differentiated at most three
times. For $r\le4$ put
\[
 k_i=\left\lceil p\big(t_i-a_B-(r/4)z_B(C)\big)_+\right\rceil .
\]
If $k_i>0$, this level is among those tested and $k_i<p$. For
$0\le j<k_i$ the column after $j$ more $\mathcal D_{Y'}$ has
remaining cutoff greater than $p(L_r(C,B)+.00001)$, since
$(.0082-.00815-.00001)p>8$ pays for the floor and the first
six units of weighted differentiation. Thus Lemma~\ref{orbit:line}
gives the hypothesis of \eqref{orbit:wedge} whenever the chosen
columns lie in a common stable space of dimension at most $r$.

\subsection{Bounding the width with the levels of the smallest space}
Suppose $246\le B\le616$. Write $c=19$ and
\[
 y=c/B,\qquad t_0=a_B+z_B(c),\qquad
 s_0=cp+\lceil t_0p\rceil .
\]
For $1\le i\le4$, let $u_i$ be the maximum of
$(s-cp)/p-t_0$ over levels $s\ge s_0$ with $r(s)\ge i$,
or zero if there are none. Then $u_1=u_2\ge u_3\ge u_4\ge0$
since every nonzero level has rank at least two. We claim
\begin{equation}\label{orbit:prefix}
               \sum_{i=2}^m u_i\le my \qquad(2\le m\le4).
\end{equation}
If $u_m>0$, choose an independent set of $m$ columns successively
from the corresponding highest levels, using the eigenvector basis
and its iterates of order at most three. This is possible by nesting
of the spaces $\mathscr E_s$. Apply \eqref{orbit:wedge} with the
ambient rank bound four and $k_i=\lceil pu_i\rceil$. Each nonzero
$m$-row minor is divisible by $U$ to order at least
$p\sum_{i=2}^m u_i$. Its widths in $i+j$ and $i-j$ are both at most
$2mcp$, while one of the two widths of $U$ is $2B$. This proves
\eqref{orbit:prefix}. If $u_m=0$ use the shorter prefix, or the
zero sum when $u_2=0$.

The prefix sums of $(u_1,u_2,u_3,u_4)$ are thus bounded by the
corresponding sums of $(2y,2y,y,y)$. Put
\[
 x'=c+t_0,\qquad I_d(v)=\int_0^v(x'+t+d)^2\,dt,\qquad
 \mathcal H(\mathbf u)=I_2(u_1)+I_0(u_2)+I_{-1}(u_3)+I_{-1}(u_4).
\]
Along the segment joining the two vectors the four components of
the gradient of $\mathcal H$ are nonnegative and in decreasing
order. Summation by parts against the differences of the prefix
sums makes the directional derivative toward $(2y,2y,y,y)$
nonnegative. Hence $\mathcal H(\mathbf u)\le \mathcal H(2y,2y,y,y)$.

Sum the first inequality of \eqref{orbit:jump} over the nonzero
levels starting at $s_0$. At such a level its right side is
$8(B_{s+2p}+B_s+(r(s)-2)B_{s-p})$. Thus
\[
 \frac{\dim_k\mathcal V_{s_0}(c)}{4p^3}
       \le \mathcal H(2y,2y,y,y)+10^5/p .
\]
Indeed for each of the four intervals use
\[
 \frac{2}{p^3}\sum_{j=a}^b B_j
  =\frac{(b+1)(b+2)(b+3)-a(a+1)(a+2)}{3p^3}.
\]
Compared with the integral, all factors after division by $p$ are
less than $23$ and each differs from its endpoint by at most $4/p$.
The eight products give the stated error, also allowing an empty
interval. By \eqref{orbit:count} the same dimension quotient is at
least
\[
 \frac{4c^3-3(x'-1)^3-(x'+2)^3}{3}-2c
       -\frac{10^5 c^2+10^5}p ,
\]
using the same endpoint comparison for the ceiling in $s_0$.

After subtracting the upper bound from the lower, the difference
apart from the errors is
\[
 \frac{4c^3-6c+(x')^3-(x'-1)^3
          -(x'+2y+2)^3-(x'+2y)^3-2(x'+y-1)^3}{3}.
\]
This increases on $[246,616]$. Indeed $x'$ is increasing and
$x'+y$ is decreasing there, since
$4.02c/D-.062/246^2>0$ and
$4.02c/D-(c+.062)/616^2<0$. At $246$ the display minus even
$(10^5 c^2+12\cdot10^5)/p$ is greater than $.718731172$,
a contradiction. We have proved $B\le245$.

\subsection{Four levels of a larger space}
Now fix $c=C$ from the row of \eqref{orbit:bands} corresponding
to $B$, and write $b=cp$ and $\mathcal V_s=\mathcal V_s(c)$.
Starting at $s_0=b-4p$, we have
$\dim_k\mathcal V_{s_0}\ge4b^2p(17-99/c)$ by \eqref{orbit:count}, and
$8B_{s+2p}\le4b^2(1+9/c)$ up to $s=b+p$. Hence
\[
 \sum_{s=s_0}^{b+p}r(s)\ge
 \frac{17-99/c}{1+9/c}p\ge (17-252/c)p>3(5p+1).
\]
In particular $r(s_0)=4$. Define
\[
 s_i=\max\{s:r(s)\ge i\},\qquad y_i=(b+p-s_i)/p\quad(1\le i\le4),
 \qquad T=1-y_1,\quad u=1-y_4 .
\]
The spaces decrease with $s$, so $0\le y_1\le\cdots\le y_4$ and
$\sum_i y_i\le3+252/c+4/p\le3+253/c$. Set $t_i=1-y_i$.
In particular $4T\ge1-253/c$ and $r=r(s_1)\ge2$.

At each $s_i$ choose an eigenvector column $\mathcal D^I P$ with
$|I|\le3$ from the spanning family of $\mathscr E_{s_i}$ extending
the preceding $i-1$ columns.
Write $F_{\rm full}$ for the resulting nonzero determinant. The three
changes of coordinates have determinants $1,1,(H/(\delta_z\delta_t\delta_w))^p$.
At each centre the third determinant has order $p$.
Allowing three differentiations per column in the two finite groups
gives
\begin{equation}\label{orbit:det}
 S(F_{\rm full})\le p-\sum_{i=1}^4(s_i-b)+24
                  =p\Big(\sum_i y_i-3\Big)+24 .
\end{equation}
This estimate uses only the orders defining the spaces.

We need a more precise upper bound on $\sum y_i-3$. Sum the first
inequality of \eqref{orbit:jump} from $s_4$ through $s_1$, using
\eqref{orbit:count} at $s_4$ and
$\sum_{j=a}^b B_j=D_3(b+1)-D_3(a)$. The term involving $r(s)$ is the
sum over $i$ of the terms with $s_4\le s\le s_i$. After division by
$4p^3/3$ this gives
\begin{align*}
 4c^3-6c-3(c+u-1)^3-(c+u+2)^3
 &\le\sum_i(c-y_i)^3-4(c+u-1)^3\\
 &\quad+3\int_u^T(8(c+v)+2)\,dv+1 .
\end{align*}
Three times the integral is the difference of the endpoint values of
$(c+v)^3+(c+v+2)^3-2(c+v-1)^3$. The error is less than
$10^5c^2/p<1$. Indeed each of the three factors of a cubic changes
by at most $3/p$, its size is at most $2c$, and the sum of the absolute
multipliers of these products is less than $100$. The remaining terms
of \eqref{orbit:count} contribute less than $10c/p$.
Replacing $T$ in the integral by $1$ and then retaining at least
$24c(1-T)$ from the difference, we find
\[
 \sum_i(c-y_i)^3\ge
 4c^3-9c^2+(6u-39)c+3u^2-3u-28+24c(1-T).
\]
Expanding the left side, using $3u^2-3u\ge-3/4$ and
$\sum_i y_i^3\ge0$, gives directly
\[
 c\left(1-\sum_i t_i\right)
 \le11+2y_4+\sum_i y_i^2-8y_1+10/c .
\]
If $\sum_i y_i\le3+\xi$, then $y_4\le3T+\xi$ and
$\sum_i y_i^2\le3(1-T)^2+(3T+\xi)^2$. Indeed subtract $1-T$
from each entry and bound the sum of the remaining squares by the
square of the sum. With $\xi=253/c$ the last right side for
$c(1-\sum t_i)$ is at most $26+8\xi+\xi^2+10/c<27$, since
$c\ge11750$. We may therefore use $\xi=27/c$ throughout.
Inserting the new bound in \eqref{orbit:det} and using
$24c/p<1/c$ gives
\begin{equation}\label{orbit:rank}
 \begin{gathered}
 T\ge u_0=(1-\xi)/4,\qquad \sum_i t_i\ge1-\xi,\qquad \xi=27/c,\\
 \frac c p S(F_{\rm full})\le f_c(T)
     :=6+8T+12T^2+8\xi+\xi^2+11/c .
 \end{gathered}
\end{equation}

Put $a=a_B,\ z'=z_B(c)$, with $a+z'<u_0$ as checked below.
In the same power series substitution and the same row operation
$M(s')$, apply Lemma~\ref{orbit:line} to the families indexed by
$0\leq j<k_i$ as in \eqref{orbit:wedge}, with the cutoffs for
the respective ranks. First use rank four for all four columns,
then rank $r$ for the first $r$ columns. These come from $s_1$
and all their additional derivatives remain in
$\mathscr E_{s_1}$. In each nonzero term of the exterior product
write $j_i$ for the exponent used from column $i$. The first
application allows at most one column with
$j_i/p<t_i-a-z'$. The second allows at most one among the first
$r$ columns with $j_i/p<T-a-rz'/4$. Each line is used separately.

The latter bound alone costs $(r-1)(T-a-rz'/4)$ in the sum of
the four normalized exponents. For a second estimate, charge each
column $(t_i-a-z')_+$, except for at most one column whose loss is
at most $T-a-z'$. At least $r-1$ of the first $r$ columns attain
the second threshold, so they incur no such loss and each contributes
at least $(1-r/4)z'$ more. The rounding and the initial derivatives
are covered by the choice of $k_i$ after \eqref{orbit:wedge}.
Thus, writing $\ord_U$ as above, we have
\begin{equation}\label{orbit:mult1}
 \begin{aligned}
 \frac{\ord_U F_{\rm full}}p &\ge Y_c(T),\\
 Y_c(T)&=\max\big\{(r-1)(T-a-rz'/4),\\
 &\hspace{56pt}1-\xi-T-3(a+z')+(r-1)(1-r/4)z'\big\}.
 \end{aligned}
\end{equation}

We include the rational comparisons for \eqref{orbit:bands}.
The two lines in \eqref{orbit:mult1} intersect at
\[
 T_* = u_0+\frac{4-r}{r}(u_0-a-z') .
\]
If $a+z'<u_0$ then $u_0\le T_*\le1/2$ and $Y_c(T)>0$
throughout $[u_0,1]$. On each of the two intervals separated by
$T_*$, the function $\epsilon_B cY_c(T)-f_c(T)$ is concave.
For clarity, the following finite computation gives lower bounds
using only the integers in \eqref{orbit:bands}. Start with $m_*=1$.
For $B=1,\ldots,245$ set $c$ to its tabulated integer, use
$\epsilon_B$ as the tabulated integer multiple of $10^{-5}$ and
compute \eqref{orbit:threshold} and \eqref{orbit:rank}. For
$r=2,3,4$ and $T=u_0,T_*,1$, replace
\[
 m_*\ \longleftarrow\
 \min\{m_*,\ \epsilon_B cY_c(T)-f_c(T)\}.
\]
The two checks, with the minimizing inputs, are
\begin{equation}\label{orbit:price}
 \begin{aligned}
  &\max_{1\le B\le245}(a+z'-u_0)<-.06418,\qquad
    (B,c)=(8,235500)\quad\text{at the maximum},\\
  &m_*>.065443919,\qquad
     (B,c,r,T)=(240,12000,4,3991/16000)
        \quad\text{at the minimum}.
 \end{aligned}
\end{equation}
Every operation here is on rationals. For the first check it
suffices to use the two endpoints of each row since $a+z'$ is
convex in $B$. For the second, the minimum on $[u_0,T_*]$ occurs
at $T_*$ because the function is decreasing there. One can also
use only the two widths at the ends of each row for $T_*,1$.
Indeed $T_*$ is concave in $B$ and the function
$\epsilon_B c(r-1)T-f_c(T)$ is concave and increasing in $T$
on this interval, since $c\epsilon_B>32=f'_c(1)$. Subtracting
$\epsilon_B c(r-1)(a+rz'/4)$ preserves concavity in $B$.

By Lemma~\ref{orbit:positive} applied to the quotient of
$F_{\rm full}$ by the indicated power of $U$,
\[
 S(U)\le \frac{f_c(T)}{cY_c(T)}<\epsilon_B .
\]
Together with \eqref{orbit:first} and the choice of $V$ this gives
\eqref{orbit:conclusion}.

\subsection{The five spaces with ordinary translation order}
\begin{lem}\label{orbit:normal}
Suppose that the rational-slope alternative in
Proposition~\ref{orbit:main} fails. For its chosen $V$ and $U$,
let $P$ belong to one of the spaces with ordinary translation
order in \eqref{tube:probes}. Use its parameter $c$ in the table
below, and suppose $B_U$ belongs to the indicated interval.
Then in $k(V)$
\begin{equation}\label{orbit:normalvector}
       (J_z,J_t,J_w)\in k(V)(E_zV,E_tV,E_wV)^{[p]} .
\end{equation}
\[
 \begin{array}{c|c|c|c}
 c&B_U&l_0&\text{lower bound for }l_0/p-L_4(c+2,B_U)-10^{-5}\\ \hline
 23&1\text{--}245&\lfloor .069p\rfloor&.006982\\
 30&131\text{--}245&\lfloor .016p\rfloor&.015257\\
 46&65\text{--}245&\lfloor .004p\rfloor&.002837\\
 48&4\text{--}64&\lfloor .016p\rfloor&.000465922\\
 60&10\text{--}245&\lfloor .016p\rfloor&.009737
 \end{array}
\]
\end{lem}
\begin{proof}
Both support bounds are at most $(c+2)p$. The last column follows
from \eqref{orbit:threshold} by using the endpoints of each interval
for the convex function $L_4(c+2,B_U)$ and subtracting $1/p$ for
rounding. The spaces are stable under $\mathcal G$. Decompose $P$
into simultaneous eigenvectors in its space and apply
Lemma~\ref{orbit:line} with $r=4$, $\rho=1$ and $J=0$ to each
nonzero summand. The normal condition is linear in the three
coefficients, giving \eqref{orbit:normalvector} for $P$.
\end{proof}
This completes the proof of Proposition~\ref{orbit:main}.

\section{Boundary coefficients and rational weights}\label{sec:edge}

Suppose the second alternative of Proposition~\ref{orbit:main} holds.
Fix the component $V$ and its orbit product $U$ as in
\eqref{orbit:conclusion}. We use the coefficients on the boundary
of the support of $U$ to find short approximations or equations in
coordinates obtained by descent. The latter equations determine the
covers used in Section~\ref{sec:cover}.

Retain $k,Q,H,\mathcal G$ from Section~\ref{sec:orbit}. Write
$t_1=t$, $t_2=w$ and
\begin{equation}\label{edge:ring}
 \mathcal R=k[z^{\pm1},t^{\pm1},w^{\pm1},(QH)^{-1}] .
\end{equation}
All factorizations in $\mathcal R$ are understood up to units.
For a reduced fraction $r'/q\in[0,1/2]$ let $C_{r'/q}(z,T)$ be
the coordinate obtained by the weighted descent of
Section~\ref{sec:descent} in tripled coordinates, starting from
\begin{equation}\label{edge:ancestor}
 X'=\frac{Q(T+T^{-1})}{H},\qquad
 Y'=\frac{Q(T/z+z/T)}{H},\qquad Q .
\end{equation}
If $r'>0$, the retained weights start at $r',q-r'$, the first
coordinate exchanged is $Q$, and the last exchange gives weight zero.
For $r'=0$ take $C_{0/1}=X'$. We call $C_{r'/q}$ the ancestor at
$r'/q$. For a pair of such fractions write
\[
 \alpha_i=r_i/q_i,\qquad C_i=C_{\alpha_i}(z,t_i),\qquad
 \delta_i=|q_i A_i-r_i| .
\]
In this section $\delta_i$ measures the real approximation error.
Set $D_0=245$ and
\[
 e=S_{A_1,A_2}(U),\qquad e_0=.00382.
\]
By \eqref{orbit:conclusion}, $0\leq e<e_0$. For a smaller radius
$B_U$ we use the corresponding bound in \eqref{orbit:bands}.
We use Lemmas~\ref{transfer:diagonal} and~\ref{transfer:exception}
below. Their proofs use only estimates at the original valuation
and are independent of this section.

\begin{prop}\label{edge:result}
Take the valuation and root obtained from the failure of
\eqref{tube:II} in Proposition~\ref{tube:dichotomy}, with $U,V$
as in Proposition~\ref{orbit:main}.
If $V$ involves only one of $t_1,t_2$, say $t_i$, then
$\theta_i=\alpha_i$ is the second selection in \eqref{tube:selection}
with $q_i\leq D_0$. Changing just $A_i$ to $\alpha_i$ gives $S(V)=0$.
There is $\xi\in k$ with $\mathcal E_{q_i}(\xi)\ne0$ such that
$V\mid C_i-\xi$ in $\mathcal R$. All prime factors of $C_i-\xi$
there occur once and belong to the orbit of $V$.

If $V$ involves both $t_1,t_2$, then either \eqref{strategy:short}
holds or one of the following descriptions applies. All equations
are taken in $\mathcal R$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The edge degrees defined below are equal. There are two reduced
fractions with
\begin{equation}\label{edge:weights}
 4\leq B_U,\qquad \max(q_1,q_2)\leq B_U,\qquad
 \max(\delta_1,\delta_2)\leq e,\qquad S_{\alpha_1,\alpha_2}(V)=0 .
\end{equation}
There is an irreducible $f_0\in k[c_1,c_2]$ involving both
variables, of total degree at most $B_U$, such that
$V\mid F=f_0(C_1,C_2)$. Every prime factor of $F$ occurs once
and belongs to the orbit of $V$. Both partials of $f_0$ are
nonzero at the generic point of $f_0=0$.
\item The edge degrees are unequal. We have
$\alpha_1=\alpha_2=r'/q$, $g=\gcd(2,q)$,
$B_U=2q/g\geq10$ and $S_{\alpha_1,\alpha_2}(V)=0$.
The errors satisfy \eqref{edge:exact} below.
Up to a change of sign of
$w$ when $q$ is odd, $V$ divides $F=C_1-C_2$ in $\mathcal R$.
For $g=\gcd(2,q)$, the diagonal factors of $F$ have product
$1-(w/t)^g$ up to a unit. Every other prime factor occurs once
and belongs to the orbit of $V$. The diagonal factors also occur once.
\item The edge degrees are equal. After interchanging the partners
if necessary, $U$ is associated to
\begin{equation}\label{edge:adjacent}
 F=X f(C)+Y g(C),\quad
 X=C_{r/q}(z,t),\quad Y=C_{r'/q'}(z,t),\quad C=C_{r_2/q_2}(z,w),
\end{equation}
with odd denominators $q>q'$, $|rq'-r'q|=1$, $131\leq q\leq B_U$ and
$q_2\leq B_U$ even. The two polynomials $f,g\in k[c]$ are
coprime, nonzero, of degrees below $p$, and have opposite
parities. Each product $X C^j$ in the expansion satisfies
$q+jq_2\leq B_U$ and $|qA_1-r|+j\delta_2\leq e$, with
the corresponding inequalities for $Y C^j$.
\end{enumerate}
\end{prop}

We prove the proposition in the remainder of this section. Any sign
change in (ii) is a change of coordinates in a polynomial identity.
After pulling back the identity we continue to work on the original $V$.

\subsection{The two edge degrees}
In the following arguments with Laurent polynomials we translate
the exponent range on each axis of $U$ to have midpoint zero.
This changes neither $S$ nor $B_U$. Indeed the ordinary representative
of $U$ is preserved up to a scalar by each independent sign change.
A term of exponent zero in the coordinate whose sign changes shows
that the scalar is one. All exponents are therefore even, so the
translation uses integral exponents. After translation all exponents
in a given coordinate have fixed parity. Simultaneous inversion
preserves the factors up to Laurent units. The centred exponent
ranges preclude any residual monomial in this action, so inversion
also multiplies the centred polynomial by a sign.

Let $R=\sum c_{ij}(z)t^iw^j$ be a nonzero Laurent polynomial with
these four symmetries, allowing either sign for each action. For real
weights $(\alpha,\beta)$ write
\[
 b=\max_{(a,i,j)\in\operatorname{supp}R}(a+i\alpha+j\beta),\qquad
 E=S_{\alpha,\beta}(R).
\]
The maximum of the negative of the same linear form also equals $b$.
The middle orders of \eqref{orbit:S} have common value $J_+$ for
the directions with equal signs and $J_-$ for opposite signs. Let
$s$ be the common order at the eight centres $H=t+t^{-1}=w+w^{-1}=0$.
Thus $E=b+(J_++J_-)/2-s$. Denote by $r$ the minimum of
$\ord_1 c_{ij}$ over the nonzero coefficients. Put
\[
 P(t,w)=\left.(z-1)^{-r}R\right|_{z=1},\qquad
 n=\max_{\operatorname{supp}P}|i+j|,\qquad
 l=\max_{\operatorname{supp}P}|i-j|.
\]
If inversion multiplies $R$ by $\eta$, then
$P(t^{-1},w^{-1})=(-1)^r\eta P(t,w)$, so the support of $P$
is symmetric about zero. The two integers $n,l$ have the same parity. We call them the edge degrees.

\begin{lem}\label{edge:bounds}
If $E<1/2$, then
\begin{equation}\label{edge:widths}
 n=b-r+J_+-E,\qquad l=b-r+J_--E,\qquad b-E\in\mathbb Z .
\end{equation}
All coefficients of $R$ satisfy $|i+j|\leq n$ and $|i-j|\leq l$.
For each nonzero coefficient on any of these four edges the
midpoint $K_{ij}$ of its $z$-exponent range is an integer, with the
same parity on all four edges, and
\begin{equation}\label{edge:mid}
 |K_{ij}+i\alpha+j\beta|\leq E .
\end{equation}
\end{lem}

\begin{proof}
The $z$-width of $c_{ij}$ is at most $2b$. At $z=\pm1$ it vanishes
to order at least $r$ at each point. At both roots of $z^2=-1$ its
order is at least $|i\pm j|-J_\pm$ for either choice of sign, by
\eqref{orbit:S}. Comparing the sum of the four orders with the
width gives
\begin{equation}\label{edge:inequality}
 |i\pm j|\leq b-r+J_\pm.
\end{equation}
Take $\iota^2=-1$ in $k$ and set
\begin{equation}\label{edge:change}
 t=\iota x^{1/2}y^{1/2},\qquad w=\iota x^{1/2}y^{-1/2},\qquad
 P_0(x,y)=x^{n/2}y^{l/2}P(t,w).
\end{equation}
Here $x,y$ are indeterminates. Every exponent in $P_0$ is a
nonnegative integer by parity. The symmetry of the support gives
bidegree $(n,l)$ and nonzero restrictions to $x=0$ and $y=0$.
At $(1,1)$ and $(-1,-1)$ the order is at least $s-r$.
Indeed dividing by $(z-1)^r$ lowers each central order over $z=1$
by $r$, and restriction to $z=1$ cannot lower it further. The change of
variables near either point is invertible in local parameters since
$p\ne2$, and both points give $t^2=w^2=-1$.

For an indeterminate $\lambda$ form the polynomial
\[
 (1+\lambda x)^l P_0\left(x,\frac{x+\lambda}{1+\lambda x}\right).
\]
It is nonzero, since the substitution has inverse
$\lambda=(y-x)/(1-xy)$. Its degree is at most $n+l$ and its orders
at $x=1,-1$ are each at least $s-r$. Hence
$2(s-r)\leq n+l\leq2(s-r)+2E$.
By Lemma~\ref{orbit:positive}, $0\leq2E<1$. We obtain $n+l=2(s-r)$.
The differences $b-r+J_+-n$ and $b-r+J_--l$ are nonnegative, agree
modulo one, and sum to $2E<1$. They therefore both equal $E$.
This proves \eqref{edge:widths}, and taking integer parts in
\eqref{edge:inequality} gives the bounds on the whole support.

On an edge the sum of the four lower bounds for the orders of
$c_{ij}$ is at least $2(b-E)$ by \eqref{edge:widths}. Its $z$-width
is even and at most $2b$, so it equals $2(b-E)$. Its midpoint
is the lowest exponent plus $b-E$, giving the common parity.
Both endpoints shifted by $i\alpha+j\beta$ lie in $[-b,b]$,
which is \eqref{edge:mid}.
\end{proof}

\subsection{The leading coefficient at unity}
For $n\geq l$ put $d=(n-l)/2$ and $s_0=(n+l)/2$.
The polynomial in the proof of Lemma~\ref{edge:bounds} has degree
at most $2s_0$ and vanishes to order at least $s_0$ at both $1$
and $-1$. Its value at zero is $P_0(0,\lambda)$, so it is
$(1-x^2)^{s_0}P_0(0,\lambda)$. Substituting back for $\lambda$ gives
\begin{equation}\label{edge:leading}
 P_0(x,y)=(1-x^2)^d G(y-x,1-xy),\qquad
 G(X,Y)=Y^l P_0(0,X/Y).
\end{equation}
Thus for $g(y)=G(y,1)$ we have $P_0(x,0)=(1-x^2)^dg(-x)$.
The coefficient of index $k'$ on $x=0$ or $y=0$ corresponds,
respectively, to the pair of exponents
\begin{equation}\label{edge:indices}
  (k'-s_0,-d-k'),\qquad (k'-s_0,k'-d)
\end{equation}
in $P$. The indices in each of the two supports have fixed parity.

If $n=l=N$, then $1-xy=t(t+t^{-1})$ and $y-x=t(w+w^{-1})$.
Hence \eqref{edge:leading} reduces to
\begin{equation}\label{edge:balanced}
 P(t,w)=\sum_{a+b'=N}\lambda_{ab'}(t+t^{-1})^a(w+w^{-1})^{b'}.
\end{equation}
When $\lambda_{ab'}\ne0$, the exponents $(-a,-b')$ and $(-a,b')$
occur on the edges. No other summand can contribute to either exponent
since the sum of the absolute exponents is already $N$. By
\eqref{edge:mid} the midpoints at these two exponents are integers
of the same parity. Their half-sum $u$ and half-difference $v$ satisfy
\begin{equation}\label{edge:approx}
 |a\alpha-u|+|b'\beta-v|\leq E,\qquad
 u+v\equiv K_{-a,-b'}\pmod 2 .
\end{equation}
Here we used $\max(|X+Y|,|X-Y|)=|X|+|Y|$.
The integers $a,b'$ have the respective parities of the exponents
of $t,w$ in $R$.

\subsection{The orders of an ancestor}
We next give the functions whose leading coefficients allow us to
remove the terms of \eqref{edge:balanced} while retaining the bounds
at all the other places.

\begin{lem}\label{edge:ancestorproperties}
Let $C=C_{r'/q}(z,T)$, with $0\leq r'/q\leq1/2$ reduced and
$q\leq D_0$. Then $H^q C$ is a Laurent polynomial with highest
and lowest $T$ terms
\[
 Q^q z^{-r'} T^q,\qquad Q^q z^{r'} T^{-q}.
\]
Its restriction to $z=1$ is $2^q(T+T^{-1})^q$.
Under $z\mapsto-z$, $T\mapsto-T$ and simultaneous inversion the
signs of $C$ are $(-1)^{r'},(-1)^q,(-1)^q$, respectively.
With weight $\alpha$ on the partner $T$ the two orders at infinity
of $C$ in \eqref{orbit:S} both equal $|q\alpha-r'|$.
At all directions above $Q=0$ and at all eight centres, $C$ has
order zero. Its residue is a polynomial of degree $q$ in a free
variable on that side, and the two sides have independent variables.
\end{lem}

\begin{proof}
The triple in \eqref{edge:ancestor} satisfies
$(X')^2+(Y')^2+Q^2=X'Y'Q$ by substitution.
For the formal polynomial in $X',Y',Q$, assign degrees $1,1,0$
to the initial coordinates. At each exchange the product of the
two retained terms has degree strictly larger than the displaced
term. This holds on the first exchange, and the new degree is then
larger than each retained degree. If $\lambda,\mu$ are the weights
of the two retained terms with degrees $d_1,d_2$, the quantity
$\lambda d_2+\mu d_1=q$ is invariant. The final degree is $q$.
The leading monomial is obtained by using the product at each
exchange. If $e_1,e_2$ are the exponents of $Y'$ in the two
retained leading monomials, the invariant $\lambda e_2+\mu e_1$
starts at $r'$. Thus the leading term is
$(X')^{q-r'}(Y')^{r'}$. This also holds for $r'=0$ by definition.
Clearing $H^q$ now gives both extreme terms and the asserted value
at $z=1$. Under each of the three transformations the signs of the
initial coordinates have product one. Hence the product and the
displaced coordinate have the same sign, and the sign on the
leading monomial determines the sign on the whole polynomial.

Above $Q=0$ use $u=QT^\sigma$ for the chosen direction
$\sigma\in\{1,-1\}$. The residues of $X',Y'$ are nonzero multiples
of $u$. At a centre use $u=(T+T^{-1})/H$ in the residue field
of the total order. Then $X'=Qu$ and $Y'=X'/z+Q/T$ have residues
of degree one in $u$. In both situations the leading monomial
computed above gives degree $q$ with nonzero leading coefficient.
For two partners the parameters at $Q=0$ vary independently.
At a centre the two ratios with denominator $H$ are likewise
independent since $H,t+t^{-1},w+w^{-1}$ form a system of local
parameters.

At infinity first give $z,T$ weights $1,r'/q$. If $r'>0$,
the initial pole orders are $r'/q,(q-r')/q,1$. At a step with
retained terms $X_1,X_2$ and largest term $X_3$, use
\[
 X_1X_2-X_3=(X_1^2+X_2^2)/X_3 .
\]
The largest order is the sum of the two retained orders. Until
they agree, the order of the new term equals their absolute
difference and the sum rule is preserved. At equal orders the
new order is at most zero. At $r'=0$ this upper bound follows
directly from \eqref{edge:ancestor}. Changing the partner weight
to $\alpha$ increases the upper bound by at most $q|\alpha-r'/q|$
since the absolute $T$-exponents are at most $q$. The extreme terms
of $H^q C$ attain the bound after subtraction of the order of $H^q$.
Inversion gives the result for the other infinity.
\end{proof}

\subsection{Subtraction when the edge degrees agree}
We record an observation for the successive remainders. For a fixed
nonnegative integer $N_0$ and $0\leq\epsilon<1/2$, suppose $R$ has
the four symmetries above and that
\begin{equation}\label{edge:limits}
 b\leq N_0+\epsilon,\qquad J_+,J_-\leq0,\qquad s\geq N_0.
\end{equation}
When $R\ne0$, the integrality of $s,J_+,J_-$ and $S(R)\geq0$
imply $s=N_0$ and $J_+=J_-=0$. Thus $E=b-N_0\leq\epsilon$
and the edge degrees are both $N=N_0-r$, by \eqref{edge:widths}.
In particular $r\leq N_0$.

To apply this to $U$, observe that $r=0$ for $U$, since no
factor of the orbit product can be a polynomial in $z$ alone.
Similarly $J_+,J_-\geq0$ because at each root of $Q$ some
coefficient does not vanish. We have $B_U=\max(n,l)$ by
Lemma~\ref{edge:bounds} and $|i|+|j|=\max(|i+j|,|i-j|)$.
Suppose first that both partners occur and $n=l$.
Then $J_+=J_-=:J$, $s=n$ and $R=Q^J U$ satisfies
\eqref{edge:limits} with $N_0=n$, $\epsilon=e$ and
$(\alpha,\beta)=(A_1,A_2)$.

We give the subtraction for any $R$ satisfying \eqref{edge:limits}
with $N_0=n\leq D_0$ and weights in $[0,1/2]$. In each nonzero term of
\eqref{edge:balanced} take the fractions $u/a$ and $v/b'$ from
\eqref{edge:approx} separately for that term. If a denominator is
zero so is its numerator, and we omit that factor. Each fraction is
in $[0,1/2]$ since otherwise its error is at least $1/2$. Reduce
these fractions and denote the resulting weights locally by
$\alpha_1,\alpha_2$. Use the errors relative to the current weights
$\alpha,\beta$ in place of $A_1,A_2$.

Subtract a suitable multiple of
\begin{equation}\label{edge:remove}
 H^n C_1^{a/q_1} C_2^{b'/q_2}
\end{equation}
for each term of \eqref{edge:balanced}. Since $a+b'=n-r$,
Lemma~\ref{edge:ancestorproperties} shows that this is Laurent
and has order $r$ at $z=1$, with the desired leading term up to
a nonzero scalar. Its parities in $t,w$ are those of $a,b'$.
Its parity in $z$ is that of $n+u+v$, agreeing with that of $R$
by \eqref{edge:approx}, since the midpoint of an edge coefficient
is its lowest exponent plus $n$. Its inversion sign is
$(-1)^{n+N}=(-1)^r$, which is the sign of $R$ by the leading
coefficient at $z=1$ and \eqref{edge:balanced}.
The finite order bounds in \eqref{edge:limits} follow for
\eqref{edge:remove} from Lemma~\ref{edge:ancestorproperties}.
The additional pole order at infinity is
$(a/q_1)\delta_1+(b'/q_2)\delta_2\leq\epsilon$ by
\eqref{edge:approx}, with a term of degree zero omitted. Hence the new remainder satisfies all of
\eqref{edge:limits} and retains the symmetries.

Removing the whole leading coefficient strictly increases $r$
unless the remainder is zero. Since $r\leq n$, this procedure gives
an expansion of $R/H^n$ as a sum of products of ancestors.
In all these terms $a$ and $b'$ each have fixed parity. The parity
of $u+v$ is fixed as well, since the lowest $z$-exponents have
fixed parity and the midpoint is obtained by adding $n$.
A given pair $a,b'$ can occur at only one stage, as it determines
$r=n-a-b'$.

Suppose $n\epsilon<1$. For any two terms, the triangle inequality
applied to \eqref{edge:approx} gives
\[
 |a_2u_1-a_1u_2|+|b'_2v_1-b'_1v_2|
 \leq 2n\epsilon<2 .
\]
If the first fraction varies, its determinant for two distinct
fractions has absolute value one. The two denominators must be odd,
as they have the same parity. Their numerators have opposite
parities. Now every $a$ is positive, and comparison with any
different fraction shows that every $u/a$ is already reduced.
There are exactly two fractions since three numerators cannot have
pairwise different parities. Between the two groups of terms the
second determinant vanishes and the second numerators have opposite
parities. Were the second fraction to vary as well, every $b'$ would
be positive by the same argument. Comparing across the two groups
would then give a single second fraction. Thus at least one axis
has a fixed fraction among its positive exponents.

Return to $R=Q^J U$ with $n=l=B_U$. Here $ne<245e_0<1$.
Both partners occur. If the first fraction varies, write the common
second fraction as $r_2/q_2$, so $b'=q_2j,\ v=r_2j$.
The parity of $v$ is constant in either group and different between
groups, so $r_2$ is odd and the two groups use opposite parities of
$j$. Since $b'$ has fixed parity, $q_2$ is even. Order the two
first fractions by $q>q'$ (equal denominators would have to be one,
which allows only $0/1$). This gives \eqref{edge:adjacent} with
the stated inequalities by \eqref{edge:approx}. In particular
$1\leq(q+q')e$ gives $q\geq131$. The uniqueness of the stage for
each pair of exponents gives $f,g\ne0$. Summing the terms
\eqref{edge:remove} over the two groups, with their scalar
coefficients included in $f,g$, gives
\[
 H^n\bigl(Xf(C)+Yg(C)\bigr)=Q^J U
\]
for the centred representative of $U$. A common root $c_0$ would
give the factor $C-c_0$ of $U$ of positive $w$-width independent
of $t$, whereas every factor in the orbit involves both partners.
Thus $f,g$ are coprime. The quotient $-g/f$ is nonconstant by parity,
and its derivative is nonzero since $f,g$ have degrees less than
$p$ (otherwise $f\mid f'$ and $g\mid g'$). This gives case
\textup{(iii)}, also when the two partners have to be interchanged.

When both fractions are fixed, the same subtraction gives a
polynomial $f\in k[c_1,c_2]$ with
\begin{equation}\label{edge:expansion}
 Q^J U=H^n f(C_1,C_2),\qquad
 iq_1+jq_2\leq n,\quad i\delta_1+j\delta_2\leq e
 \quad\text{if }[c_1^ic_2^j]f\ne0 .
\end{equation}
At least one term satisfies $iq_1+jq_2=n$ by the initial value
$r=0$. Both variables occur since $U$ involves both partners.
In particular $\delta_i\leq e$ and $q_i\leq n\leq D_0$.
Replacing the real weights by $\alpha_1,\alpha_2$ gives pole orders
at infinity at most $n$ for the right side of \eqref{edge:expansion}.
Its middle orders are at most zero and its central orders at least
$n$. Thus $S_{\alpha_1,\alpha_2}(U)=0$ since $S(Q)=0$ and $S$ is
nonnegative on Laurent polynomials. Additivity and nonnegativity
give $S_{\alpha_1,\alpha_2}(V)=0$.

For $n\leq3$, the first row of \eqref{orbit:bands} gives
$\delta_1+\delta_2\leq2e<.00040$, so $D=4$ suffices in
\eqref{strategy:short}.
In the remaining case \eqref{edge:weights} holds. In $\mathcal R$
the two factors $Q,H$ are units. Choose an irreducible factor $f_0$
of $f$ for which $V\mid F=f_0(C_1,C_2)$. The substitution into $C_1,C_2$
is injective since these are nonconstant rational functions of
independent variables over $k(z)$. The polynomial $f_0$ involves both
variables because $V$ does. By \eqref{edge:expansion}, $f_0$ has
total degree at most $n<p$. Thus its partials are nonzero and have
smaller total degree than $f_0$, so they remain nonzero on the
generic point of $f_0=0$. Since $F\mid U$ in $\mathcal R$, all the
prime factors of $F$ there are simple and in the given orbit.
This proves case \textup{(i)} of Proposition~\ref{edge:result}.

We use the same subtraction with fixed rational weights
$(\alpha,\beta)=(\alpha_1,\alpha_2)$ and $\epsilon=0$ in
\eqref{edge:limits}. In that situation \eqref{edge:approx}
already gives $q_1\mid a$ and $q_2\mid b'$. No comparison of
fractions is necessary. The argument also works if only one
partner occurs, with the missing exponent set to zero throughout.

\subsection{A component involving one partner}
Suppose $V$ involves $t$ and is independent of $w$.
Use first the ordinary representative of $U$. Its value at $x$ has
logarithm less than $-g_0d_Uh$, whereas each nonzero monomial
there has logarithm at least $-3d_Uh$ by \eqref{orbit:point}.
At least two monomials must attain the largest logarithm.
They have different $t$-exponents, since $\ell(x_z)\ne0$.
Both exponent differences are even. On dividing by two, the
equality of logarithms gives $\theta_1=r_1/q_1$ with
$q_1\leq B_U\leq D_0$. By \eqref{orbit:point} this fraction lies in
$[0,1/2]$ and satisfies $|\theta_1-A_1|<.45/D_*^2<1/D_*^2$,
so it is the second selection in \eqref{tube:selection}.

After centering $U$, we have $J_+=J_-=:J$ since $w$ is absent.
Thus $q_1S_{\theta_1,A_2}(U)$ is a nonnegative integer. By the
width of the support,
\[
 q_1 S_{\theta_1,A_2}(U)\leq D_0(e_0+D_0/D_*^2)<1.
\]
Consequently $S_{\theta_1,A_2}(U)=S_{\theta_1,A_2}(V)=0$.
Apply subtraction at this exact weight to $Q^J U$ with
$N_0=n=l$. We obtain $Q^J U=H^n f(C_1)$ with $f\in k[c_1]$.
Since $k$ is algebraically closed, $V\mid C_1-\xi$ for some root
$\xi$ of $f$. Again $C_1-\xi$ divides $U$ in $\mathcal R$, so all its
prime factors there are simple and in the given orbit.
Lemma~\ref{transfer:exception} gives $\mathcal E_{q_1}(\xi)\ne0$,
in particular $\xi\notin\{0,2,-2\}$. Interchanging $t,w$ proves
the other one-partner case.

\subsection{A common weight for unequal edge degrees}
Suppose now that $U$ involves both partners and $n>l$.
Use \eqref{edge:leading} for $U$, with $d>0$. Write
$g(y)=P_0(0,y)$ and $h(x)=P_0(x,0)=(1-x^2)^d g(-x)$.
These polynomials have the same lowest exponent $k'$.
Since $h(1)=0$ there is another nonzero coefficient. By parity
its index is $k'+2j_0$ for some $j_0>0$. For every pair of nonzero
coefficients of $h$ at distance $2j>0$, \eqref{edge:indices}
and the common parity in \eqref{edge:mid} give
\begin{equation}\label{edge:sum}
  2j\leq n,\qquad |j(A_1+A_2)-m_j|\leq e\quad(m_j\in\mathbb Z).
\end{equation}
All fractions $m_j/j$ reduce to the same $m'/v$ since
$|j_1m_{j_2}-j_2m_{j_1}|\leq ne<1$. Each $j$ is a multiple
of $v$. If $h$ has $b'$ nonzero terms with $b'\leq d$, apply
$(x\partial_x)^i$ at $1$ for $0\leq i<b'$. The order there is
at least $d$, so the coefficient vector is in the kernel of the
Vandermonde matrix of distinct exponents below $p$. Its transpose
has trivial kernel by the polynomial root bound, a contradiction. Thus the
distance $2N$ between the first and last indices satisfies $N\geq vd$.
Taking $j=N$ gives
\[
 |v(A_1+A_2)-m'|\leq ve/N\leq e/d .
\]
If $v=1$, the sum $A_1+A_2$ is within $e$ of zero or one.
Take both fractions to be $0/1$ or both to be $1/2$, respectively.
Then $\delta_1+\delta_2\leq2e<.00764$ and $D=2$ suffices.

If $v\geq2$, then $0<m'<v$ by coprimality. The coefficient of
$x^{k'+2}$ in $h$ vanishes. In $g(-x)=(1-x^2)^{-d}h(x)$ that
coefficient is $d$ times the nonzero initial coefficient.
Applying \eqref{edge:mid} on $x=0$ to these first two terms gives
$|A_1-A_2|\leq e$, since $|A_1-A_2|\leq1/2$.
The distance between the first and last indices of $g$ is exactly
$2(N-d)$. Thus $(N-d)(A_1-A_2)$ is within $e$ of an integer.
Its absolute value is at most $ne/2<1/2$, so that integer is zero.
It follows that
\begin{equation}\label{edge:close}
 d|A_1-A_2|\leq e/(v-1),\qquad
 \epsilon:=e+d|A_1-A_2|\leq ve/(v-1).
\end{equation}

We also consider $l>n$. Formally replace $w$ by $w^{-1}$ and
$A_2$ by $-A_2$. This interchanges $n,l$ and $J_+,J_-$ while
preserving $e$. Repeat the argument through \eqref{edge:sum}.
If $v\geq2$, the first two coefficients on $x=0$ give that
$A_1+A_2$ is within $e$ of an integer. We obtain the endpoint
fractions as above. If $v=1$, then $|A_1-A_2|\leq e$.
In the original coordinates consider $U(z,t,t)$. If it is nonzero,
its two orders at infinity at the single weight $A_1$ are at most
$b+B_U e$. Its middle orders are at most $J_+$, and its central
orders are at least $s$, by restricting the equal-sign directions
and the centres on $w=t$. The polynomial is independent of the
second partner, so Lemma~\ref{orbit:positive} gives
\[
 0\leq b+B_Ue+J_+-s=(1+B_U)e-(l-n)/2<0.
\]
The strict inequality uses $l-n\geq2$ and $(1+D_0)e_0<1$.
Hence $U(z,t,t)=0$, which would give the diagonal $t=w$ in the
orbit, contrary to Lemma~\ref{transfer:diagonal}.
It remains to consider $n>l$ and $v\geq2$.

\subsection{Subtraction after multiplication by the diagonal}
Put $M=t/w-w/t$. Its two orders at infinity are $|A_1-A_2|$.
Its middle orders are zero and
two for equal and opposite signs, respectively. Its order is one
at each centre, since $t^2-w^2$ has a nonzero linear term there.
The corresponding orders of $Q$ are one at infinity, minus one above
$Q=0$ and zero at the centres. Since $J_+-J_-=2d$ by
\eqref{edge:widths}, the polynomial
\begin{equation}\label{edge:corrected}
 R=Q^{J_+}UM^d
\end{equation}
has both middle orders zero, central order $s+d=n$ and orders
at infinity $n+\epsilon$. It has the four symmetries, so it
satisfies \eqref{edge:limits} with $N_0=n$ and this $\epsilon$.
Subtract using the individual fractions in each term as before.
If $v\geq16$ then $n\epsilon<245(16/15)e_0<1$, so at least
one axis has a fixed fraction.
Suppose $2\leq v\leq15$. Write $r/q=m'/(2v)$ in lowest terms
and $\chi_i=|qA_i-r|$. Adding and subtracting the two errors and
using \eqref{edge:close} gives
\[
 \max_i\chi_i\leq\frac{q}{2v}\Big(2+\frac1{v-1}\Big)\frac e d,\qquad
 \chi_1+\chi_2\leq\frac{q}{v-1}\frac e d,\qquad
 q\epsilon\leq\frac{2v^2 e}{v-1}<.123 .
\]
For the last inequality use $v^2/(v-1)=v+1+1/(v-1)$, increasing
for $v\geq2$. For each subtracted term with data $(a,b',u,v')$
let $D_1=|ar-qu|,\ D_2=|b'r-qv'|$. By \eqref{edge:approx},
\[
 D_1\leq a\chi_1+q\epsilon,\quad D_2\leq b'\chi_2+q\epsilon,
 \quad D_1+D_2\leq a\chi_1+b'\chi_2+q\epsilon.
\]
We show that one of $D_1,D_2$ vanishes throughout. Suppose each is
positive somewhere, possibly at different terms.
If $q<2v$ then $q=v$ with $v$ odd and $v\geq3$. Hence
$2(1-.123)<n(\chi_1+\chi_2)\leq1.5ne$, which is impossible.
If $q=2v$ then $r$ is odd and each $D_i$ has fixed parity.
If both are even we get
$2(2-.123)<n(\chi_1+\chi_2)\leq4ne<4\cdot245e_0$,
again impossible. If just one is even take a term where that
one is positive. Then $3\leq D_1+D_2<3ne+.123<3$.
If both are odd then $\chi_i>0$ and each term requires
\[
 n\geq a+b'\geq (1-q\epsilon)(1/\chi_1+1/\chi_2)
 \geq4(1-q\epsilon)/(\chi_1+\chi_2).
\]
For $v\geq3$ this contradicts $3ne<4(1-.123)$.
For $v=2$ use $n(\chi_1+\chi_2)\leq4ne$ and $1-8e_0>245e_0$.
This proves the assertion.

Denote the fixed fraction on one axis by $\alpha=r'/q$ in lowest
terms and take that axis to be $w$, interchanging the partners if
necessary. If every exponent on it were zero, then $R$ would be
independent of $w$, impossible since $R(z,t,t)=0$ and $R\ne0$.
Write $C(T)=C_{r'/q}(z,T)$. We have $R/H^n=\mathcal P(C(w))$
with $\mathcal P\in k(z)[t^{\pm1}][X]$. On setting $w=t$
we get $\mathcal P(C(t))=0$. Division by the monic polynomial
$X-C(t)$ gives
\begin{equation}\label{edge:difference}
 C(t)-C(w)\mid UM^d\qquad\text{in } k(z)[t^{\pm1},w^{\pm1}] .
\end{equation}

\subsection{The orbit product for unequal edge degrees}
In the ring of \eqref{edge:difference} we claim the identity up to a unit
\begin{equation}\label{edge:quotient}
 U\ \sim\ \frac{C(t)^{2/g}-C(w)^{2/g}}{t/w-w/t},
 \qquad g=\gcd(2,q).
\end{equation}
First, $C(t)-C(w)$ has no factor depending on just $w$ since the
highest $t$-coefficient is a unit. Nor can it have a repeated factor.
Indeed $C'(t)$ is nonzero because $q<p$ and the extreme terms are
nonzero. A repeated root over $k(z,w)$ would be algebraic over $k(z)$
and satisfy $C(t)=C(w)$, contrary to the transcendence of $C(w)$.
The diagonal $t=w$ occurs once, and $t=-w$ occurs once if $q$ is
even and never if $q$ is odd. For $q\geq2$ the $t$-width is $2q>2$, so there
is a nondiagonal factor. For $q=1$ use
$C(t)-C(w)=(Q/H)(t-w)(1-1/(tw))$. Every nondiagonal factor
divides $U$ by \eqref{edge:difference}.

All factors of $U$ involve both partners. They remain pairwise
nonassociate primes on extension of coefficients to $k(z)$,
since localization in the $z$-variable inverts none of them.
Also $U$ contains no diagonal by Lemma~\ref{transfer:diagonal}.
If $q$ is even then each element of $\mathcal G$ multiplies
$C(t)-C(w)$ by a sign. If $q$ is odd the images are the sum or
the difference up to sign. In this case the sum is square-free by
the preceding argument and coprime to the difference. A common
prime factor would divide both $C(t)$ and $C(w)$, which involve
independent variables over $k(z)$. Changing the sign of $w$ shows
that all nondiagonal factors of the sum divide $U$ as well.
Conversely, starting with any nondiagonal factor of the difference,
the entire orbit divides the difference for even $q$, or the
product of sum and difference for odd $q$. Since $M$ is associated
to $(t-w)(t+w)$, we obtain \eqref{edge:quotient}.

The $i+j$ and $i-j$ widths of the numerator in
\eqref{edge:quotient} both equal $4q/g$ by the extreme terms in
Lemma~\ref{edge:ancestorproperties}. Those of $M$ are zero and
four, respectively. Widths add under multiplication, so
\[
 n=2q/g,\qquad l=n-2,\qquad d=1.
\]
Here $q\geq3$. For $v\geq16$ we have $n\geq2v\geq32$,
and for $2\leq v\leq15$ we took the interior fraction $m'/(2v)$.

The association \eqref{edge:quotient} holds already in $\mathcal R$.
Indeed both diagonals divide the numerator there, giving a quotient
in $\mathcal R$. The highest $t$-coefficient of the numerator is
$(Q/H)^n z^{-2r'/g}$, a unit. Thus neither the quotient nor $U$
has a factor depending only on $z$. Unique factorization shows
that passing to $k(z)$ did not remove any of their prime factors.
Since $S(Q)=S(H)=0$ for every pair of weights, additivity and
Lemma~\ref{orbit:positive} give $S\geq0$ on nonzero elements
of $\mathcal R$. Applying this also to the inverse shows that
each unit has $S=0$.

We now return to the original real weights. The orders at infinity
of the numerator of \eqref{edge:quotient} are both
$n\max_i|A_i-\alpha|$. The extreme terms involving $t$ cannot
cancel those involving $w$, even if the two orders agree. At the
middle directions and the centres the residues of the two ancestors
are nonconstant polynomials of independent variables. Thus the
numerator has order zero at all these places. We have
$S_{A_1,A_2}(M)=|A_1-A_2|$ by the orders computed above.
At $(\alpha,\alpha)$ these calculations give
$S_{\alpha,\alpha}(U)=0$, hence $S_{\alpha,\alpha}(V)=0$ by
nonnegativity. At $(A_1,A_2)$ we obtain
\begin{equation}\label{edge:exact}
 e=n\max_i |A_i-\alpha|-|A_1-A_2|,\qquad
 \max_i |q A_i-r'|\leq\frac{q}{n-2}e .
\end{equation}
For the inequality we used $|A_1-A_2|\leq2\max_i|A_i-\alpha|$.

For $n<10$ the even integer $n$ is $4,6$ or $8$. Since $q\leq n$
and $e<.00020$, using $\alpha$ twice gives a sum of errors at most
$2ne/(n-2)$. For these three values the respective bounds are
$.00080,.00060,.00056$, giving \eqref{strategy:short} with $D=n$.
For $n\geq10$ we obtain case \textup{(ii)}, including $q=5,7$.

Finally the highest $t$-coefficient of $C(t)-C(w)$ is a unit
already in $\mathcal R$ by Lemma~\ref{edge:ancestorproperties}.
There are no missing factors depending on $z$ when we pass from
\eqref{edge:quotient} back to this ring. The factors of the
difference on the diagonals have product associated to
$1-(w/t)^g$. For odd $q$, if $V$ divides the sum, use the sign
change of $w$ to bring it into the difference. This proves case
\textup{(ii)} and completes Proposition~\ref{edge:result}.

\section{Auxiliary forms with a nonzero tangential part}\label{sec:cover}

Fix the factor $V$ of Proposition~\ref{orbit:main}, with the same
valuation and the same root as in \eqref{orbit:point}. We use the
five auxiliary spaces in \eqref{tube:probes} to find a form
on $V$. The possible obstruction is that all three coefficients of
the logarithmic variables are proportional to the $p$th powers of
the components of a normal vector. We exclude this by counting the
orders of a rational function on curves obtained by fixing the
ancestor values.

\subsection{The factors under consideration}
We write $k=\overline{\mathbb F}_p$, $t_1=t$, $t_2=w$ and use
$Q,H,Y,E_i,\delta_i$ from Section~\ref{sec:orbit}. In particular
$E_i=X_i\partial_{X_i}$ for $X=(z,t,w)$ and $\delta_i=E_iY_i$.
The symbol $\delta_i$ in this section always denotes a derivative.
All factorizations away from $QH=0$ take place in
\[
 \mathcal R=k[z^{\pm1},t^{\pm1},w^{\pm1},(QH)^{-1}].
\]
Put $k(V)=\operatorname{Frac}(k[z,t,w]/(V))$. If only one partner
occurs in $V$, the other remains an indeterminate in this field.

\begin{prop}\label{cover:result}
Assume the hypotheses of Proposition~\ref{tube:dichotomy} with
\eqref{tube:II} false, and take $V$ as in \eqref{orbit:conclusion}
at the resulting valuation. Suppose no pair of reduced fractions
satisfies the short approximation bounds \eqref{strategy:short}.
There is an affine form
\[
 P^\circ=R^\circ+J_z^\circ Z_z+J_t^\circ Z_t+J_w^\circ Z_w
\]
in the applicable auxiliary space of \eqref{tube:probes}
at the original weights $A_1,A_2$, such that
\begin{equation}\label{cover:tangent}
 (J_z^\circ,J_t^\circ,J_w^\circ)
 \notin k(V)\,\big((E_z V)^p,(E_t V)^p,(E_w V)^p\big).
\end{equation}
\end{prop}

We recall the alternatives of Proposition~\ref{edge:result} used
in the proof. Lemmas~\ref{transfer:diagonal} and
\ref{transfer:exception} below only use the original valuation
bounds and can be applied before constructing $P^\circ$.
In particular $V$ is distinct from the two diagonals $t=\pm w$.
Except in the adjacent case below, for each relevant partner let $\alpha_i=r_i/q_i$ be the rational
weight supplied by the edge argument, and let
$C_i=C_{r_i/q_i}(z,t_i)$ be its ancestor.
Write $g_i=\gcd(2,q_i)$ and $n_i=2q_i/g_i$.
We use the following equations $F$ in $\mathcal R$.

\begin{enumerate}[label=\textup{(\roman*)}]
\item If only $t$ occurs, then $F=C_1-\xi$, where
$\xi\in k$ and $\xi(\xi^2-4)\ne0$. Here $\alpha_1=\theta_1$
is the second selection on side one. Set $\alpha_2=A_2$.
We interchange the roles of the partners if necessary.
\item For equal edge degrees and fixed fractions,
$F=f_0(C_1,C_2)$, where $f_0$ is irreducible, involves both
arguments and has degree less than $p$ in each.
\item For two partners with unequal edge degrees the fractions
agree, say $\alpha_1=\alpha_2=r/q$, and
$F=C(z,t)-C(z,w)$ for $C=C_{r/q}$. Here we may have first
changed the sign of $w$ in the polynomial ring. Set
$g=\gcd(2,q)$, $n=2q/g$ and
\[
                   D=1-(w/t)^g .
\]
In this case we retain precisely the prime factors of $F$ that
do not divide $D$, keeping $F$ itself unchanged.
\item For equal edge degrees and two adjacent fractions on the
first side use $F$ in \eqref{edge:adjacent}, with $C=C_2$.
Here take $\alpha_i=A_i$ in the support conditions.
\end{enumerate}

In each case $V$ is a retained factor. All the factors of $F$
are simple and every retained factor belongs to the orbit of $V$.
In cases \textup{(ii)} and \textup{(iii)} we have respectively
\begin{equation}\label{cover:weights}
 \max_i|q_iA_i-r_i|\leq e,\qquad
 \max_i|A_i-r/q|\leq e/(n-2),\quad n=B_U\geq10
\end{equation}
by \eqref{edge:weights} and \eqref{edge:exact}. In case \textup{(iii)}
we work with the transformed factor if a sign change was needed,
and pull the form back by that sign change at the end.
The valuation is always tested at its original point.

\subsection{The map from a fixed ancestor to the common trace}
On one side suppress the index $i$. We write $v$ for its partner
and $c$ for the value of $C=C_{r/q}(z,v)$, assuming
$c(c^2-4)\ne0$. Before descent the three coordinates are
\[
       X_0=Q(v+v^{-1})/H,\qquad
       Y_0=Q(v/z+z/v)/H,\qquad Q .
\]
Each root exchange and each permutation is an automorphism of the
surface $X^2+Y^2+Z^2=XYZ$. At the end of descent the two retained
coordinates $X_*,Y_*$ satisfy $X_*^2+Y_*^2+c^2=cX_*Y_*$.
Choose $\lambda+\lambda^{-1}=c$ and put $a_c=c/(\lambda-\lambda^{-1})$.
The conic has the parametrization
\begin{equation}\label{cover:conic}
 X_*=a_c(u+u^{-1}),\qquad
 Y_*=a_c(\lambda^{-1}u+\lambda/u),\qquad
 u=(\lambda X_*-Y_*)/c .
\end{equation}
Indeed $(\lambda X_*-Y_*)(Y_*-\lambda^{-1}X_*)=c^2$.
For $r=0$, $q=1$ we take $X_*=Q$ and $Y_*=Y_0$.
Reversing the exchanges gives $Q=M_c(u)$.
On adjoining $z$ with $z+z^{-1}=Q$ we recover
\[
                 v=(zX_0-Y_0)/Q,\qquad
                 v^{-1}=(Y_0-X_0/z)/Q .
\]
On $QH\ne0$ these formulas and their inverses are regular.

At $u=0,\infty$ the respective pole orders of $X_0,Y_0,Q$ are
$r,q-r,q$, where zero means that the coordinate is bounded.
Indeed the two retained coordinates start with pole orders one
at each end, and the reverse exchanges add orders as the subtracted
term has smaller order. The first exchange subtracts the constant
$c$. Subsequent exchanges retain one of the summands together with
the new sum. This is the reverse of the subtraction of weights in
Section~\ref{sec:descent}. Under $u\mapsto-u$ the two original
coordinates change by $(-1)^r,(-1)^{q-r}$ and $Q$ by $(-1)^q$.
At the first exchange the subtracted constant has even parity, and
at every later exchange the two summands in the exchange formula
have the same parity. Thus
\[
       M_c(u)=R_c(u^g),\qquad g=\gcd(2,q),\qquad \deg R_c=2q/g .
\]
The last degree follows by counting the poles at zero and infinity.

\begin{lem}\label{cover:critical}
For $c$ transcendental over $k$, the map $R_c$ has $2q/g$
distinct finite critical values. Each is outside $k$ and has
exactly one critical point over it, of local degree two.
\end{lem}
\begin{proof}
For $q=1$, $R_c(u)=a_c(u+u^{-1})$ has critical values
$\pm2a_c$. Suppose $q\geq2$. Use the matrices
\[
 L=\begin{pmatrix}a_c u&u\\(a_c^2-1)/u&a_c/u\end{pmatrix},
 \qquad L'=\operatorname{diag}(\lambda^{-1},\lambda)L .
\]
Their traces are $X_*,Y_*$ and $\Tr(L(L')^{-1})=c$.
As in Section~\ref{sec:descent}, $M_c(u)$ is a trace of a word of
length $q$ in $L,L'$. Let $b$ be the number of letters $L'$.
The vectors consisting of length and number of second letters
start at $(1,0),(1,1)$. At each step the sum of the two vectors
is inserted between them, so consecutive vectors have determinant
one. In particular $0<b<q$ and $\gcd(b,q)=1$.

The indicator of $L'$ in position $j$ is
$\lfloor jb/q\rfloor-\lfloor (j-1)b/q\rfloor$. To prove this by
induction, concatenate the two words with successive slopes
$b'/q'<b''/q''$. In a prefix of length $i$ of the first word the
unrounded count for the mediant increases by
$i/(q'(q'+q''))$ over $ib'/q'$. In a prefix through the first
$j$ letters of the second word the increase over $b'+jb''/q''$
is $(1-j/q'')/(q'+q'')$. Both increases leave the integer parts
unchanged. Thus any cyclic interval of length $j$ has either
$\lfloor jb/q\rfloor$ or $\lceil jb/q\rceil$ second letters.

Use $T=\lambda^{-1/q}$ and substitute $u=\lambda^{b/q}X$.
In the trace expansion, the two constant row choices contribute
$a_c^q(X^q+X^{-q})$. For a mixed choice let the second rows
form $m$ cyclic intervals of lengths $j_h$ with $b_h$ second
letters in each. The summand is
\[
 a_c^{q-2m}(a_c^2-1)^m X^{q-2\sum_h j_h}
                \lambda^{2\sum_h(b_h-j_h b/q)} .
\]
Here there are $m$ changes in each direction between the two rows.
Since $a_c=1+O(T^{2q})$ and $a_c^2-1=4T^{2q}+O(T^{4q})$,
its order in $T$ is $2\sum_h(q+j_h b-qb_h)\geq 2m$.
Order two requires just one interval, with $jb\equiv1\bmod q$
and the larger possible count of second letters. There is one
such length $1\leq j<q$, and just one starting position, where
the preceding prefix length times $b$ has residue $q-1$. Hence
\begin{equation}\label{cover:expansion}
 M_c(\lambda^{b/q}X)=X^q+X^{-q}+4T^2X^{q-2j}+O(T^4).
\end{equation}
Applying $X\partial_X$ to \eqref{cover:expansion} at $T=0$ gives
$2q$ simple roots $\zeta^{2q}=1$. Each lifts uniquely to a formal
root, by determining its coefficients successively, and these
account for the full degree of the derivative after clearing
$X^q$. The corresponding critical values are
\[
               2\zeta^q+4T^2\zeta^{q-2j}+O(T^4).
\]
Indeed the roots move by $O(T^2)$ and the derivative of the leading
term vanishes there. If two values coincide, the ratio of the leading
roots has order dividing $\gcd(q,2j)=g$. Conversely the substitution
$u\mapsto u^g$ identifies precisely these groups of lifted roots
and is unramified on the multiplicative group. The nonzero
coefficient of $T^2$ proves that the values are nonconstant.
\end{proof}

We record the elementary field arguments used below.
The algebraic closures needed here can be constructed over countable
fields, starting with $\F_p$. Adjoining finitely many indeterminates
and taking fractions preserves countability. Over a countable field
list its nonconstant polynomials and split them successively.
To adjoin a root, take a nonconstant factor of least degree and
form the quotient by it. This is a field by the division algorithm.
Remove the resulting linear factor and continue in lower degree.
Each finite stage is a finite extension, by expanding in successive
power bases. Its union with the other stages is countable and
algebraic over the starting field. Repeat the entire construction
countably often. Every finite list of coefficients in the final union
occurs together at a previous stage, so every nonconstant polynomial
splits there at the next round. Each element of the union is algebraic
over the original field, since its construction uses only finitely
many earlier algebraic elements and their power bases.

If $a,b$ are transcendental over $k$ and algebraically dependent,
take the monic polynomial of least degree for $b$ over $k(a)$,
clear denominators and remove the content. The factorization
argument of Section~\ref{sec:graph} shows that this irreducible
polynomial divides every polynomial over $k$ vanishing at $(a,b)$. Interchanging
the variables gives the same polynomial up to a constant.
Its degree in $b$ is $[k(a,b):k(a)]$, by division with remainder,
and likewise for the other degree. For three elements of which
two are algebraically independent and the third algebraic over
them, the same argument, with two indeterminates in the
coefficient ring, gives one irreducible relation up to scalar.
A triple generating a field of transcendence degree two always
has such a pair. Indeed, after choosing a transcendental member,
if each other member were algebraic over it, the generated
field would be finite over a field of transcendence degree one.

Here are more details on counting conjugates. For a tower of
simple algebraic extensions, products of successive power bases
give a basis over the bottom field by successive expansion, so the
degrees multiply. An embedding at each stage extends by sending
the next generator to any root of its transported minimal
polynomial, by division with remainder. When these polynomials
have distinct roots, the number of extensions is therefore the
degree. In particular, if the generators satisfy separable
equations over the bottom field, their minimal polynomials at
every step divide those equations and also have distinct roots.
Every element of this field then has distinct conjugates in the
sense that its minimal polynomial is separable. Otherwise,
starting the tower with that element would give strictly fewer
embeddings than the total degree. The product of the images of
a nonzero element over all embeddings lies in the bottom field.
In fact, starting with that element gives the signed constant
coefficient of its monic minimal polynomial raised to the
remaining extension degree.

For a nonconstant rational function $A(u)/B(u)$ in lowest
terms of degree $d=\max(\deg A,\deg B)<p$, the fibre over an
indeterminate $Q$ has exactly $d$ distinct points. The polynomial
$A(u)-Q B(u)$ is irreducible over the rational function field
in $Q$, by primitivity and linearity in $Q$ followed by the
factorization argument above. Its derivative in $u$ is nonzero
by the degree bound. For several such equations over the same
base, each tuple of roots in an algebraic closure generates a
finite separable extension. Two tuples give the same generic
component precisely when their polynomial relations over the
base agree, equivalently when the correspondence between their
entries defines an isomorphism of these extensions over the
base. Thus counting all tuples, including every conjugate, sums
the degrees of the components. This argument also applies after
discarding tuples by an equality invariant under conjugation.

\subsection{Critical values in both directions}
We need a refinement in case \textup{(ii)} when $q_1,q_2\leq8$.
We first show that any irreducible relation of a transcendental
ancestor $c$ and a finite critical value $Q$ in
Lemma~\ref{cover:critical} has the same degree in each variable.

With $Q$ transcendental fix $z+z^{-1}=Q$. For the map
$v\mapsto c=C_{r/q}(z,v)$ the same word computation applies,
with $(\lambda,a_c,u)$ replaced by $(z,Q/H,v)$ and $b$ by $r$.
Indeed start at slopes $0/1,1/1$ with the two initial matrices
and insert their product at the mediant. If the matrices are $A,B$,
the new trace is $\Tr A\Tr B-\Tr(AB^{-1})$, by the determinant
one identity $B+B^{-1}=(\Tr B)I$. The new quotient traces are
$\Tr B,\Tr A$, respectively. The coefficients of $(q,r)$ in the
initial ordered basis are $q-r,r$. Subtraction of the smaller
from the larger when passing to a subinterval gives exactly the
descent weights in reverse order. The final trace is therefore
$C_{r/q}$, of word length $q$ with $r$ second letters.
Thus there are $2q/g$ distinct finite critical values $c$,
all transcendental, using the direct formula for $q=1$.
Changing the root $z$ amounts to replacing $v$ by $-1/v$ in the
initial pair and gives the same set. Similarly, changing
$\lambda$ to $\lambda^{-1}$ replaces $u$ by $-1/u$.

Where both coordinates are transcendental, the regular inverse
formulas before Lemma~\ref{cover:critical} identify the two
conditions. Indeed the implicit quadratic choices have invertible
derivatives, and the $(1,2)$ entries of the Jacobian matrix of
$(Q,v)\mapsto(c,u)$ and of its inverse are negatives of each
other up to the determinant. Taking $u^g$ does not change criticality
on $u\ne0$. Thus the irreducible relations obtained in the two
directions coincide. A critical value is separable over the base
variable, since the quadratic choices are separable and all
derivative roots on the torus are simple. The sum of the degrees
of the distinct relations is therefore $2q/g$ in either variable.
Indeed clearing denominators in a minimal polynomial and removing
its content gives the irreducible bivariate relation, whose distinct
roots count the conjugate values over that variable.

At $c=\infty$ use the expansions in $T=\lambda^{-1/q}$ above.
The $q/g$ values tending to $2$ form one orbit under
$T\mapsto\zeta T$, $\zeta^q=1$, since their nonzero second
coefficients are distinct and a nonzero coefficient has orbit size
$q/g$ under multiplication by $\zeta^2$. The same holds for the
values tending to $-2$. For $q=1$ each set is a singleton.
These substitutions fix $c$, so there are at most two irreducible
relations. If there are two, $z\mapsto-z$ acts by
$(c,Q)\mapsto((-1)^r c,-Q)$ and interchanges them, since it
interchanges the two limits. Here replacing $c$ by $-c$ is realized
by replacing $\lambda$ by $-\lambda$ and scaling $T$ by a constant.
The two relations then have equal degrees on each axis. The two
degree sums prove the assertion for every relation.

Suppose that the two maps in case \textup{(ii)} have a common
critical value over the generic pair $(c_1,c_2)$ of $f_0=0$.
Write $Q_*$ for this value. In $K'=k(c_1,c_2,Q_*)$ compute the
degrees over $k(c_i)$ and $k(Q_*)$ by way of $k(c_i,Q_*)$.
The preceding equality gives
$[K':k(c_i)]=[K':k(Q_*)]$ for each $i$. Dividing by the common
degree over $k(c_1,c_2)$ gives equal degrees of $f_0$ in both variables.

The full polynomial $f$ in \eqref{edge:expansion} has this property
as well. Every nonconstant factor remains a nonunit on substitution,
as the highest and lowest partner powers in an argument of positive
degree survive by Lemma~\ref{edge:ancestorproperties}. Each therefore
has a prime over it in the orbit of $V$. At any such prime $z,t$
are independent since it involves $w$, and likewise $z,w$ are
independent. Hence both ancestors are transcendental and their
irreducible relation is unique up to scalar. The orbit acts on
the ancestors by signs. Every irreducible factor of $f$ is thus
obtained from $f_0$ by signs and scaling.

Let $a'$ be the common degree of $f$ in each argument and assume
$\max q_i\leq8$. With $B_U=n$ in \eqref{edge:expansion} we get
\[
 a'\geq\lceil B_U/16\rceil,\qquad
 |q_1A_1-r_1|+|q_2A_2-r_2|\leq 2e/a'.
\]
For $B_U\leq8$ the last bound is below $.0004$.
For $9\leq B_U\leq16$, if $a'=1$ the term of weight $B_U$
must use both variables. Thus the sum is at most $e$ in this
case also when $a'=1$. For $B_U\geq17$ use the corresponding
rows of \eqref{orbit:bands}. The bounds on the sum, in units of
$10^{-5}$, are at most
\[
 \begin{aligned}
 \max\{&32,56,160/3,210/4,258/5,308/6,356/7,404/8,\\
 &454/9,502/10,552/11,600/12,650/13,698/14,748/15,764/16\}=56 .
 \end{aligned}
\]
Thus \eqref{strategy:short} holds with $D=8$.
Under the hypotheses of Proposition~\ref{cover:result}, in case
\textup{(ii)} either the maps have no common finite critical value
or $\max_i n_i\geq10$.

\subsection{Orders on the lifted curves}
For one partner we work over $k$ on the curve of $C_1=\xi$
corresponding to $V$, leaving $w$ free. For cases \textup{(ii)} and \textup{(iii)} take
$(c_1,c_2)$ to be the generic point of $f_0=0$ in case \textup{(ii)}
and $(c,c)$ with $c$ transcendental in case \textup{(iii)}.
Let $K$ be an algebraic closure of $k(c_1,c_2)$. Both $c_i$ are
transcendental over $k$. In case \textup{(ii)} both partial derivatives
of $f_0$ are nonzero at the generic point, by irreducibility and the
degree bounds. Consider all the curves over $K$ defined over the
variable $Q$ by
\begin{equation}\label{cover:lifts}
 R_{c_1}(y_1)=Q=R_{c_2}(y_2),\qquad
 y_i=u_i^{g_i},\qquad z+z^{-1}=Q .
\end{equation}
The two maps are built from the corresponding fractions on the two
sides. In case \textup{(iii)} take identical parameter choices on
the two sides, and discard the components with $y_1=y_2$.

We count orders on the branches of each retained component.
Here are elementary details for the counting conventions.
For each of $Q=M_{c_i}(u_i)$ and $Q=z+z^{-1}$, use the local parameter
$x=Q-Q_0$ or $x=1/Q$. In a source parameter $v$ the equation
is $x=v^a h(v)$ with $h(0)\ne0$, $a<p$.
Taking an $a$th root of the unit and inverting the resulting parameter
gives $a$ distinct series in $x^{1/a}$. All the series at a fixed
value of $Q$ lie in a Laurent series field in $x^{1/A}$ for $A$
the least common multiple of the local degrees. The coefficient field
is algebraically closed and $p\nmid A$.

For a fixed component the embeddings of its function field over the
rational function field of $Q$ are permuted by
$x^{1/A}\mapsto \eta x^{1/A}$, $\eta^A=1$. They are all realized in
the indicated series field by separability and the equations of the
maps. For an orbit of size $e_\nu$ its series lie in the fixed field
of the stabilizer, hence are series in $x^{1/e_\nu}$. We use the
order $\ord_\nu$ in that parameter. In particular $\sum_\nu e_\nu$
over any value of $Q$ equals the degree of that component over $Q$.
For a nonzero function $f$ on it, the product of all its conjugates
is a nonzero rational function of $Q$. A single orbit contributes
$\ord_\nu f$ to the order of this product in $x$. Consequently
\begin{equation}\label{cover:degree}
                    \sum_\nu\ord_\nu f=0 .
\end{equation}
Only finitely many terms can be nonzero, as is seen by taking monic
equations for $f$ and $f^{-1}$. On a component of degree $N$ over
$Q$, both $Q$ and $H$ have total pole order $N$ and total zero order
$N$, since $H^2=Q^2-4$.

At a pole of $Q$, let $\epsilon_\nu$ be $1$ if $z$ has a pole
and $-1$ if it has a zero. Then
\begin{equation}\label{cover:infinity}
  \ord_\nu z=-\epsilon_\nu e_\nu,\qquad
  \ord_\nu t_i=-\epsilon_\nu \alpha_i e_\nu
\end{equation}
for each partner on the curve. Indeed $u_i$ has a zero or pole
of order $e_\nu/q_i$. In the formula
$t_i=(zX_0-Y_0)/Q$, the first term in the numerator dominates
at a pole of $z$ and the second at a zero of $z$ when $r_i>0$.
For $r_i=0$ we use that $t_i+t_i^{-1}$ is bounded.
At finite $Q$ the parameters $u_i$ are units and $X_0,Y_0$
are regular. When $Q=0$ both $X_0,Y_0$ are units. Otherwise
$X_0^2+Y_0^2=0$ in the residue field would make both zero, hence
$c_i=0$ by the exchanges. Since $H$ is a unit there,
$t_i+t_i^{-1}=HX_0/Q$ has order $-\ord_\nu Q<0$. The summands
have opposite orders, so precisely one sign $\sigma_i$ gives
$\ord_\nu t_i^{\sigma_i}=-\ord_\nu Q$, making $Qt_i^{\sigma_i}$ a unit. At $H=0$, the relation
$t_i+t_i^{-1}=HX_0/Q$ gives a centre $t_i^2=-1$ in the residue
field. Its distance in order from that centre is at least
$\ord_\nu H$, and $z$ approaches $1$ or $-1$ to order
$\ord_\nu H$. Elsewhere at finite $Q$ all the original torus
coordinates are units.

In the two-partner cases, each retained component of
\eqref{cover:lifts} dominates a retained factor of $F$. First, $z,t,w$ recover $Q,c_1,c_2$. They have
transcendence degree at least two over $k$ since $Q$ is independent
of the ancestor curve. The equation $F=0$ makes the degree exactly
two. Thus the component maps to the generic point of one factor.
In case \textup{(iii)}, $y_1=y_2$ holds identically precisely on
the removed diagonals. For odd $q$ this follows from the inverse
formulas. For even $q$, the two possibilities $u_2=\pm u_1$ give
the same or the opposite pair $X_*,Y_*$ by \eqref{cover:conic}.
In the even case both initial weights $r,q-r$ are odd. Hence changing the sign of
$u$ changes both $X_0,Y_0$ to their negatives and preserves $Q$,
so it changes the sign of the partner. The reverse implication
follows by uniqueness of the inverse parameter.
In particular a nonzero element of the function field of a
retained factor remains nonzero on every lift of its generic point.

For two partners, let $N$ now denote the sum of the degrees over $Q$
of all retained components, and let $J$ count the branches at finite
$Q$ on which both maps $R_{c_i}$ are critical. We claim
\begin{equation}\label{cover:ratios}
 \frac JN\leq
 \begin{cases}
  2/\max(n_1,n_2)&\text{in case \textup{(ii)}},\\
  1/(n-1)&\text{in case \textup{(iii)}} .
 \end{cases}
\end{equation}
Indeed before adjoining $u_i,z$ the number of pairs over a general
$Q$ in case \textup{(ii)} is $n_1 n_2$. There are at most
$\min(n_1,n_2)$ shared finite critical values, each with exactly
one pair of critical preimages by Lemma~\ref{cover:critical}.
After taking square roots of local units the equation is
$v_1^2=v_2^2$, giving two branches. In case \textup{(iii)} there
are $n(n-1)$ ordered pairs over a general $Q$ after removing
$y_1=y_2$. At each of the $n$ critical values the branch $v_1=v_2$
is removed and $v_1=-v_2$ remains. The local parameters here are
chosen by the same formula on both sides. Adjoining $u_i$ and $z$
multiplies both counts by $2g_1g_2$, since at these critical
values the $u_i$ are units and $Q\notin\{0,2,-2\}$.
This proves \eqref{cover:ratios} for the sum over the components.
No bound for the ratio on an individual component is needed.

\subsection{A factor vanishing on the diagonals}
Only case \textup{(iii)} requires this construction. Take the same
ordering of the retained coordinates on both sides. As functions of
the initial coordinates, their formal degrees $q',q''$ are coprime
and add to $q$. Indeed the initial two degrees are one, and one
is replaced by their sum at each step before the last exchange,
whose degree is $q$. Here the degrees of the initial two coordinates
are counted with the initial $Q$ held fixed. Choose the coordinate
$Z(z,v)$ of smaller degree $q'<q/2$, and put
\[
                  B_d=Z(z,t)^g-Z(z,w)^g .
\]
This vanishes on each factor of $D$. Indeed $v\mapsto-v$ changes
each retained coordinate by a sign, and the extra diagonal
$w=-t$ occurs only for $g=2$. The orders at infinity of
$Z$ at the common weight $r/q$ are at most $1/q$, since the
two retained weights at the last exchange are both one.
As a rational function of $z,v$ it has pole order
at most $q'$ along $H=0$ for fixed generic $v$. It is bounded
in each direction above $Q=0$, including the direction with
$v$ a free unit, and has nonnegative order at the centres.
These facts follow by expressing $Z$ as a polynomial in $X_0,Y_0,Q$
and applying the weight subtraction to the first two entries
as in Lemma~\ref{edge:ancestorproperties}.

On each
retained lift in case \textup{(iii)}, $B_d$ is a unit above
$Q=0,\pm2$ and its pole order at each pole of $Q$ is
\begin{equation}\label{cover:exactpole}
                         (g/q)e_\nu .
\end{equation}
In particular $B_d$ does not vanish identically there. To see this,
write $Z(z,t_i)=a_c(d u_i+(d u_i)^{-1})$,
with the same $d=1$ or $\lambda^{-1}$ on both sides.
At $Q=0,\pm2$ put $T=\lambda^{-1/q}$ and
$X_i=\lambda^{-b/q}u_i$. By \eqref{cover:expansion}, after
multiplication by $X_i^q$ the equation for $X_i$ has coefficients
in $k[T]_{(T)}$ and both extreme coefficients are units.
Thus $X_i$ and $X_i^{-1}$ are integral over this ring.
If $Z(z,t_1)^g=Z(z,t_2)^g$, we have either
$d u_1=\eta d u_2$ or $d^2 u_1u_2=\eta$ with $\eta^g=1$,
by factoring the difference of $x+x^{-1}$ at two arguments.
In the first case the reduced parameters agree, so both reduced
maps have the same local inverse at a noncritical value. This
would give the deleted diagonal. In the second case $X_1X_2$
is $\eta$ times $T^{2b}$ or $T^{2b-2q}$. One of this product
and its inverse has negative order at zero since $0<b<q$.
Both are integral, as the ring generated by the four integral
elements is spanned over the base by monomials of bounded degrees
using their monic equations. Multiplication by any element on
this spanning set gives a monic equation by the determinant
identity. A negative power of $T$ times a unit cannot satisfy
such an equation, as its highest power has uniquely smallest order.

For $Q$ tending to infinity the leading terms of the roots are
\[
 u_i\sim \lambda^{b/q}a_c^{-1}\zeta_i Q^{1/q}
 \quad\text{or}\quad
 u_i\sim \lambda^{b/q}a_c\zeta_i Q^{-1/q},
 \qquad \zeta_i^q=1 .
\]
This follows from the two extreme terms of the word trace.
If the two signs in the exponents of $Q$ agree, cancellation
of the leading terms of the $g$th powers of $Z$ requires
$\zeta_1^g=\zeta_2^g$. After dividing out the leading power
each leading root is simple. Uniqueness of the expansion then
gives $u_1^g=u_2^g$ identically, which is excluded. With opposite
signs, the two leading coefficients of $Z$ are $d\lambda^{b/q}$
and its inverse, up to roots of unity. Their $g$th powers
cannot agree since $0<b<q$. This proves \eqref{cover:exactpole}.

Each retained factor $V'$ in case \textup{(iii)} admits at least
one of these lifts. In its function field, $z,t$ are algebraically
independent since $V'$ involves $w$ as well as $t$. Thus $Q,C_1$
are independent since $C_1$ is nonconstant in $t$ over $k(z)$.
The field is finite algebraic over $k(C_1,Q)$ by the two ancestor
equations. Embedding it in an algebraic closure of $K(Q)$ with
$C_1=c$ and using \eqref{cover:conic} gives a lift, necessarily
off the diagonal at its generic point. It follows that $B_d$ is
nonzero on every retained factor.

\subsection{The curve for adjacent fractions}\label{cover:adjform}
For an ancestor $C=C_{r/q}(z,t)$ the leading form
at infinity with weight $r/q$ is
$R+R^{-1}$ for a Laurent monomial $R$ with partner exponent
$\pm q$, allowing a sign in $R$. In fact, at a pole of $z$
the initial leading forms for $r>0$ are $t,z/t,z$.
While the retained weights are unequal, exchanging the largest
term by the sum of the two squares divided by that largest term
produces the quotient of the leading forms of larger and smaller
weight. Their exponents remain a unimodular basis. At equality
the new leading form is a quotient plus its inverse. The exponent
of the quotient is primitive and orthogonal to $(1,r/q)$, so
its partner exponent has absolute value $q$. The case $r=0$
is immediate, and the other infinity follows by inversion.
This also describes the leading forms for each separate partner
in cases \textup{(i)} and \textup{(ii)}.

We now treat case \textup{(iv)}. First $X,Y$ of
\eqref{edge:adjacent} occur together in a triple obtained by
exchanges. In fact start at the two endpoints $0/1,1/1$ and
insert a mediant by exchange as above. Any two reduced fractions
in $[0,1]$ with determinant of absolute value one occur as
endpoints in this construction. To see this, write each in the
coordinates (numerator, denominator minus numerator). Subtract
the vector of smaller denominator from the other. A negative
coordinate would make the determinant at least the smaller
denominator plus one in absolute value, by expanding it against
the difference vector whose coordinate sum is positive. The new
pair still has determinant of absolute value one. The denominator
sum decreases until the denominators agree, forcing the two
original endpoints. Reversing gives the required sequence.
Write $Z$ for the third entry of the resulting triple.

Fix $C=c$ transcendental over $k$. The rational function
$\lambda=-g(c)/f(c)$ is transcendental over $k$ and has nonzero
formal derivative $\lambda'(c)$ in $k(c)$. Compute this derivative
before extending the coefficient field to $K=\overline{k(c)}$.
On $X=\lambda Y$ and $Q\ne0$ we
have $Y\ne0$, since otherwise $Z=0$ and the inverse exchanges
give the origin. Also $u=Z/Y\ne0$ since $1+\lambda^2\ne0$.
The equation of the triple gives
\begin{equation}\label{cover:ratio}
 Y=\frac{u^2+1+\lambda^2}{\lambda u},\qquad X=\lambda Y,\qquad Z=uY.
\end{equation}
Reversing the exchanges expresses $Q=M_\lambda(u)$ as a Laurent
polynomial. Its degree as a rational map is $2q$. Indeed take
$Q$ independent of $c$ and choose either root $z$. The map
$t\mapsto X/Y$ has degree $2q$, since multiplication by $t^q$
gives a numerator of degree $2q$ with nonzero constant term,
a denominator of smaller degree, and no common zero, by
Lemma~\ref{edge:ancestorproperties} and the origin argument.
This map is separable since $2q<p$. Its general fibre at
$\lambda$ corresponds bijectively to the distinct roots of
$M_\lambda(u)=Q$, by \eqref{cover:ratio} and
$t=(zX_0-Y_0)/Q$. The Laurent pole orders start at most two
and at most double at each of fewer than $q+q'\leq490$
exchanges. The total degree is therefore below $2^{493}<p$,
so $M_\lambda$ is also separable and has degree $2q$.

There are two poles, at $u=0,\infty$. To verify this and find
their orders take a pole of $Q$, necessarily at one of these
points, and choose the large root $z$ of $z+z^{-1}=Q$.
Write $e_\nu$ for the pole order of $Q$ on the $u$-line and
$\beta_\nu$ for that of $t$ divided by $e_\nu$, allowing negative
orders. The leading form of $X$ at weight $r/q$ is $v^q+v^{-q}$
for $t=z^{r/q}v$, by the calculation at the start of this subsection. At every other weight the
corresponding extreme term is uniquely largest, by the two
extreme coefficients of Lemma~\ref{edge:ancestorproperties}.
The same holds for $Y$ at $r'/q'$. Since $X,Y$ both have simple
poles in \eqref{cover:ratio},
\[
 |q\beta_\nu-r|=|q'\beta_\nu-r'|=1/e_\nu .
\]
Using $|rq'-r'q|=1$ gives
$(\beta_\nu,e_\nu)=((r\pm r')/(q\pm q'),q\pm q')$.
Neither order reaches $2q$ and their sum is $2q$, so each
occurs once. For the other root of $z$ replace $t$ by $-1/t$.
It follows that
\begin{equation}\label{cover:average}
 \frac{\sum e_\nu|\beta_\nu-A_1|}{2q}
 =\frac{\max(|qA_1-r|,|q'A_1-r'|)}q\leq e/q .
\end{equation}
Indeed the two terms in the numerator on the left are the
absolute values of the sum and difference of the two errors.

We next count the critical points over any fixed transcendental
$Q$. For one of its roots $z$ form
\[
 W=Y E_t X-X E_tY .
\]
Its extreme exponents in $t$ are $\pm(q+q')$ with coefficients
containing the nonzero factors $\pm(q-q')$. Substitute
$t=z^{r/q}v$ and let $\sigma$ be the sign of $q'r/q-r'$.
In the parameter $z^{-1/q}$ the initial term of $W/z^{1/q}$ is
\[
 v^{\sigma q'}\big((q-\sigma q')v^q-(q+\sigma q')v^{-q}\big).
\]
Indeed $X$ begins with $v^q+v^{-q}$ and $Y/z^{1/q}$ with
$v^{\sigma q'}$. The $2q$ nonzero roots with
$v^{2q}=(q+\sigma q')/(q-\sigma q')$ are simple and lift uniquely
by successive solution of the linear coefficient equations.
The corresponding leading term of $X/Y$ is
\[
 \frac{2q}{q-\sigma q'} z^{-1/q}v^{-q-\sigma q'}.
\]
Equality of two values makes the ratio of the leading roots have
order dividing $\gcd(2q,q+\sigma q')=2$, since $q,q'$ are odd
and coprime. Exchanging $X,Y$ gives another $2q'$ simple roots
where $X/Y$ grows as $z^{1/q'}$. This accounts for the full
width of $W$, with the two groups distinct. The calculation is
over the algebraic closure of $k(z)$, so remains valid at any
transcendental $Q$, even if it is algebraic over $k(c)$.
There are at most two critical preimages for each nonzero finite
ratio. On $QH\ne0$ the coordinates $(Q,t)$ and $(\lambda,u)$
are locally inverse by the formulas above. Thus at a critical
preimage $\lambda_t=0$, $\lambda_{tt}\ne0$ and $\lambda_Q\ne0$.
With $\lambda$ fixed we obtain $Q'=0$ and
$Q''=-\lambda_{tt}/\lambda_Q\ne0$ in parameter $t$. In particular
the local degree is two and $E_t(X/Y)$ has a simple zero.

Use all the components defined by $M_\lambda(u)=Q=M_c(u_2)$
and $z+z^{-1}=Q$, with the second map built from $r_2/q_2$.
Their total degree over $Q$ is $N=2(2q)(2q_2)$. Each dominates
a factor of $F$, since $z,t,w$ recover $Q,c$, of transcendence
degree two. Each branch on the first line contributes with total
extension degree $4q_2$ after adjoining the second parameter and
$z$, by the local series count of \eqref{cover:degree}.
In particular the weighted average in \eqref{cover:average}
persists over this whole family. At each of the $n_2$ second
critical values, all transcendental, there are at most $2g_2$
pairs of critical preimages. There are two branches of
$v_1^2=v_2^2$ per pair and two choices of $z$. If $J$ counts
all branches with both maps critical, this gives
\begin{equation}\label{cover:shared}
 J\leq8g_2n_2,\qquad J/N\leq 2/q .
\end{equation}

\subsection{Division by the common factors}
Use the row corresponding to the equation of $V$.
\[
 \begin{array}{cc|rrrr}
 \text{Case}& B_U & c_* & \alpha &\epsilon& l_0\\ \hline
 \text{(i)}&1\text{--}245&23&.153&.001&\lfloor.069p\rfloor\\
 \text{(iv)}&131\text{--}245&30&.16&.11&\lfloor.016p\rfloor\\
 \text{(ii)}&65\text{--}245&46&.201&.184&\lfloor.004p\rfloor\\
 \text{(ii)}&4\text{--}64&48&.203&.158&\lfloor.016p\rfloor\\
 \text{(iii)}&10\text{--}245&60&.21&.164&\lfloor.016p\rfloor
 \end{array}
 \qquad B=c_*p,\qquad s=B+\lfloor\alpha p\rfloor .
\]
Use the conditions \eqref{tube:Q} and \eqref{tube:H}, initially
with the narrower support
\[
                  |i|+|j|\leq B,\qquad |l+\alpha_1i+\alpha_2j|\leq B
\]
on $z^lt^iw^j$. This space is nonzero. The lower bound
\eqref{tube:dim} holds with these weights as the count on each
line in the $z$ direction uses only its length. After division by
$4p^3$ its lower bound is
\[
 \frac{4c_*^3-3(c_*+\alpha-1)^3-(c_*+\alpha+2)^3}{3}
       -2c_*-\frac{10^5c_*^2}{p},
\]
which exceeds $.417,57.76,8.75,9.67,47.51$ in the five rows,
respectively. In case \textup{(iv)} strengthen the two conditions
at $\xi^2=-1$ on the partner coefficient $J_t$ to include
\[
 \ord_\xi [t^iw^j]J_t\geq |j|+p+r_0,\qquad r_0=\lceil.23p\rceil .
\]
Relative to $|j|+\max(p,|i|)$ the extra conditions summed over
$i$ are at most $(p+r_0)^2-p^2$, by summing the increments
$2h+1$ for $p\leq h<p+r_0$. Counting both roots and $2B+1$
choices of $j$, the additional cost after division by $4p^3$
is at most $(30+1/p)((1.23+1/p)^2-1)$. The lower bound still
exceeds $42$.

The space is stable under $\mathcal G$. The variables $Z_i$
are unchanged by sign changes of $X$ and all change sign under
simultaneous inversion. For \eqref{tube:Q}, inversion reverses
the two directional signs and changes the sign of $H$ while
$Q,\mathcal C(z,z^{-1})$ are fixed. Changing the sign of $z$
negates all three of these Laurent polynomials. For
\eqref{tube:H}, simultaneous inversion acts on $Y$ by $(-,+,+)$
and on the $\delta_i$ by $(+,-,-)$. Thus the transformed
$J_i/\delta_i^p$ and the carry terms
$\mathcal C(X_i,Y_i-X_i)$ acquire the same signs $(-,+,+)$.
For a sign change in one coordinate, its $Y_i,\delta_i$ and carry
term all change sign. In every case the three order conditions
are preserved.

For an affine form let its order on a prime mean the minimum of
the orders of its four coefficients. Among nonzero forms in this
space choose one of minimal order $b_*$ on $V$. We may choose it
to be a simultaneous eigenvector $P$ of $\mathcal G$. Indeed the
four commuting involutions have projections $(1\pm\gamma)/2$.
If every component of the decomposition had order greater than
$b_*$ on $V$, their sum would also have larger order. For this
choice of $P$ its order on every retained factor is exactly $b_*$.

In case \textup{(iv)} the $t$-width of $F$ is $2q$ by the extreme
terms of $X$. Taking any nonzero coefficient of $P$ over $k(z,w)$
gives $2q b_*\leq2B$, hence $b_*\leq30p/q<.23p$.
In cases \textup{(i)}, \textup{(ii)} and \textup{(iv)} put
$P^\circ=P/F^{b_*}$.
In case \textup{(iii)} put
\begin{equation}\label{cover:division}
 b_0=\min_{\eta^g=1}\ord_{w=\eta t} P,\qquad
 a_*=(b_*-b_0)_+,\qquad
 P^\circ=P\,B_d^{a_*}/F^{b_*}.
\end{equation}
The coefficients of $P^\circ$ belong to $\mathcal R$, since $F$
has only simple factors there and $B_d$ vanishes on the deleted
diagonals. On each retained factor at least one coefficient of
$P^\circ$ is nonzero, by \eqref{cover:exactpole} and the choice
of $P$.

We show that $P^\circ$ has Laurent polynomial coefficients and
satisfies the original local conditions.
At a generic point of either divisor $H=0$, with the partners
free, the pole order of $F$ is $q_1$ in case \textup{(i)}, the
$(q_1,q_2)$-weighted degree of $f_0$ in case \textup{(ii)}, and
$q$ in case \textup{(iii)}. Indeed the leading terms of the
ancestors are nonconstant Laurent polynomials in independent partner
variables, by Lemma~\ref{edge:ancestorproperties} and the sign
changes. The pole order of $B_d$ is at most $gq'<q$ in case
\textup{(iii)}, with $a_*\leq b_*$. Thus division produces no
pole on $H=0$.

In case \textup{(iv)}, take $U$ centred as in the derivation of
\eqref{edge:adjacent}. Then $H^n F=Q^J U$ with $n=B_U$ and
$J=J_+=J_-$. Thus $F$ has pole order $n$ along $H=0$, since $U$
has no pure $z$ factor.
Its order at every centre and in every direction with both signs
nonzero is zero, by the central order $n$ of $U$ and the definition
of $J$.

At a root of $Q$ consider the directional orders of \eqref{orbit:S}
and also allow one of the two signs to be zero. A zero sign leaves
the corresponding partner free and of order zero. In a nonzero
direction the residue of the ancestor is a nonconstant polynomial
in $Qt_i^{\sigma_i}$ of degree $q_i$. In the zero direction it
vanishes, since then $X_0,Y_0,Q$ all specialize to zero.
Consequently in cases (i)--(iii) $F$ has order zero for all eight choices of
$(\sigma,\tau)\in\{-1,0,1\}^2\setminus\{(0,0)\}$.
For the directions with a zero sign we use $\xi\ne0$ in case
\textup{(i)} and $f_0(0,y),f_0(x,0)\ne0$ as polynomials in
case \textup{(ii)}. In case \textup{(iii)} the order of $B_d$
is nonnegative at all these directions. At each centre $Y=0$
the total order of $F$ is again zero, since the residues of
the ancestors are nonconstant polynomials in the independent
ratios $(t_i+t_i^{-1})/H$ on their respective sides.
The total order of $B_d$ there is nonnegative.

In case \textup{(iv)}, for $(\sigma,0)$ we have $C=0$ in the
residue field while $f(0),g(0)$ are not both zero. The degrees
$q,q'$ are distinct, so the residue of $F$ is nonzero.
For $(0,\tau)$, $X_0,Y_0,Q$ each vanish to order one.
The linear part of each exchange at the origin changes one sign,
so $X,Y$ also have order one. The ratio of their leading terms
is in $k(t)$, whereas $-g(C)/f(C)$ has nonconstant residue in the
independent second parameter. Thus $F$ has order exactly one.
The extra $r_0$ in the bound on $J_t$ pays for $b_*$ such orders.

Use the two matrices $L_{\sigma\tau}$ and $L_0$ of
Section~\ref{sec:orbit}. The division is by a common scalar on
the four coefficients. Thus the four entries of $L_{\sigma\tau}P^\circ$
have pole order at most zero in the direction $(\sigma,\tau)$,
$\sigma,\tau=\pm1$. In the directions $(0,\tau)$ the pole order of
$J_t^\circ$ is at most $-p$, and in the directions $(\sigma,0)$
the same holds for $J_w^\circ$. These last bounds for $P$ follow
from the second line of \eqref{tube:Q}.
To spell out the consequence, the coefficient of $t^iw^j$ in
$J_t^\circ$ has order at least
$\max(|i|+|j|,|j|+p)$ at each root of $Q$, and that in $J_w^\circ$
has order at least $\max(|i|+|j|,|i|+p)$. There is no cancellation
between distinct partner exponents because the remaining two
parameters are independent. For the signs matching $i,j$, the
first two entries of $L_{\sigma\tau}P^\circ$ now give the last
line of \eqref{tube:Q}. Each of the two partner coefficients has
order at least $p$ and at least $|i|+|j|$. It follows that the
coefficients of $R^\circ,J_z^\circ$ have order at least
$(|i|+|j|-p)_+$. Hence there are no remaining poles along $Q=0$,
and all the coefficients are Laurent polynomials.
At the eight centres the entries of $L_0P^\circ$ have orders at
least $s$ by the same scalar multiplication. This is equivalent
to \eqref{tube:H} as shown in Section~\ref{sec:orbit}.

\subsection{The cost of removing the diagonals}\label{cover:diagonalcost}
In case \textup{(iii)} we claim
\begin{equation}\label{cover:amount}
                         a_*\leq p-(s-B) .
\end{equation}
Choose a diagonal $w=\eta t$, $\eta^g=1$, attaining $b_0$.
Restrict $P/D^{b_0}$ to this diagonal and select a nonzero partner
coefficient $J$ there if possible. If both vanish, take the
coefficient of $Z_z$ when nonzero, and otherwise the constant
coefficient. In the one-partner ring we use $S$ of \eqref{orbit:S}
by adjoining an unused variable and giving $t$ weight $r/q$.
In this convention $S(Q)=S(H)=0$. By additivity and
Lemma~\ref{orbit:positive} every nonzero element of the one-partner
ring with $QH$ inverted has nonnegative $S$.

We have
\begin{equation}\label{cover:restriction}
                        S(J)\leq B-s+p+b_0 .
\end{equation}
Indeed $D$ has pole order zero at the two infinities for the equal
weights, and in the equal-sign directions at $Q=0$.
The coefficients of $P/D^{b_0}$ are Laurent polynomials, because
the factors of $D$ are prime to $QH$. Substitution of $w=\eta t$
preserves or lowers the pole orders for the equal signs, since
the new partner exponent of $t^iw^j$ is $i+j$. For a partner coefficient this gives
the bounds $B,0$ respectively. If both partner coefficients
vanish upon restriction, use the second or first entry of
$L_{\sigma\sigma}(P/D^{b_0})$ to obtain the bound zero at $Q=0$.
At each centre on the chosen diagonal, $D$ has order one.
The three coefficients of the logarithmic variables of $P$ have
orders at least $s-p$. If all three vanish upon restriction of
$P/D^{b_0}$, use the first entry of $L_0(P/D^{b_0})$, whose order
is at least $s-b_0$. Its restriction is precisely the constant
coefficient, since the $\delta_i$ are units there. This proves
\eqref{cover:restriction}.

On the other hand the entries of $P/D^{b_0}$ are multiples of
$(F/D)^{b_*}$ in $\mathcal R$, since the retained factors are
distinct from all factors of $D$. On restriction we obtain
\[
       (F/D)|_{w=\eta t}=(E_t C)(z,t)/g .
\]
This follows by differentiating numerator and denominator with
respect to $w$, using $C(z,\eta t)=C(z,t)$.
We show that the right side has $S$ equal to one.

By the calculation in Section~\ref{cover:adjform}, with monomial $R$,
$E_t C$ has nonzero leading form
$\pm q(R-R^{-1})$ of pole order zero.
At $Q=0$ the leading form of $E_t C$ is, up to sign, the derivative
of the degree $q$ residue polynomial with respect to $Qt^\sigma$
times $Qt^\sigma$, and is nonzero. At a centre put
$S_t=(t+t^{-1})/H$. Then $H E_tC/\delta_t$ is the derivative with
respect to $S_t$ at fixed $z$. Its residue is the derivative of
the degree $q$ residue polynomial, also nonzero since $q<p$.
Consequently $E_t C$ has a pole of order one at each centre and
$S(E_t C/g)=1$. Additivity yields
$b_*\leq S(J)\leq B-s+p+b_0$. Since $s-B<p$, this proves
\eqref{cover:amount}.

\subsection{Restoring the original weights}
For cases \textup{(i)}--\textup{(iii)} the two pole orders of $F$
at infinity with the weights $\alpha_i$ are zero by the leading
forms just computed. In cases \textup{(ii)} and \textup{(iii)}
the two leading forms involve independent parameters, so the
defining relation remains nonzero. In case \textup{(iv)} the
two orders are $e$ at the actual weights, by $F=Q^J U/H^n$
and \eqref{edge:widths}, with $U$ centred. Thus the pole orders
of every coefficient of $P^\circ$ are at most $B$ in the three
cases without diagonal factors and at most
\[
 B'=B+(g/q)a_*\leq B+.158p+.2
\]
in case \textup{(iii)}, since $g/q=2/n\leq1/5$.
In all cases the $z$-width of a nonzero coefficient at $t^iw^j$
is at most $2(B+.158p+.2)$. Its order at each of the two roots
of $Q$ is at least $(|i|+|j|-p)_+$. Comparing the sum of these
orders with its width gives $|i|+|j|<(c_*+2)p$.

In case \textup{(i)} reverting to $A_i$ costs at most
$25p/D_*^2<.001p$ at infinity. In case \textup{(ii)} the cost is
at most $48p\cdot.00382<.184p$ for $B_U\geq65$ and
$50p\cdot.00105<.158p$ for $4\leq B_U\leq64$ by
\eqref{orbit:bands} and \eqref{cover:weights}.
In case \textup{(iii)} the total increase over $B$, divided by $p$,
is bounded above by
\[
 .158+.2/p+62e/(n-2)
 <.158+.2/p+62\max\{.00056/8,.00105/31,.00382/63\}<.164 ,
\]
using $10\leq n\leq32$, $33\leq n\leq64$ and $65\leq n\leq245$,
respectively. In case \textup{(iv)} no change is needed.
Together with \eqref{tube:Q} and \eqref{tube:H}, this puts $P^\circ$
in the required space of \eqref{tube:probes}. The enlarged support
was prescribed before choosing the valuation.

\subsection{Propagation of the normal relation}
Suppose \eqref{cover:tangent} fails on the chosen $V$. Put
$\nabla_E=(E_z,E_t,E_w)$ and denote the operation of raising each
entry of a vector to the $p$th power by $[p]$. Since $F$ has order
one on $V$, there is $U_0\in k(V)$ such that
\begin{equation}\label{cover:normal}
 (J_z^\circ,J_t^\circ,J_w^\circ)=U_0(\nabla_E F)^{[p]} .
\end{equation}
The equality allows $U_0=0$. Indeed $F/V$ is a unit at the
generic point of $V$, so $\nabla_E F=(F/V)\nabla_E V$ there.

We use \eqref{cover:normal} on every retained factor $V'$.
Choose a transformation in $\mathcal G$ sending $V$ to $V'$ up
to a Laurent unit. The original form $P$ is an eigenvector.
The transformed denominator and $F^{b_*}$ have the same order
$b_*$ along $V'$. When $B_d$ occurs, both the transformed
compensating factor and $B_d$ are units at the generic point of
$V'$ by \eqref{cover:exactpole}. Thus the two vectors of logarithmic
coefficients after division differ there by a common nonzero factor,
including a possible common sign from inversion. The chain rule for
the three $E_i$ gives the same common sign convention on the
gradients. A Laurent unit multiplying a prime multiplies its
gradient by that unit upon restriction to the prime. This proves
\eqref{cover:normal} for $V'$ with its own scalar. At least one of
the four coefficients is still nonzero on $V'$. Both statements
persist upon passing to the lifted curves. This propagation is what
allows the use of the total counts in \eqref{cover:ratios}.

\subsection{One partner}
Assume case \textup{(i)} with $V$ involving $t$.
Work on the curve for $V$ over $k$, retaining $w$ as a separate
variable. We first identify a unit among the transformed components
of $dC_1$ at each branch. On the surface of tripled coordinates
the differential of $C_1$ is nowhere zero along $C_1=\xi$.
Indeed in the coordinates of \eqref{cover:conic} the two partial
derivatives with respect to $X_*,Y_*$ of
$X_*^2+Y_*^2+\xi^2-\xi X_*Y_*$ cannot vanish together. Otherwise
$\xi^2\ne4$ would give $X_*=Y_*=0$, contradicting $\xi\ne0$.

At finite points with $QH\ne0$, the transformation to $(z,t)$
is unramified by the inverse formulas following \eqref{cover:conic}.
Thus $E_zC_1,E_tC_1$ are regular there and at least one is a unit.
At a pole of $Q$, \eqref{cover:infinity} and the leading form
$R+R^{-1}$ give a unit $E_tC_1$, since $R+R^{-1}$ takes the
residue value $\xi\ne\pm2$. At $Q=0$ use
$\kappa=Qt^\sigma$ for the sign giving a unit. In the expression
\[
 X_0=(\kappa+Q^2/\kappa)/H
\]
the derivative with respect to $\kappa$ at fixed $z$ is a unit.
Also $\partial_z Q$ and $2Y_0-QX_0$ are units at this point.
Consequently $(z,\kappa)$ give regular local parameters, and
the two logarithmic coefficients
\[
            E_z C_1-\sigma(H/Q) E_t C_1,\qquad \sigma E_t C_1
\]
are regular, with at least one a unit. Their $p$th powers agree
up to sign with the corresponding components of $L_{\sigma\tau}$
applied to the normal in \eqref{cover:normal}, for either sign
$\tau$ of the free partner.

At $H=0$ we have $(Y_0\mp X_0)^2=-4$ for $Q=\pm2$, so
$2Y_0-QX_0$ remains a unit. On the surface in tripled coordinates,
$Q\,dQ$ and $dS_t$, $S_t=X_0/Q$, form a basis of differentials.
On pulling back, $Q\,dQ=H\,dH$ and $S_t=(t+t^{-1})/H$.
The two coefficients of $dC_1$ in this basis are
\begin{equation}\label{cover:physical}
 H^{-2}\left(\frac{H E_z C_1}{Q}
        +\frac{(t+t^{-1}) E_t C_1}{\delta_t}\right),\qquad
              \frac{H E_t C_1}{\delta_t}.
\end{equation}
This follows by using $dH=Q\,d\log z$ and
$d(t+t^{-1})=\delta_t\,d\log t$. The coefficients are regular
and at least one is a unit, since the basis was chosen on the
surface before the ramified substitution. Their $p$th powers
are precisely the two corresponding entries for the normal under
$L_0$.

Suppose first $U_0\ne0$. Since $E_t C_1$ is nonzero in the curve
field and independent of $w$, we can write $U_0=\sum_j u_jw^j$
as a Laurent polynomial in $w$ over that field. Choose
$|j_*|=M=\max\{|j|:u_j\ne0\}$. At finite $QH\ne0$ the coefficient
$u_{j_*}$ has no pole by the unit calculation. At a pole of $Q$ we
use $J_t^\circ$ and \eqref{cover:infinity} to obtain
\[
                -\ord_\nu u_{j_*}\leq
                  (B-\epsilon_\nu A_2 j_*)e_\nu .
\]
The sum of the terms involving $\epsilon_\nu$ is zero by
\eqref{cover:degree} for $z$. At $Q=0$, $J_w^\circ$ vanishes on
the curve, so the unit component given by $L_{\sigma\tau}$ is
independent of $\tau$ after removal of the factor $U_0$.
Use the bounds for both signs of $\tau$ and compare coefficients
of $w^{j_*}$. This gives
\[
                    \ord_\nu u_{j_*}\geq M\ord_\nu Q .
\]

At a zero of $H$ choose the entry of $L_0P^\circ$ corresponding
to a unit in \eqref{cover:physical}. On the curve it is $U_0$
times the $p$th power of this unit, which is independent of $w$.
At either $w_0^2=-1$, the coefficient of $(w-w_0)^i$ in that entry
has order at least $(s-i)\ord_\nu H$. Indeed after multiplication
by $H^{2p}$ the entry is regular of order at least $s+2p$ at the
centre. On the branch both $z,t$ approach their respective centre
values to order at least $\ord_\nu H$. Taking the coefficient in $w$
and dividing back by $H^{2p}$ gives the claim.
The bound is unchanged on multiplying by $w^M$.
The first $M+1$ series coefficients at the two values of $w_0$
determine every coefficient of a polynomial of degree at most $2M$.
The kernel is zero by the two orders of vanishing, and the recovery
is linear over $k$. This argument uses series coefficients even
when $M\geq p$. We conclude
\[
                 \ord_\nu u_{j_*}\geq(s-M)\ord_\nu H .
\]
When $U_0=0$, all three logarithmic coefficients vanish on the
curve. Its remaining nonzero coefficient $R^\circ$ is the first
entry of both transformed columns after restriction. Applying the
same estimates to an outermost coefficient of $R^\circ$ in $w$
gives the same bounds, without the unit factors.

In either case a nonzero function on the component of degree $N$
over $Q$ has sum of orders at least
\[
                    N(-B+M+s-M)=N(s-B)>0,
\]
contrary to \eqref{cover:degree}. This proves \eqref{cover:tangent}
in case \textup{(i)}.

\subsection{Two partners with fixed fractions}
Work on every retained curve of \eqref{cover:lifts}. In case
\textup{(ii)} put $\widehat P=P^\circ$, $\widehat U=U_0$ on
that curve. In case \textup{(iii)} put
\[
           \widehat P=P^\circ/B_d^{a_*},\qquad
           \widehat U=U_0/B_d^{a_*}.
\]
These are rational functions on the components, used only in
the count of orders. In particular $\widehat P$ here denotes
the column of the four rational coefficients.
By \eqref{cover:exactpole}, division by $B_d^{a_*}$ restores a
pole bound of $Be_\nu$ for each entry at every pole of $Q$.
At $Q=0,\pm2$ the orders are unchanged since $B_d$ is a unit.

We describe the possible poles on $QH\ne0$ in case \textup{(iii)}.
In $\mathcal R$ the column
\begin{equation}\label{cover:regular}
            \frac{P/D^{b_*-a_*}}{(F/D)^{b_*}}
\end{equation}
is regular, since $b_*-a_*\leq b_0$ and all the retained factors
divide the four coefficients to order at least $b_*$. Upon
restriction its value equals $D^{a_*}\widehat P$. Thus in the
open set the only possible poles of $\widehat P$ lie on the removed
diagonals.

On this open set the two systems of coordinates
$(Q,t_i)$ and $(c_i,u_i)$ are related by an invertible local
change on the surface for partner $i$, after the unramified choices
of $z$ and $\lambda_i$. Indeed the exchanges have polynomial
inverses, and the initial and final parameters have the inverse
formulas given in \eqref{cover:conic} and thereafter.
The inverse Jacobian formula shows that
\begin{equation}\label{cover:jacobian}
  \left.\frac{\partial C_i}{\partial t_i}\right|_{Q}
       =\text{a unit times }
             \left.\frac{\partial M_{c_i}}{\partial u_i}\right|_{c_i}
\end{equation}
locally. In particular this derivative vanishes only at a critical
point of the corresponding reduced trace map, since $u_i$ is a
unit and $p\nmid g_i$.

In case \textup{(iii)} the intersection of a retained branch with
$D=0$ must lie over a critical value. At a noncritical preimage
the local inverse of $R_c$ would give $y_1=y_2$ identically.
At a critical value, after identifying the signs of the two
partners, take the same local parameters on the two copies of
the curve so that $Q-Q_*=v_i^2$. The removed branch is $v_1=v_2$
and the retained branch is $v_1=-v_2$. As $dQ/du_i=0$ at the
point and the change of coordinates is invertible, the derivative
of $t_i$ with respect to $u_i$ at fixed $c_i$ is nonzero.
Consequently $t-w$ has order one on the retained branch after
the sign adjustment. Since $p\nmid g$, $D$ has order one there.
Equation \eqref{cover:regular} proves that the extra pole order
of $\widehat P$ is at most $a_*$ at these branches and zero
elsewhere on the open set. In case \textup{(ii)} there is no
extra pole.

On a component with $\widehat U\ne0$ the two partner coefficients
of $\widehat P$ are
\[
        \widehat U\,(\lambda_i' E_{t_i} C_i)^p,\qquad i=1,2,
\]
where $\lambda_i'$ are the nonzero partial derivatives of the
ancestor relation at its generic point, hence constants in $K$.
For case \textup{(iii)} these constants are $1,-1$.
We bound the orders of $\widehat U$ at each type of branch.

\begin{enumerate}[label=\textup{(\arabic*)}]
\item At a pole of $Q$ each $E_{t_i}C_i$ is a unit. Indeed
the leading form $R+R^{-1}$ has value $c_i$, and
$c_i\notin\{2,-2\}$. Therefore
$\ord_\nu\widehat U\geq-Be_\nu$.
\item At a zero of $Q$, each $E_{t_i}C_i$ is a unit by the
degree $q_i$ residue polynomial in $Qt_i^{\sigma_i}$. Its
derivative is nonzero at any point where the value is
transcendental over $k$, since the polynomial has coefficients
in $k$ and $q_i<p$. The partner entries of $L_{\sigma_1\sigma_2}$
give $\ord_\nu\widehat U\geq0$.
\item At $H=0$, the derivative
$H E_{t_i}C_i/\delta_{t_i}$ with respect to
$(t_i+t_i^{-1})/H$ is a unit by the same argument applied to
the residue polynomial at a centre. The partner entries of
$L_0$ have order at least $s\ord_\nu H$ on the branch since
all three coordinates approach the centre to order at least
$\ord_\nu H$. Hence $\ord_\nu\widehat U\geq s\ord_\nu H$.
\item At the other finite points, if either derivative in
\eqref{cover:jacobian} is a unit, there is no pole. When both
vanish, each has order one on each branch of $v_1^2=v_2^2$
by Lemma~\ref{cover:critical}. The pole of $\widehat U$ has order
at most $p$ in case \textup{(ii)} and $p+a_*$ in case
\textup{(iii)} by \eqref{cover:regular}.
\end{enumerate}

On a component with $\widehat U=0$, the three logarithmic
coefficients vanish and the constant coefficient of $\widehat P$
is nonzero. At the two finite boundary types the first component
of the transformed column is exactly this coefficient after
restriction. It has the same lower bounds on orders, with no
loss from the derivatives at ordinary points. Thus on every
retained component we have a nonzero rational function to which
\eqref{cover:degree} applies. Summing, we get
\[
 \begin{array}{ll}
  0\geq N(s-B)-Jp&\text{in case \textup{(ii)}},\\
  0\geq N(s-B)-J(p+a_*)&\text{in case \textup{(iii)}} .
 \end{array}
\]
In case \textup{(ii)} the first inequality is impossible if $J=0$.
If $J>0$ we proved $\max(n_1,n_2)\geq10$ by the equality of the
two degrees of the critical relation and the short approximation
argument. Now \eqref{cover:ratios} gives
$\max(n_1,n_2)(s-B)\leq2p$, again impossible as $s-B>p/5$.
In case \textup{(iii)} the second inequality gives
$(n-1)(s-B)\leq p+a_*\leq2p-(s-B)$ by \eqref{cover:amount}.
This contradicts $n\geq10$ and $s-B=\lfloor.21p\rfloor>p/5$.

\subsection{The adjacent case}
Apply $E_t,E_w$ to \eqref{edge:adjacent} in the ambient Laurent
ring before restricting to the curves of \eqref{cover:ratio} with
second ancestor $C=c$. This gives
\[
 E_w F=Y(\lambda f'(c)+g'(c))E_w C,\qquad
 E_t F=f(c)Y E_t(X/Y).
\]
Here $\lambda f'(c)+g'(c)=-f(c)\lambda'(c)\ne0$.
On components with $U_0\ne0$ in \eqref{cover:normal} count the
orders of $U_0$. At every pole of $Q$ the factor $E_w C$ is a
unit as before and $Y$ has a pole. All four coefficients of
$P^\circ$ have pole bounds $B$ at weights $A_1,A_2$ and
$|i|+|j|\leq32p$. A pole above the first slope $\beta_\nu$ thus
costs at most
\[
 e_\nu\big(B+32p(|\beta_\nu-A_1|+|\alpha-A_2|)\big),
 \qquad \alpha=r_2/q_2,
\]
where $e_\nu$ now refers to the branch on the lift. By
\eqref{cover:average}, summing these bounds over all poles
on all components gives at most $N(B+32p(e/q+e))$,
since some positive power of $C$ occurs in \eqref{edge:adjacent}.

At finite $Q$, $u$ is a unit since both ends are poles. Thus
$X,Y,Z$ and the inverse coordinates $X_0,Y_0$ are regular.
When $Q\ne0$ the value of $Y$ is a unit, by
\eqref{cover:ratio} and the inverse exchanges. At $H=0$ both
partners therefore approach a centre to order at least $\ord_\nu H$.
The unit $HE_w C/\delta_w$ gives
$\ord_\nu U_0\geq s\ord_\nu H$ by the partner entry of $L_0$.
At finite $QH\ne0$ a pole is possible only at a shared critical
point. The two simple derivatives on the branches of
$v_1^2=v_2^2$ cost at most $p$ per branch, as in the preceding
count. At a zero of $Q$, $w$ is extreme and $E_w C$ is a unit.
The equation $t+t^{-1}=HX_0/Q$ gives
$|\ord_\nu t|\leq\ord_\nu Q$. The coefficient orders of
$J_w^\circ$ are at least $|i|+|j|$ above both roots of $Q$,
so $\ord_\nu U_0\geq-p\ord_\nu Y$. On the first line $Y$ has
exactly two simple zeros by \eqref{cover:ratio}. The total cost
is at most $2\cdot4q_2p=Np/q$.

On components with $U_0=0$ use the nonzero constant coefficient.
At infinity the same support bounds hold, at $H=0$ use the first
entry of $L_0$, and on the open set there is no pole. At $Q=0$
write $-\ord_\nu t=\sigma a\ord_\nu Q$ with $0\leq a\leq1$
and $-\ord_\nu w=\tau\ord_\nu Q$. For $\sigma i\geq0$ the
$t^iw^j$ coefficient of the first entry of $L_{\sigma\tau}P^\circ$
has order at least $\sigma i+\tau j\geq a\sigma i+\tau j$
at the corresponding root of $Q$. For $\sigma i<0$ the opposite
choice of $\sigma$ gives at least $|i|+\tau j$.
The difference between these first entries is a constant multiple
of $Q^{-p}\mathcal C(z,z^{-1})J_t^\circ$, whose coefficient
has order at least $|j|$ by the restored condition.
Both bounds suffice. The first entry on restriction is the
constant coefficient, so it has no pole there.

Apply \eqref{cover:degree} to the chosen nonzero functions and
sum. Using \eqref{cover:shared}, $q\geq131$ and $e<.00382$, we find
\[
 0\geq N\big(s-B-32p(e/q+e)-3p/q\big)
 >Np\big(.16-1/p-32(1+2/131)\cdot.00382-3/131\big)>0 .
\]
This excludes \eqref{cover:normal} also in case \textup{(iv)}.

This proves \eqref{cover:tangent} on the original component.
If the sign of $w$ was changed, the inverse sign substitution
preserves the test space and the inequality by the logarithmic
chain rule. The form $P^\circ$ is over $k$, so \eqref{tube:W}
applies to all its indicated translation coefficients at the
original root. This concludes the proof of
Proposition~\ref{cover:result}.

\section{Tangential elimination at the chosen valuation}\label{sec:transfer}

We pass from the component in Proposition~\ref{orbit:main} to the
two alternatives of Proposition~\ref{strategy:main}. We first control the values of the
ancestors at the original normalized coordinates. These estimates
also exclude the exceptional fibres of the one-variable covers.

\subsection{The first coordinates and the exceptional values}

Assume the conclusion of Proposition~\ref{tube:dichotomy} in the
case where \eqref{tube:II} fails. We retain the valuation, the root
and the point $x=(x_z,x_t,x_w)$ of \eqref{orbit:point} throughout this
section. Write $k=\overline{\F}_p$ and let $\ell$ be the logarithm of
the non-Archimedean absolute value, trivial on $k^\times$.
Write $t_1=t,\ t_2=w$, $Q=z+z^{-1}$, $H=z-z^{-1}$ and
$E_i=X_i\partial_{X_i}$ for $X=(z,t,w)$. In particular
\[
 Q(x)=3m_0,\qquad m_0=y_{m,0},\qquad
 x_{t_i}=\frac{y_{j_i,0}x_z-y_{j'_i,0}}{m_0},
 \qquad M_\nu=\ell(m_0)=\ell(H(x))=|\ell(x_z)|.
\]
The normalized first coordinates $y_{l,0}$ are those in
Section~\ref{sec:tube}. We write $y_0$ for the tuple of the original
five such coordinates, and $Z_0=y_{Z,0}$. By
\eqref{tube:quotient}, $r_T>0$, $f>F_0-1$ and $\mu\geq0$,
\begin{equation}\label{transfer:floor}
 \ell(Z_0)>(\lfloor f+\mu\rfloor-F_0-1)r_T\geq-2r_T.
\end{equation}
In particular $Z_0\ne0$. By Lemma~\ref{tube:bounds},
$\ell(Z_0-\Pi(y_0))\leq-R<-2r_T$. Thus
$\ell(\Pi(y_0))=\ell(Z_0)$.

If the second alternative of Proposition~\ref{orbit:main} occurs,
fix $V$ and its orbit product $U$ as in \eqref{orbit:conclusion}.
We write $d=\deg V$. Since the widths of a product in each
variable add, we have
\begin{equation}\label{transfer:smallV}
 1\leq d<3400,\qquad
 \max(\deg_t V,\deg_w V)\leq490,\qquad
 \ell(V(x))<-g_0dh.
\end{equation}
Here $g_0=5\cdot 2^{35}/(4\cdot3408)>12450000$ and the two
partner widths are at most twice the radius $245$.
\begin{lem}\label{transfer:diagonal}
For either sign, $\ell(x_t\pm x_w)\geq-2^{20}h$. In particular
neither diagonal $t=\pm w$ is a component of $U$.
\end{lem}
\begin{proof}
With $\Delta_\pm$ and $D_e$ as in \eqref{tube:factors}, we have
\[
 (x_t\pm x_w)
 \frac{(y_{a,0}\pm y_{u,0})x_z^{-1}-(y_{b,0}\pm y_{v,0})}{m_0}
   =\frac{\Delta_\pm(y_0)}{m_0^2}.
\]
Each $\ell(y_{l,0})$ is at most $M_0$ for the original five
coordinates. The second factor on the left has logarithm at most
$M_0$, since $|\ell(x_z)|=M_\nu$. On the right we use
$\ell(D_e(y_0))=8M_0-\sigma_e$.
The complementary factor of $\Delta_\pm$ in $D_e$ has degree at
most five, so $\ell(\Delta_\pm(y_0))\geq 3M_0-\sigma_e$.
Consequently $\ell(x_t\pm x_w)\geq-\sigma_e$ by $M_\nu\leq M_0$,
and \eqref{tube:rates} gives the claim. The pair of diagonals is
stable under all the generators of $\mathcal G$.
If $U$ contained one of them, $V$ itself would define a diagonal,
contradicting \eqref{transfer:smallV}.
\end{proof}

For a fraction $r'/q$ selected in either row of \eqref{tube:selection}
on side $i$, let $C_{r'/q}(z,t_i)$ denote the ancestor in tripled
coordinates. It is obtained by descent from
\begin{equation}\label{transfer:XYZ}
 X'=\frac{Q(t_i+t_i^{-1})}{H},\qquad
 Y'=\frac{Q(t_i/z+z/t_i)}{H},\qquad Q .
\end{equation}
Let $C^{\rm orig}_{r'/q}$ be the same descent polynomial evaluated
on $(3y_{j_i,0},3y_{j'_i,0},3m_0)$. We need estimates both at $x$
and at the original normalized coordinates.

\begin{lem}\label{transfer:ancestors}
For each of the selected fractions, the two values
$C_{r'/q}(x_z,x_{t_i})$ and $C^{\rm orig}_{r'/q}$ have logarithm
less than $h$. If $\theta_i=r'/q$, their logarithms are at most zero.
\end{lem}
\begin{proof}
We first compare \eqref{transfer:XYZ} at $x$ with the original
coordinates. Put $s=x_{t_i}$ and
$V_i=1-f_{j_i}(y_0)/m_0^2$ with $f_{j_i}$ as in
\eqref{tube:factors}. Substitution of
$s^{-1}=(y_{j'_i,0}-y_{j_i,0}/x_z)/(m_0V_i)$ gives
\[
 X'(x)-3y_{j_i,0}=\frac{Q(x)(1-V_i)}{H(x)s},\qquad
 Y'(x)-3y_{j'_i,0}=\frac{Q(x)x_z(1-V_i)}{H(x)s}.
\]
By Lemma~\ref{tube:bounds} and \eqref{tube:slopes}, both differences
have logarithm at most $-R+10h$. Each coordinate on either side
has logarithm at most $8h$. Subtracting the products one factor
at a time shows that the error in a polynomial of degree $n'$ with
coefficients in $k$ has logarithm at most
\begin{equation}\label{transfer:substitution}
                  -R+(10+8n')h.
\end{equation}

For the two signs of $\ell(x_z)$ take the monomial Gauss valuation
on $k(z,t_i)$ with logarithmic weights
$\ell(x_z)$ and $(r'/q)\ell(x_z)$. If $r'>0$, the three expressions
in \eqref{transfer:XYZ} have logarithms $r'M_\nu/q$,
$(q-r')M_\nu/q$ and $M_\nu$. They satisfy
$(X')^2+(Y')^2+Q^2=X'Y'Q$. At any step with retained coordinates
$X_1,X_2$ and largest coordinate $X_3$ the new root is
$(X_1^2+X_2^2)/X_3$. When the two retained logarithms are unequal,
the new logarithm is the absolute value of their difference, since
the logarithm of $X_3$ is their sum. At the last step the two
retained logarithms are equal, so the new one is at most zero.
When $r'=0$, the same bound follows directly from $C_{0/1}=X'$.

The polynomial $H^q C_{r'/q}$ is Laurent by
Lemma~\ref{descent:integer}. Its $t_i$ exponents have absolute
value at most $q$ and its $z$ exponents have absolute value at
most $4q$, by \eqref{transfer:XYZ}. Each of its monomials has
Gauss logarithm at most $q M_\nu$. Returning to the actual value
of $t_i$ and using $\ell(H(x))=M_\nu$ gives
\[
 \ell(C_{r'/q}(x_z,x_{t_i}))
       \leq q M_\nu|\theta_i-r'/q|<h .
\]
Indeed the errors in \eqref{tube:selection} and \eqref{orbit:point}
sum to less than $.9/D_*^2$ for the first selection and less than
$1.45/D_*^2$ for the second. In particular $qM_\nu(1.45/D_*^2)\leq 1.45h/D_*<h$.
For an exact slope the right side before
the strict inequality is zero. The error in
\eqref{transfer:substitution} with $n'=q\leq D_*$ has negative
logarithm, proving the corresponding assertions for the original
coordinates.
\end{proof}

\begin{lem}\label{transfer:exception}
Suppose $V$ depends on the partner $t_i$ and divides
$C_{r'/q}(z,t_i)-\xi$ in the Laurent ring with $QH$ inverted,
where $\xi\in k$ and $r'/q$ is the second selection on side $i$.
Then $\mathcal E_q(\xi)\ne0$.
\end{lem}
\begin{proof}
In $\Pi(y_0)$ all factors other than the chosen exceptional factor
have combined logarithm at most $(16+2\cdot1024+3)h$ by
Lemma~\ref{transfer:ancestors}. Since
$\ell(\Pi(y_0))=\ell(Z_0)>-2r_T$, the logarithm of the chosen
factor exceeds $-2^{14}h$. The error
\eqref{transfer:substitution} with $n'=q(2q+3)$ is smaller in
logarithm than $-2^{14}h$, since
$R/h\geq39\cdot2^{35}/64>10+8\max(D_*,1024(2\cdot1024+3))+2^{14}$
and $r_T\leq h$. Writing $C=C_{r'/q}$, we obtain
\[
                    \ell(\mathcal E_q(C(x)))>-2^{14}h .
\]
If $\mathcal E_q(\xi)=0$, the quotient
$\mathcal E_q(T)/(T-\xi)\in k[T]$ has degree at most $2q+2$.
Its value at $C(x)$ has logarithm at most $(2q+2)h$.
It follows that $\ell(C(x)-\xi)>-2^{15}h$.

On the other hand $V$ divides $H^q(C-\xi)$ in the Laurent ring
itself, since $V$ involves $t_i$ and is prime to $QH$. The
exponents of this Laurent polynomial have absolute values at most
$4q$ in $z$ and $q$ in $t_i$. The minimum and maximum exponents
in each variable add in a product, so the exponents in its quotient
by $V$ have absolute values at most $4q+d$. The quotient is
independent of the other partner. Thus by
\eqref{transfer:smallV},
\[
 \ell\big(H(x)^q(C(x)-\xi)\big)
   \leq (-g_0d+6(4q+d))h<-2^{15}h .
\]
This contradicts the lower bound just obtained since
$\ell(H(x))>0$.
\end{proof}

\subsection{The two alternatives for the original triples}

\begin{prop}\label{transfer:conclusion}
Under the hypotheses of Proposition~\ref{tube:dichotomy}, failure
of \eqref{tube:II} implies the conclusion of
Proposition~\ref{strategy:main}.
\end{prop}
\begin{proof}
Take the common root and valuation from
Proposition~\ref{tube:dichotomy}. We may suppose that
\eqref{strategy:short} fails, since otherwise (i) holds.
Suppose first that the two slopes do not both have rational
representations with denominators at most $D_*$. Choose the factor
$V$ in Proposition~\ref{orbit:main} for which
Lemma~\ref{orbit:normal} holds.
Lemma~\ref{transfer:diagonal} excludes both diagonals.
Apply Proposition~\ref{edge:result}.
In the one-partner case the corresponding fraction is the second
selection on that side, so Lemma~\ref{transfer:exception} applies.

In each case, including the one-partner case,
Proposition~\ref{cover:result} supplies a test
form whose three linear coefficients on $V$ are outside the line
spanned by $((E_zV)^p,(E_tV)^p,(E_wV)^p)$ over $k(V)$.
The form belongs to one of the five spaces at the original
weights. Lemma~\ref{orbit:normal} puts all three coefficients,
as a vector, on this line. Indeed, it suffices to apply the lemma
to the character components of the form and add, since the
line is a vector subspace. This contradiction leaves only the
case of two rational slopes with denominators at most $D_*$.

By \eqref{orbit:point} these two slopes are the first selections in
\eqref{tube:selection}. Every second selection on the same side
agrees with the first one. Thus by Lemma~\ref{transfer:ancestors}
each selected ancestor at the original normalized coordinates has
logarithm at most zero. The same holds for its image under
$\mathcal E_q$, since this polynomial has coefficients of absolute
value at most one. Taking their product as in
\eqref{strategy:product} gives $\ell(Z_0)=\ell(\Pi(y_0))\leq0$.
Together with \eqref{transfer:floor} and \eqref{tube:ar}, this gives
alternative (ii) with $r=r_T$.
\end{proof}

\section{The common valuation from the rank comparison}\label{sec:synthesis}

\begin{proof}[Proof of Proposition~\ref{strategy:main}]
Fix the two triples and use the first row in Section~\ref{sec:strategy}.
We describe the choices in the order in which the two comparisons
require them.

\emph{Arithmetic data.}
First make the selections \eqref{strategy:select} and form the
polynomial $\Pi$ giving the positive integer $Z$ in
\eqref{strategy:product}. Fix $M_*=-M_x(\mathbf x)$ as in
Section~\ref{sec:graph}. With $J=2^{-3963}L$, we have
$\log_2J>5023$, $2^XJ=64L$ and $\log M_*\leq26L$.
Choose $W$ and $t_{\rm ar}$ as in \eqref{chain:moduli} and
\eqref{tube:ar}. Thus $\log_{t_{\rm ar}}m=f\in(F_0-1,F_0-.99)$
and \eqref{chain:gcd} holds. Form the quotient and remainder.
This determines all the rational coordinates of the eighteen
original blocks. Adjoin the two blocks of the independent
incidence row. The denominator filtration uses the original
eighteen blocks, with the same exponent on both blocks of each
full row. The additional two have denominator weight zero.

For a width $s_i=zh_i$ with a dilation $z$ of
Section~\ref{sec:law}, the smallest possible main width is at
least $(5/6)^{46}\cdot.69\cdot2^{-149}>2^{-353}$.
The distinguished width is at most $2^{-62}$. For the original
blocks the displayed row weights and the integer division in
Section~\ref{sec:tube} give $0\leq c_i\leq B$ and
$|N_i|\leq t_{\rm ar}^{c_i}$ except at the distinguished block.
There $N_\circ=t_{\rm ar}^B+M_*\leq e^Jt_{\rm ar}^B$
by \eqref{chain:gcd}. For $e_i=54,56,111,134,149,62$ in the
respective width classes, $s_ic_i\leq2^{61-e_i}\leq2^7$.
The only original width with $e_i=0$ has $c_i=1$.
This verifies \eqref{chain:input}.

\emph{Simultaneous choices.}
Use one tuple of independent uniform pairs modulo $3^{512}$
and one independent noise tuple for the maps of
Section~\ref{sec:law}. Include the true centres, every grid of
Section~\ref{sec:graph} with its intermediate centres, and every
candidate dilation. At an arithmetic grid point $u'/q$ use
$(qX_i+u'V_i,V_i)$ on the original pair. In the residue model
the first coordinate may be divided by $q$ and the true centre
subtracted. The primes exclude the divisors of the nonzero
determinants, denominators and true factors in the construction.

Restrict to stages $(n,\mathfrak P)$ of Section~\ref{sec:digit}
for which $n!$ meets the bounds of Sections~\ref{sec:law} and~\ref{sec:pair}
and clears all fixed denominators, including those for the subdivision.
Require $p>(256P)^{280}n!$ and the finite exclusions just specified.
For each sufficiently large $n$ these conditions exclude only finitely
many rational primes, so the retained stages belong to the ultrafilter. Fix the tests of Section~\ref{sec:tube}
before choosing $\alpha$. In particular all the levels of
\eqref{orbit:bands} and all five auxiliary spaces use the same
choices of rows. The first dependence \eqref{tube:I} follows
from Proposition~\ref{tube:dichotomy}.

\emph{The lower bound.}
Suppose \eqref{tube:II} holds on a set of stages in the
ultrafilter. Intersect this set with the one giving the dilation
and corner class of Section~\ref{sec:law}. At each such stage we
have finitely many tests and monic relations. Increase $\alpha$
to absorb the ordinary power losses of Section~\ref{sec:polar}
simultaneously and use $\Delta=p^\alpha n!/P$. All relative
endpoints and all phase and time choices in the sampling argument
are unchanged. The movement uses $P'=256P$ and
$\Delta'=\Delta/256$, so that the spectral scale
$\sigma=P\Delta$ is unchanged as well.

Use the two representations of Section~\ref{sec:polar} with the
same ordered pairing at a given corner and grade. The polynomial
of \eqref{polar:top} has nonzero value at $\pi$ and satisfies
\eqref{polar:target}. Its nonvanishing is used only after adding
the two terms. The annihilation of the two branches of the
second intersection gives \eqref{pair:conclusion}, with
$D=K_2(t_j-\epsilon)$. Indeed the group averages have speed one
and every normalized nonnegative weighted bound uses its own
positive speed, as in Section~\ref{sec:cut}. Thus the displaced
step is contained in the space annihilated by the polynomial.
At a fixed $t_j$, adjoining the corner spaces successively
increases the dimension modulo that step by at least
$\sum_{A\in\mathcal A_j}\operatorname{rk}(U_A\bmod H_A)$. Since
$8a_0+4a_0<\epsilon$, integration on $[t_j-8a_0,t_j]$
and Corollary~\ref{law:lower} give
\[
 \mathscr R=R(\mathcal T,K_2+4a_0)
 \ \geq\ 8a_0\cdot 3\cdot 2^{11-1868}
 =\frac{3}{16P\,2^{1868}} .
\]
Only the means of $\mathcal T$ and its meet with $K_2+4a_0$
enter this inequality. They transfer to the arithmetic cone by
the common maps of Section~\ref{sec:law}. At the same stages
Section~\ref{sec:graph} gives the exact inclusions
\[
 \mathcal T\leq\Gamma_0,\qquad \mathcal T\wedge K_1\leq Y_1 .
\]
These pass to the same cone since each inclusion is equality
with a meet. The second uses the full first intersection.

\emph{The upper bound.}
The two expanded grid trees together have fewer than $2^{2000}$
leaves. The nonzero coefficients of their grid lines have
logarithmic absolute values below $P^7$, by
Section~\ref{sec:graph}. At $W=2^{33}$ we have $P^7<W^{125+3}$,
so Proposition~\ref{ordinary:height} applies at scale $2^{2016}J$.
The four bounds for $\log_2 J$ in Section~\ref{digit:applications}
are $5000,4170,5019,5023$. Thus the grid and integer estimates
and both estimates in Proposition~\ref{chain:prop} apply.
For the grid witnesses the squared error and its contribution
in Section~\ref{sec:cut} satisfy
\[
 \mathcal E=2^{2000+16}W^{-16}2^{-4032}=2^{-2544},\qquad
 2^{17}P D_t\mathcal E W^4/\mathfrak B<2^{-3}.
\]
For $\log J>2^{22}$ we have $P<W$, $2^{3970}<W^{16}$,
$2^{2014}<W^8$ and $P^7+1026<W^{44}$. The second range
of the height estimates therefore applies directly.

Choose the height witnesses in this cone. Apply
Proposition~\ref{cut:one} first to $\mathcal T$ and then to
its intersection with the first witness output. The return
estimate in Section~\ref{sec:cut} uses
$\mathcal T\wedge K_1\leq Y_1$ to bound the loss in the second
input. With the gains $s_1=\theta_1-\gamma_1=48$ and
$s_2=\theta_2-\gamma_2=3\cdot62(238\cdot2^{35}+513/512)/16-280$ of
Section~\ref{sec:polar}, returning to $K_2+4a_0$ gives
\[
 D_t\mathscr R\leq
 \mathfrak B\left(10W^{-4}+\frac{42P}{48-24}
                              +\frac{206P}{s_2-24}\right).
\]
The two bounds contradict the first row of Lemma~\ref{strategy:rank}.

Consequently \eqref{tube:II} fails on a set in the ultrafilter.
There we may take $p$ arbitrarily large.
Proposition~\ref{tube:dichotomy} gives a single valuation and a
single root for all the tests. Applying
Proposition~\ref{transfer:conclusion} to them gives the result.
\end{proof}

\section{Return to the integer solutions}\label{sec:end}

We now compare the two estimates on the original real logarithms.
The short denominators use the real weights directly. For the other
denominators we use the factor $Z_*$ of \eqref{strategy:product}.

\begin{proof}[Proof of the upper bound in Theorem~\ref{intro:main}]
Suppose $m\geq T_2(8987)$ and $r(m)>1$.
Then $L=\log(3m)>2^{8987}\log 2>2^{8986}$, so Propositions~\ref{strategy:path} and~\ref{strategy:main} apply.

\emph{Short denominators.}
Since $\log(3j_i)=A_i\log m+\log3$,
\[
 E_i\leq \delta_i L+(q_i-r_i)\log3 .
\]
We may increase $D$ from $\max(q_1,q_2)$ to the stated
cap, as every factor of $\mathcal B_D$ is nondecreasing in $D$.
For the four possibilities in \eqref{strategy:short} the quantities
$(24D+8)D e$ are at most $.855680$, $.332800$, $.547200$, and
$.896000$, respectively. As $D\leq8$, we obtain
\[
 \mathcal B_D\leq .896+1600(16\log3+512)2^{-1500}<31/32.
\]
This contradicts Proposition~\ref{strategy:path}.

\emph{Rational slopes at one valuation.}
A rational of denominator at most $D_*$ outside $[0,1/2]$ has distance
at least $1/(2D_*)$ from that interval. Thus the two slopes in
Proposition~\ref{strategy:main}(ii) are precisely the first selections in
\eqref{strategy:select}. Both $C_1$ and $C_2$ occur in $Z_*$.
As $r>0$, \eqref{strategy:floor} implies
$\lfloor f+\mu\rfloor\leq F_0$ and hence $\mu<F_0+1-f<2$. Applying
Lemma~\ref{descent:integer} at both selected fractions gives
\[
 E_1+E_2\leq\log C_1+\log C_2+4D_*^2
 \leq\tfrac18\log Z+4D_*^2
 <\tfrac14\log t_{\rm ar}+4D_*^2 .
\]
The first inequality uses the lower bound in \eqref{descent:bound},
and the second uses the positivity of every extra integer factor of $Z$.
Since $f>F_0-1$ and $F_0=8D_*^2$, we conclude
\[
 \mathcal B_{D_*}
 <26D_*^2\left(\frac{1}{4(F_0-1)}
                  +\frac{12D_*^2}{2^{1500}}\right)
 =\frac{13}{16}+\frac{13}{16(F_0-1)}+312\cdot 2^{104-1500}
 <.813<5/6.
\]
Again this contradicts Proposition~\ref{strategy:path}.
\end{proof}

\section{Separation at finite height}\label{sec:finite}
For this section put
\[
 Q_m=\frac{3m+\sqrt{9m^2-4}}2,\qquad F_m=\log Q_m,\qquad
 R=2^{427},\quad H=3R/2,\quad \Delta=4094\cdot2^{-1369}.
\]
We prove a spacing estimate for the half lengths $F_m$.
The argument uses only the Markov equation and the integer calculation below.

\subsection{Primitive vectors and half lengths}\label{finite:words}
For $1\le a\le b$ the values at $b,2b$ of
$X^2-3abX+a^2+b^2$ are $a^2+(2-3a)b^2$ and
$a^2+(5-6a)b^2$. Both are negative unless $a=b=1$.
Thus for $m>2$ the other root is positive and smaller than $b$, and
$m>2b$. Exchanging either smaller entry increases the maximum.
Each exchange preserves the gcd of the changed entry with either
fixed entry, since $\gcd(3xy-z,x)=\gcd(z,x)$ and likewise for $y$.
Descent to $(1,1,1)$ proves pairwise coprimality. Equal entries would
both be one, forcing $m=1,2$. Hence each triple
above $(1,2,5)$ has just one predecessor, and the other two exchanges
give distinct successors. The descent from $(1,2,5)$ ends with
$(1,1,2)$ and $(1,1,1)$.

Start with the columns $(0,1),(1,1)$ and the respective matrices
\[
 X=\begin{pmatrix}2&1\\1&1\end{pmatrix},\qquad
 Y=\begin{pmatrix}3&4\\2&3\end{pmatrix}.
\]
Between consecutive columns $U,V$ with matrices $A,B$ insert $U+V$
with matrix $AB$. Adjacent determinants have absolute value one.
In a closed sector a primitive vector has nonnegative relatively prime
integral coordinates in the endpoint basis. If both are positive,
subtract the smaller from the larger to pass to the appropriate
subsector. Equality gives the inserted vector. Thus the insertions
label every interior primitive vector of $0\le p\le q$ exactly once.
The two initial traces are $3,6$, and $\Tr(XY)=15$.
For a determinant-one matrix $D$ of size two, direct multiplication
gives $D+D^{-1}=\Tr(D)I$. Applying this first to $A$ and then to
$B$ shows that the next
two traces are $\Tr(A)\Tr(AB)-\Tr(B)$ and
$\Tr(AB)\Tr(B)-\Tr(A)$. The traces divided by three consequently
give exactly the tree above, the original endpoints accounting for
maxima $1,2$. Write $F(P)=F_m$ at a vector labelled $m$.
For $P=aU+bV$ its matrix is a word with $a$ copies of $A$ and $b$
of $B$, by addition of the two multiplicities at insertion.

\begin{prop}\label{finite:gap}
For distinct primitive vectors $P,P'$ in this sector,
\[
 \max(F(P),F(P'))\le H\quad\Longrightarrow\quad
 |F(P)-F(P')|>\Delta .
\]
\end{prop}

\subsection{Interpolation on a sector}
Let $u,v,w$ be the labels of $U,V,U+V$. In an eigenbasis of $B$
with eigenvalues $Q_v,Q_v^{-1}$, the diagonal entries $x,y$ of $A$
satisfy
\[
 x+y=3u,\qquad Q_vx+Q_v^{-1}y=3w,\qquad
 xy=\frac{9(3uvw-u^2-w^2)}{9v^2-4}=\frac{9v^2}{9v^2-4}.
\]
Indeed the numerator in the product is obtained by multiplying
$3w-3uQ_v^{-1}$ and $3uQ_v-3w$. Since $2w>3uv$ we have $x>y>0$.
The off-diagonal entries have positive product $xy-1$, so rescaling
one basis vector makes them equal and positive. Both matrices are
now symmetric positive definite. For a product with nonnegative entries
the larger eigenvalue is at least the upper left entry, by the quadratic
formula. The latter entry is at least $x^a Q_v^b$.
Expanding a vector in orthogonal eigenvectors shows that a factor
increases Euclidean length by at most its larger eigenvalue. Applying
this successively to an eigenvector of the word gives
\[
 0\le aF_u+bF_v-F(P)\le a\log(Q_u/x)
 \le \frac{4a}{(9v^2-4)x(x-Q_u^{-1})}.
\]
Here $(Q_u-x)(x-Q_u^{-1})=xy-1$ and $\log t\le t-1$ by integration.
Taking instead the large eigendirection of $X$ at the initial pair
gives the diagonal entry $3+6/\sqrt5$ for $Y$. Hence
\[
 F(p,q)\ge(q-p)\log Q_1+p\log(3+6/\sqrt5)>.962q.
\]
For instance $Q_1>2.618$ and
$\sum_{j=0}^{10}.962^j/j!+.962^{11}/(11!(1-.962/12))<2.618$,
by bounding the successive ratios of the tail.

For $w>1024$ we claim that
\begin{equation}\label{finite:sector}
 0\le aF_u+bF_v-F(P)\le .61\min(a,b)/w^2 .
\end{equation}
Indeed $w<xv$ by the second trace equation and $x>y$.
If $v\ge2$ and $u\ge2$, then $x>3u/2\ge3$. If $u=1$, then
$v>341$, so $xy<1.001$ and $x>2.6$ since $x(3-x)$ decreases for
$x>1.5$ and is $1.04$ at $2.6$. For $v\ge2$ we get
\[
 \frac{4w^2}{(9v^2-4)x(x-Q_u^{-1})}
 <\frac12\frac{2.6}{2.6-.4}<.61.
\]
For $v=1$ we have $u>341$, $x>511$, $y/x=1.8/x^2<10^{-5}$ and
$Q_u^{-1}/x<10^{-4}$. Using $3w/x=Q_1+Q_1^{-1}y/x$ bounds the
same expression by $4(2.619+10^{-5})^2/(45(1-10^{-4}))<.61$.
Interchanging the two matrices gives the other bound.

\subsection{Two meshes and an integer lattice}
Stop inserting whenever the next label exceeds $2^h$. Since each new
maximum exceeds twice the preceding maximum, this procedure stops.
The mesh for $h=896$ refines the one for $h=846$. Use
$T=2^{1700}$ and $W=2^{96}$. At each coarse endpoint store the nearest
integer $c$ to $TF_u$ and at each fine endpoint the nearest integer $d$
to $WTF_u$. Both rounding errors are less than $.501$ by the interval
test below. Call the scale $T_0'$ and the integer column $c_i'$ on
either mesh, so $(T_0',c_i')=(T,c_i)$ or $(WT,d_i)$.

For an unordered pair of closed sectors take the union of its distinct
endpoints $U_i=(p_i,q_i)$, of cardinality $s=2,3$ or $4$. Expand $P$
in the first pair and $P'$ in the second, filling absent coordinates
by zero. Subtract the coefficients at each endpoint to get $z_i$.
The vector
\begin{equation}\label{finite:vector}
 v(z)=(q_1z_1,\ldots,q_sz_s,\textstyle\sum_i c_i'z_i),\qquad
 D(z)=\sum_i z_i U_i=P-P'
\end{equation}
has nonzero displacement $D(z)$ if $P\ne P'$. We test all integral
$z$ with this property, regardless of the signs of the coefficients.

\subsection{The coarse test}
Assume the hypotheses of Proposition~\ref{finite:gap} and
$|F(P)-F(P')|\le\Delta$. At a coarse endpoint put
$f=\lfloor(d-1)/T\rfloor$ and $e=Wc-d$. Then $f\le WF_u$ and
$|W(c-TF_u)-e|<1$. Use primes for quantities at the other endpoint.
For sector $i$ set $\kappa=\lceil .61WT/w^2\rceil$. Define $C_i$ by
\begin{equation}\label{finite:cost}
 C_i=\max_{(r,g,l,h)}
 \left\lceil10^{12}\frac{W^2r+2\max(l^2,h^2)}{g^2}\right\rceil
\end{equation}
over the three rows
\[
 (q^2,f,e-1,e+1),\quad ((q')^2,f',e'-1,e'+1),\quad
 (q^2+(q')^2,f+f'-1,e+e'-2,e+e'+2+\kappa).
\]
The denominators are positive by the lower bound on $F$.
Consider $(aq,bq',ac+bc'-TF(P))/H$. For $a\ge b$ use weights
$(a-b)f/(WH)$ and $b(f+f'-1)/(WH)$ on the first and third rows.
Their sum is $(af+bf'-b)/(WH)\le F(P)/H$, by
\eqref{finite:sector} and $.61W/w^2<1$. Give the origin the remaining
weight. In a row the first two coordinates are $W/g$ times
$(q,0),(0,q')$ or $(q,q')$, respectively, and the last coordinate
ranges over $[l/g,h/g]$. The resulting combinations contain the required
vector. Indeed the one-sided interpolation error multiplied by $WT$
lies in $[0,b\kappa]$, in addition to the two rounding errors.
For $b>a$ use the second and third rows with the roles exchanged.
The square of a weighted mean is bounded by the mean of the squares,
by expanding the weighted sum of squared deviations. Consequently
$C_i/10^{12}$ bounds the sum of the first two squared coordinates plus
twice the last square.

At a shared endpoint $(x-y)^2\le x^2+y^2$ for the nonnegative
horizontal contributions. For the two signed errors use
$(x-y)^2\le2x^2+2y^2$. Adding back the last coordinate
$T(F(P)-F(P'))$ gives
\[
 \|v(z)\|\le H\sqrt{(C_i+C_j)/10^{12}}+T\Delta .
\]
Put $K=1777777777777$. Since
$9K/(4\cdot10^{12})<(2-2^{-82})^2$ and
$T\Delta/R=4094/2^{96}<2^{-82}$,
\begin{equation}\label{finite:coarse}
 C_i+C_j\le K\quad\Longrightarrow\quad \|v(z)\|^2<4R^2=2^{856}.
\end{equation}

\subsection{The fine test}
In each parent sector select a closed child containing its vector.
This works also at endpoints. Put $x=1.5/.962$.
On either side $a+b\le aq+bq'<xR$. The minimum of $q+q'$ on the fine
mesh is $354$, so $\min(a,b)\le xR/354$.
Since $w>2^{896}$, the interpolation error multiplied by $WT$ is
at most $9.76\min(a,b)$. The two errors have the same sign and
their difference costs at most the larger one. The rounding errors
cost at most $1.002xR$ in all. As $WT\Delta=4094R$, we obtain
\begin{equation}\label{finite:fine}
 \|v(z)\|^2/R^2\le
 2x^2+\big[4094+(1.002+9.76/354)x\big]^2<2^{24}.
\end{equation}
Thus a lower bound of $2^{878}$ for the squared lengths with nonzero
displacement suffices on every child pair.

\subsection{An exact test for nonzero displacement}\label{finite:gram}
Write $B$ for the $s$ original rows in \eqref{finite:vector} and
$G_0=BB^{\mathsf t}$. Row $i$ has entries $q_i$ in column $i$ and
$c_i'$ in the last column. The rows are independent since $q_i>0$.
We give details so that row selection in this computation requires
no hypothesis about lattice reduction.

For any list of $s$ independent integral combinations, the determinant of
its Gram matrix is $\det G_0$ times the square of the determinant of
the coefficient matrix. Equality implies that the list is a basis,
since the adjugate gives an integral inverse. To test membership of a
row, divide its horizontal entries by the $q_i$, requiring zero
remainders, and check the last entry by substitution.

Let $R_0,\ldots,R_{s-1}$ be such a basis. Set $g_{-1}=1$ and
let $g_i$ be the leading Gram determinant through row $i$.
Subtract from $R_i$ its projections on the preceding orthogonalized
rows to obtain $R_i^*$. The change is unit triangular, so
$\|R_i^*\|^2=g_i/g_{i-1}$. Denote the coefficient of $R_i^*$ in
$R_j$ by $\mu_{ji}$ for $j\ge i$. The routine \texttt{gram} starts
with the ordinary Gram matrix. Just before step $i$ its remaining
square is $g_{i-1}$ times the Gram matrix of the vectors projected
off rows $0,\ldots,i-1$. In particular $G_{ii}=g_i$ and
$G_{ji}=g_i\mu_{ji}$. Projection off one more row replaces each
remaining entry by
$(G_{jk}g_i-G_{ji}G_{ik})/g_{i-1}$, proving the invariant.
These entries are integers. Indeed the projected scalar product
times the preceding determinant is the determinant bordered by row
$j$ and column $k$, as follows by subtracting the projection from
the last row.

The squared norm of $\sum_j a_jR_j$ is therefore
\begin{equation}\label{finite:enum}
 \sum_{i=0}^{s-1}
 \frac{(g_i a_i+\sum_{j>i}G_{ji}a_j)^2}{g_i g_{i-1}} .
\end{equation}
To test a lower bound $t$, start with budget $t-1$, since the norm
squared is integral. Choose $a_i$ in reverse order. With remaining
budget $r$, the absolute value of the numerator before squaring may
not exceed $\lfloor\sqrt{\lfloor r g_i g_{i-1}\rfloor}\rfloor$.
This gives the exact inclusive range in \texttt{test}. If all unchosen
rows have zero displacement and the current displacement is zero, the
subtree may be omitted. At a leaf just check the displacement.
Consequently \texttt{safe} returns true exactly when the required
lower bound holds for every vector of nonzero displacement.

The implementation used for the full count also uses two sufficient
tests. In the first one, let $i$ be the last nonzero coefficient.
If every row through $i$ has zero displacement, that index need
not be tested. For every other index the corresponding summand
in \eqref{finite:enum} is at least $g_i/g_{i-1}$. Rounding down gives a lower bound. A value below the threshold,
including zero, requires a further test.

The second test uses independent rows of a possibly smaller lattice.
Independence follows, for example, from independence of their
coefficient vectors modulo two. Any nonzero vector of the original
lattice can replace one row while preserving independence, by using a
position where its coefficient in this list is nonzero.
The new Gram determinant is at least $\det G_0$ and at most the
product of the squared lengths, by orthogonalization. Thus it suffices
that the product of the largest $s-1$ squared lengths in the list,
multiplied by $t$, be at most
\[
 \det G_0=\left(\prod_i q_i^2\right)
 \left(1+\sum_i(c_i'/q_i)^2\right).
\]
To obtain the identity factor out the diagonal on both sides and
expand the remaining determinant by columns. Any term with two
columns from the rank-one summand vanishes.
When $s=4$, $c_i'>.96T_0'q_i$ by the support and rounding bounds,
so $\det G_0>3(T_0'\prod_i q_i)^2$. If $b_i$ is the largest bit length
of an absolute entry in row $i$, the product of any three lengths is
less than $16\cdot2^{\sum b_i-\min b_i}$ since $5^{3/2}<16$.
This gives a preliminary integer test. All these tests use rows
reconstructed from the integer coefficients. Failure to certify a
coarse pair calls for testing its whole set of child pairs.

\subsection{The finite calculation}\label{finite:run}
We give the bounds and loop limits for the calculation.
The columns are indexed from zero. Let $I_i$ be the fine index
of coarse endpoint $i$. The child indices of coarse sector $i$ are
$I_i,\ldots,I_{i+1}-1$. The coarse and fine meshes have $62\,385$
and $69\,960$ sectors, respectively. Test $i\le j$ on the coarse
mesh. For $C_i+C_j>K$ use the children regardless of the coarse
result. Otherwise require the lower bound $2^{856}$ or pass the pair
to the children. On the fine mesh test all $a\le b$ in the two
specified index ranges, with lower bound $2^{878}$.

Here is the count from the integer computation with the two sufficient
tests. For an interval $[l,h)$ of first indices the number of pairs is
$\sum_{i=l}^{h-1}(62385-i)=(h-l)(124771-l-h)/2$.
The last column counts children of the pairs for which the coarse
length test alone was inconclusive.
\begin{center}
\begin{tabular}{rrrr}
\toprule
First indices & Coarse pairs & Inconclusive & Child pairs\\
\midrule
$[0,1243)$ & $76\,772\,652$ & $50$ & $587$\\
$[1243,19749)$ & $960\,267\,087$ & $878$ & $1\,536$\\
$[19749,62385)$ & $908\,935\,566$ & $1\,641$ & $2\,983$\\
\midrule
Total & $1\,945\,975\,305$ & $2\,569$ & $5\,106$\\
\bottomrule
\end{tabular}
\end{center}
There are $175\,864\,484$ pairs with $C_i+C_j>K$.
To count their children, put $n_i=I_{i+1}-I_i$ and sum
$n_i n_j$ for $i<j$ and $n_i(n_i+1)/2$ for $i=j$ under this
condition. This gives $221\,438\,868$ pairs, of which $544$ already
occur in the last column. Thus the number of distinct fine pairs
tested was $221\,438\,868+5\,106-544=221\,443\,430$.
Of the first set, $63$ needed fresh bases from the original rows.
The smallest integral lower bounds in these $63$ tests and in the three
batches in the last column had bit lengths $912,909,907,908$,
respectively. All required fine pairs attained $2^{878}$.
These figures refer to the full calculation with integer Gram and
volume tests. Appendix~\ref{sec:code} gives an independent exhaustive
procedure for the same inequalities. Its exact enumeration can certify
additional coarse pairs, so the number of child tests can decrease.
Applying that enumeration to the $2\,569$ inconclusive pairs certifies
a further $855$. Of the children of the remaining $1\,714$ pairs,
$3\,714$ lie outside the region $C_i+C_j>K$.
The exhaustive procedure therefore needs $221\,442\,582$ fine tests.

\begin{proof}[Proof of Proposition~\ref{finite:gap}]
If two distinct vectors violate the assertion, take their coarse sectors.
Their displacement is nonzero by \eqref{finite:vector}. If the coarse
bound applies and was certified, \eqref{finite:coarse} contradicts it.
Every other pair has all its children certified. The displacement is
unchanged in the child bases, contradicting \eqref{finite:fine}.
\end{proof}

\begin{proof}[Proof of the lower bound in Theorem~\ref{intro:main}]
For $m\le2^k$ we have $F_m<\log(3m)\le H$. Two different triples
with this maximum give distinct vectors with the same half length,
contrary to Proposition~\ref{finite:gap}. For the conversion to tower
notation the interval calculation in Appendix~\ref{sec:code} gives
\[
 0<\log_2\log_2 k-8.741850290809137075237011365<10^{-27}.
\]
Exponentiating three times gives the asserted strict comparison.
\end{proof}

\appendix
\section{An integer verification of the spacing estimate}\label{sec:code}
For clarity, the logarithm routine works with integer endpoints
in units of $1/S$, where $S=2^{1920}$.  A lower endpoint $a$
becomes $\lfloor\sqrt{Sa}\rfloor$ under a square root, and we
add one to the analogous integer for the upper endpoint.
After thirty steps let $z$ be the exact root and put
$t=(z-1)/(z+1)$.  This map is increasing, so the two rounded
quotients enclose $t$.  The test $0\le t<2^{-20}$ makes the
tail estimate uniform.  Integrating the finite geometric sum
for $(1-u^2)^{-1}$ from $0$ to $t$ gives
\[
 0\le 2^{-31}\log(z^{2^{30}})
       -\sum_{j=0}^{49}\frac{t^{2j+1}}{2j+1}
 \le \frac{t^{101}}{1-t^2}<S^{-1}.
\]
Thus one extra unit in the upper sum suffices, in addition to
rounding every product and quotient outwards.  In the call for
a ray, the integer square root followed by division by two
gives the floor of $S Q_m$ exactly, since taking a floor before
division by a positive integer does not change the final floor.
The two endpoint tests certify the same nearest integer.

In \texttt{height}, the lower quotient gives a candidate $k$ and the
test on $k+1$ supplies the opposite inequality. The next two applications
of the logarithm divide by an interval for $\log 2$, using its upper
endpoint in the lower bound. The integer $v$ is the numerator of the
displayed decimal with denominator $10^{27}$.

The listing is also attached as \texttt{VerifyMarkov.py}. Run
\texttt{sage -python VerifyMarkov.py} with assertions enabled.
The optional arguments $l,h$ restrict the first index to $[l,h)$.
For a complete check use disjoint intervals covering $[0,62385)$
and require \texttt{PASS} on every interval. No stored basis, grid,
or short-vector list is read. This direct check is computationally
expensive. SageMath proposes a short basis. The code checks its
membership and determinant independently, then uses
\eqref{finite:enum}. If SageMath is absent the listing uses elementary
row operations. Subtracting a multiple of an earlier row changes no
leading Gram determinant. A swap at position $k$ changes only the
determinant through $k-1$, replacing it by
$(g_k g_{k-2}+G_{k,k-1}^2)/g_{k-1}$ by orthogonal projection.
The swap test decreases this positive integer, so the product of the
leading determinants decreases at each swap. Between swaps the index
increases. This proves termination of the fallback reduction.

The separate attachment \texttt{VerifyCorners.py} evaluates the
rational recursions of Section~\ref{sec:law} for both rows of
Section~\ref{sec:strategy}. It runs with the same interpreter.
Both files are included literally in the source.

\begin{VerbatimOut}{\jobname.corners.tmp}
#!/usr/bin/env python3
"""Integer and rational checks for the two corner counts. Run with sage -python VerifyCorners.py."""
from fractions import Fraction as F
from functools import lru_cache
from math import ceil, factorial, floor, isqrt, prod

if not __debug__:
    raise SystemExit("Assertions are needed")

def p(n):
    return F(2) ** n

def bound(x, digits=13):
    q = ceil(x * 10**digits)
    return f'{q // 10**digits}.{q 

def logceil(q):
    q=F(q)
    l=q.numerator.bit_length()-q.denominator.bit_length()
    l+=int(p(l)<q)
    assert p(l-1)<q<=p(l)
    return l

def basic_bounds():
    def exponential(x):
        t=sum(x**i/factorial(i) for i in range(17))
        return t,t+x**17/factorial(17)/(1-x/18)
    low,hi=F('.693'),F('.694')
    assert exponential(low)[1]<2<exponential(hi)[0] and exponential(F('1.1'))[0]>3
    # pi/4 = atan(1/2)+atan(1/3)
    def pi(n):
        return 4*sum((-1)**k*(F(1,2)**(2*k+1)+F(1,3)**(2*k+1))/(2*k+1) for k in range(n+1))
    assert 2*pi(16)*CL**2 < 1 < 2*pi(17)*CH**2
    assert 3*p(353)<3**256 and 2*(p(19)+405)<p(21) and 394*hi<400
    for c,b,s in [(64,4096,17),(36,8192,145)]:
        assert p(17)*F('1.1')/c**2+5-F(b,c)+(logceil(9*c*c)+s)*hi<0
    for v in [F(1,2),F(24,25),F(5,6),F('.66'),F('.56'),F('.71'),F('.69')]:
        assert v*v/(1+v*v)**2>=F(4,25) and v*v/(1+v*v)>F(1,16)
    assert 375*64*p(-120)<p(-103) and 579*16*p(-120)<p(-105)
    z=F(5,6)
    bad=329*47*5*(3*p(-76)+2*p(641-1400)+2*p(-90))
    assert z**46*p(-328)*F('.56')>p(-342) and bad<p(-53) and bad*p(26)<p(-26)
    assert 149+160<=328 and 240<=328
    assert (F('.9999')+p(-160))**2<1-p(-47)-p(-660) and 64+p(-47)<65
    assert 780*20**3*3*65*p(-228)/6<p(-199)
    assert p(-320)/(F('.01')-p(-90))**2<p(-300)
    assert F('.9999')*F('12.21')>F('12.17') and F('12.25')**2/2<109*low
    assert CL*F('.04')*p(-109)-p(-199)-p(-300)>p(-116)
    assert p(-145)/(1024*F('12.1')-12288)**2+p(-440)<p(-158)
    mass=1-F(1,25)-F(8,9)-p(-13)-p(-16)-p(-26)
    value=sum(min(p(20),F('.24')**2/z**(2*i)) for i in range(47))
    assert 1024*z**46<F('.24') and z*F('.24')==F('.20')
    assert mass>F('.0709') and value<3569992 and mass>fixed*value
    print('main widths, bad union log, lower bound on group mass in units of 1e-12',329*47*5,logceil(bad),floor(mass/value*10**12))
    ds,dt,h=F('5e-8'),F('2e-7'),p(-26)
    assert p(-27)+5*p(-150)<h
    for x,tol in ((F('.2'),ds),(F('.06'),dt),(F('.072'),F('.00001')),(F('.36'),F('.00001'))):
        assert (x-tol)**2 < x*x-h < x*x+h < (x+tol)**2
    assert dt+F('1.5')*ds<mu*F('.19999') and h+F('.361')*ds+F('.24')*dt<mu*F('.19999')*F('.05999')
    assert 11*p(44-320)<p(-270) and 11*F('.361')**2<32
    d=p(-19)
    err=27*780**3*3*32*p(-135)/(6*d**3)+27*p(-300)/(d-3*p(-160))**2
    assert 2*d<e and F('.251')+2*d<D and err<p(-30) and (40*p(320))**2/p(1400)<p(-740)
    print('main normal comparison log',logceil(err))

# Positive series, not quadrature. For x in [0,3], H(x)=exp(x^2/2) int_0^x exp(-s^2/2) ds
# solves H'=1+x H. Both that series and E=exp(x^2/2) use successive ratios x^2/(2k+i).
# Every step rounds outward to multiples of 10^-26. After k=40 the tail is < the last term.
CL,CH=F('.39894'),F('.39895')
unit=10**26
K=2000
fixed=F(19,10**9)
e=F('0.000004')
mu=F('0.00002')
D=F('0.2512')
eps=p(-30)
def down(x,n):
    return F(floor(x*10**n),10**n)
def up(x,n):
    return F(ceil(x*10**n),10**n)

@lru_cache(None)
def series(j,i):
    assert j>=0 and i in [0,1] and unit
    a=b=l=r=unit if i==0 else unit*j//K
    for k in range(1,41):
        div=K*K*(2*k+i)
        a=a*j*j//div
        b=-((-b*j*j)//div)
        l+=a
        r+=b
    # Only E's lower bound will be used above 3.
    return F(l,unit), (F(r+b,unit) if j<=3*K else None)

@lru_cache(None)
def lookup(j,mode):
    E,EE=series(j,0)
    if mode=='phi':
        assert EE is not None
        return down(CL/EE,12)
    if j>=3*K:
        return up(CH*K/(E*j),12) if mode=='hi' else F(0)
    H,HH=series(j,1)
    if mode=='hi':
        return up(F(1,2)-CL*H/EE,12)
    assert mode=='lo'
    return down(F(1,2)-CH*HH/E,12)

def tail(x):
    assert x>=0
    return lookup(floor(x*K),'hi')

def lower(n,v):
    if n<0:
        return F(1,2)
    assert v>0
    # ceil(sqrt(w)) equals isqrt(ceil(w)-1)+1 for w>0.
    w=(n*K)**2/v
    j=1+isqrt(ceil(w)-1) if n else 0
    assert w<=j*j and (j==0 or (j-1)**2<w)
    return lookup(j,'lo')

def rectangle():
    a,b,c=F('.19999'),F('.24001'),F('.36001')
    r=lower(D,2*a*a)
    def cost(x,t):
        return tail((F(x)-e)/t)
    num=r-cost('.15',b)*cost('.4012',b)-cost('.58',b)-2*cost('.95',c)-eps
    first=r-2*cost('1.2',b)-2*cost('.23',F('.07201'))-eps
    second=lower(D,a*a)-2*cost('2.4',c)-2*cost('.23',F('.07201'))-eps
    checks=[down(m,8) for m in (num,first,second)]
    print('basic probability floors in units of 1e-8',*[int(q*10**8) for q in checks])
    assert checks==list(map(F,['.15836607','.18560481','.10293525']))
    return checks[0],checks[1]**10*checks[2]**9

B=[300,500,750,950,1100,1250,1500]
R=[0,240,450,640,820,940,1000]
# Thousandths. Paired centres in rows of the b partition.
centres=[
'11 11 31 30 49 48 66 66 79 96 87 114',
'17 16 49 47 77 75 103 102 124 149 136 178',
'23 22 66 65 104 102 140 139 168 203 186 241',
'28 27 80 78 126 123 168 168 203 245 224 291',
'32 31 91 89 144 141 193 193 233 281 256 334',
'37 36 107 104 169 165 226 226 272 329 300 390']
def intervals(x,y,j):
    for m in range(x,y,j):
        yield F(m,1000)-mu,F(min(m+j,y),1000)+mu

def boxes():
    counters=[0,0]
    zmargin=F(1)
    tmargin=F(1)
    rows=[]
    for i,pairs in enumerate(centres):
        centres_row=[F(int(k),1000) for k in pairs.split()]
        assert len(centres_row)==12
        cost=0
        for j in range(6):
            C=centres_row[2*j:2*j+2]
            left,right=([c+f for c in C] for f in [F('-.0045'),F('.0045')])
            assert min(left)>0 and max(right)<F('.75')
            worst=1
            for b,B1 in intervals(B[i],B[i+1],25):
                for v,V in intervals(R[j],R[j+1],25):
                    V=min(V,1)
                    assert abs(v)<=V and b>0
                    g1=2-V*V
                    g2=max(F(0),b-V,v-B1)**2+2*(1-V*V)
                    def deficit(idx):
                        return D-min(v*left[idx]/B1,v*right[idx]/b)
                    n1,n2=deficit(0),deficit(1)
                    cT=D+F('.24')-e-V*right[0]/b
                    assert cT>0
                    tmargin=min(tmargin,cT)
                    for s,S in intervals(200,240,5):
                        counters[0]+=1
                        if not g2:
                            assert n2<0
                            counters[1]+=1
                            zmargin=min(zmargin,-n2)
                        def strip(A):
                            return (F('.009')-2*e)*min(lookup(ceil(K*A/t),'phi')/t for t in (s*b,S*B1))
                        q1,q2=strip(right[0]),strip(right[1])
                        p1,p2=lower(n1,g1*s*s),lower(n2,g2*s*s)
                        loss=tail((F('.24')-e)/S)*tail(cT/S)+tail((F('.64')-e)/S)
                        test=down(q1*(p1-loss)-eps,10)
                        first=down(q1*p1-2*tail((F('1.2')-e)/S)-eps,10)
                        second=down(q2*p2-2*tail((F('2.4')-e)/(S*B1))-eps,10)
                        assert min(test,first,second)>0
                        worst=min(worst,test*first**9*second**9)
            cost+=2/worst
        rows.append(cost)
    print('all / zero-variance boxes',*counters,'strict margins, zero variance / T, in units of 1e-8',
          floor(zmargin*10**8),floor(tmargin*10**8))
    assert counters==[16512,16]
    return rows

def grid(groups,P,mesh,nt,vertical,theta):
    a=p(-18)/P
    duration=nt*8*a
    common=loss=1
    nc=sum(map(len,groups))
    for k,group in enumerate(groups):
        sw=sum(F(1,d) for _,d,_,_ in group)
        sh=sum(h/d for h,d,_,_ in group)
        span=0
        for h,d,ax,ay in group:
            u,v=sw*h/sh, (F(1) if k==0 else min(F(1),h*vertical))
            gap=d*mesh
            lx,x=map(F,ax)
            ly,y=map(F,ay)
            assert h<=v<=1 and x*h+gap+u*duration<4*h
            assert y*h+gap+v*duration<min(3*h,4*v)
            assert P*h/d>p(23) and 2*gap+16*a<h/1000
            if nc in (20,21):
                assert gap*F(1023,1024)<gap-32*a
            else:
                assert gap+32*a==1/P
            loss*=1+ceil((lx*h+u*duration)/gap)
            sy=1+ceil((ly*h+v*duration)/gap)
            common*=sy
            span+=lx*h/d
        common*=len(group)+ceil((span+sw*duration)/mesh)
    tax=8*nc*nt*loss/P**560
    return common,loss,tax,nt*theta**nc

def main_count(tiny):
    P=p(173)
    groups=[[(p(-62),1,('.73','.58'),('1.9','.95'))],[]]
    for j,n in enumerate([0]+[54]*5+[56]*2+[111]+[134]*6+[149]*2+[54,134]):
        h=p(-n)*F({56:'.66',111:'.56',134:'.71',149:'.69'}.get(n,'1'))
        d=1 if j<17 else 8
        ax=('4.8','2.4') if n>=134 else (('.88','.64') if not tiny and j==0 else ('2.4','1.2'))
        ay=('.46','.23') if tiny else ('.009','.75')
        groups[1].append((h,d,ax,ay))
    theta=F(sum(range(1,1023)),1024**2)
    assert theta==F(1022*1023,2*1024**2)

    common,loss,tax,mass=grid(groups,P,1/P,p(125),p(50),theta)
    sizes=(logceil(loss),logceil(common),logceil(tax))
    print('corner logs',*sizes)
    assert sizes==((1636,1868,-95111) if tiny else (1635,1760,-95113))
    assert tax<p(11-1868)
    return (p(13-1868)*common/mass+p(-740))/fixed

def trace_count():
    q=F(24,25)
    err=2*329*252*(p(-85)+p(341-800)+p(-290))
    assert err<p(-64) and q**251>p(-15) and 8192*q**251<F(7,24)
    assert 1-F(1,12)-F(5,6)-p(-13)-p(26)*err>F('1.28')*p(-34)*sum((F(7,24)*q**(-i))**2 for i in range(252))
    tol=p(-14)
    assert 27*780**3*3*32*p(-103)/(6*tol**3)+27*p(-100)/(tol-3*p(-42))**2<p(-20)
    assert (F('.2799')+p(-50))**2<F('.28')**2-p(-20)-p(-340)
    assert F('.3958')**2<2*F('.2799')**2 and F(12,5)*F(7,24)**2+p(-20)<F('.453')**2
    inner=prod(1-2*tail((F(x)-2*tol)/F('.453')) for x in ('1.2','.75'))
    for sd,claim in [('.3958','.207'),('.2799','.1289')]:
        assert inner/2-F(1,2)+lower(F('.251')+2*tol,F(sd)**2)-p(-20)>F(claim)
    B,P=p(69),p(150)
    base=p(-34)*F('.207')**10*F('.1289')**7
    assert (34*p(256))**2/p(800)<F('.03')*base
    results=[]
    for j in range(27):
        rows=[[68],[0]+[65]*12+[65-j]*3]
        groups=[[(p(-n),1,('2.4','1.2'),('1.5','.75')) for n in row] for row in rows]
        common,loss,tax,mass=grid(groups,P,(1-p(-13))/P,p(97),B/4096,F(1023,2048))
        assert loss<(64*P)**19 and tax<p(11-1845)
        V=11+logceil(4*common/(mass*F(5,4)*base))
        results.append((logceil(common),V,logceil(tax),logceil(loss)))
    ends=tuple(map(max,zip(*results)))
    assert ends==(1831,1841,-82288,1607)
    print('trace A max across 27 band tables',*ends)

if __name__=='__main__':
    basic_bounds()
    base,small=rectangle()
    terms=[main_count(True)/(base*small)]
    fee=main_count(False)/base
    terms.extend(fee*r for r in boxes())
    print('V=1868 row shares, both signs',*[bound(m,10) for m in terms])
    print('V=1868 total upper',bound(sum(terms)))
    assert sum(terms)<F('.074')
    assert 8*p(-18)*3*p(11-1868)==3*p(-1868)/16
    trace_count()
    print('All rational bounds passed')
\end{VerbatimOut}
\embedfile[filespec={VerifyCorners.py},mimetype={text/plain}]{\jobname.corners.tmp}
\begin{VerbatimOut}{\jobname.spacing.tmp}
# sage -python VerifyMarkov.py [lo hi]
if not __debug__: raise RuntimeError("Enable assertions")
from math import isqrt
S, T, W = 1 << 1920, 1 << 1700, 1 << 96
K = 1777777777777

def up(a, b):
    return -(-a // b)

def logbox(a, b):
    assert S <= a <= b
    for _ in range(30):
        a, b = isqrt(a << 1920), isqrt(b << 1920) + 1
    l, h = (a-S)*S//(a+S), up((b-S)*S, b+S)
    assert 0 <= l <= h < S >> 20
    c, d = l*l >> 1920, (h*h >> 1920)+1
    x, y = 0, 1
    for j in range(1, 100, 2):
        x, y = x + l//j, y + up(h, j)
        l, h = l*c >> 1920, (h*d >> 1920)+1
    return x << 31, y << 31

def height():
    l, h = logbox(2*S, 2*S)
    a, b = logbox(3*S, 3*S)
    H = 3 << 426
    k = (H*S-b)//h
    assert (k+1)*l+a > H*S
    x = y = k*S
    for _ in range(2):
        a, b = logbox(x, y)
        x, y = a*S//h, up(b*S, l)
    v = 8741850290809137075237011365
    assert S*v < 10**27*x <= 10**27*y < S*(v+1)
    print("k", k, "tower parameter", v, "/ 10^27")

def rays():
    stack = [((0,1,1), (1,1,2), 1)]
    while stack:
        A, B, u = stack.pop()
        p, q, m = A
        r, s, n = B
        w = 3*m*n-u
        if w > 1 << 896:
            yield A
        else:
            C = (p+r, q+s, w)
            stack.extend([(C,B,m), (A,C,n)])
    yield (1,1,2)

def vertex(P):
    p, q, m = P
    a = (3*m*S + isqrt((9*m*m-4)*S*S))//2
    l, h = logbox(a, a+1)
    def nearest(t):
        c = (2*l*t+S)//(2*S)
        assert 2*max(c*S-l*t, h*t-c*S) < S
        return c
    return (p, q, m, nearest(T*W), nearest(T) if m <= 1 << 846 else None)

def price(A, B):
    p, q, m, d, c = A
    r, s, n, b, a = B
    D = 9*m*m*n*n-4*(m*m+n*n)
    w = (3*m*n+isqrt(D))//2
    assert w > 1 << 846 and w*w-3*m*n*w+m*m+n*n == 0
    f, g, e, u = (d-1)//T, (b-1)//T, W*c-d, W*a-b
    t = up(61*W*T, 100*w*w)
    def cost(r, z, v):
        assert z > 0
        return up(10**12*(W*W*r+2*v*v), z*z)
    return max(cost(q*q, f, abs(e)+1), cost(s*s, g, abs(u)+1),
               cost(q*q+s*s, f+g-1, max(abs(e+u-2), abs(e+u+2+t))))

def grids(V):
    I = [i for i, v in enumerate(V) if v[4] is not None]
    assert len(V) == 69961 and len(I) == 62386
    assert I[0] == 0 and I[-1] == 69960
    assert min(a[1]+b[1] for a,b in zip(V,V[1:])) >= 354
    C = [V[i] for i in I]
    Z = [price(a,b) for a,b in zip(C,C[1:])]
    def rows(A, j):
        return [(v[0], v[1], v[j]) for v in A]
    return I, Z, rows(C,4), rows(V,3)

from fractions import Fraction as Q
import sys
try:
    from sage.all import ZZ, matrix
except ImportError:
    matrix = None

def gram(B):
    n = len(B)
    G = [[sum(x*y for x,y in zip(a,b)) for b in B] for a in B]
    h = 1
    for i in range(n):
        g = G[i][i]
        assert g > 0
        for j in range(i+1,n):
            for k in range(i+1,n):
                z, r = divmod(G[j][k]*g-G[j][i]*G[i][k], h)
                assert r == 0
                G[j][k] = z
        h = g
    return G

def basis(B):
    if matrix is not None:
        return [list(map(int,r)) for r in matrix(ZZ,B).LLL()]
    B = [r[:] for r in B]
    k = 1
    while k < len(B):
        G = gram(B)
        for j in reversed(range(k)):
            g = G[j][j]
            z = (2*G[k][j]+g)//(2*g)
            if z:
                B[k] = [x-z*y for x,y in zip(B[k],B[j])]
                for i in range(j+1):
                    G[k][i] -= z*G[j][i]
        h = G[k-2][k-2] if k >= 2 else 1
        if 4*(G[k][k]*h+G[k][k-1]**2) < 3*G[k-1][k-1]**2:
            B[k-1], B[k] = B[k], B[k-1]
            k = max(1,k-1)
        else:
            k += 1
    return B

def safe(A, i, j, t):
    V = [A[k] for k in sorted({i,i+1,j,j+1})]
    n = len(V)
    B = [[q*int(h==k) for h in range(n)]+[c] for k,(p,q,c) in enumerate(V)]
    R = basis(B)
    assert len(R) == n and all(len(r) == n+1 for r in R)
    G = gram(R)
    assert G[-1][-1] == gram(B)[-1][-1]
    D = []
    for row in R:
        z = [x//q for x,(p,q,c) in zip(row,V)]
        assert all(row[h] == z[h]*V[h][1] for h in range(n))
        def coord(k):
            return sum(a*v[k] for a,v in zip(z,V))
        assert row[n] == coord(2)
        D.append((coord(0),coord(1)))
    z = [0]*n
    def test(k, x, y, r):
        if k < 0:
            return x == y == 0
        if x == y == 0 and not any(a or b for a,b in D[:k+1]):
            return True
        g = G[k][k]
        d = g*(G[k-1][k-1] if k else 1)
        u = sum(z[j]*G[j][k] for j in range(k+1,n))
        h = isqrt(int(r*d))
        for a in range(up(-h-u,g), (h-u)//g+1):
            z[k] = a
            if not test(k-1, x+a*D[k][0], y+a*D[k][1], r-Q((g*a+u)**2,d)):
                return False
        return True
    return test(n-1,0,0,Q(t-1))

def verify(lo=0, hi=62385):
    assert 0 <= lo < hi <= 62385
    height()
    I,Z,C,F = grids(list(map(vertex,rays())))
    count = fine = 0
    for i in range(lo,hi):
        for j in range(i,len(Z)):
            count += 1
            if Z[i]+Z[j] <= K and safe(C,i,j,1<<856):
                continue
            for a in range(I[i],I[i+1]):
                for b in range(max(a,I[j]),I[j+1]):
                    assert safe(F,a,b,1<<878), (i,j,a,b)
                    fine += 1
    assert 2*count == (hi-lo)*(124771-lo-hi)
    print("PASS", lo, hi, count, fine)

if __name__ == "__main__":
    verify(*map(int,sys.argv[1:]))
\end{VerbatimOut}
\embedfile[filespec={VerifyMarkov.py},mimetype={text/plain}]{\jobname.spacing.tmp}
\VerbatimInput[fontsize=\footnotesize,baselinestretch=0.98]{\jobname.spacing.tmp}


\begin{thebibliography}{FLLT26}
\bibitem[Aig13]{Aigner}
M.~Aigner,
\href{https://doi.org/10.1007/978-3-319-00888-2}{\emph{Markov's Theorem and 100 Years of the Uniqueness Conjecture}},
Springer, Cham, 2013.

\bibitem[Bar96]{Baragar}
A.~Baragar,
\href{https://doi.org/10.4153/CMB-1996-001-x}{\emph{On the unicity conjecture for Markoff numbers}},
Canad. Math. Bull. \textbf{39} (1996), 3--9.

\bibitem[But98]{Button}
J.~O.~Button,
\href{https://doi.org/10.1112/S0024610798006292}{\emph{The uniqueness of the prime Markoff numbers}},
J. London Math. Soc. (2) \textbf{58} (1998), 9--17.

\bibitem[But01]{ButtonII}
J.~O.~Button,
\href{https://doi.org/10.1006/jnth.2000.2578}{\emph{Markoff numbers, principal ideals and continued fraction expansions}},
J. Number Theory \textbf{87} (2001), 77--95.

\bibitem[Che26]{Chen} W.~Y.~Chen, \emph{Almost all Markoff numbers are unique},
\href{https://hexagonmath.org/2610.00281v2}{Hexagon 2610.00281v2}, 2026.

\bibitem[Doa26a]{DoanIV}
N.~M.~Doan, \emph{A conditional proof of Markoff uniqueness},
\href{https://hexagonmath.org/2612.00839v4}{Hexagon 2612.00839v4}, 2026.

\bibitem[Doa26b]{Doan} N.~M.~Doan, \emph{Uniqueness of Markoff numbers},
\href{https://hexagonmath.org/2612.00839v5}{Hexagon 2612.00839v5}, 2026.

\bibitem[FLLT26]{FLLT} Z.~Fang, J.~Li, W.~Liao and Q.~Tang,
\emph{On the Markov uniqueness conjecture},
\href{https://hexagonmath.org/2612.05259v3}{Hexagon 2612.05259v3}, 2026.

\bibitem[FT26]{FT} Z.~Fang and Q.~Tang, \emph{On the Markov uniqueness conjecture},
\href{https://hexagonmath.org/2612.05259v2}{Hexagon 2612.05259v2}, 2026.

\bibitem[Fro13]{Frob} G.~Frobenius, \emph{\"Uber die Markoffschen Zahlen},
Sitzungsber. K\"onigl. Preuss. Akad. Wiss. Berlin (1913), 458--487.

\bibitem[Hef26]{HefRank}
E.~F.~W.~Heffern, \emph{Algorithm XXXX: Certifying uniqueness of the first 2.627 decillion Markov numbers by lattice reduction},
\href{https://hexagonmath.org/2612.01100v1}{Hexagon 2612.01100v1}, 2026.

\bibitem[LT07]{LT}
M.~L.~Lang and S.~P.~Tan,
\href{https://doi.org/10.1007/s10711-007-9189-x}{\emph{A simple proof of the Markoff conjecture for prime powers}},
Geom. Dedicata \textbf{129} (2007), 15--22.

\bibitem[LT26]{TL} Z.~Lu and Q.~Tang, \emph{On the generalized Markov uniqueness conjecture},
\href{https://hexagonmath.org/2612.05371v4}{Hexagon 2612.05371v4}, 2026.

\bibitem[Mar79]{MarkoffI}
A.~Markoff,
\href{https://doi.org/10.1007/BF02086269}{\emph{Sur les formes quadratiques binaires ind\'efinies}},
Math. Ann. \textbf{15} (1879), 381--406.

\bibitem[Mar80]{MarkoffII}
A.~Markoff,
\href{https://doi.org/10.1007/BF01446234}{\emph{Sur les formes quadratiques binaires ind\'efinies (second m\'emoire)}},
Math. Ann. \textbf{17} (1880), 379--399.

\bibitem[MR95]{MR}
G.~McShane and I.~Rivin,
\href{https://doi.org/10.1155/S1073792895000055}{\emph{A norm on homology of surfaces and counting simple geodesics}},
Int. Math. Res. Not. (1995), no.~2, 61--69.

\bibitem[OAI26]{ATG} OpenAI, \href{https://github.com/openai/math/tree/main/preprints/Arithmetic-tensor-geometry-December-11-2026}{\emph{Arithmetic tensor geometry}}, 2026.

\bibitem[Sch96]{Schmutz}
P.~Schmutz,
\href{https://doi.org/10.1007/BF01444218}{\emph{Systoles of arithmetic surfaces and the Markoff spectrum}},
Math. Ann. \textbf{305} (1996), 191--203.

\bibitem[Ser26]{Lean}
L.~Sernau with Claude, \emph{abc-lean}, Lean development based on the work of Alp\"oge and collaborators,
\href{https://github.com/lsernau/abc-lean/tree/6b1a33c1a32933e35fb9584b09ac00f74f4eea16}{commit \texttt{6b1a33c1a329}},
18 December 2026.

\bibitem[Sut26]{Sutherland}
A.~V.~Sutherland,
\href{https://math.mit.edu/~drew/abc-lean/}{\emph{Lean verification of lsernau/abc-lean}},
MIT, 20 December 2026.

\bibitem[Tan26]{Tang}
Q.~Tang, \emph{On the Markov Uniqueness Conjecture},
\href{https://hexagonmath.org/2612.05259v1}{Hexagon 2612.05259v1}, 2026.

\bibitem[TZ26]{TZ}
H.~Tan and Y.~Zhang,
\emph{A computational verification of the Markov uniqueness conjecture for $z\leq 10^{500000}$},
\href{https://arxiv.org/abs/2611.01007v1}{arXiv:2611.01007v1}, 2026.

\bibitem[Zag82]{Zagier}
D.~Zagier,
\href{https://doi.org/10.1090/S0025-5718-1982-0669663-7}{\emph{On the number of Markoff numbers below a given bound}},
Math. Comp. \textbf{39} (1982), 709--723.

\bibitem[Zha07]{Zhang}
Y.~Zhang,
\href{https://doi.org/10.4064/aa128-3-7}{\emph{Congruence and uniqueness of certain Markoff numbers}},
Acta Arith. \textbf{128} (2007), 295--301.
\end{thebibliography}
\end{document}